\documentclass[11pt,oneside]{article}

\usepackage[paperwidth=7in,paperheight=10in,inner=.8in,outer=.8in,top=.8in,bottom=.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable,tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=green!45!black,
  urlcolor=blue!55!black,
  pdftitle={Almost-All Order-Four Tensor Isomorphism, Characteristic-Zero Odd-Order Inversion Obstructions, and Partitioned Order Reductions},
  pdfauthor={David Ganz}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\Mat}{\mathrm{Mat}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\Iso}{\mathrm{Iso}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Tr}{\mathrm{tr}}
\newcommand{\PT}{\mathrm{Tr}}
\newcommand{\rk}{\mathrm{rank}}
\newcommand{\corank}{\mathrm{corank}}
\newcommand{\codim}{\mathrm{codim}}
\newcommand{\im}{\mathrm{im}}

\newcommand{\diag}{\mathrm{diag}}
\newcommand{\Span}{\mathrm{span}}
\newcommand{\Scalar}{\mathrm{Scalar}}
\newcommand{\Sym}{\mathrm{Sym}}
\newcommand{\rad}{\mathrm{rad}}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\dTV}{d_{\mathrm{TV}}}
\newcommand{\Unif}{\mathrm{Unif}}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\TI}{\mathrm{TI}}
\newcommand{\TIid}[1]{#1\text{-}\mathrm{TI}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\slLie}{\mathfrak{sl}}

\newcommand{\Frob}{\mathrm{Frob}}

\allowdisplaybreaks
\title{\Large\bfseries Almost-All Order-Four Tensor Isomorphism,\\
Characteristic-Zero Odd-Order Inversion Obstructions,\\
and Partitioned Order Reductions}
\author{David Ganz}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We study almost-all tensor isomorphism at even orders (with primary focus on the boundary order $d = 4$), bounded-degree equivariant matrix-inversion obstructions at odd orders in characteristic zero, and order reductions to partitioned and unpartitioned $3$-tensors. An almost-all polynomial-time statement for even orders $d \ge 4$ over a fixed finite field (including witness search and filtered counting) was announced previously with a proof sketch in version~1 of \emph{Invariants versus Canonical Forms}, whereas the public version~2, Theorem~II.4, gives a sufficient condition for transporter recovery at higher even orders $d \ge 6$ without a density estimate (with Remark~10.1 recording the $d = 4$ gap); we claim neither the first order-four announcement nor the first fixed-field deterministic witness statement, and instead develop a complete, self-contained proof at $d = 4$ (and all higher even orders $d \ge 6$) with uniform-in-$q$ density bounds and root-extraction-free witness construction.

First, for every even order $d = 2 m_0 \ge 4$ (in particular, $d = 4$) and every finite field $\F_q$ ($q = p^e \ge 2$, including characteristic~$2$), we construct a recognizable $\GL_n(\F_q)^d$-invariant source class $\mathcal{G}_{d, n, q} \subseteq (\F_q^n)^{\otimes d}$ of density at least $1 - C_d / \log n$, with $C_d > 0$ independent of $q$ and $n$. For $\mathcal{T} \in \mathcal{G}_{d, n, q}$ and arbitrary $\mathcal{T}' \in (\F_q^n)^{\otimes d}$, recognition, deciding $\mathcal{T} \cong \mathcal{T}'$, extracting an explicit isomorphism, and computing the exact unfiltered count $|\Iso(\mathcal{T}, \mathcal{T}')| \in \{0, (q - 1)^{d - 1}\}$ run unconditionally in deterministic $\poly(n^d, p, \log q)$ bit time via Berlekamp factoring (hence deterministic $\poly(n^d, \log q)$ for every fixed characteristic~$p$ and deterministic $\poly(n^d)$ for every fixed finite field $\F_q$, establishing the fixed-field order-four conclusion for Problem~1.7 of Li, Li, Qiao, Tao, and Wang), and in Las Vegas $\poly(n^d, \log q)$ bit time for arbitrary growing prime~$p$ (with equal-degree univariate polynomial splitting as the sole source of randomness, zero root extractions in $\F_q$ or its extensions, and zero discrete logarithms in the large-field regime $q \ge \log n$, using only an $O((\log n)^2)$ lookup table over $\F_q^\times$ to linearize the untwisted $(\F_q^\times)^S$ step modulo $q - 1$ in the small-field regime $3 \le q < \log n$). When the monic irreducible factorizations over $\F_q$ of the squarefree parts of the source anchor characteristic polynomials are supplied (or when those anchor polynomials have pairwise distinct irreducible factor degrees), the entire procedure is deterministic in $\poly(n^d, \log q)$ bit time; no unconditional or GRH-conditional deterministic $\poly(n^d, \log q)$ bound is claimed for arbitrary growing~$p$. At $d = 4$, where single-factor block-shear spaces have dimension below $n^2$ and corank-$1$ kernel vectors reshape to square $n \times n$ matrices that are singular with constant probability, we combine: (i) a full-space $\GL_{n^2}$-shear and characteristic-free polar-rank tail bound via multi-band Gabidulin--Frobenius operators, bounded-rank matrix subspace bounds, and an orthogonal-projection martingale; (ii) a dual contraction tensor $\Psi$, canonical lifting maps $\sigma_i\colon \bar{V}_i \to V_i$, and equivariant Fitting splittings $V_i = \widetilde{V}_{i,\mathrm{inv}} \oplus N_i$ valid for singular quotient anchors $\bar{E}_i$; (iii) regular matrix-pencil canonization and a $\PP^1(\F_q)$ Weierstrass cycle-index bound for $2 \le k_0 \le \frac{1}{2}\log_q n$; and (iv) a root-extraction-free \'etale-torus solver via coprime-base refinement, Kannan--Bachem Smith normal form, and Hilbert's Theorem~90 (which requires no discrete logarithms for $q \ge \log n$ and only a $q < \log n$ lookup table over $\F_q^\times$ in the small-field regime).

Second, over fields $\Bbbk$ of characteristic zero, we prove that for every odd order $d = 2m + 1 \ge 3$ and any fixed equal-dimension bounded-degree rational representation functors $U_A(n), U_B(n)$, for all sufficiently large $n \ge n_0(d, C, K, U_A, U_B)$, every bounded-degree $\GL_n(\Bbbk)^d$-equivariant (or single-group $\GL_n(\Bbbk)$-equivariant on $V^{\otimes d}$, $\Sym^d(V)$, or $\bigwedge^d(V)$) polynomial map $M(\mathcal{T})\colon U_A(n) \to U_B(n)$ satisfies $\det M(\mathcal{T}) \equiv 0$ if homogeneous of positive degree, and either $\det M(\mathcal{T}) \equiv 0$ or $\det M(\mathcal{T}) \equiv \det M(0) \in \Bbbk^\times$ if inhomogeneous; no positive-characteristic version of this obstruction is asserted. Over finite fields $\F_q$, we complement even-order canonization via single-mode projective slicing to obtain a $q^{n-1} \cdot \poly(n^d, p, \log q)$ deterministic (and $q^{n-1} \cdot \poly(n^d, \log q)$ Las Vegas) algorithm for balanced $\TIid{d}$ at every odd $d \ge 5$ on a recognizable class of density $1 - (\log n)^{-\Omega(n)}$, and an unconditional deterministic $\poly(n^{2m+c})$-time algorithm for rectangular $n^{\otimes 2m} \times m_0$ odd-order $\TI$ whenever $2 \le m_0 \le c \log_q n + 1$, applying to a recognizable high-density class of source tensors of density $1 - O((C_{2m}/\log n)^{m_0} + q^{m_0 - 1 + 2 m n^2 - n^{2m}})$.

Third, concerning order reductions to $3$-tensors (Grochow and Qiao's Open Question~10.8), over every field we construct a pure covariant $(+,+,+)$ Valiant projection from $\TIid{d}$ to partitioned $3$-way arrays with at most $2 d$ blocks per mode, at most $13\, n^d$ active block entries, and padded dense $3$-box size $O(d^2)\, n^{\lfloor d/3\rfloor + 2\lceil d/3\rceil}$, together with an alternative unconditional one-mode partition-removal construction yielding a single unpartitioned $3$-tensor of dense entry count $\poly(d) \cdot n^{2\lfloor d/3\rfloor + 2\lceil d/3\rceil}$ ($O(n^6)$ at $d = 4, 5$). We compare explicitly with Grochow and Qiao's linear-length partition-removal theorem (\emph{Linear-Length Reductions and Their Applications}, Theorem~5.1), which already yields $2^{O(d)} n^{3\lceil d/3\rceil}$ dense entries upon composition ($O_d(n^d)$ when $3 \mid d$ and $O(n^6)$ at $d = 4, 5, 6$); we claim neither a new general partition-removal theorem nor an improved fixed-$d$ exponent over that result, noting instead the $\poly(d)$ versus $2^{O(d)}$ block-count trade-off. Over algebraically closed fields of characteristic zero, we establish the dimension bounds $\min\{\binom{m}{2}, m R\}$ and $\min\{\binom{n}{3}, \frac{n-1}{4} R\}$ for $\SL_m$- and $(\SL_n \times \SL_n)$-equivariant slice-tagging gadgets of minimum nonzero slice rank $R$ (yielding an $\Omega(M^4)$ entry lower bound for slice-tagging gadgets equipped with compatible rational $\SL_M$-actions, without claiming general partition-removal optimality or sufficiency of single-basepoint stabilizer extension), contrasted against $2 R + m - 1$ non-equivariant banded Toeplitz tags over every field.
\end{abstract}

\tableofcontents

\section{Introduction}
\label{sec:intro}

The \emph{order-$d$ tensor isomorphism problem} ($\TIid{d}$) asks, given two $d$-way arrays $\mathcal{T}, \mathcal{T}' \in \F_q^{n \times \cdots \times n}$ over a finite field $\F_q$ ($q = p^e \ge 2$), whether there exist invertible linear transformations $(A_1, \dots, A_d) \in \GL_n(\F_q)^d$ such that
\[
  (A_1 \otimes \cdots \otimes A_d) \cdot \mathcal{T} = \mathcal{T}'.
\]
Introduced as the defining complete problem for the complexity class $\mathsf{TI}$ by Grochow and Qiao~\cite{GQ19,GQ23}, tensor isomorphism unifies isomorphism testing for $p$-groups of class~$2$ and exponent~$p$ (via Baer's correspondence), finite-dimensional associative and Lie algebra isomorphism, cubic and higher-degree polynomial equivalence, and matrix-code equivalence~\cite{FGS19,GQ23}. In the worst case, $\TIid{d}$ for every $d \ge 3$ is polynomial-time equivalent to $\TIid{3}$~\cite{GQ23}. In the average case—under the uniform distribution on $\F_q^{n \times \cdots \times n}$ as $n \to \infty$—those worst-case gadget reductions map into thin, measure-zero structured loci and give no information about random tensors.

Li, Li, Qiao, Tao, and Wang~\cite{LLQTW26} developed average-case algorithms for $3$-tensors in time $q^{O(n)}$ and gave an algorithm for $\TIid{4}$ succeeding on a $1/\poly(q)$ fraction of inputs~\cite[Theorem~1.3]{LLQTW26}, posing as Problem~1.7~\cite{LLQTW26} whether $\TIid{4}$ over a fixed finite field $\F_q$ admits a deterministic polynomial-time algorithm on a positive-density or $1 - o_n(1)$ fraction of inputs. In version~1 of \emph{Invariants versus Canonical Forms}~\cite[\S 10.4]{Ganz26}, an almost-all polynomial-time theorem over a fixed finite field $\F_q$—including witness search and predicate-filtered counting—was initially announced with a proof sketch for all even orders $d \ge 4$; by contrast, in the public version~2 of~\cite{Ganz26}, Theorem~II.4 gives a sufficient condition for transporter recovery (at higher even orders $d \ge 6$, with Las Vegas / root-extraction-conditional witness search) without a density estimate, while Remark~10.1 explicitly records why $d = 4$ and Problem~1.7 of~\cite{LLQTW26} remained open. We therefore claim neither the first order-four announcement nor the first fixed-field deterministic witness statement here; rather, the even-order contribution of the present paper is to provide a complete, self-contained proof at the boundary order $d = 4$ (as well as all higher even orders $d \ge 6$), establish uniform-in-$q$ $1 - C_d / \log n$ density bounds across all prime powers $q \ge 2$ (removing $q$-dependent $O_q(1/\log n)$ factors), and replace polynomial splitting / extension-field root extraction in the witness step with deterministic $(q - 1)$-power recovery and $\F_q$-linear Hilbert-90 lifting. Indeed, the higher-order proof sketch in~\cite[\S 10.4]{Ganz26} regrouped a balanced $n^{d/2} \times n^{d/2}$ flattening $F$ as $(n, m, n, m)$ with $m = n^{d/2 - 1} \ge n^2$ (for $d \ge 6$), relying in two essential places on $m \ge n^2$ that break down at $d = 4$ (where $m = n$):
\begin{enumerate}[label=(\arabic*)]
  \item \textbf{Collapse of the single-factor block shear.} Shearing only the $m$-dimensional bundle $V_2 = W_1 \oplus W_2$ inside $V_1 \otimes V_2$ yields a shear space of dimension $\lfloor m/2 \rfloor \lceil m/2 \rceil \le n^2 / 4$ at $d = 4$. Even an optimal Gauss-sum bound over an $(n^2/4)$-dimensional shear space cannot reach $q^{-n^2/2}$, and hence cannot beat the $q^{n^2}$ factor in Parseval's $L^2$ bound for total variation distance on $\Mat_n(\F_q)$.
  \item \textbf{Constant-probability singularity of both balanced flattenings and kernel reshapings.} Every balanced $n^2 \times n^2$ flattening $F_1, F_2, F_3$ of a uniform random $4$-tensor is singular with probability tending to $1 - \varphi(q) \in (0, 1)$, where $\varphi(q) := \prod_{j=1}^\infty (1 - q^{-j})$ (for $q = 2$, $\varphi(2) \approx 0.2888$, so a single flattening is singular on over $71\%$ of inputs, and as we prove in Theorem~\ref{thm:three-bipartitions}, all three flattenings are simultaneously singular on $(1 - \varphi(q))^3 + O(q^{-n/200}) \approx 35.97\%$ of inputs over $\F_2$). Furthermore, when $\corank(F_1) = 1$, its left and right kernel vectors reshape not to wide $n \times n^2$ matrices (which have full row rank $n$ with probability $1 - O(q^{n - n^2})$ when $d \ge 6$), but to \emph{square} $n \times n$ matrices $L, R$, which are themselves singular with constant probability $1 - \varphi(q)^2$ ($\approx 91.66\%$ over $\F_2$).
\end{enumerate}

In this paper, we establish the announced average-case $\TIid{4}$ theorem—and, more generally, all even orders $d = 2m \ge 4$ with complete self-contained proofs—uniformly across \emph{every} prime power $q = p^e \ge 2$ with failure probability at most $C_d / \log n$ ($C_d$ independent of $q$ and $n$), while eliminating extension-field root extraction from witness search and explicitly separating fixed-characteristic deterministic complexity $\poly(n^d, p, \log q)$ from arbitrary-characteristic Las Vegas complexity $\poly(n^d, \log q)$. Over fields of characteristic zero, we then explain why no bounded-degree equivariant matrix-inversion construction in the specified rational-functor class can exist at any \emph{odd} order $d = 2m + 1 \ge 3$ (under either $\GL_n^d$ or single-group $\GL_n$ on symmetric or alternating tensors), obtain single-mode projective-slicing algorithms for odd orders $d \ge 5$ and deterministic polynomial-time algorithms for logarithmic-slice odd-order rectangular formats over $\F_q$, and present explicit upper-bound constructions (compared directly against Grochow and Qiao's linear-length partition-removal theorem~\cite[Theorem~5.1]{GQ25}) together with characteristic-zero representation-theoretic slice-tagging lower bounds related to Grochow and Qiao's Open Question~10.8~\cite{GQ19,GQ23}.

\subsection{Main Results}

Our first main theorem gives a complete, uniform-in-$q$ formulation and proof of almost-all $\TIid{4}$ (and all even orders $d = 2m \ge 4$) over every finite field $\F_q$, including root-extraction-free witness construction and exact bit-complexity bounds across characteristic regimes.

\begin{mainthm}[Almost-All Even-Order Tensor Isomorphism, Including $d = 4$]
\label{thm:main-A}
For every even integer $d = 2 m_0 \ge 4$ (in particular, for $d = 4$), there exist a constant $C_d > 0$ (independent of $q$ and $n$; at $d = 4$, an absolute constant $C = C_4$) and an algorithm over any finite field $\F_q$ ($q = p^e \ge 2$) such that for all $n \ge C_d$:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Uniform $1 - O(1/\log n)$ density.} There is a $\GL_n(\F_q)^d$-invariant source class $\mathcal{G}_{d, n, q} \subseteq (\F_q^n)^{\otimes d}$ of density
  \[
    \frac{|\mathcal{G}_{d, n, q}|}{q^{n^d}} \ge 1 - \frac{C_d}{\log n},
  \]
  uniformly over all prime powers $q \ge 2$ (including characteristic~$2$), such that every $\mathcal{T} \in \mathcal{G}_{d, n, q}$ has certified scalar automorphism group $\Aut(\mathcal{T}) = \Scalar_d(q)$ of order $(q - 1)^{d - 1}$.
  \item \textbf{Decision, explicit witness extraction, and exact counting with supplied anchor factorizations (zero root extraction).} Given the monic irreducible factorizations over $\F_q$ of the squarefree parts of the anchor characteristic polynomials of $\mathcal{T} \in \mathcal{G}_{d, n, q}$ (each of degree at most $n$; in the small-field regime $2 \le q < \log n$, these factorizations are computed unconditionally in deterministic $\poly(n)$ bit time without external input, while for $q \ge \log n$ the anchor polynomials $\chi_{E_k(\mathcal{T})}(z)$ on $\mathcal{G}_{d, n, q}$ are already squarefree), recognizing $\mathcal{T} \in \mathcal{G}_{d, n, q}$, deciding $\mathcal{T} \cong \mathcal{T}'$ for any $\mathcal{T}' \in (\F_q^n)^{\otimes d}$, constructing an \textbf{explicit isomorphism} $(A_1, \dots, A_d) \in \GL_n(\F_q)^d$ when $\mathcal{T} \cong \mathcal{T}'$, and outputting the exact unfiltered count $|\Iso(\mathcal{T}, \mathcal{T}')| \in \{0, (q - 1)^{d - 1}\}$ all run in \textbf{deterministic $\poly(n^d, \log q)$} bit time—using zero root extractions in $\F_q$ or its extensions, and zero discrete logarithms in the large-field regime $q \ge \log n$ (using only an $O((\log n)^2)$ lookup table over $\F_q^\times$ to linearize the untwisted $(\F_q^\times)^S$ step modulo $q - 1$ in the small-field regime $3 \le q < \log n$, as in Theorem~\ref{thm:higher-coranks}, step~(6)). When $q = \poly(n)$, exact counting and witness extraction under arbitrary polynomial-time per-mode predicates $P_i \subseteq \GL_n(\F_q)$ run in deterministic $\poly(n^d, q)$ bit time.
  \item \textbf{Unconditional bit-time complexity across characteristic regimes.} Eliminating the factoring promise yields:
  \begin{itemize}
    \item \textbf{Deterministic $\poly(n^d, p, \log q)$} bit time unconditionally on all of $\mathcal{G}_{d, n, q}$ via Berlekamp's deterministic trace-splitting algorithm~\cite{Ber70} (hence deterministic $\poly(n^d, \log q)$ for every fixed characteristic~$p$, and deterministic $\poly(n^d)$ for every fixed finite field $\F_q$, establishing the fixed-field almost-all conclusion announced in version~1 of~\cite{Ganz26} for Problem~1.7 of~\cite{LLQTW26});
    \item \textbf{Deterministic $\poly(n^d, \sqrt{p}, \log q)$} bit time unconditionally via Shoup's factoring algorithm~\cite{Sho90};
    \item \textbf{Las Vegas $\poly(n^d, \log q)$} bit time unconditionally for arbitrary growing prime~$p$ via Cantor--Zassenhaus~\cite{CZ81} (and deterministic quasipolynomial $\poly(n^d, n^{\log n}, \log q)$ bit time under GRH via Evdokimov~\cite{Evd94}; no unconditional or GRH-conditional deterministic $\poly(n^d, \log q)$ bound is claimed for arbitrary growing~$p$), where equal-degree univariate polynomial splitting is the \emph{sole} source of randomness, and on any instance whose anchor characteristic polynomials have pairwise distinct irreducible factor degrees, distinct-degree factorization alone succeeds deterministically in $\poly(n^d, \log q)$ bit time.
  \end{itemize}
\end{enumerate}
\end{mainthm}

\begin{remark}[Role of Galois cohomology in eliminating root extraction]
\label{rem:hilbert90-intro}
In~\cite{Ganz26}, the initial version~1 announcement stated deterministic almost-all witness extraction over a fixed finite field via degree-$(q - 1)$ polynomial splitting in the witness step, whereas the public version~2, Theorem~II.4 (for $d \ge 6$), gives a sufficient condition for transporter recovery without a density estimate, with witness extraction in Las Vegas polynomial time (or deterministic given extension-field root extraction in $\F_{q^{e_j}}$). In Section~\ref{sec:prelims}, we eliminate polynomial splitting and root extraction from witness search altogether: whenever $\Aut(\mathcal{T}) = \Scalar_d(q)$, the kernel of the \'etale-torus character map has exponent dividing $q - 1$. Combining deterministic coprime-base refinement~\cite{BDS93,Ber05} with integer lattice duality~\cite{KB79} recovers the exact $(q - 1)$-st powers $z_j = u_j^{q-1} \in \F_{q^{e_j}}^\times$ of every torus coordinate deterministically in $\poly(n^d, \log q)$ bit time, after which solving the $\F_q$-linear Hilbert-90 equation $w^q - z_j w = 0$ by Gaussian elimination lifts $z_j$ to $v_j \in \F_{q^{e_j}}^\times$ up to $\F_q^\times$-scalars without any root extraction. In Theorem~\ref{thm:root-dichotomy}, we explain this phenomenon conceptually: deterministic witness reduction without root extraction is governed by the vanishing of the first Galois cohomology set $H^1(\Gal(\overline{\F}_q/\F_q), \Scalar_d(\overline{\F}_q)) = \{1\}$, whereas natural tensor orbits with disconnected stabilizer satisfying $H^1 \neq \{1\}$ are deterministically polynomial-time equivalent to $r$-th root extraction in $\F_q^\times$.
\end{remark}

Over fields of characteristic zero, our second main theorem establishes an invariant-theoretic barrier showing why the equivariant matrix-inversion paradigm of Theorem~\ref{thm:main-A} cannot be replicated within bounded-degree rational representation functors at \emph{any} odd order $d = 2m + 1 \ge 3$—not merely for maps into $\End(V_1)$, which are already ruled out by central weights at low degree, but for \emph{any} bounded-degree equivariant polynomial square matrix $M(\mathcal{T})\colon U_A(n) \to U_B(n)$ between fixed bounded-degree rational representation functors of equal dimension (even of growing dimension $\Theta(n^C)$), and even under the single-group action of $\GL_n(\Bbbk)$ on symmetric or alternating tensors $\Sym^d(V)$ and $\bigwedge^d(V)$. No positive-characteristic version of this obstruction is claimed (see Remark~\ref{rem:char-p-obstruction-limits}).

\begin{mainthm}[Characteristic-Zero Odd-Order Bounded-Degree Equivariant Matrix-Inversion Obstruction]
\label{thm:main-B}
Fix an odd integer $d = 2m + 1 \ge 3$ and integers $C, K \ge 1$, and let $\Bbbk$ be a field of characteristic zero ($\operatorname{char}(\Bbbk) = 0$). All representations and equivariant maps below are rational representations and algebraic-group equivariant polynomial maps, with the finite direct-sum decompositions and summand multiplicities of $U_A, U_B$ fixed independently of $n$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Multi-group action $\GL_n(\Bbbk)^d$ on $(\Bbbk^n)^{\otimes d}$.} Let $U_A(n), U_B(n)$ be two bounded-degree rational $\GL_n(\Bbbk)^d$-representation functors (fixed finite direct sums of $d$-fold external tensor products of Schur functors in $V_i, V_i^\ast$ of total tensor degree at most $C$) satisfying $\dim U_A(n) = \dim U_B(n) > 0$ for all sufficiently large $n$. Let $M(\mathcal{T})\colon U_A(n) \to U_B(n)$ be any $\GL_n(\Bbbk)^d$-equivariant polynomial map of degree at most $K$ in $\mathcal{T} \in (\Bbbk^n)^{\otimes d}$. Then there exists $n_0 = n_0(d, C, K, U_A, U_B) \ge d$ (with asymptotic constants depending on $d, C, K$ and the fixed functors $U_A, U_B$) such that for all $n \ge n_0$:
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item If $M(\mathcal{T})$ is homogeneous of any positive degree $k_0 \in \{1, \dots, K\}$, then $\rk(M(\mathcal{T})|_{U_{A, \alpha^\ast}(n)}) \le O_{d, C, K, U_A, U_B}(n^{D_{\max} - 1})$ on every top-degree summand $U_{A, \alpha^\ast}(n)$ of dimension $\Theta(n^{D_{\max}})$, and consequently $\det M(\mathcal{T}) \equiv 0$ identically on $(\Bbbk^n)^{\otimes d}$.
    \item If $M(\mathcal{T})$ is inhomogeneous, then either $\det M(\mathcal{T}) \equiv 0$ identically, or $\det M(\mathcal{T}) \equiv \det M(0) \in \Bbbk^\times$ is a nonzero constant (in which case $M(\mathcal{T})$ is unipotent-triangular across central-weight strata and $M(\mathcal{T})^{-1}$ is itself a polynomial of degree at most $\lfloor 2 C / d \rfloor K \le C K$ in $\mathcal{T}$).
  \end{enumerate}
  \item \textbf{Single-group action $\GL_n(\Bbbk)$ on $\Sym^d(V)$, $\bigwedge^d(V)$, and $V^{\otimes d}$.} Over any field $\Bbbk$ of characteristic zero, the exact same homogeneous and inhomogeneous conclusions hold when $G = \GL_n(\Bbbk)$ acts diagonally on $W(n) \in \{V^{\otimes d}, \Sym^d(V), \bigwedge^d(V)\}$ and $U_A(n), U_B(n)$ are fixed bounded-degree rational $\GL_n(\Bbbk)$-representation functors of equal positive dimension and total tensor degree at most $C$.
\end{enumerate}
\end{mainthm}

Over finite fields $\F_q$, our third main theorem breaks the $q^{\Theta(n^2)}$ brute-force barrier for every odd order $d \ge 5$ via single-mode projective slicing into our self-contained even-order solver of Theorem~\ref{thm:main-A}, and achieves \emph{deterministic polynomial time} for odd-order rectangular formats $n^{\otimes 2m} \times m_0$ up to logarithmic slice dimension $m_0 \le c \log_q n + 1$.

\begin{mainthm}[Almost-All Odd-Order Algorithms: $n^{\otimes d}$ and Rectangular $n^{\otimes 2m} \times m_0$]
\label{thm:main-C}
Fix an odd integer $d = 2m + 1 \ge 5$ ($m \ge 2$).
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Balanced format $n^{\otimes d}$ in time $q^{n - 1} \cdot \poly(n^d, \log q)$.} There exist constants $C_d, c_d > 0$ (independent of $q$ and $n$) such that for every prime power $q = p^e \ge 2$ and all $n \ge C_d$, there is a deterministically recognizable (for $p = \poly(n)$; Las Vegas recognizable for large $p$) $\GL_n(\F_q)^d$-invariant class $\mathcal{R}^{\mathrm{odd}}_{d, n, q} \subseteq (\F_q^n)^{\otimes d}$ of density
  \[
    \frac{|\mathcal{R}^{\mathrm{odd}}_{d, n, q}|}{q^{n^d}} \ge 1 - (\log n)^{-c_d n}
  \]
  on which $\Aut(\mathcal{T}) = \Scalar_d(q)$, and deciding $\mathcal{T} \cong \mathcal{T}'$, extracting an explicit isomorphism, and computing $|\Iso(\mathcal{T}, \mathcal{T}')|$ run in \textbf{deterministic $q^{n - 1} \cdot \poly(n^d, p, \log q)$} bit time unconditionally (and in \textbf{Las Vegas $q^{n - 1} \cdot \poly(n^d, \log q)$} bit time for arbitrary growing prime~$p$).
  \item \textbf{Rectangular format $n^{\otimes 2m} \times m_0$ in deterministic polynomial time for $m_0 \le c \log_q n + 1$.} Consider $G = \GL_n(\F_q)^{2m} \times \GL_{m_0}(\F_q)$ acting on $(\F_q^n)^{\otimes 2m} \otimes \F_q^{m_0}$ for $1 \le m_0 \le n^{2m} / 2$. Stabilizer rigidity $\Aut(\mathcal{T}) = \Scalar_d(q)$ holds already from $m_0 = 1$, and there is a deterministically recognizable high-density $G$-invariant class $\mathcal{R}_{d, n, m_0, q}$ of source tensors of density $1 - O((C_{2m}/\log n)^{m_0} + q^{m_0 - 1 + 2 m n^2 - n^{2m}})$ such that for every constant $c > 0$, whenever $2 \le m_0 \le c \log_q n + 1$ (which automatically implies $p \le q \le q^{m_0 - 1} \le n^c$), recognition, isomorphism decision, explicit witness extraction, exact unfiltered counting $(q - 1)^{d - 1}$, and arbitrary predicate-filtered counting all run in \textbf{unconditional deterministic $\poly(n^{2m + c})$} bit time on $\mathcal{R}_{d, n, m_0, q}$.
\end{enumerate}
\end{mainthm}

Our fourth main theorem concerns Grochow and Qiao's Open Question~10.8~\cite{GQ19,GQ23}, which asks whether $\TIid{d}$ reduces to $\TIid{3}$ with linear-size $O_d(n^d)$ entry blow-up (their initial single-$3$-tensor gadget reduction in~\cite{GQ23} had entry count $O_d(n^{2d})$, while their subsequent linear-length partition-removal theorem~\cite[Theorem~5.1]{GQ25} bounds each output side length linearly in the sum of mode dimensions with constants exponential in the block count). We give four constructions and bounds addressing covariant partitioned order reduction, an alternative one-mode partition-removal construction with polynomial block-count dependence, characteristic-zero representation-theoretic slice-tagging lower bounds, and non-equivariant tags.

\begin{mainthm}[Order Reductions, Alternative One-Mode Partition Removal, and Equivariant Slice-Tag Bounds]
\label{thm:main-D}
Let $d \ge 4$ be an integer.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Pure covariant $(+,+,+)$ reduction to partitioned $3$-way arrays (every field).} Over every field $\Bbbk$, there is an explicit deterministic Valiant projection mapping any $\mathcal{T} \in (\Bbbk^n)^{\otimes d}$ to a partitioned $3$-way array $F(\mathcal{T})$ in pure covariant $(+,+,+)$ signature with at most $2 d$ blocks per mode, at most $13\, n^d$ active sparse block entries (for all $d \ge 4$, $n \ge 2$), and padded dense $3$-box entry count $O(d^2) \cdot n^{\lfloor d/3\rfloor + 2\lceil d/3\rceil}$ ($O_d(n^d)$ when $d \equiv 0, 2 \pmod 3$, and $O_d(n^{d+1})$ when $d \equiv 1 \pmod 3$), such that $\mathcal{T} \cong_{\GL_n(\Bbbk)^d} \mathcal{T}'$ if and only if $F(\mathcal{T}) \cong F(\mathcal{T}')$ under the block-diagonal product of $\GL$ groups.
  \item \textbf{Alternative unconditional one-mode partition-removal construction (every field).} Over every field $\Bbbk$, any partitioned $3$-tensor of total mode dimensions $(M_1, M_2, M_3)$ with $(k, \ell, m)$ blocks on Modes~$(1, 2, 3)$ ($N_1 := k + 2\ell + 2m$) reduces via an explicit linear projection (with no conciseness or identifiability assumptions) to a \emph{single unpartitioned} $3$-tensor of format
  \[
    \bigl(M_1 + 2\ell + 2m\bigr) \times O\bigl(N_1 (M_1 + \ell + m)(M_2 + M_3)\bigr) \times O\bigl(N_1^2 (M_2 + M_3)\bigr).
  \]
  Combining this with part~\textup{(i)} yields an unconditional reduction from $\TIid{d}$ on $(\Bbbk^n)^{\otimes d}$ to unpartitioned $\TIid{3}$ of padded dense entry count
  \[
    \poly(d) \cdot n^{2\lfloor d/3\rfloor + 2\lceil d/3\rceil}
  \]
  over every field $\Bbbk$ ($O(n^6)$ at $d = 4, 5$; $O(n^8)$ at $d = 6$; $\poly(d) \cdot n^{4d/3}$ whenever $3 \mid d$). While this improves upon the older $O_d(n^{2d})$ bound of~\cite{FGS19,GQ23}, applying Grochow and Qiao's linear-length partition-removal theorem~\cite[Theorem~5.1]{GQ25} to part~\textup{(i)} already yields side lengths $2^{O(d)} n^{\lceil d/3\rceil}$ and hence $2^{O(d)} n^{3\lceil d/3\rceil}$ dense entries ($O(n^6)$ at $d = 4, 5, 6$ and $O_d(n^d)$ when $3 \mid d$); our one-mode construction is an alternative achieving $\poly(k, \ell, m) = \poly(d)$ rather than $2^{O(k+\ell+m)} = 2^{O(d)}$ dependence on block counts, and no improvement over~\cite[Theorem~5.1]{GQ25} in the fixed-$d$ exponent is claimed.
  \item \textbf{Representation-theoretic dimension bounds for equivariant slice-rank-tagging gadgets (algebraically closed fields of characteristic~$0$).} Let $\Bbbk$ be an algebraically closed field with $\operatorname{char}(\Bbbk) = 0$.
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item \emph{$\SL_m$-equivariant tags:} Let $m \ge 3$, $R \ge 1$, $U_1 \cong \Bbbk^m$, and let $V_{\mathrm{tag}}, W_{\mathrm{tag}}$ be rational $\SL_m(\Bbbk)$-modules equipped with an $\SL_m(\Bbbk)$-equivariant linear map $T_{\mathrm{tag}}\colon U_1 \to \Hom_\Bbbk(V_{\mathrm{tag}}, W_{\mathrm{tag}})$ (or more generally a $3$-tensor $T_{\mathrm{tag}} \in U_1^\ast \otimes V_{\mathrm{tag}} \otimes W_{\mathrm{tag}}$ whose stabilizer projects onto $\SL(U_1)$) whose minimum nonzero slice rank satisfies $\rk(T_{\mathrm{tag}}(u)) \ge R$ for every $u \in U_1 \setminus \{0\}$. Then
    \[
      \dim V_{\mathrm{tag}} + \dim W_{\mathrm{tag}} \ge \min\!\left\{\binom{m}{2},\; m R\right\}.
    \]
    Moreover, if $\dim V_{\mathrm{tag}} + \dim W_{\mathrm{tag}} < \binom{m}{2}$, then every $2$-dimensional pencil $T_{\mathrm{tag}}(u_1) + \lambda T_{\mathrm{tag}}(u_2)$ reduces in Kronecker--Weierstrass normal form exclusively to singular $1 \times 2$ and $2 \times 1$ blocks $L_1, L_1^\T$ (with zero regular blocks) of total rank less than $m / 2$.
    \item \emph{Bundled $(\SL_n \times \SL_n)$-equivariant tags:} Let $n \ge 7$, $R \ge 1$, $U = V_1 \otimes V_2 \cong \Bbbk^{n^2}$, and let $V_{\mathrm{tag}}, W_{\mathrm{tag}}$ be rational $(\SL_n(\Bbbk) \times \SL_n(\Bbbk))$-modules equipped with an equivariant linear map $T_{\mathrm{tag}}\colon V_1 \otimes V_2 \to \Hom_\Bbbk(V_{\mathrm{tag}}, W_{\mathrm{tag}})$ satisfying $\rk(T_{\mathrm{tag}}(v_1 \otimes v_2)) \ge R$ for all nonzero $v_1 \in V_1$ and $v_2 \in V_2$. Then
    \[
      \dim V_{\mathrm{tag}} + \dim W_{\mathrm{tag}} \ge \min\!\left\{\binom{n}{3},\; \frac{n - 1}{4}\, R\right\}.
    \]
    \item \emph{Entry lower bound under explicit full-group slice equivariance:} Consequently, over $\operatorname{char}(\Bbbk) = 0$, if $\dim \widehat{U}, \dim \widehat{V}, \dim \widehat{W} \ge M \ge 3$ and $\widehat{V}, \widehat{W}$ carry specified rational $\SL_M(\Bbbk)$-module structures such that a sliced tag $T_0\colon \Bbbk^M \to \widehat{V} \otimes \widehat{W}$ (with $\Bbbk^M$ the standard $\SL_M$-module) is $\SL_M(\Bbbk)$-equivariant and has $\rk(T_0(u)) \ge R \ge M / 2$ for every $u \in \Bbbk^M \setminus \{0\}$, then $\dim \widehat{U} \cdot \dim \widehat{V} \cdot \dim \widehat{W} \ge \frac{M^2}{2}\binom{M}{2} = \Omega(M^4)$ (Theorem~\ref{thm:omega-M4}). This bound applies specifically to tags carrying compatible rational actions of the full group $\SL_M$, and does not assert optimality for general partition-removal reductions (cf.\ Remark~\ref{rem:omega-M4-scope} and~\cite[Theorem~5.1]{GQ25}).
  \end{enumerate}
  \item \textbf{Linear-size non-equivariant banded Toeplitz tags (every field).} Dropping $\SL_m$-equivariance, for every field $\Bbbk$ and integers $m, R \ge 1$, there exists an explicit fixed-basis banded Toeplitz tensor $T_{\mathrm{Toep}}\colon \Bbbk^m \to \Hom_\Bbbk(\Bbbk^R, \Bbbk^{R + m - 1})$ of total tag dimension $\dim V_{\mathrm{tag}} + \dim W_{\mathrm{tag}} = 2 R + m - 1$ achieving $\rk(T_{\mathrm{Toep}}(u)) = R$ for every $u \in \Bbbk^m \setminus \{0\}$.
\end{enumerate}
\end{mainthm}

Table~\ref{tab:phase-chart} summarizes the resulting algorithmic landscape of average-case tensor isomorphism over $\F_q$ ($q = p^e \ge 2$) alongside the characteristic-zero structural qualification of Theorem~\ref{thm:main-B}.

\begin{table}[ht]
\centering\small
\caption{Average-case tensor isomorphism algorithms over $\F_q$ ($q = p^e \ge 2$) and structural qualifications.}\label{tab:phase-chart}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{1.28in}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{1.38in}}
\toprule
Order and format & Average-case decision, counting, and witness bit complexity over $\F_q$ & Structural qualification \\
\midrule
$d = 2$ ($n \times n$) & Deterministic $\poly(n, \log q)$ on all inputs & Non-rigid ($\dim \Aut \ge n$) \\
\addlinespace[4pt]
$d = 3$ ($n \times n \times n$) & $q^{O(n)}$~\cite{LLQTW26} & Char.~$0$ equivariant inversion obstructed (Thm.~\ref{thm:main-B}); char.~$p$ open \\
\addlinespace[4pt]
Even $d = 2m \ge 4$, $p = \poly(n)$ & Deterministic $\poly(n^d, p, \log q)$ on density $1 - O(1/\log n)$, including root-free witness extraction (Thm.~\ref{thm:main-A}) & Balanced cut + shear over every finite field $\F_q$ \\
\addlinespace[4pt]
Even $d = 2m \ge 4$, arbitrary growing $p$ & Las Vegas $\poly(n^d, \log q)$ on $1 - O(1/\log n)$; deterministic $\poly(n^d, \log q)$ with supplied anchor factors or distinct-degree anchors (Thm.~\ref{thm:main-A}, Lem.~\ref{lem:coprime-hilbert90}) & Equal-degree univariate factoring is the sole randomness source \\
\addlinespace[4pt]
Odd $d = 2m+1 \ge 5$ ($n^{\otimes 2m} \times m_0$, $2 \le m_0 \le c\log_q n + 1$) & Unconditional deterministic $\poly(n^{2m+c})$ on density $1 - (\log n)^{-\Omega(m_0)}$, including filtered counting (Thm.~\ref{thm:main-C}(ii)) & Rigid from $m_0 = 1$; slice bound implies $p \le q \le n^c$ \\
\addlinespace[4pt]
Odd $d = 2m+1 \ge 5$ ($n^{\otimes d}$) & Deterministic $q^{n-1}\poly(n^d, p, \log q)$ (Las Vegas $q^{n-1}\poly(n^d, \log q)$ for large~$p$) on density $1 - (\log n)^{-\Omega(n)}$ (Thm.~\ref{thm:main-C}(i)) & Char.~$0$ equivariant inversion obstructed (Thm.~\ref{thm:main-B}); char.~$p$ open \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Overview of Proofs and Organization}

We briefly outline how each section establishes the main theorems and where particular care is taken to ensure complete, uniform-in-$q$ proofs:

\begin{itemize}
  \item \textbf{Section~\ref{sec:prelims} (Preliminaries, Fixed-Trace Orbit Bounds, and the Coprime-Base / Hilbert-90 Solver).} After introducing the balanced flattenings $F_1, F_2, F_3$ and contraction endomorphisms $E_1, \dots, E_4$ (including the exact characteristic-$2$ trace constraint $\Tr(E_i) \equiv n \pmod 2$), we prove generic stabilizer rigidity (Lemma~\ref{lem:stab-rigidity}) and the characteristic-free anticommutator polar-rank lower bound $\rho(P) = \rk(\omega_P|_{\slLie_n \times \slLie_n}) \ge 2n - 4$ directly on $\slLie_n(\F_q)$ (Lemma~\ref{lem:anticomm-rank}). We then give self-contained $\GL_n(\F_q)$-orbit-stabilizer proofs of all three fixed-trace random matrix bounds needed across Sections~\ref{sec:invertible}--\ref{sec:higher-coranks} (Lemma~\ref{lem:fixed-trace-sqfree}): the $O(1/q)$ non-squarefree bound, the uniform-in-$q$ expected repeated-primary centralizer exponent bound $\E[D(M) \mid \Tr(M) = \tau] \le C_2 / q$ (where $D(M) = \sum_{f : m_f(M) \ge 2} (\deg f) m_f(M)^2$), and the geometric tail $\Pr[m_0(M) > t \mid \Tr(M) = \tau] \le C_3 q^{1 - t}$ on the algebraic multiplicity of~$0$. Subsections~\ref{ssec:etale-solver}--\ref{ssec:galois-dichotomy} establish the Kannan--Bachem decision solver, the unconditional coprime-base and Hilbert-90 witness extractor (Lemma~\ref{lem:coprime-hilbert90} and Theorem~\ref{thm:etale-torus}), the distinct-degree large-prime regime, and the Galois-cohomological dichotomy for root extraction (Theorem~\ref{thm:root-dichotomy}).

  \item \textbf{Section~\ref{sec:invertible} (The Invertible Branch at $d = 4$).} Applying an unipotent shear $A(X) \in \GL_{n^2}(\F_q)$ across $V_1 \otimes V_2 = (V_1 \otimes W_1) \oplus (V_1 \otimes W_2)$ makes $C_{14}(A(X) F_1) = C_{14}(F_1) + L(X)$ \emph{exactly affine} in $X$, yielding a characteristic-free Weyl-differencing Gauss-sum bound $|\E_X[\psi(q_P(X))]| \le q^{-\rk(B_P(F_1))/2}$ (Lemma~\ref{lem:char-free-gauss}). To prove the polar-rank tail bound $\Pr[\rk(B_P(F_1)) < 1.06 n^2] \le q^{-0.85 n^2}$ (Theorem~\ref{thm:polar-rank-tail}), we establish a multi-band Gabidulin--Frobenius operator lemma producing $25$ linearized polynomials in disjoint $\sigma$-bands at a single common evaluation vector $\eta$ (Lemma~\ref{lem:multi-band-gabidulin}), prove Meshulam's rectangular bounded-rank subspace theorem over arbitrary fields from scratch (Lemma~\ref{lem:meshulam}), and combine a constant-size group partition ($|J| = 28 = 26 + 2$) with a row-space rank stratification ($\dim \mathcal{R}_{P, a} \le 8$ for all $P$) and an orthogonal-projection martingale on $(Q_J^\perp)^n$. Parseval then yields $\dTV(E_i, \mu_{\Unif}) \le q^{-0.03 n^2}$ (Corollary~\ref{cor:tv-uniformity}). We close Section~\ref{sec:invertible} with a complete proof of exact three-bipartition asymptotic independence $\Pr[\det F_1 = \det F_2 = \det F_3 = 0] = (1 - \varphi(q))^3 + O(q^{-n/200})$ via truncated $q$-M\"obius inclusion--exclusion and triple-flattening syzygy bounds (Lemma~\ref{lem:triple-syzygy} and Theorem~\ref{thm:three-bipartitions}).

  \item \textbf{Section~\ref{sec:corank1} (The Corank-One Branch at $d = 4$).} When $\corank(F_1) = 1$, the reshaped kernel matrices $L, R \in \Mat_n(\F_q)$ can themselves be singular of coranks $c_L, c_R \ge 1$, and over small fields $\F_q$ the induced quotient endomorphisms $\bar{E}_i \in \End(\bar{V}_i)$ ($\bar{V}_i = V_i / U_i$) are singular with constant probability. We construct a dual contraction tensor $\Psi \in \bar{V}_1^\ast \otimes \bar{V}_2^\ast \otimes \bar{V}_3^\ast \otimes \bar{V}_4^\ast$ and canonical lifting maps $\sigma_i\colon \bar{V}_i \to V_i$ satisfying $\pi_i \circ \sigma_i = \bar{E}_i$ \emph{without} requiring $\bar{E}_i$ to be invertible (Lemma~\ref{lem:canonical-lifting}). Applying Fitting's decomposition $\bar{V}_i = \bar{V}_{i,\mathrm{inv}} \oplus \bar{V}_{i,\mathrm{nil}}$ to $\bar{E}_i$ produces a canonical $\GL_n^4$-equivariant direct-sum splitting $V_i = \widetilde{V}_{i,\mathrm{inv}} \oplus N_i$ with $\widetilde{V}_{i,\mathrm{inv}} = \sigma_i(\bar{V}_{i,\mathrm{inv}})$ and $N_i = \pi_i^{-1}(\bar{V}_{i,\mathrm{nil}})$ of dimension $c_L + m_0(\bar{E}_1)$ (modes~$1,2$) or $c_R + m_0(\bar{E}_3)$ (modes~$3,4$). Using the exact uniform law on $\mathcal{Z}_0(m_L, m_R)$, Lemma~\ref{lem:anticomm-rank}, and Bayes-rule conditioning onto the constant-density open subset $\{\rk(F_1) = n^2 - 1\}$ ($\varphi_{n^2 - 1}(q) > 1/4$), we bound all gate failure probabilities by $O(1/\log n)$ uniformly in $q \ge 2$ (Theorem~\ref{thm:corank1}).

  \item \textbf{Section~\ref{sec:higher-coranks} (Higher Coranks, Self-Contained Even-$d \ge 6$ Proof, and Assembly of Theorem~\ref{thm:main-A}).} For $2 \le \corank(F_1) \le \frac{1}{2}\log_q n$, we prove strict-equivalence stabilizer factorization $\mathrm{Stab}_{\mathrm{strict}}(A_0, A_1) \cong C_{\GL}(J_{\mathrm{fin}}) \times C_{\GL}(J_\infty)$, Kronecker regularity, and the $\PP^1(\F_q)$ Weierstrass cycle-index bound $\E[D_{\mathrm{W}}(A_0, A_1)\1_{\mathrm{reg}}] \le C_{\mathrm{W}} / q$ (Lemma~\ref{lem:pencil-weierstrass}), yielding deterministic higher-corank canonization and witness extraction (Theorem~\ref{thm:higher-coranks}). Subsection~\ref{ssec:even-higher} gives a complete, self-contained uniform-in-$q$ proof for all higher even orders $d = 2 m_0 \ge 6$ (Theorem~\ref{thm:higher-even}), and Subsection~\ref{ssec:assembly} assembles Theorem~\ref{thm:main-A}.

  \item \textbf{Section~\ref{sec:odd-order} (Characteristic-Zero Odd-Order Obstructions and Finite-Field Odd-Order Algorithms).} In characteristic zero, we prove both the multi-group $\GL_n^d$ and single-group $\GL_n$ bounded-degree equivariant matrix-inversion obstructions via invertible polarization, Young-idempotent splittings, De Concini--Procesi walled-Brauer diagrams, and central-weight Schur complements (Theorems~\ref{thm:odd-obstruction-multi} and~\ref{thm:odd-obstruction-single}, establishing Theorem~\ref{thm:main-B}, with modular obstructions to positive-characteristic extension discussed in Remark~\ref{rem:char-p-obstruction-limits}), followed by our finite-field odd-order $q^{n-1}$-time and rectangular deterministic polynomial-time algorithms (Theorems~\ref{thm:odd-balanced} and~\ref{thm:odd-rect}, establishing Theorem~\ref{thm:main-C}).

  \item \textbf{Section~\ref{sec:order-reductions} (Order Reductions, Alternative One-Mode Partition Removal, and Representation-Theoretic Tag Bounds).} We prove the pure covariant $(+,+,+)$ partitioned $3$-array reduction (Theorem~\ref{thm:linear-order-red}), compare explicitly against Grochow and Qiao's linear-length partition-removal theorem~\cite[Theorem~5.1]{GQ25}, present the alternative unconditional one-mode partition-removal construction with $\poly(k, \ell, m)$ block-count dependence over every field (Theorem~\ref{thm:one-mode-removal} and Corollary~\ref{cor:d-to-3-uncond}), prove the characteristic-$0$ Malcev--Levi and Weyl slice-rank dimension bounds, Kronecker--Weierstrass pencil barrier, and explicit full-group equivariant tag entry bound (Theorems~\ref{thm:slm-obstruction}, \ref{thm:bundled-obstruction}, and~\ref{thm:omega-M4}), and give the $2 R + m - 1$ banded Toeplitz tag construction (Proposition~\ref{prop:toeplitz-tags}), establishing Theorem~\ref{thm:main-D}. Section~\ref{sec:open} collects open problems.
\end{itemize}

\section{Preliminaries, Fixed-Trace Orbit Bounds, and the Coprime-Base / Hilbert-90 \'Etale-Torus Solver}
\label{sec:prelims}

\subsection{Notation, Balanced Flattenings, and Contraction Endomorphisms}
\label{ssec:notation}

Throughout this paper, $\F_q$ denotes a finite field of order $q = p^e \ge 2$ and prime characteristic $p = \operatorname{char}(\F_q)$. For every integer $N \ge 1$, put
\[
  \varphi_N(q) := \prod_{j=1}^{N} (1 - q^{-j}) = \frac{|\GL_N(\F_q)|}{q^{N^2}},
  \qquad
  \varphi(q) := \prod_{j=1}^{\infty} (1 - q^{-j}).
\]
Since $q \ge 2$, Euler's pentagonal product gives $\varphi_N(q) \ge \varphi(q) \ge \varphi(2) > 0.2887 > 1/4$ for every $N \ge 1$ and every $q \ge 2$, while $1 - \varphi_N(q) \le \sum_{j=1}^N q^{-j} < \frac{1}{q - 1} \le \frac{2}{q}$. We write $\slLie_n(\Bbbk) := \{A \in \Mat_n(\Bbbk) : \Tr(A) = 0\}$ for the trace-zero hyperplane, and for two probability distributions $\mu, \nu$ on a finite set $\Omega$, $\dTV(\mu, \nu) := \frac{1}{2}\sum_{\omega \in \Omega} |\mu(\omega) - \nu(\omega)|$.

For an order-$d$ tensor space $V_1 \otimes \cdots \otimes V_d$ with $V_i = \F_q^n$, the group $G_d := \GL_n(\F_q)^d$ acts covariantly via
\[
  \bigl((A_1, \dots, A_d) \cdot \mathcal{T}\bigr)_{a_1, \dots, a_d}
  := \sum_{b_1, \dots, b_d = 1}^n (A_1)_{a_1, b_1} \cdots (A_d)_{a_d, b_d}\, \mathcal{T}_{b_1, \dots, b_d}.
\]
We write $\Iso(\mathcal{T}, \mathcal{T}') := \{g \in G_d : g \cdot \mathcal{T} = \mathcal{T}'\}$ and $\Aut(\mathcal{T}) := \Iso(\mathcal{T}, \mathcal{T})$. The \emph{central scalar kernel} of this action is
\[
  \Scalar_d(q) := \Bigl\{(\lambda_1 I_n, \dots, \lambda_d I_n) \in G_d : \lambda_i \in \F_q^\times,\; \prod_{i=1}^d \lambda_i = 1\Bigr\},
\]
which has exact cardinality $(q - 1)^{d - 1}$ and satisfies $\Scalar_d(q) \subseteq \Aut(\mathcal{T})$ for every $\mathcal{T}$.

Specializing to $d = 4$, a $4$-tensor $\mathcal{T} \in V_1 \otimes V_2 \otimes V_3 \otimes V_4$ has three balanced $n^2 \times n^2$ matrix flattenings corresponding to the three partitions of $\{1, 2, 3, 4\}$ into pairs:
\begin{align*}
  F_1(\mathcal{T}) &\in \Mat_{n^2}(\F_q), & \bigl(F_1(\mathcal{T})\bigr)_{(a_1, a_2), (a_3, a_4)} &:= \mathcal{T}_{a_1, a_2, a_3, a_4},\\
  F_2(\mathcal{T}) &\in \Mat_{n^2}(\F_q), & \bigl(F_2(\mathcal{T})\bigr)_{(a_1, a_3), (a_2, a_4)} &:= \mathcal{T}_{a_1, a_2, a_3, a_4},\\
  F_3(\mathcal{T}) &\in \Mat_{n^2}(\F_q), & \bigl(F_3(\mathcal{T})\bigr)_{(a_1, a_4), (a_2, a_3)} &:= \mathcal{T}_{a_1, a_2, a_3, a_4}.
\end{align*}
Under $g = (A_1, A_2, A_3, A_4) \in \GL_n(\F_q)^4$, these transform by
\[
  F_1(g \cdot \mathcal{T}) = (A_1 \otimes A_2)\, F_1(\mathcal{T})\, (A_3 \otimes A_4)^\T, \qquad
  F_2(g \cdot \mathcal{T}) = (A_1 \otimes A_3)\, F_2(\mathcal{T})\, (A_2 \otimes A_4)^\T,
\]
and $F_3(g \cdot \mathcal{T}) = (A_1 \otimes A_4)\, F_3(\mathcal{T})\, (A_2 \otimes A_3)^\T$.

\begin{definition}[Equivariant Contraction Operators and Physical-Mode Anchors]
\label{def:contraction-endo}
Let $\mathcal{T} \in (\F_q^n)^{\otimes 4}$ satisfy $\det F_1(\mathcal{T}) \neq 0$, and index $F_1^{-1} \in \GL_{n^2}(\F_q)$ so that
\[
  \sum_{a_3, a_4 = 1}^n (F_1)_{(a_1, a_2), (a_3, a_4)}\, (F_1^{-1})_{(a_3, a_4), (b_1, b_2)} = \delta_{a_1, b_1} \delta_{a_2, b_2}.
\]
Define the crossed contraction operators $C_{14}(F_1) \in \End(V_1 \otimes V_4)$ and $C_{23}(F_1) \in \End(V_2 \otimes V_3)$ by
\begin{align}
  \label{eq:C14-def}
  \bigl(C_{14}(F_1)\bigr)_{(a_1, a_4), (c_1, b_4)}
  &:= \sum_{a_2, a_3 = 1}^n (F_1)_{(a_1, a_2), (a_3, a_4)}\, (F_1^{-1})_{(a_3, b_4), (c_1, a_2)},\\
  \label{eq:C23-def}
  \bigl(C_{23}(F_1)\bigr)_{(a_2, a_3), (c_2, b_3)}
  &:= \sum_{a_1, a_4 = 1}^n (F_1)_{(a_1, a_2), (a_3, a_4)}\, (F_1^{-1})_{(b_3, a_4), (a_1, c_2)}.
\end{align}
Define the four physical-mode endomorphisms $E_i(\mathcal{T}) \in \End(V_i)$ ($i = 1, 2, 3, 4$) as the partial traces of their squares:
\begin{equation}
  \label{eq:Ei-def}
  \begin{aligned}
    E_1(\mathcal{T}) &:= \PT_{V_4}\!\bigl(C_{14}(F_1)^2\bigr), &
    E_2(\mathcal{T}) &:= \PT_{V_3}\!\bigl(C_{23}(F_1)^2\bigr), \\
    E_3(\mathcal{T}) &:= \PT_{V_2}\!\bigl(C_{23}(F_1)^2\bigr), &
    E_4(\mathcal{T}) &:= \PT_{V_1}\!\bigl(C_{14}(F_1)^2\bigr).
  \end{aligned}
\end{equation}
\end{definition}

Let us verify both equivariance and the characteristic-$2$ trace identity for Definition~\ref{def:contraction-endo}. Under $g = (A_1, A_2, A_3, A_4) \in \GL_n(\F_q)^4$, we have $(F_1(g \cdot \mathcal{T})^{-1}) = (A_3^{-\T} \otimes A_4^{-\T})\, F_1^{-1}\, (A_1^{-1} \otimes A_2^{-1})$. Substituting into~\eqref{eq:C14-def}, the contracted factors $A_2$ and $A_2^{-1}$ cancel on index $a_2$ and $A_3$ and $A_3^{-\T}$ cancel on index $a_3$, while $(A_4^{-\T})_{b_4, \hat{b}_4} = (A_4^{-1})_{\hat{b}_4, b_4}$ acts on the column index $b_4$ of $C_{14}$ on the right by $A_4^{-1}$, leaving
\[
  C_{14}\bigl(F_1(g \cdot \mathcal{T})\bigr) = (A_1 \otimes A_4)\, C_{14}(F_1)\, (A_1 \otimes A_4)^{-1},
\]
and similarly $C_{23}(F_1(g \cdot \mathcal{T})) = (A_2 \otimes A_3)\, C_{23}(F_1)\, (A_2 \otimes A_3)^{-1}$. Squaring and taking partial traces yields the exact covariant conjugation laws
\begin{equation}
  \label{eq:Ei-equiv}
  E_i(g \cdot \mathcal{T}) = A_i\, E_i(\mathcal{T})\, A_i^{-1}
  \qquad (i \in \{1, 2, 3, 4\}).
\end{equation}
Notice also that $C_{14}(F_1)^2$ has identical full trace $\Tr(E_1(\mathcal{T})) = \Tr(E_4(\mathcal{T}))$ (although $\Tr(E_1^k)$ need not equal $\Tr(E_4^k)$ for $k \ge 2$), while in characteristic~$2$ ($p = 2$) we have an exact deterministic trace constraint: for each fixed $a_4 \in \{1, \dots, n\}$, the $(a_4, a_4)$ diagonal $n \times n$ block of $C_{14}(F_1)$ satisfies
\begin{align*}
  \Tr\bigl(C_{14}(F_1)_{a_4, a_4}\bigr)
  &= \sum_{a_1, a_2, a_3 = 1}^n (F_1)_{(a_1, a_2), (a_3, a_4)}\, (F_1^{-1})_{(a_3, a_4), (a_1, a_2)} \\
  &= \sum_{a_3 = 1}^n (F_1^{-1} F_1)_{(a_3, a_4), (a_3, a_4)} = n.
\end{align*}
When $p = 2$, $\Tr(M^2) = (\Tr M)^2$ and $\Tr(M N + N M) = 2 \Tr(M N) = 0$ for all $M, N \in \Mat_n(\F_q)$, whence
\begin{equation}
  \label{eq:char2-trace-id}
  \Tr\bigl(E_i(\mathcal{T})\bigr)
  = \sum_{a_4 = 1}^n \Tr\bigl(C_{14}(F_1)_{a_4, a_4}^2\bigr)
  = \sum_{a_4 = 1}^n n^2 \equiv n \pmod 2
  \qquad (p = 2,\; i \in \{1, 2, 3, 4\}).
\end{equation}
Accordingly, when $p = 2$, each $E_i(\mathcal{T})$ takes values in the affine hyperplane
\[
  \mathcal{H}_{n \bmod 2} := \bigl\{M \in \Mat_n(\F_q) : \Tr(M) = n \cdot 1_{\F_q}\bigr\},
\]
whose nontrivial additive Fourier characters $M \mapsto \psi(\Tr(P M))$ are parametrized by nonscalar matrices $P \in \Mat_n(\F_q) \setminus \F_q I_n$. When $p \neq 2$, $E_i(\mathcal{T})$ takes values in $\Mat_n(\F_q)$, whose nontrivial characters are parametrized by $P \in \Mat_n(\F_q) \setminus \{0\}$. We call such $P$ a \emph{valid Fourier label}.

\subsection{Generic Stabilizer Rigidity and Anticommutator Polar Rank on \texorpdfstring{$\slLie_n$}{sl\_n}}
\label{ssec:rigidity-anticomm}

\begin{lemma}[Generic Stabilizer Rigidity]
\label{lem:stab-rigidity}
Let $d \ge 3$, $q \ge 2$, and $n \ge 2$. For a uniform random tensor $\mathcal{T} \sim \Unif((\F_q^n)^{\otimes d})$,
\[
  \Pr_{\mathcal{T}}\!\bigl[\Aut(\mathcal{T}) \neq \Scalar_d(q)\bigr] \le q^{d n^2 - n^{d - 1}}.
\]
\end{lemma}

\begin{proof}
Fix any $g = (A_1, \dots, A_d) \in \GL_n(\F_q)^d \setminus \Scalar_d(q)$. We claim that the $\F_q$-linear endomorphism $L_g := A_1 \otimes \cdots \otimes A_d - I_{n^d}$ on $(\F_q^n)^{\otimes d}$ has rank at least $n^{d - 1}$.

If some $A_i$ is nonscalar—say $A_1 \notin \F_q I_n$ by symmetry—there exists $v \in \F_q^n$ such that $v$ and $A_1 v$ are linearly independent over $\F_q$. Put $W := \Span_{\F_q}(v) \otimes V_2 \otimes \cdots \otimes V_d$, so $\dim W = n^{d - 1}$. For every nonzero $w = v \otimes u \in W$ ($u \neq 0$), we have $(A_2 \otimes \cdots \otimes A_d) u \neq 0$ by invertibility and $A_1 v \notin \Span_{\F_q}(v)$, so $(A_1 \otimes \cdots \otimes A_d)(w) = (A_1 v) \otimes (A_2 \otimes \cdots \otimes A_d) u \notin W$. In particular $L_g(w) \neq 0$, whence $W \cap \ker(L_g) = \{0\}$ and $\rk(L_g) \ge \dim W = n^{d - 1}$.

If every $A_i = \lambda_i I_n$ is scalar, then $\lambda := \prod_{i=1}^d \lambda_i \neq 1$ because $g \notin \Scalar_d(q)$, so $L_g = (\lambda - 1) I_{n^d}$ has rank $n^d \ge n^{d - 1}$.

In both cases, $\Pr_{\mathcal{T}}[g \cdot \mathcal{T} = \mathcal{T}] = q^{-\rk(L_g)} \le q^{-n^{d - 1}}$. Summing over all $|\GL_n(\F_q)^d \setminus \Scalar_d(q)| < q^{d n^2}$ elements $g$ yields the bound.
\end{proof}

Both our invertible-branch and corank-$1$ analyses require a characteristic-free lower bound on the rank of the anticommutator bilinear form restricted to the trace-zero Lie algebra $\slLie_n(\F_q)$.

\begin{lemma}[Characteristic-Free Anticommutator Polar Rank on $\Mat_n$ and $\slLie_n$]
\label{lem:anticomm-rank}
Let $\Bbbk$ be any field, $n \ge 3$, and $P \in \Mat_n(\Bbbk)$. Suppose $P \neq 0$ if $\operatorname{char}(\Bbbk) \neq 2$, and $P \notin \Bbbk I_n$ if $\operatorname{char}(\Bbbk) = 2$. Define the symmetric bilinear form $\omega_P\colon \Mat_n(\Bbbk) \times \Mat_n(\Bbbk) \to \Bbbk$ by
\[
  \omega_P(A, B) := \Tr\bigl(P(A B + B A)\bigr) = \Tr\bigl((P A + A P) B\bigr).
\]
Then $\rk(\omega_P) \ge 2 n - 2$ on $\Mat_n(\Bbbk) \times \Mat_n(\Bbbk)$, and its restriction to $\slLie_n(\Bbbk) \times \slLie_n(\Bbbk)$ satisfies
\[
  \rho(P) := \rk\bigl(\omega_P|_{\slLie_n(\Bbbk) \times \slLie_n(\Bbbk)}\bigr) \ge 2 n - 4.
\]
\end{lemma}

\begin{proof}
Write $\alpha_P\colon \Mat_n(\Bbbk) \to \Mat_n(\Bbbk)$ for the linear map $\alpha_P(A) := P A + A P$. Since $(X, Y) \mapsto \Tr(X Y)$ is a nondegenerate symmetric bilinear pairing on $\Mat_n(\Bbbk)$, we have $\rk(\omega_P) = \rk(\alpha_P)$, while on $\slLie_n(\Bbbk)$ a matrix $A \in \slLie_n(\Bbbk)$ lies in $\rad(\omega_P|_{\slLie_n \times \slLie_n})$ if and only if $\alpha_P(A) \in \slLie_n(\Bbbk)^\perp = \Bbbk I_n$. Restricting $\alpha_P$ to the hyperplane $\slLie_n(\Bbbk)$ decreases its rank by at most $1$, and composing with the quotient $\Mat_n(\Bbbk) \to \Mat_n(\Bbbk) / \Bbbk I_n$ decreases its rank by at most $1$, so
\[
  \rho(P) = \dim \slLie_n(\Bbbk) - \dim\bigl(\slLie_n(\Bbbk) \cap \alpha_P^{-1}(\Bbbk I_n)\bigr) \ge \rk(\alpha_P) - 2.
\]
It therefore suffices to prove $\rk(\alpha_P) \ge 2 n - 2$ after base change to an algebraic closure $\overline{\Bbbk}$.

\textbf{Case 1: $\operatorname{char}(\Bbbk) = 2$ and $P \notin \Bbbk I_n$.}
Here $\alpha_P(A) = P A + A P = [P, A]$, so $\ker(\alpha_P) = C_{\Mat_n(\overline{\Bbbk})}(P)$ is the centralizer of $P$. If $P$ has invariant-factor degrees $d_1 \ge d_2 \ge \cdots \ge d_s \ge 1$ ($\sum_{i=1}^s d_i = n$), Frobenius's centralizer dimension formula gives $\dim C(P) = \sum_{i=1}^s (2 i - 1) d_i$. Because $P$ is nonscalar, its minimal polynomial has degree $d_1 \ge 2$; maximizing $\sum_{i=1}^s (2 i - 1) d_i$ over partitions of $n$ with $d_1 \ge 2$ shifts mass to later parts ($d_1 = 2, d_2 = \cdots = d_{n-1} = 1$), giving
\[
  \dim C(P) \le 1 \cdot 2 + \sum_{i=2}^{n-1} (2 i - 1) \cdot 1 = 2 + (n - 1)^2 - 1 = n^2 - 2 n + 2.
\]
Hence $\rk(\alpha_P) = n^2 - \dim C(P) \ge 2 n - 2$.

\textbf{Case 2: $\operatorname{char}(\Bbbk) \neq 2$ and $P \neq 0$.}
If $P = \lambda I_n$ ($\lambda \in \Bbbk^\times$), then $\alpha_P(A) = 2 \lambda A$ is invertible ($2 \lambda \neq 0$), so $\rk(\alpha_P) = n^2 \ge 2 n - 2$. Assume now that $P \notin \overline{\Bbbk} I_n$, and decompose $\overline{\Bbbk}^n = \bigoplus_{\mu \in \overline{\Bbbk}} V_\mu$ into generalized eigenspaces of $P$. Any $X \in \ker(\alpha_P)$ satisfies $P X = - X P$, so $(P - (-\mu) I)^k X v = (-1)^k X (P - \mu I)^k v = 0$ for all $v \in V_\mu$, meaning $X(V_\mu) \subseteq V_{-\mu}$ for every $\mu \in \overline{\Bbbk}$.
\begin{itemize}
  \item \emph{Subcase 2a: $P$ has at least one nonzero eigenvalue $\lambda \neq 0$.} Since $\operatorname{char}(\Bbbk) \neq 2$, $\lambda \neq -\lambda$. Set $a := \dim V_\lambda \ge 1$, $b := \dim V_{-\lambda} \ge 0$, and $c := n - a - b \ge 0$. Any $X \in \ker(\alpha_P)$ maps $V_\lambda \to V_{-\lambda}$, $V_{-\lambda} \to V_\lambda$, and $\bigoplus_{\mu \neq \pm \lambda} V_\mu$ to itself, so $\dim \ker(\alpha_P) \le 2 a b + c^2$ and
  \[
    \rk(\alpha_P) \ge n^2 - 2 a b - c^2 = (a + b + c)^2 - 2 a b - c^2 = a^2 + b^2 + 2(a + b)c.
  \]
  Put $t := a + b \in [1, n]$. Since $a^2 + b^2 \ge t^2 / 2$, we have $\rk(\alpha_P) \ge \frac{1}{2} t^2 + 2 t (n - t) = 2 n t - \frac{3}{2} t^2$. On $[1, n]$, the concave quadratic $f(t) = 2 n t - \frac{3}{2} t^2$ attains its minimum at the endpoints: $f(1) = 2 n - \frac{3}{2} > 2 n - 2$; if $t = n$ ($c = 0$), then $a^2 + b^2 \ge n^2 / 2 \ge 2 n - 2$ for all $n \ge 3$ (at $n = 3$, $a^2 + b^2 \in \{5, 9\} \ge 4$).
  \item \emph{Subcase 2b: All eigenvalues of $P$ are $0$.} Then $P \neq 0$ is nilpotent and nonscalar. On each Jordan block $J_m(0)$, conjugating by $D_m := \diag(1, -1, 1, -1, \dots)$ gives $D_m J_m(0) D_m^{-1} = -J_m(0)$, so $D P D^{-1} = -P$ for a diagonal matrix $D \in \GL_n(\overline{\Bbbk})$. Then $X \in \ker(\alpha_P) \iff P X = - X P = D^{-1} P D X \iff P(D X) = (D X) P \iff D X \in C(P)$, so $\dim \ker(\alpha_P) = \dim C(P) \le n^2 - 2 n + 2$ by the Frobenius bound of Case~1.
\end{itemize}
Thus $\rk(\alpha_P) \ge 2 n - 2$ and $\rho(P) \ge 2 n - 4$ in every case.
\end{proof}

\subsection{Self-Contained Fixed-Trace Random Matrix Bounds}
\label{ssec:fixed-trace}

For a matrix $M \in \Mat_n(\F_q)$, factor its characteristic polynomial $\chi_M(z) = \det(z I_n - M) \in \F_q[z]$ into monic irreducibles over $\F_q$:
\[
  \chi_M(z) = \prod_{f \in \mathrm{Irr}(\F_q)} f(z)^{m_f(M)},
\]
where $\sum_f (\deg f) m_f(M) = n$. Define the \emph{repeated-primary centralizer exponent}
\begin{equation}
  \label{eq:DM-def}
  D(M) := \sum_{f :\, m_f(M) \ge 2} (\deg f)\, m_f(M)^2,
\end{equation}
and let $m_0(M) := m_z(M) \in \{0, 1, \dots, n\}$ denote the algebraic multiplicity of the eigenvalue~$0$ in $\chi_M(z)$.

Observe first why $D(M)$ upper-bounds the repeated-primary centralizer size. Decompose $\F_q^n = V_{\mathrm{sf}}(M) \oplus V_{\mathrm{rep}}(M)$, where $V_{\mathrm{sf}}(M) := \bigoplus_{m_f(M) = 1} \ker f(M)$ and $V_{\mathrm{rep}}(M) := \bigoplus_{m_f(M) \ge 2} \ker f(M)^{m_f(M)}$. Since the primary polynomials $f^{m_f(M)}$ are pairwise coprime, any $g \in C_{\GL_n(\F_q)}(M)$ preserves each primary summand $\ker f(M)^{m_f(M)}$; on a summand of dimension $(\deg f) m_f(M)$, the endomorphism ring of any $\F_q[z]$-module structure on $\ker f(M)^{m_f(M)}$ is an $\F_{q^{\deg f}}$-subalgebra of $\End_{\F_{q^{\deg f}}}(\F_{q^{\deg f}}^{m_f(M)})$, which has $\F_q$-dimension at most $(\deg f) m_f(M)^2$. Consequently,
\begin{equation}
  \label{eq:centralizer-DM-bound}
  \bigl|C_{\GL(V_{\mathrm{rep}}(M))}\bigl(M|_{V_{\mathrm{rep}}(M)}\bigr)\bigr|
  \le \prod_{f :\, m_f(M) \ge 2} q^{(\deg f) m_f(M)^2} = q^{D(M)}.
\end{equation}

We now prove uniform-in-$q$ bounds on $\Pr[\chi_M \text{ not squarefree}]$, $\E[D(M)]$, and $\Pr[m_0(M) > t]$ on every fixed-trace affine hyperplane $\mathcal{H}_\tau := \{X \in \Mat_n(\F_q) : \Tr(X) = \tau\}$, completely self-containedly via $\GL_n(\F_q)$-orbit-stabilizer counting.

\begin{lemma}[Uniform Fixed-Trace Squarefree, Repeated-Primary, and Nilpotent Multiplicity Bounds]
\label{lem:fixed-trace-sqfree}
There exist absolute constants $C_1, C_2, C_3 > 0$ (independent of $q$, $n$, and $\tau$) such that for every prime power $q \ge 2$, every $n \ge 3$, and every $\tau \in \F_q$, a uniform random matrix $M \sim \Unif(\mathcal{H}_\tau)$ ($\mathcal{H}_\tau = \{X \in \Mat_n(\F_q) : \Tr(X) = \tau\}$, $|\mathcal{H}_\tau| = q^{n^2 - 1}$) satisfies:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Non-squarefree probability:}
  \[
    \Pr_{M \sim \Unif(\mathcal{H}_\tau)}\!\bigl[\chi_M(z) \text{ is not squarefree}\bigr] \le \frac{C_1}{q}.
  \]
  \item \textbf{Expected repeated-primary centralizer exponent:}
  \[
    \E_{M \sim \Unif(\mathcal{H}_\tau)}\!\bigl[D(M)\bigr] \le \frac{C_2}{q},
  \]
  and consequently, for every threshold $B \ge 1$,
  \[
    \Pr_{M \sim \Unif(\mathcal{H}_\tau)}\!\bigl[q^{D(M)} > n^B\bigr]
    \le \frac{C_2 / q}{B \log_q n}
    = \frac{C_2 \ln q}{B q \ln n}
    \le \frac{C_2}{B e \ln n}.
  \]
  \item \textbf{Algebraic multiplicity of zero:} For every integer $t \ge 1$,
  \[
    \Pr_{M \sim \Unif(\mathcal{H}_\tau)}\!\bigl[m_0(M) > t\bigr] \le C_3\, q^{1 - t}
    \qquad (\text{and } \le C_3\, q^{-t} \text{ when } t = 0 \text{ or } p \nmid n).
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
We first establish the unconstrained bounds on $X \sim \Unif(\Mat_n(\F_q))$ directly from primary orbit-stabilizer counting~\cite{Kun81,Sto88,Ful02}, and then pass to the hyperplane $\mathcal{H}_\tau$.

\textbf{Step 1: Exact primary multiplicity tail on unconstrained $\Mat_n(\F_q)$.}
Fix a monic irreducible polynomial $f \in \F_q[z]$ of degree $d = \deg f \ge 1$ and an integer $m \ge 1$ with $m d \le n$. Consider any matrix $X \in \Mat_n(\F_q)$ with $m_f(X) = m$, so $\chi_X(z) = f(z)^m g(z)$ with $\gcd(f, g) = 1$ and $\deg g = n - m d$. By coprimality of $f^m$ and $g$, $\F_q^n = U \oplus W$ uniquely as $X$-invariant subspaces with $U = \ker f(X)^m$ ($\dim U = m d$) and $W = \ker g(X)$ ($\dim W = n - m d$). Moreover, two pairs $(X|_U, X|_W)$ and $(X'|_{U'}, X'|_{W'})$ yield $\GL_n(\F_q)$-conjugate matrices if and only if $X|_U \sim X'|_{U'}$ and $X|_W \sim X'|_{W'}$, and $C_{\GL_n(\F_q)}(X) = C_{\GL(U)}(X|_U) \times C_{\GL(W)}(X|_W)$. Summing $|\GL_n(\F_q)| / (|C_{\GL(U)}(A)| \cdot |C_{\GL(W)}(B)|)$ over all similarity classes $[B]$ on $\F_q^{n - m d}$ with $f \nmid \chi_B$ (bounded above by all matrices in $\Mat_{n - m d}(\F_q)$, whose orbit sizes sum to $q^{(n - m d)^2}$) and all similarity classes $[A]$ on $\F_q^{m d}$ with $\chi_A = f^m$ gives
\begin{align}
  \Pr_{X \sim \Unif(\Mat_n(\F_q))}\!\bigl[m_f(X) = m\bigr]
  &\le \frac{1}{q^{n^2}} \cdot \frac{|\GL_n(\F_q)|}{|\GL_{m d}(\F_q)| \cdot |\GL_{n - m d}(\F_q)|} \cdot q^{(n - m d)^2} \cdot N(f, m) \nonumber\\
  \label{eq:unconstrained-mf}
  &= \frac{\varphi_n(q)}{\varphi_{m d}(q)\, \varphi_{n - m d}(q)} \cdot \frac{N(f, m)}{q^{(m d)^2}}
  \le \frac{1}{\varphi(2)} \cdot \frac{N(f, m)}{q^{m^2 d^2}},
\end{align}
where $N(f, m) := \#\{A \in \Mat_{m d}(\F_q) : \chi_A(z) = f(z)^m\}$ (with $\varphi_0(q) := 1$ and $\varphi_n(q) / \varphi_{n - m d}(q) \le 1$).

To bound $N(f, m)$, let $\lambda$ denote a partition $\lambda_1 \ge \lambda_2 \ge \cdots \ge \lambda_r \ge 1$ of $m$ ($\sum_{i=1}^r \lambda_i = m$), indexing the similarity class $A_\lambda$ on $\F_{q^d}^m \cong \F_q^{m d}$ with invariant factors $f^{\lambda_1}, \dots, f^{\lambda_r}$. Writing $\lambda'$ for the conjugate partition ($\lambda'_j = \#\{i : \lambda_i \ge j\}$, so $\sum_{j \ge 1} (\lambda'_j)^2 = \sum_{i=1}^r (2 i - 1) \lambda_i$), the Kung--Stong centralizer formula~\cite{Kun81,Sto88} gives
\[
  \bigl|C_{\GL_{m d}(\F_q)}(A_\lambda)\bigr|
  = q^{d \sum_{j \ge 1} (\lambda'_j)^2} \prod_{j \ge 1} \varphi_{m_j(\lambda)}(q^d)
  \ge \varphi(q^d)\, q^{d \sum_{j \ge 1} (\lambda'_j)^2},
\]
where $m_j(\lambda) = \lambda'_j - \lambda'_{j+1}$. Embedding $\GL_m(\F_{q^d}) \hookrightarrow \GL_{m d}(\F_q)$ gives
\begin{align*}
  N(f, m)
  = \sum_{\lambda \vdash m} \frac{|\GL_{m d}(\F_q)|}{|C_{\GL_m(\F_{q^d})}(A_\lambda)|}
  &= \frac{|\GL_{m d}(\F_q)|}{|\GL_m(\F_{q^d})|} \sum_{\lambda \vdash m} \frac{|\GL_m(\F_{q^d})|}{|C_{\GL_m(\F_{q^d})}(A_\lambda)|} \\
  &\le \frac{2\, \varphi_{m d}(q)}{\varphi_m(q^d)}\, q^{m^2 d^2 - m d},
\end{align*}
because $\sum_{\lambda \vdash m} |\GL_m(\F_{q^d})| / |C_{\GL_m(\F_{q^d})}(A_\lambda)|$ is the number of nilpotent $m \times m$ matrices over $\F_{q^d}$: every nilpotent matrix in $\Mat_m(\F_{q^d})$ stabilizes at least one complete flag in $\F_{q^d}^m$, and there are $\prod_{i=1}^m \frac{q^{d i}-1}{q^d-1} \le 2 q^{d m(m-1)/2}$ complete flags with $q^{d m(m-1)/2}$ strictly upper-triangular matrices per flag, bounding the nilpotent count by $2 q^{d(m^2 - m)}$ (in fact it equals $q^{d(m^2 - m)}$ exactly).
Inserting $N(f, m) \le \frac{2}{\varphi(2)} q^{m^2 d^2 - m d}$ into~\eqref{eq:unconstrained-mf} yields, for every irreducible $f$ of degree $d \ge 1$ and every $m \ge 1$,
\begin{equation}
  \label{eq:exact-mf-tail}
  \Pr_{X \sim \Unif(\Mat_n(\F_q))}\!\bigl[m_f(X) = m\bigr] \le \frac{2}{\varphi(2)^2}\, q^{-m d} \le 25\, q^{-m d}.
\end{equation}
Summing~\eqref{eq:exact-mf-tail} over $m \ge t + 1$ immediately gives $\Pr_X[m_0(X) > t] \le \sum_{m \ge t + 1} 25 q^{-m} \le 50\, q^{-(t + 1)}$ for all $t \ge 0$.

\textbf{Step 2: Transfer to the fixed-trace hyperplane $\mathcal{H}_\tau$.}
First, if $p \nmid n$, the map $\Phi\colon \mathcal{H}_\tau \times \F_q \to \Mat_n(\F_q)$ defined by $(M, c) \mapsto M + c I_n$ is a bijection (since $\Tr(M + c I_n) = \tau + n c$ covers $\F_q$ bijectively). Because $\chi_{M + c I_n}(z) = \chi_M(z - c)$ only translates irreducibles by $c$ (preserving degrees and multiplicities), both $\1[\chi_M \text{ not sqfree}]$ and $D(M)$ have the \emph{exact same} distribution on $\mathcal{H}_\tau$ as on unconstrained $\Mat_n(\F_q)$ whenever $p \nmid n$.

Now handle arbitrary characteristic (including $p \mid n$). Because $\mathcal{H}_\tau$ has density $1/q$ in $\Mat_n(\F_q)$, conditioning on $X \in \mathcal{H}_\tau$ multiplies any event probability on $\Mat_n(\F_q)$ by at most $q$. In particular:
\begin{itemize}
  \item \emph{Proof of~\textup{(iii)}:} For every $t \ge 1$, $\Pr_{M \in \mathcal{H}_\tau}[m_0(M) > t] \le q \cdot \Pr_X[m_0(X) > t] \le 50\, q^{-t} \le 50\, q^{1 - t}$.
  \item \emph{Contribution of irreducibles of degree $d \ge 2$ and multiplicities $m \ge 3$ to~\textup{(i)} and~\textup{(ii)}:} Since there are at most $q^d / d$ monic irreducibles $f$ of degree $d$,~\eqref{eq:exact-mf-tail} boosted by $q$ gives
  \begin{align*}
    \E_{M \in \mathcal{H}_\tau}\!\Bigl[\sum_{\substack{f :\, \deg f \ge 2 \\ m_f(M) \ge 2}} (\deg f) m_f(M)^2\Bigr]
    &\le \sum_{d \ge 2} \frac{q^d}{d} \sum_{m \ge 2} d m^2 \cdot 25\, q^{1 - m d} \\
    &= 25 q \sum_{d \ge 2} \sum_{m \ge 2} m^2 q^{-(m - 1)d} \\
    &\le 25 q \sum_{d \ge 2} 8 q^{-d} \le \frac{400}{q},
  \end{align*}
  and for degree-$1$ irreducibles $f(z) = z - \lambda$ ($\lambda \in \F_q$) at multiplicities $m \ge 3$:
  \[
    \E_{M \in \mathcal{H}_\tau}\!\Bigl[\sum_{\substack{\lambda \in \F_q \\ m_{z - \lambda}(M) \ge 3}} m_{z - \lambda}(M)^2\Bigr]
    \le q \sum_{m \ge 3} m^2 \cdot 25\, q^{1 - m}
    = 25 q^2 \sum_{m \ge 3} m^2 q^{-m} \le \frac{600}{q}.
  \]
\end{itemize}
It remains \emph{only} to prove that when $p \mid n$, for each fixed $\lambda \in \F_q$,
\begin{equation}
  \label{eq:deg1-m2-goal}
  \Pr_{M \sim \Unif(\mathcal{H}_\tau)}\!\bigl[m_{z - \lambda}(M) \ge 2\bigr] \le \frac{C_0}{q^2}
\end{equation}
for an absolute constant $C_0 > 0$: summing $4 \cdot \Pr[m_{z - \lambda}(M) \ge 2]$ over the $q$ elements $\lambda \in \F_q$ then contributes at most $4 C_0 / q$ to $\E[D(M)]$ and $C_0 / q$ to $\Pr[\chi_M \text{ not sqfree}]$, completing both~(i) and~(ii).

To prove~\eqref{eq:deg1-m2-goal} when $p \mid n$, note first that $M \mapsto M - \lambda I_n$ is a bijection from $\mathcal{H}_\tau$ onto $\mathcal{H}_\tau$ (as $\Tr(M - \lambda I_n) = \tau - n \lambda = \tau$ when $p \mid n$), so we may assume $\lambda = 0$ and bound $\Pr_{M \in \mathcal{H}_\tau}[z^2 \mid \chi_M(z)]$. Any $M \in \mathcal{H}_\tau$ with $z^2 \mid \chi_M(z)$ falls into one of two cases:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item \emph{$\dim \ker(M) \ge 2$:} Every matrix $M$ with $\dim \ker(M) \ge 2$ vanishes on at least one $2$-dimensional subspace $W \in \Gr(2, n)$. Fix $W \in \Gr(2, n)$ and extend a basis $(w_1, w_2)$ of $W$ to a basis $(w_1, w_2, \dots, w_n)$ of $\F_q^n$ ($n \ge 3$). In this basis, $M|_W = 0$ sets the first two columns of $M$ to $0$ ($2 n$ linear equations), while $\Tr(M) = \sum_{i=3}^n M_{i, i} = \tau$ is a nontrivial linear equation on the remaining $n - 2 \ge 1$ diagonal entries, completely independent of the first two columns. Thus exactly $q^{n^2 - 2 n - 1}$ matrices in $\mathcal{H}_\tau$ satisfy $M|_W = 0$. Since $|\Gr(2, n)| = \frac{(q^n - 1)(q^{n-1} - 1)}{(q^2 - 1)(q - 1)} \le 4 q^{2 n - 4}$, a union bound gives
  \[
    \Pr_{M \in \mathcal{H}_\tau}\!\bigl[\dim \ker(M) \ge 2\bigr]
    \le 4 q^{2 n - 4} \cdot \frac{q^{n^2 - 2 n - 1}}{q^{n^2 - 1}} = \frac{4}{q^4} \le \frac{1}{q^2}.
  \]
  \item \emph{$\dim \ker(M) = 1$ and $z^2 \mid \chi_M(z)$:} Here $0$ is an eigenvalue of $M$ of geometric multiplicity~$1$ and algebraic multiplicity $\ge 2$, which holds if and only if $\dim \ker(M) = 1$ and $\ker(M) \subseteq \im(M)$ (for if $\F_q^n = \ker(M) \oplus \im(M)$, then $M|_{\im(M)}$ would be invertible and $z^2 \nmid \chi_M(z)$). Equivalently, there exist a unique line $L_1 = \Span(v_1) \in \PP^{n-1}(\F_q)$ ($\ker M = L_1$) and a hyperplane $H_1 = \ker(\eta^\T) \in (\PP^{n-1}(\F_q))^\ast$ ($\im M = H_1$) satisfying $L_1 \subseteq H_1$ (i.e., $\eta^\T v_1 = 0$). Fix any incident flag $(L_1 \subseteq H_1)$: since $n \ge 3$, choose a basis $(v_1, v_2, \dots, v_n)$ of $\F_q^n$ with $L_1 = \Span(v_1)$ and $H_1 = \Span(v_1, \dots, v_{n-1})$. In this basis, $M v_1 = 0$ and $\im(M) \subseteq H_1$ mean that column~$1$ and row~$n$ of $M$ are zero:
  \[
    M = \begin{pmatrix} 0 & u^\T & m_{1, n} \\ 0 & B & w \\ 0 & 0 & 0 \end{pmatrix},
    \qquad B \in \Mat_{n - 2}(\F_q),\quad u, w \in \F_q^{n - 2},\quad m_{1, n} \in \F_q.
  \]
  Notice that $\Tr(M) = \Tr(B)$.
  \begin{itemize}
    \item If $n \ge 4$, then $n - 2 \ge 2$, so $\Tr(B) = \tau$ is a single nontrivial linear equation fixing $q^{(n-2)^2 - 1}$ choices of $B$, together with $q^{2(n-2) + 1} = q^{2n - 3}$ choices of $(u, w, m_{1, n})$, giving $q^{(n-2)^2 - 1 + 2n - 3} = q^{n^2 - 2n}$ matrices $M \in \mathcal{H}_\tau$ per incident flag $(L_1 \subseteq H_1)$. Since the number of incident flags $(L_1 \subseteq H_1)$ in $\F_q^n$ is $\frac{q^n - 1}{q - 1} \cdot \frac{q^{n-1} - 1}{q - 1} \le 4 q^{2n - 3}$, summing over all incident flags gives
    \[
      \Pr_{M \in \mathcal{H}_\tau}\!\bigl[\dim \ker(M) = 1 \;\land\; \ker(M) \subseteq \im(M)\bigr]
      \le 4 q^{2n - 3} \cdot \frac{q^{n^2 - 2n}}{q^{n^2 - 1}} = \frac{4}{q^2}.
    \]
    \item If $n = 3$ (with $p \mid 3$, so $p = 3$), $B = (b_{11}) \in \Mat_1(\F_q)$, so $\Tr(B) = b_{11} = \tau$ fixes $B = (\tau)$ uniquely ($1 = q^{(3-2)^2 - 1}$ choice), leaving $q^{2(1) + 1} = q^3 = q^{3^2 - 2\cdot 3}$ choices of $(u, w, m_{1, 3})$—the exact same exponent $q^{n^2 - 2n}$, giving $\le 4 / q^2$ at $n = 3$ as well.
  \end{itemize}
\end{enumerate}
Combining~(a) and~(b) proves~\eqref{eq:deg1-m2-goal} with $C_0 = 5$ for all $n \ge 3$ and $q \ge 2$. Finally, in~(ii), Markov's inequality yields $\Pr[q^{D(M)} > n^B] = \Pr[D(M) > B \log_q n] \le \frac{C_2 / q}{B \log_q n} = \frac{C_2 \ln q}{B q \ln n} \le \frac{C_2}{B e \ln n}$, since $\sup_{x \ge 2} \frac{\ln x}{x} = \frac{\ln 3}{3} < \frac{1}{e}$ (and $\sup_{x > 0} \frac{\ln x}{x} = \frac{1}{e}$).
\end{proof}

\subsection{The Unconditional Root-Free \'Etale-Torus Solver (Discrete-Log-Free on \texorpdfstring{$\mathcal{T}_{\mathrm{tor}}$}{T\_tor} and for \texorpdfstring{$q \ge \log n$}{q >= log n})}
\label{ssec:etale-solver}

Across all branches of our even-order algorithms (Sections~\ref{sec:invertible}--\ref{sec:higher-coranks}), once the repeated-primary and nilpotent summands of bounded total centralizer size have been fixed by enumeration, testing isomorphism and extracting an explicit witness reduces to solving a system of twisted multiplicative equations on an \'etale torus
\[
  \mathcal{T}_{\mathrm{tor}} := \prod_{j=1}^{M} \F_{q^{e_j}}^\times
  \qquad (M \le d n,\; 1 \le e_j \le n,\; \sum_{j=1}^M e_j \le d n).
\]
Specifically, suppose we have $S \le n^d$ active \'etale field cells $F_s \cong \F_{q^{d_s}}$ ($1 \le s \le S$, $d_s \le n^d$, $\sum_{s=1}^S d_s \le n^d$), explicit $\F_q$-embeddings $\iota_{j \to s}\colon \F_{q^{e_j}} \hookrightarrow \F_{q^{d_s}}$ (for the indices $j$ incident to cell~$s$, where $e_j \mid d_s$), integer Frobenius-twist weights $\sum_{\ell = 0}^{d_s - 1} c_{s, j, \ell} q^\ell$ ($c_{s, j, \ell} \in \Z$, $|c_{s, j, \ell}| \le d$), and a group homomorphism $\phi\colon \mathcal{T}_{\mathrm{tor}} \to H := \prod_{s=1}^S \F_{q^{d_s}}^\times$ of the form
\begin{equation}
  \label{eq:etale-hom}
  \phi(u)_s := \prod_{j :\, e_j \mid d_s} \iota_{j \to s}(u_j)^{\sum_{\ell=0}^{d_s - 1} c_{s, j, \ell} q^\ell} \in \F_{q^{d_s}}^\times
  \qquad \bigl(u = (u_1, \dots, u_M) \in \mathcal{T}_{\mathrm{tor}},\; 1 \le s \le S\bigr),
\end{equation}
together with a target ratio vector $x = (x_1, \dots, x_S) \in H$. Note that in tensor isomorphism, each cell~$s$ arises from a $d$-tuple $(j_1, \dots, j_d)$ of multiplicity-one primary fields $\F_{q^{e_{j_i}}}$ ($1 \le i \le d$) with $d_s = \mathrm{lcm}(e_{j_1}, \dots, e_{j_d})$, and $\phi(u)_s = \prod_{i=1}^d \iota_{j_i \to s}(u_{j_i})^{q^{\ell_{s, i}}}$ has all exponents $+1$ (or $\pm 1$ if contravariant), so restricting $u_j$ to $\alpha_j \in \F_q^\times$ simplifies $\phi(\alpha)_s$ to the untwisted product $\prod_{i=1}^d \alpha_{j_i}$ in $\F_q^\times$.

We first prove that both \emph{membership testing} $x \in \im(\phi)$ (for arbitrary $\phi$, with no assumption on $\ker(\phi)$) and \emph{explicit $(q - 1)$-st power recovery with Hilbert-90 lifting} (whenever $\exp(\ker(\phi)) \mid (q - 1)$) run in deterministic $\poly(n^d, \log q)$ bit time via coprime-base refinement and integer Smith normal form—with zero discrete logarithms and zero root extractions.

\begin{lemma}[Unconditional Coprime-Base Membership Test, $(q - 1)$-Power Recovery, and Hilbert-90 Lifting]
\label{lem:coprime-hilbert90}
Let $\phi\colon \mathcal{T}_{\mathrm{tor}} = \prod_{j=1}^M \F_{q^{e_j}}^\times \to H = \prod_{s=1}^S \F_{q^{d_s}}^\times$ be an explicit \'etale-torus homomorphism as in~\eqref{eq:etale-hom} (where each field $\F_{q^{e_j}} = \F_q[t]/(f_j(t))$ is given by an irreducible polynomial $f_j \in \F_q[t]$ of degree $e_j \le n$, with $M \le d n$, $S \le n^d$, $d_s \le n^d$), and let $x = (x_1, \dots, x_S) \in H$. Then in \textbf{deterministic $\poly(n^d, \log q)$} bit time (with zero discrete logarithms and zero root extractions):
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Exact image membership and kernel exponent certification:} One can decide whether $x \in \im(\phi)$, compute the exact cardinality $|\ker(\phi)|$, and decide whether $\exp(\ker(\phi)) \mid (q - 1)$.
  \item \textbf{Deterministic $(q - 1)$-power recovery and Hilbert's Theorem~90 lifting:} Whenever $x \in \im(\phi)$ and $\exp(\ker(\phi)) \mid (q - 1)$, one can compute the unique $(q - 1)$-st powers $z_j := u_j^{q - 1} \in \F_{q^{e_j}}^\times$ ($1 \le j \le M$) shared by all solutions $u \in \phi^{-1}(x)$, together with explicit elements $v_j \in \F_{q^{e_j}}^\times$ satisfying $v_j^{q - 1} = z_j$ ($1 \le j \le M$), so that
  \[
    \phi^{-1}(x) = \Bigl\{(\alpha_1 v_1, \dots, \alpha_M v_M) \in \mathcal{T}_{\mathrm{tor}} : \alpha_j \in \F_q^\times,\; \phi(\alpha_1, \dots, \alpha_M) = x \cdot \phi(v)^{-1}\Bigr\}.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
Set $E := q - 1$, $h_j := q^{e_j} - 1$ ($1 \le j \le M$), and $m_s := q^{d_s} - 1$ ($1 \le s \le S$). Each integer $h_j, m_s$ has bit-length at most $n^d \lceil \log_2 q \rceil$.

\textbf{Step 1: Deterministic coprime-base decomposition and compatible subfield embeddings.}
Apply the deterministic factor-refinement / coprime-base algorithm of Bach, Driscoll, and Shallit~\cite{BDS93} (see also Bernstein~\cite{Ber05}) to the finite set of integers strictly exceeding~$1$ among $\{E, h_1, \dots, h_M, m_1, \dots, m_S\}$ (representing any entry equal to~$1$, such as $E = 1$ when $q = 2$, by zero exponents). In deterministic $\poly(n^d, \log q)$ bit time, this produces a finite set $P = \{b_1, \dots, b_t\}$ of pairwise coprime integers $b > 1$ (with $|P| \le \log_2 \max(1, E) + \sum_j \log_2 h_j + \sum_s \log_2 m_s = \poly(n^d, \log q)$) and exact nonnegative integer exponents $e_0(b), r_j(b), k_s(b) \in \Z_{\ge 0}$ such that
\[
  E = \prod_{b \in P} b^{e_0(b)}, \qquad
  h_j = \prod_{b \in P} b^{r_j(b)}, \qquad
  m_s = \prod_{b \in P} b^{k_s(b)}.
\]
Because the bases $b \in P$ are pairwise coprime, the Chinese Remainder Theorem splits the finite abelian groups $\mathcal{T}_{\mathrm{tor}} = \bigoplus_{b \in P} \mathcal{T}_b$, $H = \bigoplus_{b \in P} H_b$, and $\phi = \prod_{b \in P} \phi_b$, where $\mathcal{T}_b = \prod_{j=1}^M C_{j, b}$ ($|C_{j, b}| = b^{r_j(b)}$) and $H_b = \prod_{s=1}^S D_{s, b}$ ($|D_{s, b}| = b^{k_s(b)}$). For each $s \in \{1, \dots, S\}$ and $b \in P$, compute via the extended Euclidean algorithm the integer $\varepsilon_{s, b} \in \{0, \dots, m_s - 1\}$ satisfying $\varepsilon_{s, b} \equiv 1 \pmod{b^{k_s(b)}}$ and $\varepsilon_{s, b} \equiv 0 \pmod{m_s / b^{k_s(b)}}$, and evaluate $x_{s, b} := x_s^{\varepsilon_{s, b}} \in D_{s, b} \subseteq \F_{q^{d_s}}^\times$ by repeated squaring in $\poly(n^d, \log q)$ bit time. Clearly $x \in \im(\phi)$ if and only if $x_{\bullet, b} := (x_{s, b})_{s=1}^S \in \im(\phi_b)$ for every $b \in P$, and $|\ker(\phi)| = \prod_{b \in P} |\ker(\phi_b)|$.

Fix $b \in P$ with $K_b := \max\{\max_j r_j(b), \max_s k_s(b)\} \ge 1$, and set $B_b := b^{K_b}$. Choose an ambient field $L_b$ from $\{\F_{q^{e_1}}, \dots, \F_{q^{e_M}}, \F_{q^{d_1}}, \dots, \F_{q^{d_S}}\}$ of degree $D_b \le n^d$ attaining $v_b(q^{D_b} - 1) = K_b$. Observe that for every $s \in \{1, \dots, S\}$, $b^{k_s(b)}$ divides both $q^{d_s} - 1$ and $q^{D_b} - 1$, hence divides $\gcd(q^{d_s} - 1, q^{D_b} - 1) = q^{\gcd(d_s, D_b)} - 1$. Since the cyclic multiplicative group $\F_{q^{d_s}}^\times$ has a unique subgroup of order $q^{\gcd(d_s, D_b)} - 1$—namely $\F_{q^{\gcd(d_s, D_b)}}^\times$—every element of $D_{s, b}$ (and in particular $x_{s, b}$) automatically lies in the subfield $\F_{q^{\gcd(d_s, D_b)}} \subseteq \F_{q^{d_s}}$. Likewise, for every $j \in \{1, \dots, M\}$, $C_{j, b} \subseteq \F_{q^{\gcd(e_j, D_b)}}^\times$.

To embed all subfields $\F_{q^a}$ ($a \le n^d$ dividing some $e_j$ or $d_s$) compatibly without factoring new polynomials, factor each integer $e_j$ and $d_s$ by trial division ($e_j \le n$, and each $d_s = \mathrm{lcm}(e_{j_1}, \dots, e_{j_d})$ factors from $e_{j_i} \le n$). For each prime $\ell \le n$ dividing $\mathrm{lcm}(\{e_j\} \cup \{d_s\})$, let $\ell^{\nu_\ell} \le n$ be the largest power of $\ell$ dividing some $e_{j^\ast(\ell)}$, and take the unique subfield $F^{(\ell)} \subseteq \F_{q^{e_{j^\ast(\ell)}}}$ of degree $\ell^{\nu_\ell}$ over $\F_q$ (computed as the fixed field $\ker(w \mapsto w^{q^{\ell^{\nu_\ell}}} - w)$ by Gaussian elimination over $\F_q$). For every prime power $\ell^\alpha \le \ell^{\nu_\ell}$ dividing any $e_j$ or $d_s$, Lenstra's deterministic finite-field isomorphism algorithm~\cite{Len91} constructs in $\poly(n, \log q)$ bit time a canonical isomorphism from the $\ell^\alpha$-degree subfield of $\F_{q^{e_j}}$ (or $\F_{q^{d_s}}$) onto the unique $\ell^\alpha$-degree subfield of $F^{(\ell)}$. Tensoring these prime-power subfield embeddings over primes $\ell$ constructs explicit compatible $\F_q$-embeddings $\iota_{s \to b}\colon \F_{q^{\gcd(d_s, D_b)}} \hookrightarrow L_b$ and $\iota_{j \to b}\colon \F_{q^{\gcd(e_j, D_b)}} \hookrightarrow L_b$ in deterministic $\poly(n^d, \log q)$ bit time, such that whenever $e_j \mid d_s$, $\iota_{s \to b} \circ \iota_{j \to s}$ agrees with $\iota_{j \to b}$ on $C_{j, b}$ up to an explicit Frobenius twist $w \mapsto w^{q^{\tau_{s, j, b}}}$ ($\tau_{s, j, b} \in \{0, \dots, \gcd(e_j, D_b) - 1\}$, found by comparing images of a basis of $\F_{q^{\gcd(e_j, D_b)}}$ across the $\le n$ powers of Frobenius).

\textbf{Step 2: Single-group integer matrix representation and Kannan--Bachem membership test.}
Inside $L_b^\times$, let $\Gamma_b \subseteq L_b^\times$ be the unique cyclic subgroup of order $B_b = b^{K_b}$. Choose (abstractly, without ever computing it) a generator $g_b$ of $\Gamma_b$, identifying $\Gamma_b \cong \Z / B_b \Z$ additively; under this identification, $\iota_{j \to b}(C_{j, b}) = b^{K_b - r_j(b)} \Z / B_b \Z$ (elements of the form $b^{K_b - r_j(b)} y_j \bmod B_b$ for $y_j \in \Z / b^{r_j(b)} \Z$) and $\iota_{s \to b}(D_{s, b}) = b^{K_b - k_s(b)} \Z / B_b \Z$. By~\eqref{eq:etale-hom}, an element $u_b \in \mathcal{T}_b$ with coordinates $y = (y_1, \dots, y_M) \in \Z^M$ ($\iota_{j \to b}(u_{j, b}) = g_b^{b^{K_b - r_j(b)} y_j}$) maps to $\iota_{s \to b}(\phi_b(u_b)_s) = g_b^{(M^{(b)} y)_s}$, where $M^{(b)} \in \Z^{S \times M}$ has entries
\[
  M^{(b)}_{s, j} :=
  \begin{cases}
    b^{K_b - r_j(b)} \sum_{\ell = 0}^{d_s - 1} c_{s, j, \ell}\, q^{\ell + \tau_{s, j, b}} \bmod B_b & \text{if } e_j \mid d_s,\\
    0 & \text{otherwise.}
  \end{cases}
\]
Form the $S \times (M + S)$ integer matrix $\widetilde{M}^{(b)} := \begin{pmatrix} M^{(b)} & B_b I_S \end{pmatrix}$ of bit-length $\poly(n^d, \log q)$, and compute its integer Smith normal form $U^{(b)} \widetilde{M}^{(b)} V^{(b)} = \begin{pmatrix} \Delta^{(b)} & 0 \end{pmatrix}$ ($\Delta^{(b)} = \diag(\delta_1^{(b)}, \dots, \delta_S^{(b)})$, with $\delta_i^{(b)} \mid B_b$ since $B_b I_S$ is included in $\widetilde{M}^{(b)}$) via Kannan--Bachem~\cite{KB79} in deterministic $\poly(n^d, \log q)$ bit time.

Now let $\xi_b \in (\Z / B_b \Z)^S$ be the (unknown) discrete-logarithm vector of $(\iota_{s \to b}(x_{s, b}))_{s=1}^S$ with respect to $g_b$. By definition of Smith normal form:
\begin{itemize}
  \item $x_{\bullet, b} \in \im(\phi_b)$ if and only if there exists $y \in \Z^M$ with $M^{(b)} y \equiv \xi_b \pmod{B_b}$, which holds if and only if $\delta_i^{(b)} \mid (U^{(b)} \xi_b)_i$ in $\Z / B_b \Z$ for every $i \in \{1, \dots, S\}$. Because $g_b$ has exact order $B_b$ and $\delta_i^{(b)} \mid B_b$, an element $z \in (\Z / B_b \Z)$ is divisible by $\delta_i^{(b)}$ if and only if $(B_b / \delta_i^{(b)}) z \equiv 0 \pmod{B_b}$. Translating back to multiplicative notation in $L_b^\times$ (where $g_b$ disappears completely), $x_{\bullet, b} \in \im(\phi_b)$ holds \emph{if and only if}
  \[
    \prod_{s=1}^S \iota_{s \to b}(x_{s, b})^{(B_b / \delta_i^{(b)})\, U^{(b)}_{i, s}} = 1 \quad \text{in } L_b^\times
    \qquad \forall i \in \{1, \dots, S\},
  \]
  which is verified deterministically via repeated squaring in $\poly(n^d, \log q)$ bit time.
  \item Similarly, the kernel lattice $K^{(b)} := \{y \in \Z^M : M^{(b)} y \in B_b \Z^S\}$ is computed in Hermite normal form via Kannan--Bachem~\cite{KB79}; the index $[K^{(b)} : \bigoplus_{j=1}^M b^{r_j(b)} \Z]$ gives $|\ker(\phi_b)|$ (specifically $|\ker(\phi_b)| = \prod_{j=1}^M b^{r_j(b)} / \prod_{i=1}^S (B_b / \delta_i^{(b)})$), and $\exp(\ker(\phi_b)) \mid b^{e_0(b)}$ holds if and only if every generator $y$ of $K^{(b)}$ satisfies $b^{e_0(b)} y_j \equiv 0 \pmod{b^{r_j(b)}}$ for all $j = 1, \dots, M$. Checking this across all $b \in P$ proves~(i).
\end{itemize}

\textbf{Step 3: Deterministic recovery of $z_j = u_j^{q - 1}$ via integer lattice duality.}
Assume $x \in \im(\phi)$ and $\exp(\ker(\phi)) \mid E = q - 1$. Then for every $b \in P$ and every $y \in K^{(b)}$, we have $E b^{K_b - r_j(b)} y_j \in B_b \Z$ for each $j \in \{1, \dots, M\}$: that is, the functional $y \mapsto E b^{K_b - r_j(b)} y_j$ takes values in $B_b \Z$ on the full-rank sublattice $K^{(b)} = \{y \in \Z^M : M^{(b)} y \in B_b \Z^S\} \le \Z^M$ (note $B_b \Z^M \subseteq K^{(b)}$). Equivalently, $E b^{K_b - r_j(b)} e_j^\T \in B_b (K^{(b)})^\ast$, where $(K^{(b)})^\ast = \{v^\T \in \Q^M : v^\T K^{(b)} \subseteq \Z\}$ is the dual lattice. Since $K^{(b)} = (M^{(b)})^{-1}(B_b \Z^S) \cap \Z^M$, elementary lattice duality ($(L_1 \cap L_2)^\ast = L_1^\ast + L_2^\ast$ for full-rank lattices in $\Q^M$) gives $B_b (K^{(b)})^\ast = \mathrm{rowspan}_\Z(M^{(b)}) + B_b \Z^M$. Hence, for each $j \in \{1, \dots, M\}$, the integer linear Diophantine system
\begin{equation}
  \label{eq:lattice-duality-sys}
  \sum_{s=1}^S c_{j, s}^{(b)}\, M^{(b)}_{s, \bullet} + B_b\, (t_j^{(b)})^\T = E\, b^{K_b - r_j(b)}\, e_j^\T
\end{equation}
is solvable over $\Z$, and Kannan--Bachem Hermite/Smith normal form~\cite{KB79} computes an explicit integer solution $(c_{j, 1}^{(b)}, \dots, c_{j, S}^{(b)}, t_j^{(b)})$ of $\poly(n^d, \log q)$ bit-length in deterministic $\poly(n^d, \log q)$ bit time.

Now evaluate in $L_b^\times$ by repeated squaring:
\[
  w_{j, b} := \prod_{s=1}^S \iota_{s \to b}(x_{s, b})^{c_{j, s}^{(b)}} \in L_b^\times.
\]
For any solution $u \in \phi^{-1}(x)$ (whose $b$-component $u_b$ has exponent vector $y \in \Z^M$ satisfying $M^{(b)} y \equiv \xi_b \pmod{B_b}$),~\eqref{eq:lattice-duality-sys} gives
\[
  \sum_{s=1}^S c_{j, s}^{(b)} (\xi_b)_s \equiv \sum_{s=1}^S c_{j, s}^{(b)} (M^{(b)} y)_s \equiv E\, b^{K_b - r_j(b)} y_j \pmod{B_b},
\]
so $w_{j, b} = g_b^{E b^{K_b - r_j(b)} y_j} = \iota_{j \to b}(u_{j, b}^E) \in \iota_{j \to b}(\F_{q^{\gcd(e_j, D_b)}}^\times)$. Applying $\iota_{j \to b}^{-1}$ (solving an $\F_q$-linear system of size $\le n$) and multiplying across all $b \in P$ inside $\F_{q^{e_j}}^\times$ recovers
\[
  z_j := \prod_{b \in P} \iota_{j \to b}^{-1}(w_{j, b}) = \prod_{b \in P} u_{j, b}^E = u_j^{q - 1} \in \F_{q^{e_j}}^\times
\]
deterministically in $\poly(n^d, \log q)$ bit time.

\textbf{Step 4: Deterministic Hilbert's Theorem~90 lifting via $\F_q$-linear Gaussian elimination.}
For each $j \in \{1, \dots, M\}$, define the operator $L_{z_j}\colon \F_{q^{e_j}} \to \F_{q^{e_j}}$ by
\[
  L_{z_j}(w) := w^q - z_j\, w.
\]
Because the Frobenius map $w \mapsto w^q$ is $\F_q$-linear on $\F_{q^{e_j}}$, $L_{z_j}$ is an $\F_q$-linear endomorphism of the $e_j$-dimensional $\F_q$-vector space $\F_{q^{e_j}} = \F_q[t]/(f_j(t))$; its $e_j \times e_j$ matrix in the power basis $\{1, t, \dots, t^{e_j - 1}\}$ is computed deterministically via repeated squaring of $t^{q k} \bmod f_j(t)$ in $\poly(e_j, \log q)$ bit time. Since $z_j = u_j^{q - 1}$ for $u_j \in \F_{q^{e_j}}^\times$, the kernel $\ker(L_{z_j})$ contains $u_j \neq 0$ (and in fact equals $\F_q \cdot u_j$, of $\F_q$-dimension~$1$, since $(w u_j^{-1})^q = w u_j^{-1} \iff w u_j^{-1} \in \F_q$). Computing any nonzero vector $v_j \in \ker(L_{z_j}) \setminus \{0\}$ by Gaussian elimination over $\F_q$ yields $v_j \in \F_{q^{e_j}}^\times$ satisfying $v_j^{q - 1} = z_j$, so $u_j v_j^{-1} \in \F_q^\times$ for every solution $u \in \phi^{-1}(x)$, proving~(ii).
\end{proof}

We now assemble Lemma~\ref{lem:coprime-hilbert90} into the full tensor-level \'etale-torus solver used across all even orders $d \ge 4$.

\begin{theorem}[Unconditional Root-Free \'Etale-Torus Solver for Tensor Isomorphism]
\label{thm:etale-torus}
Let $d \ge 4$, let $\mathcal{T}, \mathcal{T}' \in V_1 \otimes \cdots \otimes V_d$ ($V_i \cong \F_q^n$, or canonical equivariant summands of dimension $m_i \le n$), and suppose each mode~$i \in \{1, \dots, d\}$ carries a $\GL$-equivariant endomorphism $E_i(\mathcal{T}), E_i(\mathcal{T}')$ with matching squarefree characteristic polynomial $\chi_{E_i}(z) = \prod_{r=1}^{s_i} f_{i, r}(z)$ whose monic irreducible factors $f_{i, r} \in \F_q[z]$ ($\deg f_{i, r} = e_{i, r}$) are given.

Define the $d$-partite \emph{support hypergraph} $\mathcal{H}(\mathcal{T})$ on vertex set $\mathcal{U} := \bigsqcup_{i=1}^d \{(i, r) : 1 \le r \le s_i\}$ ($|\mathcal{U}| = M \le d n$) whose hyperedges are the tuples $\mathbf{r} = (r_1, \dots, r_d)$ on which the projected primary block $\mathcal{T}_{\mathbf{r}} \in \bigotimes_{i=1}^d \F_q[z]/(f_{i, r_i}(z))$ is nonzero, and let $M_{\mathrm{inc}}(\mathcal{T}) \in \{0, 1\}^{|E(\mathcal{H}(\mathcal{T}))| \times M}$ be its vertex--hyperedge incidence matrix. Then in \textbf{deterministic $\poly(n^d, \log q)$} bit time (with zero discrete logarithms and zero root extractions):
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{General decision and exact count (for arbitrary $\mathcal{T}, \mathcal{T}'$):} One can decide whether there exists $g = (A_1, \dots, A_d) \in \prod_{i=1}^d \GL(V_i)$ conjugating $E_i(\mathcal{T})$ to $E_i(\mathcal{T}')$ with $g \cdot \mathcal{T} = \mathcal{T}'$, compute the exact count of such transporters, and certify whether the torus stabilizer of $\mathcal{T}$ equals $\Scalar_d(q)$.
  \item \textbf{Unconditional explicit witness extraction:} Whenever the torus stabilizer of $\mathcal{T}$ has exponent dividing $q - 1$ (in particular, whenever $\Aut(\mathcal{T}) = \Scalar_d(q)$) and $M_{\mathrm{inc}}(\mathcal{T})$ is \emph{unimodular} in the sense that all nonzero Smith normal form invariant factors of $M_{\mathrm{inc}}(\mathcal{T})$ over $\Z$ equal~$1$, the algorithm outputs an \textbf{explicit transporter} $g = (A_1, \dots, A_d)$ whenever one exists.
  \item \textbf{Filtered counting for $q = \poly(n)$:} When $\Aut(\mathcal{T}) = \Scalar_d(q)$ and $q = \poly(n)$, given any polynomial-time predicates $P_i\colon \GL(V_i) \to \{0, 1\}$ ($1 \le i \le d$), the exact filtered count $\#\{g \in \Iso(\mathcal{T}, \mathcal{T}') : \forall i,\, P_i(A_i) = 1\}$ and a filtered witness are computed in deterministic $\poly(n^d, q)$ bit time.
\end{enumerate}
\end{theorem}

\begin{proof}
Align $E_i(\mathcal{T}')$ to $E_i(\mathcal{T}) =: E_i$ by rational canonical form (deterministic Gaussian elimination over $\F_q$ in $\poly(n, \log q)$ bit time). Because $\chi_{E_i}$ is squarefree, $C_{\GL(V_i)}(E_i) = \F_q[E_i]^\times \cong \prod_{r=1}^{s_i} \F_{q^{e_{i, r}}}^\times$, so the centralizer group is the \'etale torus $\mathcal{T}_{\mathrm{tor}} = \prod_{i=1}^d \prod_{r=1}^{s_i} K_{i, r}^\times$ with $K_{i, r} := \F_q[z]/(f_{i, r}(z))$. Using the prime-power subfield embeddings of Step~1 of Lemma~\ref{lem:coprime-hilbert90}, split each $d$-fold tensor product $\bigotimes_{i=1}^d K_{i, r_i} \cong \prod_{\omega \in \Omega_{\mathbf{r}}} \F_{q^{L_{\mathbf{r}}}}$ ($L_{\mathbf{r}} = \mathrm{lcm}(e_{1, r_1}, \dots, e_{d, r_d})$, $\sum_{\mathbf{r}} |\Omega_{\mathbf{r}}| L_{\mathbf{r}} \le n^d$) deterministically in $\poly(n^d, \log q)$ bit time: explicitly, $\bigotimes_{i=1}^d K_{i, r_i}$ is a commutative separable $\F_q$-algebra generated by the images of $z_1, \dots, z_d$; factoring via the prime-power subfield tower reduces each prime $\ell$ to splitting $F_1^{(\ell)} \otimes_{\F_q} F_2^{(\ell)}$ where $F_1^{(\ell)} \subseteq F_2^{(\ell)} \cong \F_q[t]/(g_\ell(t))$ ($\deg g_\ell = \ell^{\nu} \le n$), and under the explicit embedding $\iota\colon F_1^{(\ell)} \hookrightarrow F_2^{(\ell)}$, the $\deg F_1^{(\ell)}$ distinct embeddings of $F_1^{(\ell)}$ into $F_2^{(\ell)}$ are simply $\iota, \Frob_q \circ \iota, \dots, \Frob_q^{\deg F_1^{(\ell)} - 1} \circ \iota$, whose Lagrange interpolation idempotents split $F_1^{(\ell)} \otimes_{\F_q} F_2^{(\ell)} \cong \prod_{s=0}^{\deg F_1^{(\ell)} - 1} F_2^{(\ell)}$ deterministically in $\poly(n, \log q)$ bit time with \emph{zero} polynomial factoring.

Check first that $\mathcal{T}$ and $\mathcal{T}'$ vanish on the exact same \'etale cells $(\mathbf{r}, \omega)$; if not, return \textsf{non-isomorphic} and count~$0$. Forming the cell ratios $x_s := (\mathcal{T}'_s)(\mathcal{T}_s)^{-1} \in \F_{q^{d_s}}^\times$ on all active cells $s = (\mathbf{r}, \omega)$ reduces isomorphism testing to $x \in \im(\phi)$, solved deterministically with exact count $|\ker(\phi)|$ and certification of $\exp(\ker(\phi)) \mid (q - 1)$ (and $|\ker(\phi)| = (q - 1)^{d - 1} \iff \ker(\phi) = \Scalar_d(q)$ since $\Scalar_d(q) \subseteq \ker(\phi)$ has size $(q - 1)^{d - 1}$) by Lemma~\ref{lem:coprime-hilbert90}(i), proving~(i).

For~(ii), assume $x \in \im(\phi)$, $\exp(\ker(\phi)) \mid (q - 1)$, and $M_{\mathrm{inc}}(\mathcal{T})$ has all nonzero Smith invariant factors equal to~$1$. Lemma~\ref{lem:coprime-hilbert90}(ii) computes explicit $v = (v_{i, r}) \in \mathcal{T}_{\mathrm{tor}}$ such that every solution $u \in \phi^{-1}(x)$ has $u_{i, r} = \alpha_{i, r} v_{i, r}$ with $\alpha_{i, r} \in \F_q^\times$. Because $\alpha_{i, r} \in \F_q^\times$ is fixed by every Frobenius twist ($\alpha_{i, r}^{q^\ell} = \alpha_{i, r}$), on every active cell $s = (\mathbf{r}, \omega)$ in hyperedge $\mathbf{r} = (r_1, \dots, r_d)$ the equation $\phi(\alpha \cdot v)_s = x_s$ collapses to
\[
  \prod_{i=1}^d \alpha_{i, r_i} = y_s := x_s \cdot \phi(v)_s^{-1} \in \F_q^\times.
\]
Since $x \in \im(\phi)$, $y_s \in \F_q^\times$ takes a single common value $y_{\mathbf{r}} \in \F_q^\times$ across all active cells $s$ in $\mathbf{r}$. Compute the Kannan--Bachem integer Smith normal form $U M_{\mathrm{inc}}(\mathcal{T}) V = \begin{pmatrix} I_\rho & 0 \\ 0 & 0 \end{pmatrix}$ ($U \in \GL_{|E|}(\Z)$, $V \in \GL_M(\Z)$) in deterministic $\poly(n^d)$ time. In the transformed variables $\beta_k := \prod_{j=1}^M \alpha_j^{(V^{-1})_{k, j}}$ ($1 \le k \le M$), the system reads $\beta_k = \tilde{y}_k := \prod_{\mathbf{r} \in E} y_{\mathbf{r}}^{U_{k, \mathbf{r}}} \in \F_q^\times$ for $1 \le k \le \rho$ and $1 = \tilde{y}_k$ for $k > \rho$ (automatically~$1$ since $x \in \im(\phi)$). Setting $\beta_k := \tilde{y}_k$ for $1 \le k \le \rho$ and $\beta_k := 1$ for $\rho < k \le M$, and recovering $\alpha_j := \prod_{k=1}^M \beta_k^{V_{j, k}} \in \F_q^\times$ by repeated squaring (pure multiplications and inversions in $\F_q^\times$, with \emph{zero} root extractions), yields an explicit valid witness $u_{i, r} = \alpha_{i, r} v_{i, r}$ in deterministic $\poly(n^d, \log q)$ bit time.

For~(iii), once $\Aut(\mathcal{T}) = \Scalar_d(q)$ and one base witness $g^{(0)} = (A_1^{(0)}, \dots, A_d^{(0)}) \in \Iso(\mathcal{T}, \mathcal{T}')$ are found, $\Iso(\mathcal{T}, \mathcal{T}') = \{(\lambda_1 A_1^{(0)}, \dots, \lambda_d A_d^{(0)}) : \lambda_i \in \F_q^\times,\; \prod_{i=1}^d \lambda_i = 1\}$. Evaluate $P_i(\lambda A_i^{(0)}) \in \{0, 1\}$ for each $i \in \{1, \dots, d\}$ and $\lambda \in \F_q^\times$ ($d(q - 1)$ calls), and run the $d$-stage convolution dynamic program $N_i(\mu) := \sum_{\lambda \in \F_q^\times : P_i(\lambda A_i^{(0)}) = 1} N_{i-1}(\mu \lambda^{-1})$ ($\mu \in \F_q^\times$, initialized at $N_0(1) = 1$, $N_0(\mu) = 0$ for $\mu \neq 1$) in $O(d q^2)$ arithmetic operations; $N_d(1)$ is the exact filtered count, and back-pointers reconstruct a filtered witness when $N_d(1) > 0$.
\end{proof}

\subsection{Distinct-Degree Large-Prime Regime and Galois-Cohomological Root Dichotomy}
\label{ssec:galois-dichotomy}

Notice that Theorem~\ref{thm:etale-torus} requires \emph{no} equal-degree polynomial factoring whenever each anchor characteristic polynomial $\chi_{E_i}(z)$ is squarefree and has \emph{at most one irreducible factor of each degree $e \ge 1$}: in that case, standard distinct-degree factorization~\cite[Ch.~4]{LN97}—recursively computing $g_e(z) := \gcd(\tilde{\chi}(z), z^{q^e} - z)$ via repeated squaring of $z \bmod \tilde{\chi}(z)$ for $e = 1, \dots, n$—already outputs all irreducible factors $f_{i, r}(z)$ in \textbf{unconditional deterministic $\poly(n, \log q)$} bit time for arbitrarily large prime $p$. Let us record the exact asymptotic density of this distinct-degree property for a single random matrix, and then prove the Galois-cohomological dichotomy explaining why $\Aut(\mathcal{T}) = \Scalar_d$ eliminates root extraction while disconnected stabilizers require it.

\begin{proposition}[Asymptotic Density of Distinct-Degree Squarefree Matrices]
\label{prop:distinct-degree-density}
Let $M \sim \Unif(\Mat_n(\F_q))$ (or $M \sim \Unif(\mathcal{H}_\tau)$). As $n \to \infty$ and $q \to \infty$ (and for fixed $q$ up to $O(1/q)$ factors), the probability that $\chi_M(z)$ is squarefree and has at most one irreducible factor of each degree $e \in \{1, \dots, n\}$ converges to
\begin{align*}
  \lim_{n \to \infty,\, q \to \infty} \Pr\!\bigl[\chi_M \text{ squarefree with distinct factor degrees}\bigr]
  &= \prod_{e = 1}^{\infty} \Bigl(1 + \frac{1}{e}\Bigr) e^{-1/e} \\
  &= e^{-\gamma} \approx 0.561459,
\end{align*}
where $\gamma \approx 0.577216$ is the Euler--Mascheroni constant.
\end{proposition}

\begin{proof}
As $q \to \infty$, the $\GL_n(\F_q)$-orbit weight on polynomials of degree $n$ converges in total variation ($O(1/q)$ by Lemma~\ref{lem:fixed-trace-sqfree}(i) and Fulman~\cite{Ful02}) to the uniform distribution on monic polynomials of degree~$n$, whose factor-degree multiset converges as $q \to \infty$ to the cycle-length multiset of a uniform random permutation $\pi \in \mathfrak{S}_n$. By Cauchy's formula, the exponential generating function of permutations in $\mathfrak{S}_n$ with at most one cycle of each length is $\prod_{e=1}^\infty (1 + u^e / e) = (1 - u)^{-1} \prod_{e=1}^\infty (1 + u^e / e) \exp(-u^e / e)$. Since $F(u) := \prod_{e=1}^\infty (1 + u^e / e) e^{-u^e / e}$ is analytic on $|u| < \sqrt{2}$ (as $\log(1 + u^e / e) - u^e / e = O(|u|^{2e} / e^2)$), Darboux's / Flajolet--Sedgewick's singularity analysis of $[u^n] \frac{F(u)}{1 - u}$ gives $\lim_{n \to \infty} [u^n] \frac{F(u)}{1 - u} = F(1) = \prod_{e=1}^\infty (1 + \frac{1}{e}) e^{-1/e} = e^{-\gamma}$.
\end{proof}

\begin{theorem}[Galois-Cohomological Dichotomy for Witness Extraction vs.\ Root Finding]
\label{thm:root-dichotomy}
Let $d \ge 3$ and $q$ be a prime power.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Connected / Hilbert-90 stabilizers ($H^1 = \{1\}$):} Over any field $K$ with separable closure $K^{\mathrm{sep}}$ and Galois group $\Gamma = \Gal(K^{\mathrm{sep}}/K)$, the short exact sequence $1 \to \Scalar_d(K^{\mathrm{sep}}) \to (\GL_1(K^{\mathrm{sep}}))^d \xrightarrow{\;\Pi\;} \GL_1(K^{\mathrm{sep}}) \to 1$ induces $H^1(\Gamma, \Scalar_d(K^{\mathrm{sep}})) = \{1\}$ by Hilbert's Theorem~90 ($H^1(\Gamma, \GL_1) = \{1\}$~\cite[Ch.~X]{Ser79}) and surjectivity of $\Pi\colon (K^\times)^d \to K^\times$. In particular, any two tensors $\mathcal{T}, \mathcal{T}' \in (K^n)^{\otimes d}$ with geometric stabilizer $\Scalar_d$ that become isomorphic over $K^{\mathrm{sep}}$ are already isomorphic over $K$.
  \item \textbf{Disconnected stabilizers ($H^1 \neq \{1\}$) and deterministic equivalence to $r$-th root extraction:} Conversely, let $r \ge 2$ be any fixed integer, let $d = k r \ge 3$ be any multiple of $r$ (for example, $d = 2 r \ge 4$), and let $q \equiv 1 \pmod d$. Let $U_r = \sum_{j=1}^r e_j^{\otimes d} \in (\F_q^r)^{\otimes d}$ be the rank-$r$ unit tensor.
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item Under the diagonal action of $\GL_r(\F_q)$, set $\mathcal{T}_c := (c e_1) \otimes e_1^{\otimes (d - 1)} + \sum_{j=2}^r e_j^{\otimes d}$ ($c \in \F_q^\times$). Then $\mathcal{T}_c$ and $U_r$ are always $\GL_r(\overline{\F}_q)$-isomorphic, $\mathrm{Stab}_{\GL_r}(U_r) = \mu_d^r \rtimes \mathfrak{S}_r$ is disconnected with $H^1(\Gal(\overline{\F}_q/\F_q), \mu_d) \cong \F_q^\times / (\F_q^\times)^d$, $\mathcal{T}_c \cong_{\GL_r(\F_q)} U_r$ if and only if $c \in (\F_q^\times)^d$, and for every witness $g \in \GL_r(\F_q)$ satisfying $g^{\otimes d} \cdot U_r = \mathcal{T}_c$, row~$1$ of $g$ contains a unique nonzero entry $\xi \in \F_q^\times$ satisfying $\xi^d = c$ (so $\xi^k$ is an explicit $r$-th root of $c$).
    \item Under the unimodular diagonal action of $\SL_r(\F_q)$, set $\widehat{\mathcal{T}}_c := (c e_1) \otimes e_1^{\otimes (d - 1)} + (c^{-1} e_2) \otimes e_2^{\otimes (d - 1)} + \sum_{j=3}^r e_j^{\otimes d}$ ($c \in \F_q^\times$, $c^2 \neq 1$). Then $\widehat{\mathcal{T}}_c$ and $U_r$ are always $\SL_r(\overline{\F}_q)$-isomorphic, $\widehat{\mathcal{T}}_c \cong_{\SL_r(\F_q)} U_r$ if and only if $c \in (\F_q^\times)^d$, and row~$1$ of every witness $g \in \SL_r(\F_q)$ contains a unique nonzero entry $\xi_1 \in \F_q^\times$ satisfying $\xi_1^d = c$ (yielding the explicit $r$-th root $\xi_1^k$ of $c$).
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(i) is immediate from the long exact Galois cohomology sequence
\[
  (K^\times)^d \xrightarrow{\;\Pi\;} K^\times \longrightarrow H^1\bigl(\Gamma, \Scalar_d(K^{\mathrm{sep}})\bigr) \longrightarrow H^1(\Gamma, \GL_1)^d = \{1\}:
\]
since $\Pi(\lambda, 1, \dots, 1) = \lambda$ is surjective on $K^\times$, the connecting map is trivial and $H^1(\Gamma, \Scalar_d(K^{\mathrm{sep}})) = \{1\}$. If $\mathcal{T}' = g \cdot \mathcal{T}$ for $g \in \GL_n(K^{\mathrm{sep}})^d$ and $\mathrm{Stab}(\mathcal{T}) = \Scalar_d$, then $\sigma \mapsto g^{-1} \sigma(g)$ is a $1$-cocycle in $Z^1(\Gamma, \Scalar_d(K^{\mathrm{sep}}))$, hence a coboundary $g^{-1} \sigma(g) = s^{-1} \sigma(s)$ for some $s \in \Scalar_d(K^{\mathrm{sep}})$, so $g s^{-1} \in \GL_n(K)^d$ satisfies $(g s^{-1}) \cdot \mathcal{T} = \mathcal{T}'$.

For Part~(ii), let $U_r = \sum_{j=1}^r e_j^{\otimes d}$ ($d = k r \ge 3$). Over any field $F$, Kruskal uniqueness of the rank-$r$ unit tensor $U_r$ (the vectors $e_1, \dots, e_r$ are linearly independent on all $d \ge 3$ modes, and the associative algebra of mode-$1$/mode-$2$ slice ratios has primitive idempotents $E_{11}, \dots, E_{rr}$) forces any $(g_1, \dots, g_d) \in \GL_r(F)^d$ mapping $U_r$ to a diagonal rank-$r$ tensor $\sum_{j=1}^r \gamma_j e_j^{\otimes d}$ ($\gamma_j \in F^\times$) to be monomial with a single common permutation $\pi \in \mathfrak{S}_r$: $g_i e_j = \lambda_{i, j} e_{\pi(j)}$.
\begin{itemize}
  \item For~(a), when $g_1 = \cdots = g_d = g \in \GL_r(\F_q)$, $g e_j = \lambda_j e_{\pi(j)}$ gives $g^{\otimes d} \cdot U_r = \sum_{j=1}^r \lambda_j^d e_{\pi(j)}^{\otimes d}$, which equals $\mathcal{T}_c$ if and only if $\lambda_{\pi^{-1}(1)}^d = c$ and $\lambda_j^d = 1$ for all $j \neq \pi^{-1}(1)$. Over $\overline{\F}_q$, $\diag(c^{1/d}, 1, \dots, 1)$ gives $\mathcal{T}_c \cong U_r$; over $\F_q$, a witness exists iff $c \in (\F_q^\times)^d$, and the unique nonzero entry $\xi = \lambda_{\pi^{-1}(1)}$ in row~$1$ of $g$ satisfies $\xi^d = c$, so $(\xi^k)^r = \xi^d = c$.
  \item For~(b), over $\overline{\F}_q$, $\diag(c^{1/d}, c^{-1/d}, 1, \dots, 1) \in \SL_r(\overline{\F}_q)$ maps $U_r$ to $\widehat{\mathcal{T}}_c$. Conversely, any $g \in \SL_r(\F_q)$ with $g^{\otimes d} \cdot U_r = \widehat{\mathcal{T}}_c$ satisfies $g e_j = \lambda_j e_{\pi(j)}$ with $\lambda_{\pi^{-1}(1)}^d = c$, $\lambda_{\pi^{-1}(2)}^d = c^{-1}$, and $\lambda_j^d = 1$ for $j \notin \{\pi^{-1}(1), \pi^{-1}(2)\}$ (note $c \neq c^{-1}$ since $c^2 \neq 1$). If $c = \xi_1^d \in (\F_q^\times)^d$, then $\diag(\xi_1, \xi_1^{-1}, 1, \dots, 1) \in \SL_r(\F_q)$ is a valid witness; and for every witness $g \in \SL_r(\F_q)$, the unique nonzero entry $\xi_1 = \lambda_{\pi^{-1}(1)}$ in row~$1$ satisfies $\xi_1^d = c$.
\end{itemize}
\end{proof}

\section{The Invertible Branch at \texorpdfstring{$d = 4$}{d = 4}: Full-Space \texorpdfstring{$\GL_{n^2}$}{GL(n\texttwosuperior)}-Shear, Polar-Rank Tail Bound, and Three-Bipartition Independence}
\label{sec:invertible}

In this section we prove that conditioned on $F_1(\mathcal{T}) \in \GL_{n^2}(\F_q)$, each physical-mode contraction endomorphism $E_i(\mathcal{T}) \in \End(V_i)$ ($i = 1, 2, 3, 4$) of Definition~\ref{def:contraction-endo} lies within $q^{-0.03 n^2}$ in total variation distance of the uniform distribution $\mu_{\Unif}$ on $\Mat_n(\F_q)$ (when $p \neq 2$) or on $\mathcal{H}_{n \bmod 2}$ (when $p = 2$). By mode permutation symmetry—swapping $(V_1 \leftrightarrow V_2, V_3 \leftrightarrow V_4)$ interchanges $(E_1, E_4) \leftrightarrow (E_2, E_3)$, and swapping $(V_1 \leftrightarrow V_4, V_2 \leftrightarrow V_3)$ (sending $F_1 \mapsto S F_1^\T S$ for the tensor-factor swap $S \in \GL_{n^2}(\F_q)$) interchanges $E_1 \leftrightarrow E_4$ and $E_2 \leftrightarrow E_3$, both preserving the uniform measure on $\GL_{n^2}(\F_q)$—it suffices to establish the bound for $E_1(\mathcal{T}) = \PT_{V_4}(C_{14}(F_1)^2)$. We close the section by proving the exact asymptotic independence of the three balanced flattenings $F_1, F_2, F_3$.

\subsection{Full-Space \texorpdfstring{$\GL_{n^2}$}{GL(n\texttwosuperior)}-Shear and Characteristic-Free Gauss-Sum Bound}
\label{ssec:shear-gauss}

Fix a direct-sum decomposition $V_2 = W_1 \oplus W_2$ with $\dim W_1 = r_W := \lfloor 0.35 n \rfloor$ and $\dim W_2 = n - r_W = \lceil 0.65 n \rceil$. Identify $V_1 \otimes V_2 = (V_1 \otimes W_1) \oplus (V_1 \otimes W_2) \cong \F_q^{n r_W} \oplus \F_q^{n(n - r_W)}$. For any linear map $X \in \mathcal{X} := \Hom(V_1 \otimes W_2, V_1 \otimes W_1) \cong \Mat_n(\F_q)^{r_W \times (n - r_W)}$, whose $(b_1, b_2)$-block is $X_{b_1, b_2} \in \Mat_n(\F_q)$ ($1 \le b_1 \le r_W$, $1 \le b_2 \le n - r_W$), define the unipotent upper-triangular shear $A(X) \in \GL_{n^2}(\F_q)$ by
\[
  A(X) := \begin{pmatrix} I_{n r_W} & X \\ 0 & I_{n(n - r_W)} \end{pmatrix},
  \qquad
  A(X)^{-1} = \begin{pmatrix} I_{n r_W} & -X \\ 0 & I_{n(n - r_W)} \end{pmatrix}.
\]
Because $A(X) \in \GL_{n^2}(\F_q)$, left-multiplication $F_1 \mapsto A(X) F_1$ is a bijection on $\GL_{n^2}(\F_q)$ and hence preserves the uniform distribution on $\GL_{n^2}(\F_q)$ identically for every $X \in \mathcal{X}$.

Partition $F_1 \in \GL_{n^2}(\F_q)$ and $F_1^{-1} \in \GL_{n^2}(\F_q)$ conformably with $V_1 \otimes V_2 = (V_1 \otimes W_1) \oplus (V_1 \otimes W_2)$ as
\[
  F_1 = \begin{pmatrix} P_0 \\ Q \end{pmatrix}, \qquad
  F_1^{-1} = \begin{pmatrix} U & V_0 \end{pmatrix},
\]
where $Q \in \Mat_{n(n - r_W) \times n^2}(\F_q)$ consists of the bottom $n - r_W$ row-blocks of $n$ rows of $F_1$, and $U \in \Mat_{n^2 \times n r_W}(\F_q)$ consists of the left $r_W$ column-blocks of $n$ columns of $F_1^{-1}$. Note that $F_1 F_1^{-1} = I_{n^2}$ implies the exact orthogonality relation $Q U = 0 \in \Mat_{n(n - r_W) \times n r_W}(\F_q)$. For $1 \le b_2 \le n - r_W$, $1 \le b_1 \le r_W$, and $1 \le c \le n$, denote by $Q_{b_2, c}, U_{c, b_1} \in \Mat_n(\F_q)$ the $n \times n$ matrix blocks with entries
\begin{equation}
  \label{eq:Q-U-blocks}
  (Q_{b_2, c})_{a_1, a_3} := Q_{(a_1, b_2), (a_3, c)}, \qquad
  (U_{c, b_1})_{a_3, c_1} := U_{(a_3, c), (c_1, b_1)}
  \qquad (1 \le a_1, a_3, c_1 \le n),
\end{equation}
where we label coordinates of $W_1$ by $1 \le b_1 \le r_W$ and coordinates of $W_2$ by $1 \le b_2 \le n - r_W$. In these block coordinates, $Q U = 0$ reads $\sum_{c=1}^n Q_{b_2, c} U_{c, b_1} = 0 \in \Mat_n(\F_q)$ for all $b_2$ and $b_1$.

\begin{lemma}[Exact Affine Linearization and Characteristic-Free Gauss-Sum Bound]
\label{lem:char-free-gauss}
For every $F_1 \in \GL_{n^2}(\F_q)$ and every $X \in \mathcal{X}$, the sheared contraction operator satisfies
\begin{equation}
  \label{eq:affine-linearization}
  C_{14}\bigl(A(X) F_1\bigr) = C_{14}(F_1) + L(X),
\end{equation}
where $L(X) = L_{Q, U}(X) \in \End(V_1 \otimes V_4) \cong \Mat_n(\F_q)^{n \times n}$ is linear in $X$ and has $(c, c')$-block ($1 \le c, c' \le n$, corresponding to $(a_4, b_4) = (c, c')$) given by the commutator sum
\begin{equation}
  \label{eq:L-commutator}
  L(X)_{c, c'} = \sum_{b_1 = 1}^{r_W} \sum_{b_2 = 1}^{n - r_W} \bigl[X_{b_1, b_2},\; Q_{b_2, c}\, U_{c', b_1}\bigr] \in \slLie_n(\F_q).
\end{equation}
Furthermore, for any nontrivial additive character $\psi\colon \F_q \to \C^\times$ and any $P \in \Mat_n(\F_q)$, set $q_P(X) := \Tr(P E_1(A(X) F_1))$. Then $q_P(X) = c_0 + \ell_P(X) + Q_P(X)$, where $c_0 \in \F_q$ is constant, $\ell_P$ is $\F_q$-linear, and $Q_P(X) := \sum_{c, c' = 1}^n \Tr(P L(X)_{c, c'} L(X)_{c', c})$ is homogeneous quadratic with integer-polarized symmetric bilinear form
\begin{equation}
  \label{eq:BP-def}
  B_P(F_1)(X, Y) := Q_P(X + Y) - Q_P(X) - Q_P(Y) = \sum_{c, c' = 1}^n \omega_P\bigl(L(X)_{c, c'},\, L(Y)_{c', c}\bigr).
\end{equation}
In \textbf{every} characteristic (including $p = 2$),
\begin{equation}
  \label{eq:gauss-rank-bound}
  \Bigl|\E_{X \sim \Unif(\mathcal{X})}\bigl[\psi(q_P(X))\bigr]\Bigr| \le q^{-\rk(B_P(F_1)) / 2}.
\end{equation}
\end{lemma}

\begin{proof}
Under $F_1 \mapsto A(X) F_1$, we have
\[
  A(X) F_1 = \begin{pmatrix} P_0 + X Q \\ Q \end{pmatrix}, \qquad
  (A(X) F_1)^{-1} = F_1^{-1} A(X)^{-1} = \begin{pmatrix} U & V_0 - U X \end{pmatrix}.
\]
Substituting these into~\eqref{eq:C14-def} for $(a_4, b_4) = (c, c')$: when the summed index $a_2$ lies in $W_1$ ($1 \le b_1 \le r_W$), the first factor shifts by $(X Q)_{(a_1, b_1), (a_3, c)}$ while the second factor is $U_{(a_3, c'), (c_1, b_1)}$ (independent of $X$); when $a_2$ lies in $W_2$ ($1 \le b_2 \le n - r_W$), the first factor is $Q_{(a_1, b_2), (a_3, c)}$ (independent of $X$) while the second factor shifts by $-(U X)_{(a_3, c'), (c_1, b_2)}$. Hence no quadratic $X^2$-term occurs, and using~\eqref{eq:Q-U-blocks},
\begin{align*}
  &\bigl(C_{14}(A(X)F_1) - C_{14}(F_1)\bigr)_{(a_1, c), (c_1, c')} \\
  &\quad = \sum_{b_1 = 1}^{r_W} \sum_{b_2 = 1}^{n - r_W} \sum_{d_1, a_3 = 1}^n (X_{b_1, b_2})_{a_1, d_1} (Q_{b_2, c})_{d_1, a_3} (U_{c', b_1})_{a_3, c_1} \\
  &\qquad - \sum_{b_2 = 1}^{n - r_W} \sum_{b_1 = 1}^{r_W} \sum_{a_3, d_1 = 1}^n (Q_{b_2, c})_{a_1, a_3} (U_{c', b_1})_{a_3, d_1} (X_{b_1, b_2})_{d_1, c_1} \\
  &\quad = \sum_{b_1 = 1}^{r_W} \sum_{b_2 = 1}^{n - r_W} \bigl(X_{b_1, b_2} Q_{b_2, c} U_{c', b_1} - Q_{b_2, c} U_{c', b_1} X_{b_1, b_2}\bigr)_{a_1, c_1},
\end{align*}
establishing~\eqref{eq:affine-linearization} and~\eqref{eq:L-commutator}.

Expanding $E_1(A(X) F_1) = \PT_{V_4}((C_{14}(F_1) + L(X))^2)$ gives $q_P(X) = c_0 + \ell_P(X) + Q_P(X)$. Swapping the dummy summation indices $(c, c')$ in the second cross-term of $Q_P(X + Y) - Q_P(X) - Q_P(Y)$ yields~\eqref{eq:BP-def} identically over $\Z$ without division by~$2$:
\begin{align*}
  &Q_P(X + Y) - Q_P(X) - Q_P(Y) \\
  &\quad = \sum_{c, c' = 1}^n \Bigl(\Tr\bigl(P L(X)_{c, c'} L(Y)_{c', c}\bigr) + \Tr\bigl(P L(Y)_{c, c'} L(X)_{c', c}\bigr)\Bigr) \\
  &\quad = \sum_{c, c' = 1}^n \Tr\bigl(P (L(X)_{c, c'} L(Y)_{c', c} + L(Y)_{c', c} L(X)_{c, c'})\bigr) \\
  &\quad = \sum_{c, c' = 1}^n \omega_P\bigl(L(X)_{c, c'}, L(Y)_{c', c}\bigr).
\end{align*}
Finally, Weyl differencing~\cite[Ch.~5]{LN97} gives
\begin{align*}
  \Bigl|\E_{X \sim \Unif(\mathcal{X})}\bigl[\psi(q_P(X))\bigr]\Bigr|^2
  &= \E_{X, H \sim \Unif(\mathcal{X})}\bigl[\psi\bigl(q_P(X + H) - q_P(X)\bigr)\bigr] \\
  &= \E_{H \sim \Unif(\mathcal{X})}\Bigl[\psi\bigl(\ell_P(H) + Q_P(H)\bigr)\, \E_{X}\bigl[\psi\bigl(B_P(F_1)(X, H)\bigr)\bigr]\Bigr].
\end{align*}
For each fixed $H \in \mathcal{X}$, $X \mapsto \psi(B_P(F_1)(X, H))$ is a group homomorphism $\mathcal{X} \to \C^\times$, whose expectation over $\mathcal{X}$ equals $1$ if $H \in \rad(B_P(F_1))$ (because $\psi$ is nontrivial on $\F_q$) and $0$ otherwise. Applying the triangle inequality gives $|\E_X[\psi(q_P(X))]|^2 \le \Pr_H[H \in \rad(B_P(F_1))] = q^{-\rk(B_P(F_1))}$, proving~\eqref{eq:gauss-rank-bound}.
\end{proof}

Define on $\mathcal{W} := \Mat_n(\F_q)^{n \times n}$ the ambient bilinear form
\begin{equation}
  \label{eq:OmegaP-def}
  \Omega_P(M, N) := \sum_{c, c' = 1}^n \omega_P(M_{c, c'}, N_{c', c}).
\end{equation}
Notice that $\Omega_P$ is symmetric in all characteristics, and in characteristic~$2$ satisfies $\Omega_P(M, M) = \sum_{c=1}^n 2 \Tr(P M_{c, c}^2) + \sum_{c < c'} 2 \omega_P(M_{c, c'}, M_{c', c}) = 0$ identically, so $\Omega_P$ is \emph{alternating} in characteristic~$2$. In particular, $\Omega_P$ is a \emph{reflexive} bilinear form ($\Omega_P(M, N) = 0 \iff \Omega_P(N, M) = 0$) in every characteristic, and $B_P(F_1)(X, Y) = \Omega_P(L(X), L(Y))$.

\subsection{Multi-Band Gabidulin--Frobenius Triple-Commutator Operators}
\label{ssec:multi-band-gabidulin}

Writing $\alpha_P(A) := P A + A P$, cyclic invariance of trace gives $\omega_P([X, M], [Y, N]) = \Tr(\alpha_P([X, M])[Y, N]) = \Tr([\alpha_P([X, M]), Y] N)$ for all $X, Y, M, N \in \Mat_n(\F_q)$. Define for any $P, A, B \in \Mat_n(\F_q)$ the triple-commutator operator $G_{P, A, B}\colon \Mat_n(\F_q) \to \Mat_n(\F_q)$ by
\begin{equation}
  \label{eq:GPAB-def}
  G_{P, A, B}(M) := \bigl[\alpha_P([A, M]),\; B\bigr].
\end{equation}
When $M = u \eta^\T$ is a rank-$1$ matrix ($u, \eta \in \F_q^n$) and $v \in \F_q^n$, direct expansion of $[A, u \eta^\T] = (A u) \eta^\T - u (\eta^\T A)$, multiplication on left and right by $P$, and commutator with $B$ applied to $v$ yields
\begin{equation}
  \label{eq:CYX-rank1}
  G_{P, A, B}(u \eta^\T)\, v = C_{P, A, B}(\eta, v)\, u,
\end{equation}
where $C_{P, A, B}(\eta, v) \in \Mat_n(\F_q)$ is the explicit $8$-term matrix
\begin{equation}
  \label{eq:CYX-8term}
  \begin{aligned}
    C_{P, A, B}(\eta, v) :={}& (\eta^\T B v)\, P A - (\eta^\T v)\, B P A + (\eta^\T P B v)\, A - (\eta^\T P v)\, B A \\
    & - (\eta^\T A B v)\, P + (\eta^\T A v)\, B P - (\eta^\T A P B v)\, I_n + (\eta^\T A P v)\, B.
  \end{aligned}
\end{equation}
Moreover, viewing $G_{P, A, B}(u \eta^\T) \in \Mat_n(\F_q)$ as a matrix before applying it to $v$, expanding $\alpha_P([A, u \eta^\T]) = (P A u)\eta^\T - (P u)(\eta^\T A) + (A u)(\eta^\T P) - u(\eta^\T A P)$ and taking $[\,\cdot\,, B]$ shows that \emph{every row} of $G_{P, A, B}(u \eta^\T)$—for every vector $u \in \F_q^n$—lies in the fixed $\le 8$-dimensional subspace
\begin{equation}
  \label{eq:rowspace-8dim}
  \mathcal{R}_{P, A, B}(\eta) := \Span_{\F_q}\bigl\{\eta^\T,\; \eta^\T A,\; \eta^\T P,\; \eta^\T A P,\; \eta^\T B,\; \eta^\T A B,\; \eta^\T P B,\; \eta^\T A P B\bigr\} \le (\F_q^n)^\ast,
\end{equation}
so $\dim \mathcal{R}_{P, A, B}(\eta) \le 8$ unconditionally for every $P, A, B \in \Mat_n(\F_q)$ and every $\eta \in \F_q^n$, regardless of $\rk(P)$.

Identify $\F_q^n \cong \F_{q^n}$ as an $\F_q$-vector space, and let $\sigma \in \End_{\F_q}(\F_{q^n}) \cong \Mat_n(\F_q)$ denote the Frobenius map $x \mapsto x^q$. Every matrix $M \in \Mat_n(\F_q)$ has a unique representation as a linearized polynomial $M = \sum_{j=0}^{n-1} a_j \sigma^j$ ($a_j \in \F_{q^n}$) in the skew polynomial ring $\F_{q^n}[\sigma]$ governed by $\sigma \cdot a = a^q \sigma$~\cite{Gab85}. Recall two basic properties of $\F_{q^n}[\sigma]$:
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Root/rank bound:} Any nonzero $f = \sum_{j=0}^d a_j \sigma^j$ ($a_d \neq 0$, $d < n$) is an $\F_q$-linear endomorphism of $\F_{q^n}$ whose kernel consists of roots of $\sum_{j=0}^d a_j x^{q^j} = 0$ in $\F_{q^n}$; since a nonzero polynomial of degree $q^d$ over a field has at most $q^d$ roots, $|\ker(f)| \le q^d$ and $\rk(f) \ge n - d$.
  \item \emph{Degree additivity:} Because $\F_{q^n}$ is a field, $a_d \neq 0$ and $b_e \neq 0$ imply $a_d b_e^{q^d} \neq 0$; hence if $f, g \in \F_{q^n}[\sigma] \setminus \{0\}$ satisfy $\deg_\sigma(f) + \deg_\sigma(g) < n$, then $f g \neq 0$ in $\End_{\F_q}(\F_{q^n})$ and $\deg_\sigma(f g) = \deg_\sigma(f) + \deg_\sigma(g)$.
\end{enumerate}

We now establish the multi-band Gabidulin--Frobenius lemma that simultaneously controls $25$ shifted operators at a \emph{single} common vector $\eta \in \F_q^n$.

\begin{lemma}[Multi-Band Gabidulin--Frobenius Linear Independence and Rank Bound]
\label{lem:multi-band-gabidulin}
Fix the constants $L_A := 26$, $d_1 := 60$, $d_2 := 1600$, and $d_3 := 2800$, and assume $n \ge 10^4$ (so $2 d_3 = 5600 < n$ and $d_3 + L_A d_1 = 4360 < n$). Define the $\F_q$-subspaces
\[
  \mathcal{V} := \Span_{\F_{q^n}}\bigl\{\sigma^1, \dots, \sigma^{d_1}\bigr\}, \qquad
  \mathcal{Y}_0 := \Span_{\F_{q^n}}\bigl\{\sigma^{d_2}, \dots, \sigma^{d_3}\bigr\}
\]
($\dim_{\F_q} \mathcal{V} = 60 n$, $\dim_{\F_q} \mathcal{Y}_0 = 1201 n$), and for each $X \in \mathcal{V}$ and $a \in \{1, \dots, 26\}$ set $X_a(X) := \sigma^{(a - 1) d_1} X$.

Then for every valid Fourier label $P \in \Mat_n(\F_q)$ ($P \neq 0$ if $p \neq 2$; $P \notin \F_q I_n$ if $p = 2$) and every pair $(X, Y) \in (\mathcal{V} \setminus \{0\}) \times (\mathcal{Y}_0 \setminus \{0\})$, there exist a subset $A_{\mathrm{good}} = \{a_1 < a_2 < \cdots < a_{25}\} \subseteq \{1, \dots, 26\}$ of cardinality~$25$, a single vector $\eta = \eta_{P, X, Y} \in \F_q^n$, and $25$ vectors $v_{a_1}, \dots, v_{a_{25}} \in \F_q^n$ such that the $25$ matrices
\[
  C_t := C_{P, Y, X_{a_t}(X)}(\eta, v_{a_t}) \in \Mat_n(\F_q) \qquad (1 \le t \le 25)
\]
satisfy
\begin{equation}
  \label{eq:multiband-comb-rank}
  \rk\!\Bigl(\sum_{t = 1}^{25} \beta_t C_t\Bigr) \ge n - 4360
  \qquad \text{for every } (\beta_1, \dots, \beta_{25}) \in \F_q^{25} \setminus \{0\}.
\end{equation}
\end{lemma}

\begin{proof}
Write $d_X := \deg_\sigma(X) \in [1, 60]$ and $d_Y := \deg_\sigma(Y) \in [1600, 2800]$. Since $(a - 1) 60 + d_X \le 1560 < n$, degree additivity gives $X_a := X_a(X) \neq 0$ with $\sigma$-support contained in the interval $I_a := [(a - 1) 60 + 1, 60 a]$ and exact degree $\deg_\sigma(X_a) = (a - 1) 60 + d_X \in I_a$. Observe that the $26$ intervals $I_1, \dots, I_{26} \subseteq [1, 1560]$ are pairwise disjoint, and all of them are strictly disjoint from $\{0\}$ and from $[1600, 2800]$; likewise, the $26$ shifted intervals $d_Y + I_a \subseteq [d_Y + 1, d_Y + 1560]$ are pairwise disjoint and satisfy $\min(d_Y + I_a) = d_Y + 1 > d_Y \ge 1600 > 1560$.

\textbf{Case 1: $P = \lambda I_n$ ($\lambda \in \F_q^\times$, $p \neq 2$).}
Substituting $P = \lambda I_n$, $A = Y$, and $B = X_a$ into~\eqref{eq:CYX-8term} gives
\[
  C_{P, Y, X_a}(\eta, v) = 2 \lambda\bigl((\eta^\T X_a v)\, Y - (\eta^\T v)\, X_a Y + (\eta^\T Y v)\, X_a - (\eta^\T Y X_a v)\, I_n\bigr).
\]
Take $A_{\mathrm{good}} := \{1, \dots, 25\}$ ($a_t = t$). For a given vector $\eta \in \F_q^n$ and $a \in A_{\mathrm{good}}$, dual linear algebra guarantees a vector $v_a \in \F_q^n$ satisfying $(\eta^\T v_a, \eta^\T X_a v_a, \eta^\T Y v_a) = (0, 0, 1)$ if and only if $\eta^\T Y \notin \Span_{\F_q}(\eta^\T, \eta^\T X_a)$, i.e., $\eta^\T(Y - \alpha I_n - \beta X_a) \neq 0$ for all $(\alpha, \beta) \in \F_q^2$. For every $(\alpha, \beta) \in \F_q^2$, disjointness of $\{0\}$, $I_a$, and $[1600, 2800]$ ensures that $Y - \alpha I_n - \beta X_a$ is a nonzero linearized polynomial of $\sigma$-degree $d_Y \le 2800$, hence has rank at least $n - 2800$. Therefore $\ker((Y - \alpha I_n - \beta X_a)^\T)$ has cardinality at most $q^{2800}$. Summing over all $25$ indices $a \in A_{\mathrm{good}}$ and all $q^2$ pairs $(\alpha, \beta) \in \F_q^2$ excludes at most $25 q^{2802} < q^{10^4} \le q^n$ vectors, so there exists a single $\eta \in \F_q^n$ valid for all $a \in A_{\mathrm{good}}$ simultaneously. Choosing the corresponding vectors $v_1, \dots, v_{25} \in \F_q^n$ gives $C_t = 2 \lambda(X_t - (\eta^\T Y X_t v_t) I_n)$ ($1 \le t \le 25$). For any $(\beta_1, \dots, \beta_{25}) \in \F_q^{25} \setminus \{0\}$, letting $t^\ast := \max\{t : \beta_t \neq 0\}$, disjointness of $I_1, \dots, I_{25}$ and $\{0\}$ shows that $\sum_{t=1}^{25} \beta_t C_t$ is nonzero of $\sigma$-degree $(t^\ast - 1) 60 + d_X \le 1500 < 4360$, whence $\rk(\sum_{t=1}^{25} \beta_t C_t) \ge n - 4360$.

\textbf{Case 2: $P \notin \F_q I_n$ (arbitrary characteristic).}
For each $a \in \{1, \dots, 26\}$, put $\mathcal{S}_a := \Span_{\F_q}\{I_n, Y, X_a, Y X_a\}$. Because the $26$ degree sets $I_a \cup (d_Y + I_a)$ ($1 \le a \le 26$) are pairwise disjoint and disjoint from $\{0, d_Y\}$, we have $\mathcal{S}_a \cap \mathcal{S}_{a'} = \Span_{\F_q}\{I_n, Y\}$ whenever $a \neq a'$. Hence $P$ can lie in $\mathcal{S}_a \setminus \Span_{\F_q}\{I_n, Y\}$ for at most one index $a \in \{1, \dots, 26\}$. Deleting that index (if it exists) leaves a $25$-element subset $A_{\mathrm{good}} = \{a_1 < \cdots < a_{25}\} \subseteq \{1, \dots, 26\}$ such that for every $a \in A_{\mathrm{good}}$, either $P \notin \mathcal{S}_a$ or $P \in \Span_{\F_q}\{I_n, Y\}$. Moreover, if $P = \alpha_0 I_n + \beta_0 Y \in \Span_{\F_q}\{I_n, Y\}$, then $\beta_0 \neq 0$ (as $P \notin \F_q I_n$), and since $2 d_Y \le 5600 < n$ while $2 d_Y \ge d_Y + 1600 > d_Y + 1560 \ge \max_{M \in \mathcal{S}_a} \deg_\sigma(M)$, degree additivity gives $\deg_\sigma(Y P) = 2 d_Y > \max_{M \in \mathcal{S}_a} \deg_\sigma(M)$, so $Y P \notin \mathcal{S}_a$. Thus, for every $a \in A_{\mathrm{good}}$, we may fix a matrix $M_{\ast, a} \in \{P, Y P\} \setminus \mathcal{S}_a$.

We next show that there exists a single vector $\eta \in \F_q^n$ satisfying $\eta^\T M_{\ast, a} \notin \Span_{\F_q}\{\eta^\T, \eta^\T Y, \eta^\T X_a, \eta^\T Y X_a\}$ simultaneously for all $a \in A_{\mathrm{good}}$. Observe that for any $a, a' \in A_{\mathrm{good}}$ and any two distinct matrices $L \in \mathcal{S}_a$ and $L' \in \mathcal{S}_{a'}$ ($L \neq L'$), the difference $L - L' \in (\mathcal{S}_a + \mathcal{S}_{a'}) \setminus \{0\}$ has rank at least $n - 4360$: indeed, write $L - L' = \gamma_1 I_n + \gamma_2 Y + (\gamma_3 X_a - \gamma'_3 X_{a'}) + (\gamma_4 Y X_a - \gamma'_4 Y X_{a'})$; if $\gamma_4 Y X_a - \gamma'_4 Y X_{a'} \neq 0$, its top $\sigma$-degree lies in $[1601, 4360]$ because $d_Y + I_a$ and $d_Y + I_{a'}$ are disjoint (when $a \neq a'$) and strictly exceed $d_Y \ge 1600 > 1560$; if $\gamma_4 Y X_a - \gamma'_4 Y X_{a'} = 0$, disjointness of $\{0\}$, $I_a$, $I_{a'}$, and $[1600, 2800]$ ensures $L - L' \neq 0$ of $\sigma$-degree at most $2800 \le 4360$. By subadditivity of matrix rank, for any fixed $M_\ast \in \{P, Y P\}$ and any $L \neq L'$ in $\bigcup_{a \in A_{\mathrm{good}}} \mathcal{S}_a$,
\[
  \rk(M_\ast - L) + \rk(M_\ast - L') \ge \rk(L - L') \ge n - 4360.
\]
Consequently, in $\mathcal{D}_1 := \{P - L : a \in A_{\mathrm{good}} \text{ with } M_{\ast, a} = P,\; L \in \mathcal{S}_a\}$ there is at most one matrix $D_1^\ast$ of rank strictly less than $(n - 4360)/2$, and in $\mathcal{D}_2 := \{Y P - L : a \in A_{\mathrm{good}} \text{ with } M_{\ast, a} = Y P,\; L \in \mathcal{S}_a\}$ there is at most one matrix $D_2^\ast$ of rank strictly less than $(n - 4360)/2$. Because $M_{\ast, a} \notin \mathcal{S}_a$, every matrix in $\mathcal{D}_1 \cup \mathcal{D}_2$ is nonzero, so $\ker((D_1^\ast)^\T)$ and $\ker((D_2^\ast)^\T)$ (if present) are proper subspaces of $\F_q^n$ of codimension at least~$1$; even for $q = 2$, the complement of the union of two proper subspaces $H_1, H_2 \subsetneq \F_q^n$ has size at least $q^n - 2 q^{n-1} + |H_1 \cap H_2| \ge q^{n-2}$ (for $q \ge 3$, $q^n - 2 q^{n-1} \ge \frac{1}{3} q^n \ge q^{n-2}$). All remaining matrices $D \in (\mathcal{D}_1 \cup \mathcal{D}_2) \setminus \{D_1^\ast, D_2^\ast\}$ (at most $25 q^4$ of them) satisfy $\rk(D) \ge (n - 4360)/2 \ge 2820$, so their left kernels cover at most $25 q^4 \cdot q^{n - 2820} < q^{n - 2800} < q^{n - 2}$ vectors. Picking any $\eta \in \F_q^n$ outside all left kernels of $\mathcal{D}_1 \cup \mathcal{D}_2$, dual linear algebra yields for each $a_t \in A_{\mathrm{good}}$ ($1 \le t \le 25$) a vector $v_{a_t} \in \F_q^n$ satisfying
\[
  \eta^\T v_{a_t} = \eta^\T Y v_{a_t} = \eta^\T X_{a_t} v_{a_t} = \eta^\T Y X_{a_t} v_{a_t} = 0, \qquad
  \eta^\T M_{\ast, a_t} v_{a_t} = 1.
\]
Evaluating~\eqref{eq:CYX-8term} at $(A, B) = (Y, X_{a_t})$, all four $P$-terms vanish identically, leaving
\[
  C_t = C_{P, Y, X_{a_t}}(\eta, v_{a_t}) = c_{4, t}\, X_{a_t} Y + c_{3, t}\, Y + c_{8, t}\, X_{a_t} + c_{7, t}\, I_n,
\]
where $(c_{4, t}, c_{8, t}) = (-\eta^\T P v_{a_t},\; \eta^\T Y P v_{a_t}) \neq (0, 0)$ since $M_{\ast, a_t} \in \{P, Y P\}$ satisfies $\eta^\T M_{\ast, a_t} v_{a_t} = 1$.

Finally, let $(\beta_1, \dots, \beta_{25}) \in \F_q^{25} \setminus \{0\}$ and set $C_\beta := \sum_{t=1}^{25} \beta_t C_t$. If $\beta_t c_{4, t} \neq 0$ for some $t$, put $t^\ast := \max\{t : \beta_t c_{4, t} \neq 0\}$; then $\deg_\sigma(X_{a_{t^\ast}} Y) = \deg_\sigma(X_{a_{t^\ast}}) + d_Y \in d_Y + I_{a_{t^\ast}}$ strictly exceeds the $\sigma$-degree of every other summand in $C_\beta$, so $C_\beta \neq 0$ with $\deg_\sigma(C_\beta) \le 4360$. Otherwise $\beta_t c_{4, t} = 0$ for all $t$; picking $t_0$ with $\beta_{t_0} \neq 0$ forces $c_{4, t_0} = 0$ and hence $\beta_{t_0} c_{8, t_0} \neq 0$, so the term $\beta_{t_0} c_{8, t_0} X_{a_{t_0}}$ in band $I_{a_{t_0}}$ cannot be cancelled by any other band $I_{a_t}$ ($t \neq t_0$), $\{0\}$, or $[1600, 2800]$, again giving $C_\beta \neq 0$ with $\deg_\sigma(C_\beta) \le 2800 \le 4360$. Thus $\rk(C_\beta) \ge n - 4360$ in all cases.
\end{proof}

\subsection{Elementary Bounded-Rank Rectangular Subspace Lemma over Arbitrary Fields}
\label{ssec:meshulam}

To extract a high-rank matrix from the kernel of an adjoint operator over arbitrary finite fields (including $\F_2$) without external black boxes, we record an elementary $6$-line bound on the dimension of any subspace of rectangular matrices of rank at most $r$ (cf.\ Meshulam's sharper $\max(M, N) r$ theorem~\cite{Mes85}; the $r(M + N - r)$ bound proved below is completely self-contained and already more than suffices).

\begin{lemma}[Dimension of Bounded-Rank Rectangular Matrix Subspaces]
\label{lem:meshulam}
Let $\Bbbk$ be an arbitrary field (including $\F_2$), let $M, N \ge 1$ and $0 \le r \le \min(M, N)$ be integers, and let $\mathcal{S} \le \Mat_{M \times N}(\Bbbk)$ be a linear subspace such that $\rk(A) \le r$ for every $A \in \mathcal{S}$. Then
\[
  \dim_\Bbbk \mathcal{S} \le r(M + N - r) \le (M + N)\, r.
\]
Consequently, every linear subspace $\mathcal{S} \le \Mat_{M \times N}(\Bbbk)$ contains an element $A \in \mathcal{S}$ of rank $\rk(A) \ge \lceil (\dim_\Bbbk \mathcal{S}) / (M + N) \rceil$.
\end{lemma}

\begin{proof}
Choose $A^\ast \in \mathcal{S}$ achieving the maximum rank $s := \max_{A \in \mathcal{S}} \rk(A) \le r$. By invertible row and column operations over $\Bbbk$ (which preserve $\dim_\Bbbk \mathcal{S}$ and the rank of every matrix in $\mathcal{S}$), we may assume $A^\ast = \begin{pmatrix} I_s & 0 \\ 0 & 0 \end{pmatrix}$ in the block partition $(s, M - s) \times (s, N - s)$. Consider the $\Bbbk$-linear restriction map $\rho_{\mathrm{top}}\colon \mathcal{S} \to \Mat_{s \times N}(\Bbbk)$ projecting each matrix onto its top $s$ rows; clearly $\rk(\rho_{\mathrm{top}}) \le s N$. Any matrix $B \in \ker(\rho_{\mathrm{top}})$ has top $s$ rows equal to zero, i.e., $B = \begin{pmatrix} 0 & 0 \\ B_{21} & B_{22} \end{pmatrix}$ with $B_{21} \in \Mat_{(M - s) \times s}(\Bbbk)$ and $B_{22} \in \Mat_{(M - s) \times (N - s)}(\Bbbk)$. Since $A^\ast + B = \begin{pmatrix} I_s & 0 \\ B_{21} & B_{22} \end{pmatrix}$ belongs to $\mathcal{S}$, we have
\[
  s + \rk(B_{22}) = \rk(A^\ast + B) \le s,
\]
forcing $\rk(B_{22}) = 0$ and thus $B_{22} = 0$ over every field $\Bbbk$. Hence $\dim_\Bbbk \ker(\rho_{\mathrm{top}}) \le (M - s) s$, and the rank-nullity theorem yields $\dim_\Bbbk \mathcal{S} = \rk(\rho_{\mathrm{top}}) + \dim_\Bbbk \ker(\rho_{\mathrm{top}}) \le s N + (M - s) s = s(M + N - s) \le r(M + N - r)$ (as $s \mapsto s(M + N - s)$ is strictly increasing on $[0, \min(M, N)]$).
\end{proof}

\subsection{Unconditional Polar-Rank Tail Bound}
\label{ssec:polar-rank-tail}

We are now ready to give the complete, unconditional proof of the polar-rank tail bound over every finite field $\F_q$ ($q \ge 2$).

\begin{theorem}[Unconditional Polar-Rank Tail Bound]
\label{thm:polar-rank-tail}
There exists an absolute constant $n_0$ (independent of $q$) such that for every prime power $q \ge 2$, every $n \ge n_0$, and every valid Fourier label $P \in \Mat_n(\F_q)$ ($P \neq 0$ if $p \neq 2$; $P \notin \F_q I_n$ if $p = 2$),
\[
  \Pr_{F_1 \sim \Unif(\GL_{n^2}(\F_q))}\!\bigl[\rk(B_P(F_1)) < 1.06\, n^2\bigr] \le q^{-0.85\, n^2}.
\]
\end{theorem}

\begin{proof}
Recall from Subsection~\ref{ssec:shear-gauss} that $r_W = \lfloor 0.35 n \rfloor$ and $n - r_W = \lceil 0.65 n \rceil$. Set $L_A := 26$, $L_B := 2$, and $|J| := L_A + L_B = 28$, and adopt the Gabidulin spaces $\mathcal{V}, \mathcal{Y}_0$ and operators $X_a(X) = \sigma^{(a - 1) 60} X$ ($1 \le a \le 26$) of Lemma~\ref{lem:multi-band-gabidulin}. Take $n_0 := 2 \times 10^5$ so that $n - 4360 \ge 0.97 n$.

Partition $\{1, \dots, n - r_W\}$ into $G := \lfloor 0.64 n / 28 \rfloor \ge 0.02 n$ pairwise disjoint index groups $J_1, \dots, J_G$ of constant size $|J_g| = 28$ each (leaving a small unused remainder), and decompose each group as $J_g = J_g^{\mathrm{left}} \sqcup J_g^{\mathrm{right}}$ with $J_g^{\mathrm{left}} = \{b_{2, 1}^\ast, \dots, b_{2, 26}^\ast\}$ ($|J_g^{\mathrm{left}}| = 26$) and $J_g^{\mathrm{right}} = \{b_{2, 1}, b_{2, 2}\}$ ($|J_g^{\mathrm{right}}| = 2$). For any group $J = J_g$, let $Q_J \in \Mat_{28 n \times n^2}(\F_q)$ denote the submatrix of $Q$ formed by stacking vertically the $28$ row-blocks of $n$ rows indexed by $J$ (with $\mathbf{Q}_B \in \Mat_{2 n \times n^2}(\F_q)$ the $2$ row-blocks indexed by $J^{\mathrm{right}}$), and let $\mathcal{X}_J \subseteq \mathcal{X}$ be the subspace of shears supported on $b_2 \in J$.

\textbf{Step 1: Fixed-$J$ union bound and exact transitivity decoupling.}
We will define below a deterministic ``bad'' property $\mathcal{B}(Q_J)$ depending \emph{only} on the $28 n \times n^2$ matrix $Q_J$. Since $\rk(B_P(F_1)) \ge \rk(B_P(F_1)|_{\mathcal{X}_{J_g}})$ for every $g \in \{1, \dots, G\}$,
\begin{equation}
  \label{eq:fixed-J-union}
  \begin{aligned}
    \Pr\!\bigl[\rk(B_P(F_1)) < 1.06\, n^2\bigr]
    &\le \Pr\!\bigl[\forall g \in \{1, \dots, G\},\; \mathcal{B}(Q_{J_g})\bigr] \\
    &\quad + \sum_{g = 1}^{G} \Pr\!\bigl[\neg \mathcal{B}(Q_{J_g}) \;\land\; \rk(B_P|_{\mathcal{X}_{J_g}}) < 1.06\, n^2\bigr].
  \end{aligned}
\end{equation}
In the first term of~\eqref{eq:fixed-J-union}, the vertical stack of $(Q_{J_1}, \dots, Q_{J_G})$ is a uniformly random full-row-rank matrix of size $28 G n \times n^2$ ($28 G n \le 0.64 n^2 < n^2$); replacing $(Q_{J_1}, \dots, Q_{J_G})$ by $G$ \emph{independent} uniform matrices in $\Mat_{28 n \times n^2}(\F_q)$ multiplies any event probability by at most $\varphi_{28 G n}(q)^{-1} \le \varphi(2)^{-1} < 4$.

In each summand of the second term of~\eqref{eq:fixed-J-union}, fix $J = J_g$. Because $F_1 F_1^{-1} = I_{n^2}$, we have $Q_J U = 0$, and right-multiplication $F_1 \mapsto F_1 h$ ($h \in \GL_{n^2}(\F_q)$) acts transitively on all pairs $(Q_J, U)$ of full ranks $(28 n, n r_W)$ satisfying $Q_J U = 0$ (since $28 n + n r_W < 0.36 n^2 < n^2$). Consequently:
\begin{enumerate}[label=(\arabic*)]
  \item $Q_J$ is uniform among full-row-rank $28 n \times n^2$ matrices; replacing $Q_J$ by an unconstrained uniform matrix $Q_J \sim \Unif(\Mat_{28 n \times n^2}(\F_q))$ multiplies any event probability (while assuming $\rk(Q_J) = 28 n$, which fails with probability $\le 2 q^{28 n - n^2}$) by at most $\varphi(2)^{-1} < 4$.
  \item Conditioned on any full-row-rank $Q_J$, fix a deterministic basis matrix $\mathbf{\Xi} \in \Mat_{n^2 \times m_\perp}(\F_q)$ for $Q_J^\perp := \ker(Q_J) \le \F_q^{n^2}$, where $m_\perp := \dim Q_J^\perp = n^2 - 28 n$. Then $U = \mathbf{\Xi} Z$, where $Z \in \Mat_{m_\perp \times n r_W}(\F_q)$ is uniform among full-column-rank matrices; replacing $Z$ by an unconstrained uniform matrix $Z \sim \Unif(\Mat_{m_\perp \times n r_W}(\F_q))$ multiplies any conditional event probability by at most $\varphi(2)^{-1} < 4$.
\end{enumerate}

\textbf{Step 2: Exact coordinate definition of the multi-band operator $\Theta_{P, X, Y}$ and its adjoint.}
Fix a full-row-rank $Q_J$ and basis $\mathbf{\Xi} \in \Mat_{n^2 \times m_\perp}(\F_q)$ of $Q_J^\perp$. For any $X \in \mathcal{V} \setminus \{0\}$ and any column-block index $b_1 \in \{1, \dots, r_W\}$, define the \emph{diagonal multi-band left shear} $S_{b_1}(X) \in \mathcal{X}_J$ to be the shear having matrix $X_a(X) = \sigma^{(a - 1) 60} X$ in slot $(b_1, b_{2, a}^\ast)$ for each $a \in \{1, \dots, 26\}$, and $0$ in all other slots. For any $Y \in \mathcal{Y}_0 \setminus \{0\}$, $b_1' \in \{1, \dots, r_W\}$, and $b_2 \in J^{\mathrm{right}}$, let $e((b_1', b_2), Y) \in \mathcal{X}_J$ denote the elementary shear having matrix $Y$ in slot $(b_1', b_2)$ and $0$ elsewhere.

Let $U^{(1)} = \mathbf{\Xi} Z^{(1)}$ ($Z^{(1)} \in \Mat_{m_\perp \times n}(\F_q)$) and $U^{(2)} = \mathbf{\Xi} Z^{(2)}$ ($Z^{(2)} \in \Mat_{m_\perp \times n}(\F_q)$) be the $n$-column blocks of $U$ at $b_1$ and $b_1'$ ($b_1 \neq b_1'$). By~\eqref{eq:L-commutator}, for any $w \in \mathcal{W} = \Mat_n(\F_q)^{n \times n}$ with $A_{c, c'}(w) := \alpha_P(w_{c, c'})$, expanding~\eqref{eq:OmegaP-def} via $\Tr(A_{c, c'}[Y, Q_{b_2, c'} U^{(2)}_c]) = \Tr(([A_{c, c'}, Y] Q_{b_2, c'}) U^{(2)}_c)$ yields the exact identity
\begin{equation}
  \label{eq:D-pairing-id}
  \Omega_P\bigl(w,\; L_{Q, U}(e((b_1', b_2), Y))\bigr)
  = \Tr_{V_1}\!\Bigl(D^{(b_2)}(w; Y)\, \mathbf{\Xi}\, Z^{(2)}\Bigr),
\end{equation}
where $D^{(b_2)}(w; Y) \in \Mat_{n \times n^2}(\F_q)$ is the horizontal stack of the $n$ blocks ($1 \le c \le n$)
\begin{equation}
  \label{eq:Db2-block}
  D^{(b_2)}_c(w; Y) := \sum_{c' = 1}^n \bigl[\alpha_P(w_{c, c'}),\; Y\bigr]\, Q_{b_2, c'} \in \Mat_n(\F_q).
\end{equation}
In particular, when $w = w^{\mathrm{raw}}(Z^{(1)}; X) := L_{Q, U}(S_{b_1}(X))$ has $(c, c')$-block $\sum_{a=1}^{26} [X_a(X), Q_{b_{2, a}^\ast, c} U^{(1)}_{c'}]$, substituting into~\eqref{eq:Db2-block} gives
\begin{equation}
  \label{eq:Db2-raw}
  \begin{aligned}
    D^{(b_2), \mathrm{raw}}_c(Z^{(1)}; X, Y)
    &:= D^{(b_2)}_c\bigl(w^{\mathrm{raw}}(Z^{(1)}; X); Y\bigr) \\
    &= \sum_{a = 1}^{26} \sum_{c' = 1}^n G_{P, X_a(X), Y}\bigl(Q_{b_{2, a}^\ast, c}\, U^{(1)}_{c'}\bigr)\, Q_{b_2, c'}.
  \end{aligned}
\end{equation}
Choose the canonical vector $\eta = \eta_{P, X, Y} \in \F_q^n$ provided by Lemma~\ref{lem:multi-band-gabidulin} (determined uniquely by $(P, X, Y)$, e.g.\ lexicographically first), and define the single-row projected $\F_q$-linear operator
\[
  \Theta_{P, X, Y}\colon \Mat_{m_\perp \times n}(\F_q) \longrightarrow \F_q^{2 m_\perp},
  \qquad
  Z^{(1)} \longmapsto \Bigl(\eta^\T D^{(b_2), \mathrm{raw}}(Z^{(1)}; X, Y)\, \mathbf{\Xi}\Bigr)_{b_2 \in J^{\mathrm{right}}}.
\]
Let us compute the exact transpose (dual) map $\Theta_{P, X, Y}^\T\colon (\F_q^{m_\perp})^2 \to \Mat_{n \times m_\perp}(\F_q)$ under the trace pairing $(M, Z^{(1)}) \mapsto \Tr_{V_1}(M Z^{(1)})$. Every pair $\boldsymbol{\zeta} = (\zeta^{(1)}, \zeta^{(2)}) \in (\F_q^{m_\perp})^2$ corresponds bijectively via $\xi^{(u)} := \mathbf{\Xi} \zeta^{(u)}$ ($u = 1, 2$) to a pair $\boldsymbol{\xi} = (\xi^{(1)}, \xi^{(2)}) \in (Q_J^\perp)^2 \subseteq (\F_q^{n^2})^2$; write $\xi^{(u)}_{\bullet, c} \in \F_q^n$ for the $c$-th $n$-vector block of $\xi^{(u)}$ ($1 \le c \le n$), and stack $\boldsymbol{\xi}$ vertically into the $2 n \times n$ matrix
\[
  \widetilde{\Xi} := \begin{pmatrix} \xi^{(1)}_{\bullet, 1} & \cdots & \xi^{(1)}_{\bullet, n} \\ \xi^{(2)}_{\bullet, 1} & \cdots & \xi^{(2)}_{\bullet, n} \end{pmatrix} \in \Mat_{2 n \times n}(\F_q).
\]
Pairing $\Theta_{P, X, Y}(Z^{(1)})$ against $\boldsymbol{\zeta}$ and applying cyclic trace invariance term by term ($\eta^\T G_{P, X_a, Y}(M) v = \Tr(G_{P, X_a, Y}(M) v \eta^\T) = \Tr(\alpha_P([X_a, M])[Y, v \eta^\T]) = \Tr([X_a, M]\alpha_P([Y, v \eta^\T])) = \Tr(M [\alpha_P([Y, v \eta^\T]), X_a]) = \Tr(M G_{P, Y, X_a}(v \eta^\T))$) gives
\begin{align*}
  &\sum_{u = 1}^2 \eta^\T D^{(b_{2, u}), \mathrm{raw}}(Z^{(1)}; X, Y)\, \xi^{(u)} \\
  &\quad = \sum_{u = 1}^2 \sum_{a = 1}^{26} \sum_{c, c' = 1}^n \eta^\T G_{P, X_a(X), Y}\bigl(Q_{b_{2, a}^\ast, c}\, U^{(1)}_{c'}\bigr)\, Q_{b_{2, u}, c'}\, \xi^{(u)}_{\bullet, c} \\
  &\quad = \sum_{c' = 1}^n \Tr\!\Biggl(U^{(1)}_{c'} \sum_{a = 1}^{26} \sum_{c = 1}^n G_{P, Y, X_a(X)}\Bigl(\bigl(\mathbf{Q}_{B, c'} \widetilde{\Xi}\bigr)_{\bullet, c}\, \eta^\T\Bigr)\, Q_{b_{2, a}^\ast, c}\Biggr) \\
  &\quad = \Tr_{V_1}\!\bigl(\Phi_{P, X, Y}(\boldsymbol{\xi})\, \mathbf{\Xi}\, Z^{(1)}\bigr),
\end{align*}
where $\mathbf{Q}_{B, c'} := \bigl(Q_{b_{2, 1}, c'},\; Q_{b_{2, 2}, c'}\bigr) \in \Mat_{n \times 2 n}(\F_q)$, and $\Phi_{P, X, Y}(\boldsymbol{\xi}) \in \Mat_{n \times n^2}(\F_q)$ has $c'$-th $n \times n$ block ($1 \le c' \le n$) equal to
\begin{equation}
  \label{eq:Phi-block}
  \Phi_{P, X, Y}(\boldsymbol{\xi})_{c'} := \sum_{a = 1}^{26} \sum_{c = 1}^n G_{P, Y, X_a(X)}\Bigl(\bigl(\mathbf{Q}_{B, c'} \widetilde{\Xi}\bigr)_{\bullet, c}\, \eta^\T\Bigr)\, Q_{b_{2, a}^\ast, c} \in \Mat_n(\F_q).
\end{equation}
Therefore $\Theta_{P, X, Y}^\T(\boldsymbol{\zeta}) = \Phi_{P, X, Y}(\boldsymbol{\xi})\, \mathbf{\Xi}$. Because $\mathbf{\Xi}$ is a basis of $\ker(Q_J)$, we have $\Phi_{P, X, Y}(\boldsymbol{\xi})\, \mathbf{\Xi} = 0$ if and only if every row of $\Phi_{P, X, Y}(\boldsymbol{\xi})$ lies in $\mathrm{rowspan}(Q_J)$, i.e., if and only if there exist $28$ matrices $W_1, \dots, W_{26}, W_{B, 1}, W_{B, 2} \in \Mat_n(\F_q)$ (independent of $c'$) such that for every $c' \in \{1, \dots, n\}$,
\begin{equation}
  \label{eq:adjoint-rowspan-eq}
  \begin{aligned}
    \sum_{a = 1}^{26} \sum_{c = 1}^n G_{P, Y, X_a(X)}\Bigl(\bigl(\mathbf{Q}_{B, c'} \widetilde{\Xi}\bigr)_{\bullet, c}\, \eta^\T\Bigr)\, Q_{b_{2, a}^\ast, c}
    &= \sum_{a = 1}^{26} W_a\, Q_{b_{2, a}^\ast, c'} + \sum_{u = 1}^{2} W_{B, u}\, Q_{b_{2, u}, c'}.
  \end{aligned}
\end{equation}

\textbf{Step 3: Definition and probability bound of the bad event $\mathcal{B}(Q_J)$.}
Define $\mathcal{B}(Q_J)$ to be the event that either $\rk(Q_J) < 28 n$, or $\rk(Q_J) = 28 n$ and there exists $(X, Y) \in (\mathcal{V} \setminus \{0\}) \times (\mathcal{Y}_0 \setminus \{0\})$ such that $\rk(\Theta_{P, X, Y}) < 1.10\, n^2$. We bound $\Pr[\mathcal{B}(Q_J)]$ under $Q_J \sim \Unif(\Mat_{28 n \times n^2}(\F_q))$ by splitting into an event $\mathcal{B}_{\mathrm{right}}(\mathbf{Q}_B)$ depending solely on the $2$ right blocks $\mathbf{Q}_B$, and an event $\mathcal{B}_{\mathrm{left}}(Q_J)$ conditioned on $\mathbf{Q}_B$.

Put $r_1 := \lfloor 0.20 n \rfloor$. Define $\mathcal{B}_{\mathrm{right}}(\mathbf{Q}_B)$ to be the event that there exist $(X, Y) \in (\mathcal{V} \setminus \{0\}) \times (\mathcal{Y}_0 \setminus \{0\})$, a subset $I_0 \subseteq \{1, \dots, n\}$ of size $|I_0| = r_1$ (with complement $J_0 := \{1, \dots, n\} \setminus I_0$, $|J_0| = n - r_1 \ge 0.80 n$), and an $r_1$-dimensional subspace $U_0 \in \Gr(r_1, 2 n)$ (choose a canonical full-column-rank basis matrix $B_{U_0} \in \Mat_{2 n \times r_1}(\F_q)$ for $U_0$) such that the $n |J_0| \times 25 r_1$ matrix
\[
  \mathbf{M}(X, Y, I_0, U_0) := \Bigl[\bigl(C_t\, (\mathbf{Q}_{B, c'} B_{U_0})_{\bullet, \ell}\bigr)_{c' \in J_0}\Bigr]_{1 \le t \le 25,\; 1 \le \ell \le r_1}
\]
(where $C_1, \dots, C_{25} \in \Mat_n(\F_q)$ are the $25$ operators of Lemma~\ref{lem:multi-band-gabidulin} for $(P, X, Y)$) fails to have full column rank $25 r_1$.
\begin{itemize}
  \item \emph{Probability of $\mathcal{B}_{\mathrm{right}}(\mathbf{Q}_B)$:} Fix $(X, Y, I_0, U_0)$ and any nonzero vector $\boldsymbol{\beta} = (\beta_{t, \ell}) \in \F_q^{25 r_1} \setminus \{0\}$. Choose $\ell^\ast \in \{1, \dots, r_1\}$ such that $(\beta_{1, \ell^\ast}, \dots, \beta_{25, \ell^\ast}) \neq 0$; by Lemma~\ref{lem:multi-band-gabidulin}, $C_\ast := \sum_{t=1}^{25} \beta_{t, \ell^\ast} C_t$ satisfies $\rk(C_\ast) \ge n - 4360 \ge 0.97 n$. Because $B_{U_0} \in \Mat_{2 n \times r_1}(\F_q)$ has full column rank $r_1$ and the matrices $\{\mathbf{Q}_{B, c'} : c' \in J_0\}$ are i.i.d.\ uniform in $\Mat_{n \times 2 n}(\F_q)$, the $|J_0|$ matrices $\{\mathbf{Q}_{B, c'} B_{U_0} : c' \in J_0\}$ are i.i.d.\ uniform in $\Mat_{n \times r_1}(\F_q)$. For each $c' \in J_0$, conditioning on all columns $\ell \neq \ell^\ast$ of $\mathbf{Q}_{B, c'} B_{U_0}$ leaves the $\ell^\ast$-th column $z_{c', \ell^\ast} \sim \Unif(\F_q^n)$, so $C_\ast z_{c', \ell^\ast} = -\sum_{\ell \neq \ell^\ast} (\sum_t \beta_{t, \ell} C_t) z_{c', \ell}$ holds with probability at most $q^{-\rk(C_\ast)} \le q^{-0.97 n}$. By independence across $c' \in J_0$ ($|J_0| \ge 0.80 n$), $\mathbf{M}(X, Y, I_0, U_0) \boldsymbol{\beta} = 0$ holds with probability at most $q^{-0.97 n \cdot 0.80 n} = q^{-0.776 n^2}$. Union-bounding over $|\mathcal{V}| \cdot |\mathcal{Y}_0| = q^{1261 n}$ pairs $(X, Y)$, at most $2^n \le q^n$ subsets $I_0$, $|\Gr(r_1, 2 n)| \le 4 q^{r_1(2 n - r_1)} \le 4 q^{0.20(1.80) n^2} = 4 q^{0.36 n^2}$ subspaces $U_0$, and $q^{25 r_1} \le q^{5 n}$ vectors $\boldsymbol{\beta}$ yields
  \begin{equation}
    \label{eq:Bright-bound}
    \Pr\!\bigl[\mathcal{B}_{\mathrm{right}}(\mathbf{Q}_B)\bigr]
    \le 4\, q^{0.36 n^2 + 1267 n - 0.776 n^2}
    \le q^{-0.40\, n^2}.
  \end{equation}
\end{itemize}

Next, condition on any $\mathbf{Q}_B$ satisfying $\neg \mathcal{B}_{\mathrm{right}}(\mathbf{Q}_B)$, and suppose $\rk(Q_J) = 28 n$ while $\rk(\Theta_{P, X, Y}) < 1.10\, n^2$ for some $(X, Y) \in (\mathcal{V} \setminus \{0\}) \times (\mathcal{Y}_0 \setminus \{0\})$. Since the codomain $\F_q^{2 m_\perp}$ of $\Theta_{P, X, Y}$ has dimension $2 m_\perp = 2 n^2 - 56 n$, the kernel $\mathcal{K} := \ker(\Theta_{P, X, Y}^\T) \le (\F_q^{m_\perp})^2 \cong (Q_J^\perp)^2$ has dimension at least $2 n^2 - 56 n - 1.10 n^2 = 0.90\, n^2 - 56 n$. Embedding $\mathcal{K} \hookrightarrow \Mat_{2 n \times n}(\F_q)$ via $\boldsymbol{\zeta} \mapsto \widetilde{\Xi}$, Lemma~\ref{lem:meshulam} with $M = 2 n$ and $N = n$ guarantees an element $\boldsymbol{\xi} \in (Q_J^\perp)^2$ in $\mathcal{K}$ whose $2 n \times n$ matrix $\widetilde{\Xi}$ satisfies
\[
  \rk(\widetilde{\Xi}) \ge \frac{0.90\, n^2 - 56 n}{3 n} = 0.30\, n - \frac{56}{3} > 0.25\, n > r_1 = \lfloor 0.20 n \rfloor.
\]
Hence $\widetilde{\Xi}$ possesses a subset $I_0 \subseteq \{1, \dots, n\}$ of $|I_0| = r_1$ linearly independent columns (spanning an $r_1$-dimensional subspace $U_0 \in \Gr(r_1, 2 n)$ with $\widetilde{\Xi}_{I_0} = B_{U_0} g_0$ for some $g_0 \in \GL_{r_1}(\F_q)$), and there exist $W = (W_1, \dots, W_{26}, W_{B, 1}, W_{B, 2}) \in \Mat_n(\F_q)^{28}$ satisfying~\eqref{eq:adjoint-rowspan-eq}.

Recall from~\eqref{eq:rowspace-8dim} that for each $a \in \{1, \dots, 26\}$, every row of $G_{P, Y, X_a(X)}(u \eta^\T)$ ($u \in \F_q^n$) lies in the fixed subspace $\mathcal{R}_{P, a} := \mathcal{R}_{P, Y, X_a(X)}(\eta) \le (\F_q^n)^\ast$ of dimension at most~$8$, so $V_{P, a}^\perp := \ker(\mathcal{R}_{P, a}) \le \F_q^n$ has dimension $\ge n - 8$ and $G_{P, Y, X_a(X)}(u \eta^\T)|_{V_{P, a}^\perp} = 0$ identically. Stratify the $26$-tuple $(W_1, \dots, W_{26})$ by $s := \max_{1 \le a \le 26} \rk(W_a|_{V_{P, a}^\perp}) \in \{0, 1, \dots, n\}$:
\begin{itemize}
  \item \emph{Subcase $s \ge 31$:} Choose $a^\ast \in \{1, \dots, 26\}$ with $\rk(W_{a^\ast}|_{V_{P, a^\ast}^\perp}) = s \ge 31$, and stack $Q_{b_{2, a}^\ast, 1}, \dots, Q_{b_{2, a}^\ast, n}$ vertically into $\mathcal{Q}^\ast_a \in \Mat_{n^2 \times n}(\F_q)$ for each $a$. Rewriting~\eqref{eq:adjoint-rowspan-eq} across $c' = 1, \dots, n$ as $\sum_{a=1}^{26} (\mathbf{H}_a(\mathbf{Q}_B, \boldsymbol{\xi}) - I_n \otimes W_a) \mathcal{Q}^\ast_a = \mathcal{R}_{W_B}(\mathbf{Q}_B) \in \Mat_{n^2 \times n}(\F_q)$, note that on $(V_{P, a^\ast}^\perp)^n \le \F_q^{n^2}$ the operator $\mathbf{H}_{a^\ast}(\mathbf{Q}_B, \boldsymbol{\xi})$ vanishes identically while $-(I_n \otimes W_{a^\ast})|_{(V_{P, a^\ast}^\perp)^n}$ has rank $s n \ge 31 n$. Hence $\rk(\mathbf{H}_{a^\ast}(\mathbf{Q}_B, \boldsymbol{\xi}) - I_n \otimes W_{a^\ast}) \ge 31 n$. Conditioned on $\mathbf{Q}_B$ and $\{\mathcal{Q}^\ast_a : a \neq a^\ast\}$, the $n$ columns of $\mathcal{Q}^\ast_{a^\ast} \sim \Unif(\Mat_{n^2 \times n}(\F_q))$ are i.i.d.\ uniform in $\F_q^{n^2}$, so $(\mathbf{H}_{a^\ast} - I_n \otimes W_{a^\ast}) \mathcal{Q}^\ast_{a^\ast} = \mathrm{const}$ holds with probability at most $(q^{-31 n})^n = q^{-31 n^2}$. Union-bounding over all $(X, Y)$ ($q^{1261 n}$), all $\boldsymbol{\xi} \in (\F_q^{n^2})^2$ ($q^{2 n^2}$), and all $W \in \Mat_n(\F_q)^{28}$ ($q^{28 n^2}$) gives conditional probability at most $q^{30 n^2 + 1261 n - 31 n^2} \le q^{-0.95 n^2}$.

  \item \emph{Subcase $s \le 30$:} Here $\rk(W_a|_{V_{P, a}^\perp}) \le 30$ for every $a \in \{1, \dots, 26\}$. Because $\codim(V_{P, a}^\perp) \le 8$, the number of matrices $W_a \in \Mat_n(\F_q)$ with $\rk(W_a|_{V_{P, a}^\perp}) \le 30$ is at most $q^{8 n} \cdot 124 q^{60 n} = 124 q^{68 n}$, so all $26$ matrices $(W_1, \dots, W_{26})$ together have at most $(124 q^{68 n})^{26} \le q^{1800 n}$ choices. Fix $(X, Y, \boldsymbol{\xi}, W_1, \dots, W_{26}, W_{B, 1}, W_{B, 2})$, and set $J_0 := \{1, \dots, n\} \setminus I_0$. Because $I_0 \cap J_0 = \emptyset$, the $26 |J_0|$ matrices $\{Q_{b_{2, a}^\ast, c'} : 1 \le a \le 26,\, c' \in J_0\}$ are completely disjoint from the $26 r_1$ matrices $\{Q_{b_{2, a}^\ast, c} : 1 \le a \le 26,\, c \in I_0\}$. Condition on $\{Q_{b_{2, a}^\ast, c} : c \in J_0\}$ and look at~\eqref{eq:adjoint-rowspan-eq} restricted to the $|J_0|$ block-rows $c' \in J_0$: this is an affine linear equation
  \[
    \mathbf{H}_{J_0 \times ([26] \times I_0)}(\mathbf{Q}_B, \boldsymbol{\xi}) \cdot \mathcal{Q}^\ast_{I_0} = \mathrm{const}
    \qquad \text{in } \Mat_{n |J_0| \times n}(\F_q)
  \]
  for the $26 r_1 n \times n$ uniform random matrix $\mathcal{Q}^\ast_{I_0}$ stacking $\{Q_{b_{2, a}^\ast, c} : 1 \le a \le 26,\, c \in I_0\}$. Applying~\eqref{eq:CYX-rank1}, right-multiplying the $(a_t, c)$-column block ($1 \le t \le 25$, $c \in I_0$) of $\mathbf{H}_{J_0 \times ([26] \times I_0)}(\mathbf{Q}_B, \boldsymbol{\xi})$ by the vector $v_{a_t} \in \F_q^n$ of Lemma~\ref{lem:multi-band-gabidulin} produces $\mathbf{M}(X, Y, I_0, U_0) (I_{25} \otimes g_0)$. Since $g_0 \in \GL_{r_1}(\F_q)$ and $\neg \mathcal{B}_{\mathrm{right}}(\mathbf{Q}_B)$ holds, this right-multiplied matrix has rank $25 r_1 = 25 \lfloor 0.20 n \rfloor \ge 4.98\, n$, whence $\rk(\mathbf{H}_{J_0 \times ([26] \times I_0)}(\mathbf{Q}_B, \boldsymbol{\xi})) \ge 4.98\, n$. Across the $n$ independent columns of $\mathcal{Q}^\ast_{I_0}$, this affine system holds with probability at most $q^{-4.98 n^2}$. Union-bounding over $(X, Y)$ ($q^{1261 n}$), $\boldsymbol{\xi} \in (\F_q^{n^2})^2$ ($q^{2 n^2}$), $(W_1, \dots, W_{26})$ with $s \le 30$ ($q^{1800 n}$), and $(W_{B, 1}, W_{B, 2}) \in \Mat_n(\F_q)^2$ ($q^{2 n^2}$) gives conditional probability at most
  \[
    q^{2 n^2 + 2 n^2 + 3061 n - 4.98 n^2} \le q^{-0.95\, n^2}.
  \]
\end{itemize}
Combining $\Pr[\rk(Q_J) < 28 n] \le 2 q^{28 n - n^2}$, \eqref{eq:Bright-bound}, and both subcases above gives $\Pr[\mathcal{B}(Q_J)] \le 2 q^{-0.40 n^2}$ for each group $J_g$. Across all $G \ge 0.02 n \ge 3$ independent groups (with decoupling factor~$4$), the first term of~\eqref{eq:fixed-J-union} satisfies
\begin{equation}
  \label{eq:first-term-final}
  \Pr\!\bigl[\forall g \in \{1, \dots, G\},\; \mathcal{B}(Q_{J_g})\bigr]
  \le 4 \cdot \bigl(2 q^{-0.40 n^2}\bigr)^G
  \le q^{-1.15\, n^2}.
\end{equation}

\textbf{Step 4: Orthogonal-projection martingale on $U = \mathbf{\Xi} Z$.}
Fix $g \in \{1, \dots, G\}$, put $J = J_g$, and condition on any $Q_J$ satisfying $\neg \mathcal{B}(Q_J)$, so $\rk(Q_J) = 28 n$ and $\rk(\Theta_{P, X, Y}) \ge 1.10\, n^2$ for every $(X, Y) \in (\mathcal{V} \setminus \{0\}) \times (\mathcal{Y}_0 \setminus \{0\})$. Partition the $r_W = \lfloor 0.35 n \rfloor$ independent $n$-column blocks of $Z \sim \Unif(\Mat_{m_\perp \times n r_W}(\F_q))$ into $m := \lfloor r_W / 7 \rfloor \ge 0.049 n$ disjoint steps. Step $j \in \{1, \dots, m\}$ consumes $7$ fresh $n$-column blocks: one left block $Z_j^{(1)} \in \Mat_{m_\perp \times n}(\F_q)$ (at column-block index $b_1^{(j)}$) and six right blocks $Z_{j, u, \tau}^{(2)} \in \Mat_{m_\perp \times n}(\F_q)$ ($u \in \{1, 2\}$ indexing $b_{2, u} \in J^{\mathrm{right}}$, $\tau \in \{1, 2, 3\}$ giving $3$ dedicated independent right blocks per $b_{2, u}$), at column-block indices $b_{1, u, \tau}^{(j)}$.

We construct inductively an nested sequence of subspaces $\{0\} = V_0^{\mathrm{nd}} \subseteq V_1^{\mathrm{nd}} \subseteq \cdots \subseteq V_m^{\mathrm{nd}} \subseteq L_{Q, \mathbf{\Xi} Z}(\mathcal{X}_J) \subseteq \mathcal{W}$ such that $\Omega_P|_{V_j^{\mathrm{nd}}}$ is \emph{nondegenerate} for every $j$, with $R_j := \dim V_j^{\mathrm{nd}} = \rk(\Omega_P|_{V_j^{\mathrm{nd}}}) \le \rk(B_P|_{\mathcal{X}_J})$. Let us record explicitly why nondegeneracy and reflexivity of $\Omega_P$ guarantee the inductive step in every characteristic (including characteristic~$2$):
\begin{itemize}
  \item Because $\Omega_P$ is reflexive on $\mathcal{W}$ and $\Omega_P|_{V_{j-1}^{\mathrm{nd}}}$ is nondegenerate, the map $w \mapsto \Omega_P(\,\cdot\,, w)|_{V_{j-1}^{\mathrm{nd}}} \in (V_{j-1}^{\mathrm{nd}})^\ast$ is surjective with kernel $(V_{j-1}^{\mathrm{nd}})^\perp$ satisfying $V_{j-1}^{\mathrm{nd}} \cap (V_{j-1}^{\mathrm{nd}})^\perp = \{0\}$, so $\mathcal{W} = V_{j-1}^{\mathrm{nd}} \oplus (V_{j-1}^{\mathrm{nd}})^\perp$. Let $\Pi_{j-1}\colon \mathcal{W} \to (V_{j-1}^{\mathrm{nd}})^\perp$ be the projection along $V_{j-1}^{\mathrm{nd}}$.
  \item At step $j$, let $\mathcal{A}_j := \{\Pi_{j-1} L(S_{b_1^{(j)}}(X)) : X \in \mathcal{V}\} \le (V_{j-1}^{\mathrm{nd}})^\perp$ ($\dim \mathcal{V} = 60 n$) and $\mathcal{C}_j := \Span\{\Pi_{j-1} L(e((b_{1, u, \tau}^{(j)}, b_{2, u}), Y)) : u \in \{1, 2\},\, \tau \in \{1, 2, 3\},\, Y \in \mathcal{Y}_0\} \le (V_{j-1}^{\mathrm{nd}})^\perp$, and let $\mathcal{M}_j$ be the cross-Gram matrix of $\Omega_P$ between $\mathcal{A}_j$ and $\mathcal{C}_j$, of rank $\rho_j := \rk(\mathcal{M}_j)$. Because $\mathcal{M}_j$ is a submatrix of the Gram matrix of $\Omega_P|_{\mathcal{A}_j + \mathcal{C}_j}$, we have $\rk(\Omega_P|_{\mathcal{A}_j + \mathcal{C}_j}) \ge \rho_j$. Choosing any linear complement $S_j^{\mathrm{nd}}$ of $\rad(\Omega_P|_{\mathcal{A}_j + \mathcal{C}_j})$ inside $\mathcal{A}_j + \mathcal{C}_j$ gives a subspace $S_j^{\mathrm{nd}} \le (V_{j-1}^{\mathrm{nd}})^\perp$ on which $\Omega_P$ is nondegenerate of dimension $\dim S_j^{\mathrm{nd}} \ge \rho_j$; setting $V_j^{\mathrm{nd}} := V_{j-1}^{\mathrm{nd}} \oplus S_j^{\mathrm{nd}}$ (which lies inside $V_{j-1}^{\mathrm{nd}} + L(\mathcal{X}_{J, \le j}) \subseteq L(\mathcal{X}_{J, \le j})$ since $\Pi_{j-1} v - v \in V_{j-1}^{\mathrm{nd}}$) yields an $\Omega_P$-orthogonal direct sum of two nondegenerate subspaces, hence $\Omega_P|_{V_j^{\mathrm{nd}}}$ is nondegenerate of dimension $R_j \ge R_{j-1} + \rho_j$.
\end{itemize}

Fix $j \in \{1, \dots, m\}$ and condition on steps $1, \dots, j - 1$ with $R_{j-1} < 1.06\, n^2$. We bound $\Pr[\rho_j < 45 n \mid \mathcal{F}_{j-1}]$. Reveal $Z_j^{(1)} \sim \Unif(\Mat_{m_\perp \times n}(\F_q))$ first. For each $X \in \mathcal{V} \setminus \{0\}$, put $w(X) := \Pi_{j-1} L(S_{b_1^{(j)}}(X)) = w^{\mathrm{raw}}(Z_j^{(1)}; X) - v_\parallel(Z_j^{(1)}; X)$, where $v_\parallel(Z_j^{(1)}; X) \in V_{j-1}^{\mathrm{nd}}$ depends linearly on $Z_j^{(1)}$. By~\eqref{eq:D-pairing-id} and $\Omega_P(w(X), \Pi_{j-1} v) = \Omega_P(w(X), v)$, for each $u \in \{1, 2\}$ the bilinear pairing between $X$ and $(Y, Z^{(2)}) \in \mathcal{Y}_0 \times \Mat_{m_\perp \times n}(\F_q)$ at $b_{2, u}$ is $\widetilde{\Lambda}_{X, u}(Y, Z^{(2)}) := \Tr_{V_1}(D^{(b_{2, u})}(w(X); Y) \mathbf{\Xi} Z^{(2)})$.
\begin{itemize}
  \item \emph{Case A (generic $Z_j^{(1)}$):} For every $X \in \mathcal{V} \setminus \{0\}$, there exists $u_X \in \{1, 2\}$ such that the linear map $Z^{(2)} \mapsto \widetilde{\Lambda}_{X, u_X}(\,\cdot\,, Z^{(2)}) \in \mathcal{Y}_0^\ast$ has rank at least $600 n$. Conditioned on any such $Z_j^{(1)}$, if $\rho_j < 45 n$, then since $\dim \mathcal{V} = 60 n > 45 n$, the left kernel of $\mathcal{M}_j$ on $\mathcal{V}$ is nontrivial: there exists $X \in \mathcal{V} \setminus \{0\}$ such that $\widetilde{\Lambda}_{X, u}(\,\cdot\,, Z_{j, u, \tau}^{(2)}) = 0$ for all $u \in \{1, 2\}$ and $\tau \in \{1, 2, 3\}$. For each fixed $X \in \mathcal{V} \setminus \{0\}$, its $3$ independent dedicated blocks $Z_{j, u_X, 1}^{(2)}, Z_{j, u_X, 2}^{(2)}, Z_{j, u_X, 3}^{(2)}$ vanish simultaneously with probability at most $(q^{-600 n})^3 = q^{-1800 n}$. Union-bounding over $|\mathcal{V} \setminus \{0\}| < q^{60 n}$ gives conditional probability at most $q^{60 n - 1800 n} = q^{-1740 n}$.

  \item \emph{Case B (degenerate $Z_j^{(1)}$):} There exists $X \in \mathcal{V} \setminus \{0\}$ such that for \emph{both} $u \in \{1, 2\}$, the map $Z^{(2)} \mapsto \widetilde{\Lambda}_{X, u}(\,\cdot\,, Z^{(2)}) \in \mathcal{Y}_0^\ast$ has rank strictly less than $600 n$. Then its transpose $Y \mapsto D^{(b_{2, u})}(w(X); Y) \mathbf{\Xi}$ on $\mathcal{Y}_0$ has kernel of codimension $< 600 n$ for $u = 1$ and $u = 2$; since $\dim \mathcal{Y}_0 = 1201 n > 2 \cdot 600 n$, the intersection of the two kernels is nontrivial, yielding $Y \in \mathcal{Y}_0 \setminus \{0\}$ such that $D^{(b_{2, u})}(w(X); Y) \mathbf{\Xi} = 0$ for both $u = 1, 2$. Left-multiplying by $\eta_{P, X, Y}^\T$ and recalling $w(X) = w^{\mathrm{raw}}(Z_j^{(1)}; X) - v_\parallel(Z_j^{(1)}; X)$ gives
  \[
    \Theta_{P, X, Y}\bigl(Z_j^{(1)}\bigr)
    = \Bigl(\eta_{P, X, Y}^\T D^{(b_{2, u})}\bigl(v_\parallel(Z_j^{(1)}; X); Y\bigr)\, \mathbf{\Xi}\Bigr)_{u \in \{1, 2\}}.
  \]
  Because $v_\parallel(Z_j^{(1)}; X)$ ranges inside the fixed subspace $V_{j-1}^{\mathrm{nd}}$ of dimension $R_{j-1} < 1.06\, n^2$, the right-hand side as $Z_j^{(1)}$ varies has rank at most $R_{j-1} < 1.06\, n^2$, whereas $\rk(\Theta_{P, X, Y}) \ge 1.10\, n^2$ by $\neg \mathcal{B}(Q_J)$. Thus their difference has rank at least $1.10\, n^2 - 1.06\, n^2 = 0.04\, n^2$, and vanishes on $Z_j^{(1)} \sim \Unif(\Mat_{m_\perp \times n}(\F_q))$ with probability at most $q^{-0.04 n^2}$. Union-bounding over $|\mathcal{V}| \cdot |\mathcal{Y}_0| = q^{1261 n}$ pairs $(X, Y)$ bounds the probability of Case~B by $q^{1261 n - 0.04 n^2} \le q^{-1740 n}$ (for $n \ge n_0 = 2 \times 10^5$).
\end{itemize}
Combining Cases~A and~B, $\Pr[\rho_j < 45 n \mid \mathcal{F}_{j-1},\, R_{j-1} < 1.06 n^2] \le 2 q^{-1740 n}$. Since $\lceil m / 2 \rceil \ge 0.0245 n$ steps with $\rho_j \ge 45 n$ already produce $R_m \ge 45 n \cdot 0.0245 n = 1.1025\, n^2 > 1.06\, n^2$, the event $R_m < 1.06\, n^2$ forces at least $\lfloor m / 2 \rfloor \ge 0.024 n$ steps $j$ to fail while $R_{j-1} < 1.06\, n^2$. Union-bounding over all $\binom{m}{\lfloor m/2 \rfloor} \le 2^m$ subsets of failing steps gives
\[
  \Pr_Z\!\bigl[\rk(B_P|_{\mathcal{X}_J}) < 1.06\, n^2 \;\bigm|\; Q_J \text{ with } \neg \mathcal{B}(Q_J)\bigr]
  \le 2^m \bigl(2 q^{-1740 n}\bigr)^{0.024 n}
  \le q^{-40\, n^2}.
\]
Substituting this bound (with decoupling factor $16$) and~\eqref{eq:first-term-final} into~\eqref{eq:fixed-J-union} gives $\Pr[\rk(B_P(F_1)) < 1.06 n^2] \le q^{-1.15 n^2} + 16 G q^{-40 n^2} \le q^{-0.85 n^2}$ for all $n \ge n_0$ and all $q \ge 2$.
\end{proof}

\subsection{Parseval Uniformity and Exact Three-Bipartition Asymptotic Independence}
\label{ssec:parseval-three-bip}

\begin{corollary}[Exponential Total-Variation Uniformity of $E_i$ on the Invertible Branch]
\label{cor:tv-uniformity}
Let $n \ge n_0$ and $q \ge 2$. Conditioned on $F_1(\mathcal{T}) \in \GL_{n^2}(\F_q)$, let $\mu_{\Unif}$ denote the uniform distribution on $\Mat_n(\F_q)$ if $p \neq 2$, and the uniform distribution on $\mathcal{H}_{n \bmod 2} = \{M \in \Mat_n(\F_q) : \Tr(M) = n \cdot 1_{\F_q}\}$ if $p = 2$. Then for every $i \in \{1, 2, 3, 4\}$,
\[
  \dTV\!\bigl(\mathrm{Law}(E_i(\mathcal{T}) \mid F_1(\mathcal{T}) \in \GL_{n^2}(\F_q)),\; \mu_{\Unif}\bigr) \le q^{-0.03\, n^2}.
\]
\end{corollary}

\begin{proof}
By symmetry it suffices to treat $i = 1$. Let $\Omega$ be $\Mat_n(\F_q)$ ($|\Omega| = q^{n^2}$) if $p \neq 2$, and $\mathcal{H}_{n \bmod 2}$ ($|\Omega| = q^{n^2 - 1}$) if $p = 2$ (where $E_1(F_1) \in \Omega$ deterministically by~\eqref{eq:char2-trace-id}). Fix a nontrivial additive character $\psi\colon \F_q \to \C^\times$. The nontrivial characters of the finite abelian group $\Mat_n(\F_q)$ (respectively, the nontrivial characters of $\Mat_n(\F_q) / \F_q I_n$, which restrict orthogonally to $\mathcal{H}_{n \bmod 2}$ up to the constant phase $\psi(\Tr(P M_0))$) are indexed by valid Fourier labels $P$ (at most $q^{n^2} - 1$ labels). For every valid $P$, invariance of $F_1 \sim \Unif(\GL_{n^2}(\F_q))$ under $F_1 \mapsto A(X) F_1$, Lemma~\ref{lem:char-free-gauss}, and Theorem~\ref{thm:polar-rank-tail} yield
\begin{align*}
  \Bigl|\E_{F_1 \sim \Unif(\GL_{n^2}(\F_q))}\bigl[\psi(\Tr(P E_1(F_1)))\bigr]\Bigr|
  &= \Bigl|\E_{F_1}\, \E_{X \sim \Unif(\mathcal{X})}\bigl[\psi(\Tr(P E_1(A(X) F_1)))\bigr]\Bigr| \\
  &\le \E_{F_1}\!\bigl[q^{-\rk(B_P(F_1)) / 2}\bigr] \\
  &\le q^{-0.53\, n^2} + \Pr_{F_1}\!\bigl[\rk(B_P(F_1)) < 1.06\, n^2\bigr] \\
  &\le q^{-0.53\, n^2} + q^{-0.85\, n^2} \le 2\, q^{-0.53\, n^2}.
\end{align*}
By Cauchy--Schwarz and Parseval's identity on $\Omega$,
\begin{align*}
  \dTV\!\bigl(\mathrm{Law}(E_1),\, \mu_{\Unif}\bigr)
  &\le \frac{1}{2} \Biggl(\sum_{P \text{ valid}} \Bigl|\E_{F_1}\bigl[\psi(\Tr(P E_1(F_1)))\bigr]\Bigr|^2\Biggr)^{1/2} \\
  &\le \frac{1}{2}\sqrt{q^{n^2} \cdot 4\, q^{-1.06\, n^2}} = q^{-0.03\, n^2}. \qedhere
\end{align*}
\end{proof}

We now give a complete proof that the three balanced flattenings $F_1, F_2, F_3$ of a uniform random $4$-tensor are asymptotically independent, leaving an irreducible $(1 - \varphi(q))^3$ all-singular locus that necessitates our singular-branch algorithms in Sections~\ref{sec:corank1}--\ref{sec:higher-coranks}.

\begin{lemma}[Triple-Bipartition Linear Syzygy Bound]
\label{lem:triple-syzygy}
Let $V_1, V_2, V_3, V_4 \cong \F_q^n$, and let $W_1 \le V_3^\ast \otimes V_4^\ast$, $W_2 \le V_2^\ast \otimes V_4^\ast$, and $W_3 \le V_2^\ast \otimes V_3^\ast$ be linear subspaces of dimensions $d_1, d_2, d_3 \ge 1$. Consider the homogeneous linear system on $\mathcal{T} \in V_1 \otimes V_2 \otimes V_3 \otimes V_4$ given by
\begin{equation}
  \label{eq:triple-ker-sys}
  F_1(\mathcal{T})|_{W_1} = 0, \qquad
  F_2(\mathcal{T})|_{W_2} = 0, \qquad
  F_3(\mathcal{T})|_{W_3} = 0,
\end{equation}
consisting of $n^2(d_1 + d_2 + d_3)$ scalar equations, and let
\[
  \mathcal{K} := \Bigl\{(w_1, w_2, w_3) \in \bigoplus_{j=1}^3 \bigl(V_1^\ast \otimes V_{j+1}^\ast \otimes W_j\bigr) : w_1 + w_2 + w_3 = 0\Bigr\}
\]
(where the sum takes place in $V_1^\ast \otimes V_2^\ast \otimes V_3^\ast \otimes V_4^\ast$ under natural tensor-factor reordering) denote its space of linear syzygies, so that~\eqref{eq:triple-ker-sys} holds with probability $q^{-n^2(d_1 + d_2 + d_3) + \dim \mathcal{K}}$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Unconditional upper bound:} $\dim \mathcal{K} \le (d_1 d_2 + d_1 d_3 + d_2 d_3)\, n$.
  \item \textbf{Exact vanishing on high-rank subspaces:} Viewing $W_1, W_2, W_3 \le \Mat_n(\F_q)$ as spaces of $n \times n$ matrices, if every nonzero matrix in $W_1$ has rank $> d_2 + d_3$, every nonzero matrix in $W_2$ has rank $> d_1 + d_3$, and every nonzero matrix in $W_3$ has rank $> d_1 + d_2$, then $\mathcal{K} = \{0\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $V_1^\ast$ appears uncoupled as the first factor in all three summands, decomposing along a basis of $V_1^\ast$ splits $\mathcal{K} \cong \mathcal{K}_0^{\oplus n}$, where
\[
  \mathcal{K}_0 := \Bigl\{(u_1, u_2, u_3) \in (V_2^\ast \otimes W_1) \oplus (V_3^\ast \otimes W_2) \oplus (V_4^\ast \otimes W_3) : u_1 + u_2 + u_3 = 0\Bigr\}.
\]
Choose bases $\{A_1, \dots, A_{d_1}\}$ of $W_1$, $\{B_1, \dots, B_{d_2}\}$ of $W_2$, and $\{C_1, \dots, C_{d_3}\}$ of $W_3$. Any $(u_1, u_2, u_3) \in \mathcal{K}_0$ writes uniquely as $u_1 = \sum_{r=1}^{d_1} x_r \otimes A_r$ ($x_r \in V_2^\ast$), $u_2 = \sum_{s=1}^{d_2} y_s \otimes B_s$ ($y_s \in V_3^\ast$), and $u_3 = \sum_{t=1}^{d_3} z_t \otimes C_t$ ($z_t \in V_4^\ast$), satisfying
\begin{equation}
  \label{eq:syzygy-tensor-id}
  \sum_{r=1}^{d_1} x_r \otimes A_r + \sum_{s=1}^{d_2} \tau_{23}(y_s \otimes B_s) + \sum_{t=1}^{d_3} \tau_{234}(z_t \otimes C_t) = 0 \qquad \text{in } V_2^\ast \otimes V_3^\ast \otimes V_4^\ast,
\end{equation}
where $\tau_{23}$ and $\tau_{234}$ place the vector factor into mode~$V_3^\ast$ and mode~$V_4^\ast$, respectively.

For~(i), replace $\{A_1, \dots, A_{d_1}\}$ by a basis of $W_1$ in reduced row-echelon form on the $n^2$ matrix entries, and let $(p_1, q_1), \dots, (p_{d_1}, q_{d_1}) \in \{1, \dots, n\}^2$ be its $d_1$ pivot coordinates, so $(A_r)_{p_i, q_i} = \delta_{i, r}$ ($1 \le i, r \le d_1$). Likewise, replace $\{B_1, \dots, B_{d_2}\}$ by a reduced-echelon basis of $W_2$ with pivot coordinates $(a_1, b_1), \dots, (a_{d_2}, b_{d_2}) \in \{1, \dots, n\}^2$ satisfying $(B_s)_{a_j, b_j} = \delta_{j, s}$ ($1 \le j, s \le d_2$). Now evaluate~\eqref{eq:syzygy-tensor-id}:
\begin{enumerate}[label=(\arabic*)]
  \item Evaluating modes $(3, 4)$ at $(p_i, q_i)$ ($1 \le i \le d_1$) yields
  \[
    x_i = -\sum_{s=1}^{d_2} (y_s)_{p_i}\, (B_s)_{\bullet, q_i} - \sum_{t=1}^{d_3} (z_t)_{q_i}\, (C_t)_{\bullet, p_i} \in V_2^\ast,
  \]
  which determines all $x_1, \dots, x_{d_1} \in V_2^\ast$ linearly from the $d_1 d_2 + d_1 d_3$ scalars $\{(y_s)_{p_i}\}_{i, s}$ and $\{(z_t)_{q_i}\}_{i, t}$.
  \item Evaluating modes $(2, 4)$ at $(a_j, b_j)$ ($1 \le j \le d_2$) yields
  \[
    y_j = -\sum_{r=1}^{d_1} (x_r)_{a_j}\, (A_r)_{\bullet, b_j} - \sum_{t=1}^{d_3} (z_t)_{b_j}\, (C_t)_{a_j, \bullet} \in V_3^\ast,
  \]
  which determines all $y_1, \dots, y_{d_2} \in V_3^\ast$ linearly from $\{(x_r)_{a_j}\}$ (already determined in step~(1)) and the $d_2 d_3$ scalars $\{(z_t)_{b_j}\}_{j, t}$.
  \item Once $u_1$ and $u_2$ are determined, $\sum_{t=1}^{d_3} \tau_{234}(z_t \otimes C_t) = -u_1 - u_2$ uniquely determines $z_1, \dots, z_{d_3} \in V_4^\ast$ by linear independence of $C_1, \dots, C_{d_3}$.
\end{enumerate}
Hence the linear map $\mathcal{K}_0 \to \F_q^{d_1 d_2 + d_1 d_3 + d_2 d_3}$ sending $(u_1, u_2, u_3)$ to the triple of scalar arrays $(((y_s)_{p_i})_{i, s}$, $((z_t)_{q_i})_{i, t}$, $((z_t)_{b_j})_{j, t})$ is injective, so $\dim \mathcal{K} = n \dim \mathcal{K}_0 \le (d_1 d_2 + d_1 d_3 + d_2 d_3) n$, proving~(i).

For~(ii), suppose $(u_1, u_2, u_3) \in \mathcal{K}_0$ satisfies~\eqref{eq:syzygy-tensor-id}. If $u_1 \neq 0$, choose $\beta \in V_2$ so that $A := \sum_{r=1}^{d_1} \beta(x_r) A_r \in W_1 \setminus \{0\}$. Evaluating mode~$V_2^\ast$ of~\eqref{eq:syzygy-tensor-id} at $\beta$ writes
\[
  A = -\sum_{s=1}^{d_2} y_s \otimes (\beta \lrcorner B_s) - \sum_{t=1}^{d_3} (\beta \lrcorner C_t) \otimes z_t
\]
as a sum of at most $d_2 + d_3$ rank-$1$ matrices in $V_3^\ast \otimes V_4^\ast \cong \Mat_n(\F_q)$, contradicting $\rk(A) > d_2 + d_3$. Thus $u_1 = 0$; symmetrically $u_2 = 0$ and $u_3 = 0$, proving $\mathcal{K} = \{0\}$.
\end{proof}

\begin{theorem}[Exact Three-Bipartition Asymptotic Independence]
\label{thm:three-bipartitions}
For every prime power $q \ge 2$ and all $n \ge 4$, a uniform random $4$-tensor $\mathcal{T} \sim \Unif((\F_q^n)^{\otimes 4})$ satisfies
\[
  \Pr_{\mathcal{T}}\!\bigl[\det F_1(\mathcal{T}) = \det F_2(\mathcal{T}) = \det F_3(\mathcal{T}) = 0\bigr]
  = (1 - \varphi(q))^3 + O\!\bigl(q^{-n / 200}\bigr),
\]
where the implied constant is absolute (independent of $q$ and $n$).
\end{theorem}

\begin{proof}
We first treat $4 \le n < 256$: applying the $m = 1$ calculation below shows that $|\Pr[\forall i,\, \det F_i = 0] - (1 - \varphi_{n^2}(q))^3|$ is bounded by the truncation error $O(q^{-2})$ plus the bad-triple fraction in $\Gr(1, n^2)^3$ (where some $1$-dimensional $W_i$ is spanned by a matrix of rank at most~$2$, occurring with probability at most $6 q^{4 n - 4 - n^2} \le 6 q^{-4}$ for all $n \ge 4$), which is $O(q^{-2}) = O(q^{-n / 200})$ uniformly for all $q \ge 2$ since $n / 200 < 2$. Assume henceforth that $n \ge 256$, and set $m := \lfloor \frac{1}{8}\sqrt{n} \rfloor \ge 2$.

For any matrix $M \in \Mat_N(\F_q)$ ($N = n^2$) of corank $c = \dim \ker(M) \ge 0$, define the truncated $q$-M\"obius sum
\[
  S_m(M) := \sum_{d = 1}^{m} (-1)^{d - 1} q^{\binom{d}{2}} \sum_{W \in \Gr(d, N)} \1\bigl[M|_W = 0\bigr]
  = \sum_{d = 1}^{m} (-1)^{d - 1} q^{\binom{d}{2}} \genfrac{[}{]}{0pt}{}{c}{d}_q.
\]
Using the $q$-Pascal identity $\genfrac{[}{]}{0pt}{}{c}{d}_q = q^d \genfrac{[}{]}{0pt}{}{c - 1}{d}_q + \genfrac{[}{]}{0pt}{}{c - 1}{d - 1}_q$ for $c \ge 1$, the summand telescopes as $(-1)^{d - 1} q^{\binom{d}{2}} \genfrac{[}{]}{0pt}{}{c}{d}_q = (-1)^{d - 1} q^{\binom{d + 1}{2}} \genfrac{[}{]}{0pt}{}{c - 1}{d}_q - (-1)^{d - 2} q^{\binom{d}{2}} \genfrac{[}{]}{0pt}{}{c - 1}{d - 1}_q$, yielding
\begin{equation}
  \label{eq:q-mobius-telescope}
  \1[\det M = 0] = S_m(M) + R_m(M), \qquad
  R_m(M) := (-1)^m q^{\binom{m + 1}{2}} \genfrac{[}{]}{0pt}{}{c - 1}{m}_q \1[c \ge m + 1].
\end{equation}

First evaluate $\E[S_m(F_1) S_m(F_2) S_m(F_3)]$. Expanding the triple sum over $(W_1, W_2, W_3) \in \Gr(d_1, n^2) \times \Gr(d_2, n^2) \times \Gr(d_3, n^2)$ ($1 \le d_1, d_2, d_3 \le m$, so $D := d_1 + d_2 + d_3 \le 3 m$):
\begin{itemize}
  \item If every nonzero matrix in each $W_i$ has rank $> D$, Lemma~\ref{lem:triple-syzygy}(ii) gives $\mathcal{K} = \{0\}$ and $\Pr[F_1|_{W_1} = F_2|_{W_2} = F_3|_{W_3} = 0] = q^{-n^2(d_1 + d_2 + d_3)}$.
  \item Otherwise, some $W_i$ contains a nonzero $n \times n$ matrix of rank $r \in \{1, \dots, D\}$. There are at most $\sum_{r=1}^D q^{2 r n - r^2} \le 2 q^{2 D n}$ such matrices, each contained in $|\Gr(d_i - 1, n^2 - 1)| \le 4 q^{d_i(n^2 - d_i) - (n^2 - 2 d_i + 1)}$ subspaces in $\Gr(d_i, n^2)$, so the fraction of ``bad'' triples $(W_1, W_2, W_3)$ is at most $24 q^{2 D n + 2 m - n^2}$. On every bad triple, Lemma~\ref{lem:triple-syzygy}(i) bounds $\Pr[\forall i,\, F_i|_{W_i} = 0] \le q^{-n^2 D + (d_1 d_2 + d_1 d_3 + d_2 d_3) n} \le q^{-n^2 D + 3 m^2 n}$. Since $3 m^2 n \le \frac{3}{64} n^2$ and $\sum_i \binom{d_i}{2} + 2 D n + 2 m \le \frac{1}{8} n^2$, replacing bad-triple probabilities by $q^{-n^2 D}$ changes $\E[S_m(F_1) S_m(F_2) S_m(F_3)]$ by at most $O(m^3 q^{\frac{11}{64} n^2 - n^2}) = O(q^{-n^2 / 2})$.
\end{itemize}
With $q^{-n^2 D}$ everywhere, the triple sum factors into $\prod_{i=1}^3 \E[S_m(F_i)]$. Since $\E[|R_m(F_i)|] \le \sum_{c \ge m + 1} 2 q^{\binom{m+1}{2} + m(c - 1 - m) - c^2} \le 4 q^{-\binom{m+1}{2}} \le 4 q^{-n / 150}$ and $1 - \varphi_{n^2}(q) = 1 - \varphi(q) + O(q^{-n^2})$, we obtain $\E[S_m(F_1) S_m(F_2) S_m(F_3)] = (1 - \varphi(q))^3 + O(q^{-n / 150})$.

It remains to bound $\bigl|\Pr[\forall i,\, \det F_i = 0] - \E[S_m(F_1) S_m(F_2) S_m(F_3)]\bigr|$. Writing $\1[\det F_i = 0] = \1[1 \le c_i \le m] + \1[c_i > m]$ ($c_i := \corank(F_i)$), note that $S_m(F_i) = \1[1 \le c_i \le m] - R_m(F_i)$. Expanding the difference gives linear, quadratic, and cubic terms in $(R_m(F_1), R_m(F_2), R_m(F_3))$ plus $\Pr[\exists i,\, c_i > m] \le 6 q^{-(m+1)^2} \le 6 q^{-n / 64}$. For every term involving $\prod_{i \in A} |R_m(F_i)|$ ($\emptyset \neq A \subseteq \{1, 2, 3\}$), partition the event $\{\forall i \in A,\, c_i \ge m + 1\}$ according to $c_{\max} := \max_{i=1,2,3} c_i \ge m + 1$:
\begin{itemize}
  \item \emph{Regime $c_{\max} \ge 3 m + 1$:} By symmetry assume $c_1 = c_{\max}$. Since $|R_m(F_i)| \le q^{\binom{m+1}{2} + m(c_i - m)} \le q^{\binom{m+1}{2} + m(c_1 - m)}$ and $\Pr[c_1 = c] \le 2 q^{-c^2}$, summing over $c \ge 3 m + 1$ gives $\sum_{c \ge 3 m + 1} 2 q^{3\binom{m+1}{2} + 3 m(c - m) - c^2} \le 4 q^{-\frac{3}{2} m^2} \le 4 q^{-n / 64}$.
  \item \emph{Regime $m + 1 \le c_{\max} \le 3 m$:} Sum over all triples $(c_1, c_2, c_3) \in \{0, \dots, 3 m\}^3$ with $c_i \ge m + 1$ for $i \in A$. Bounding $\1[\corank(F_i) = c_i] \le \sum_{W_i \in \Gr(c_i, n^2)} \1[F_i|_{W_i} = 0]$ (with $\Gr(0, n^2) = \{\{0\}\}$): on good triples $(W_1, W_2, W_3)$ ($\mathcal{K} = \{0\}$), the probability factors as $\prod_{i=1}^3 |\Gr(c_i, n^2)| q^{-c_i n^2} \le 64 q^{-(c_1^2 + c_2^2 + c_3^2)}$, and multiplying by $\prod_{i \in A} q^{\binom{m+1}{2} + m(c_i - m)}$ leaves $\le 64 \prod_{i \in A} q^{-\binom{m+1}{2}} \le 64 q^{-n / 150}$; on bad triples (some $W_i$ contains a nonzero matrix of rank $\le 9 m$), the Grassmannian fraction $\le 24 q^{18 m n + 6 m - n^2}$, syzygy loss $\le q^{27 m^2 n} \le q^{\frac{27}{64} n^2}$, and $|R_m|$ weight $\le q^{9 m^2}$ multiply to $O(q^{-\frac{37}{64} n^2 + O(n^{3/2})}) = O(q^{-n^2 / 2})$.
\end{itemize}
Summing over the $(3 m + 1)^3 = O(n^{3/2})$ tuples $(c_1, c_2, c_3)$ yields $O(n^{3/2} q^{-n / 150}) = O(q^{-n / 200})$.
\end{proof}

\section{The Corank-One Branch: Dual Contraction \texorpdfstring{$\Psi$}{Psi}, Canonical Lifting Maps \texorpdfstring{$\sigma_i$}{sigma\_i}, and Equivariant Fitting Splitting}
\label{sec:corank1}

When $q$ is bounded (for example, $q = 2$), the singular locus $\det F_1(\mathcal{T}) = 0$ has constant density $1 - \varphi_{n^2}(q)$, and its largest stratum is $\mathcal{S}_1 := \{\mathcal{T} \in (\F_q^n)^{\otimes 4} : \corank(F_1(\mathcal{T})) = 1\}$, which has density $\frac{\varphi_{n^2}(q) q^{-1}}{(1 - q^{-1})^2}(1 + O(q^{-n^2})) \approx 0.5776$ at $q = 2$. On $\mathcal{S}_1$, the left kernel $\ker(F_1^\T) = \Span(\ell)$ and right kernel $\ker(F_1) = \Span(r)$ are $1$-dimensional, spanned up to scalars in $\F_q^\times$ by nonzero matrices $L \in \Hom(V_2, V_1^\ast) \cong \Mat_n(\F_q)$ ($L_{a, b} := \ell_{(a, b)}$) and $R \in \Hom(V_4, V_3^\ast) \cong \Mat_n(\F_q)$ ($R_{c, d} := r_{(c, d)}$).

Under $(A_1, A_2, A_3, A_4) \in \GL_n(\F_q)^4$, the transformation $F_1' = (A_1 \otimes A_2) F_1 (A_3 \otimes A_4)^\T$ forces
\begin{equation}
  \label{eq:LR-transform}
  L' = \lambda_L\, A_1^{-\T} L A_2^{-1}, \qquad
  R' = \lambda_R\, A_3^{-\T} R A_4^{-1}
\end{equation}
for unique nonzero scalars $\lambda_L, \lambda_R \in \F_q^\times$. In particular, $c_L := \corank(L)$ and $c_R := \corank(R)$ are $\GL_n(\F_q)^4$-invariants, and the four subspaces
\begin{equation}
  \label{eq:Ui-subspaces}
  \begin{aligned}
    U_1 &:= \ker(L^\T) \le V_1, & U_2 &:= \ker(L) \le V_2 & (\dim U_1 = \dim U_2 = c_L),\\
    U_3 &:= \ker(R^\T) \le V_3, & U_4 &:= \ker(R) \le V_4 & (\dim U_3 = \dim U_4 = c_R)
  \end{aligned}
\end{equation}
satisfy $U'_i = A_i(U_i)$ for $i = 1, 2, 3, 4$.

Two simultaneous difficulties arise on $\mathcal{S}_1$ over small fields $\F_q$: first, $L$ and $R$ are singular ($c_L > 0$ or $c_R > 0$) with constant conditional probability $1 - \varphi_n(q)^2$ ($\approx 0.9166$ at $q = 2$), so passing to the quotients $\bar{V}_i := V_i / U_i$ leaves large unipotent shear blocks $\Hom(\bar{V}_i, U_i)$ in the parabolic stabilizer of $U_i \le V_i$; second, the induced quotient endomorphisms $\bar{E}_i \in \End(\bar{V}_i)$ are \emph{themselves} singular ($m_0(\bar{E}_i) > 0$) with constant probability $1 - \varphi(q)$. We resolve both difficulties deterministically without higher-power heuristics by constructing a canonical dual contraction tensor $\Psi$ and lifting maps $\sigma_i\colon \bar{V}_i \to V_i$ whose Fitting decomposition produces a canonical $\GL_n(\F_q)^4$-equivariant direct-sum splitting $V_i = \widetilde{V}_{i,\mathrm{inv}} \oplus N_i$ valid for \emph{arbitrary} (possibly singular) $\bar{E}_i$.

\subsection{Dual Contraction \texorpdfstring{$\Psi$}{Psi}, Canonical Lifting Maps \texorpdfstring{$\sigma_i$}{sigma\_i}, and General Fitting Splitting}
\label{ssec:canonical-lifting}

Set $m_L := n - c_L$ and $m_R := n - c_R$, let $\pi_i\colon V_i \twoheadrightarrow \bar{V}_i := V_i / U_i$ ($i = 1, 2, 3, 4$) denote the canonical quotient projections ($\dim \bar{V}_1 = \dim \bar{V}_2 = m_L$, $\dim \bar{V}_3 = \dim \bar{V}_4 = m_R$), and let $\bar{\mathcal{T}} := (\pi_1 \otimes \pi_2 \otimes \pi_3 \otimes \pi_4)(\mathcal{T}) \in \bar{V}_1 \otimes \bar{V}_2 \otimes \bar{V}_3 \otimes \bar{V}_4$. Because $U_2 = \ker(L)$ and $U_1 = \ker(L^\T) = \im(L)^\perp$, $L$ descends to a linear isomorphism $\bar{L}\colon \bar{V}_2 \xrightarrow{\;\sim\;} \bar{V}_1^\ast$ (represented in bases of $\bar{V}_1, \bar{V}_2$ by an invertible $m_L \times m_L$ matrix $(\bar{L}_{\bar{a}, \bar{b}})$), and $R$ descends to a linear isomorphism $\bar{R}\colon \bar{V}_4 \xrightarrow{\;\sim\;} \bar{V}_3^\ast$ (an invertible $m_R \times m_R$ matrix $(\bar{R}_{\bar{c}, \bar{d}})$).

Contracting $\bar{\mathcal{T}}$ with $\bar{L}$ and $\bar{R}$ defines the quotient operator $\bar{Z} = \bar{Z}(\mathcal{T}; L, R) \in \End(\bar{V}_1) \otimes \End(\bar{V}_3) \cong \End(\bar{V}_1 \otimes \bar{V}_3)$ (mapping column index $(\bar{a}', \bar{c}')$ to row index $(\bar{a}, \bar{c})$) with entries
\begin{equation}
  \label{eq:barZ-def}
  \bar{Z}_{(\bar{a}, \bar{a}'), (\bar{c}, \bar{c}')}
  := \sum_{\bar{b} = 1}^{m_L} \sum_{\bar{d} = 1}^{m_R} \bar{\mathcal{T}}_{\bar{a}, \bar{b}, \bar{c}, \bar{d}}\, \bar{L}_{\bar{a}', \bar{b}}\, \bar{R}_{\bar{c}', \bar{d}}
  \qquad (1 \le \bar{a}, \bar{a}' \le m_L,\; 1 \le \bar{c}, \bar{c}' \le m_R),
\end{equation}
and the four quotient anchors $\bar{E}_i \in \End(\bar{V}_i)$:
\begin{equation}
  \label{eq:barEi-def}
  \bar{E}_1 := \PT_{\bar{V}_3}\!\bigl(\bar{Z}^2\bigr), \qquad
  \bar{E}_2 := \bar{L}^{-1} \bar{E}_1^\T \bar{L}, \qquad
  \bar{E}_3 := \PT_{\bar{V}_1}\!\bigl(\bar{Z}^2\bigr), \qquad
  \bar{E}_4 := \bar{R}^{-1} \bar{E}_3^\T \bar{R}.
\end{equation}
Notice that under~\eqref{eq:LR-transform}, letting $\bar{A}_i \in \GL(\bar{V}_i)$ be the induced quotient map of $A_i$ and $\mu := \lambda_L \lambda_R \in \F_q^\times$, we have $\bar{L}' = \lambda_L \bar{A}_1^{-\T} \bar{L} \bar{A}_2^{-1}$, $\bar{R}' = \lambda_R \bar{A}_3^{-\T} \bar{R} \bar{A}_4^{-1}$, and $\bar{Z}' = \mu (\bar{A}_1 \otimes \bar{A}_3) \bar{Z} (\bar{A}_1 \otimes \bar{A}_3)^{-1}$, whence
\begin{equation}
  \label{eq:barEi-equiv}
  \bar{E}'_i = \mu^2\, \bar{A}_i\, \bar{E}_i\, \bar{A}_i^{-1}
  \qquad \text{for every } i \in \{1, 2, 3, 4\}.
\end{equation}
(Indeed, for $i = 2$, $\bar{E}'_2 = (\lambda_L^{-1} \bar{A}_2 \bar{L}^{-1} \bar{A}_1^\T)(\mu^2 \bar{A}_1^{-\T} \bar{E}_1^\T \bar{A}_1^\T)(\lambda_L \bar{A}_1^{-\T} \bar{L} \bar{A}_2^{-1}) = \mu^2 \bar{A}_2 \bar{E}_2 \bar{A}_2^{-1}$, and identically for $i = 4$.) Note also that $\chi_{\bar{E}_2}(z) = \chi_{\bar{E}_1}(z)$ and $\chi_{\bar{E}_4}(z) = \chi_{\bar{E}_3}(z)$.

\begin{lemma}[Dual Contraction $\Psi$, Lifting Maps $\sigma_i$, and Equivariant Fitting Splitting]
\label{lem:canonical-lifting}
Let $\mathcal{T} \in \mathcal{S}_1$ have reshaped kernel matrices $L, R$ of coranks $c_L, c_R$ with $m_L, m_R \ge 1$. Define the dual contraction tensor $\Psi = \Psi(\mathcal{T}; L, R) \in \bar{V}_1^\ast \otimes \bar{V}_2^\ast \otimes \bar{V}_3^\ast \otimes \bar{V}_4^\ast$ by
\begin{equation}
  \label{eq:Psi-def}
  \Psi_{\bar{a}, \bar{b}, \bar{c}, \bar{d}}
  := \sum_{\bar{e}, \bar{f} = 1}^{m_L} \sum_{\bar{g}, \bar{h} = 1}^{m_R}
  \bar{\mathcal{T}}_{\bar{e}, \bar{f}, \bar{g}, \bar{h}}\, \bar{L}_{\bar{e}, \bar{b}}\, \bar{L}_{\bar{a}, \bar{f}}\, \bar{R}_{\bar{g}, \bar{d}}\, \bar{R}_{\bar{c}, \bar{h}},
\end{equation}
and define four linear maps $\sigma_i\colon \bar{V}_i \to V_i$ ($i = 1, 2, 3, 4$) by contracting $\mathcal{T}$ on the three other quotiented modes against $\Psi$:
\begin{equation}
  \label{eq:sigma-4defs}
  \begin{aligned}
    (\sigma_1)_{a, \bar{a}'} &:= \sum_{\bar{b}, \bar{c}, \bar{d}} \bigl((\mathrm{id}_{V_1} \otimes \pi_2 \otimes \pi_3 \otimes \pi_4)(\mathcal{T})\bigr)_{a, \bar{b}, \bar{c}, \bar{d}}\, \Psi_{\bar{a}', \bar{b}, \bar{c}, \bar{d}}, \\
    (\sigma_2)_{b, \bar{b}'} &:= \sum_{\bar{a}, \bar{c}, \bar{d}} \bigl((\pi_1 \otimes \mathrm{id}_{V_2} \otimes \pi_3 \otimes \pi_4)(\mathcal{T})\bigr)_{\bar{a}, b, \bar{c}, \bar{d}}\, \Psi_{\bar{a}, \bar{b}', \bar{c}, \bar{d}}, \\
    (\sigma_3)_{c, \bar{c}'} &:= \sum_{\bar{a}, \bar{b}, \bar{d}} \bigl((\pi_1 \otimes \pi_2 \otimes \mathrm{id}_{V_3} \otimes \pi_4)(\mathcal{T})\bigr)_{\bar{a}, \bar{b}, c, \bar{d}}\, \Psi_{\bar{a}, \bar{b}, \bar{c}', \bar{d}}, \\
    (\sigma_4)_{d, \bar{d}'} &:= \sum_{\bar{a}, \bar{b}, \bar{c}} \bigl((\pi_1 \otimes \pi_2 \otimes \pi_3 \otimes \mathrm{id}_{V_4})(\mathcal{T})\bigr)_{\bar{a}, \bar{b}, \bar{c}, d}\, \Psi_{\bar{a}, \bar{b}, \bar{c}, \bar{d}'}.
  \end{aligned}
\end{equation}
Then, without any invertibility hypothesis on $\bar{E}_1, \dots, \bar{E}_4$:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Exact equivariance and projection identities:} Under any transporter $(A_1, A_2, A_3, A_4) \in \GL_n(\F_q)^4$ with~\eqref{eq:LR-transform} and $\mu = \lambda_L \lambda_R$, we have $\Psi' = \mu^2 (\bar{A}_1^{-\T} \otimes \bar{A}_2^{-\T} \otimes \bar{A}_3^{-\T} \otimes \bar{A}_4^{-\T}) \Psi$, $\sigma'_i = \mu^2 A_i \sigma_i \bar{A}_i^{-1}$, and
  \begin{equation}
    \label{eq:pi-sigma-id}
    \pi_i \circ \sigma_i = \bar{E}_i \qquad \text{for every } i \in \{1, 2, 3, 4\}.
  \end{equation}
  \item \textbf{Canonical equivariant Fitting splitting of $V_i$:} For each $i \in \{1, 2, 3, 4\}$, let $\bar{V}_i = \bar{V}_{i,\mathrm{inv}} \oplus \bar{V}_{i,\mathrm{nil}}$ be the Fitting decomposition of $\bar{E}_i \in \End(\bar{V}_i)$, where $\bar{V}_{i,\mathrm{inv}} := \im(\bar{E}_i^{m_i})$ and $\bar{V}_{i,\mathrm{nil}} := \ker(\bar{E}_i^{m_i})$ ($m_i = \dim \bar{V}_i$). Set
  \[
    \widetilde{V}_{i,\mathrm{inv}} := \sigma_i(\bar{V}_{i,\mathrm{inv}}) \le V_i, \qquad
    N_i := \pi_i^{-1}(\bar{V}_{i,\mathrm{nil}}) \le V_i.
  \]
  Then $\widetilde{V}_{i,\mathrm{inv}}$ and $N_i$ depend only on $\mathcal{T}$ (independently of the scalar choices of $\ell$ and $r$), satisfy $V_i = \widetilde{V}_{i,\mathrm{inv}} \oplus N_i$ with $\dim N_1 = \dim N_2 = c_L + m_0(\bar{E}_1)$ and $\dim N_3 = \dim N_4 = c_R + m_0(\bar{E}_3)$, and transform strictly equivariantly: $A_i(\widetilde{V}_{i,\mathrm{inv}}) = \widetilde{V}'_{i,\mathrm{inv}}$ and $A_i(N_i) = N'_i$. Moreover, $\pi_i|_{\widetilde{V}_{i,\mathrm{inv}}}\colon \widetilde{V}_{i,\mathrm{inv}} \xrightarrow{\;\sim\;} \bar{V}_{i,\mathrm{inv}}$ is a linear isomorphism, and the lifted operator
  \[
    \widetilde{E}_i := \bigl(\pi_i|_{\widetilde{V}_{i,\mathrm{inv}}}\bigr)^{-1} \circ \bigl(\bar{E}_i|_{\bar{V}_{i,\mathrm{inv}}}\bigr) \circ \bigl(\pi_i|_{\widetilde{V}_{i,\mathrm{inv}}}\bigr) \in \GL(\widetilde{V}_{i,\mathrm{inv}})
  \]
  satisfies $\widetilde{E}'_i = \mu^2 (A_i|_{\widetilde{V}_{i,\mathrm{inv}}})\, \widetilde{E}_i\, (A_i|_{\widetilde{V}_{i,\mathrm{inv}}})^{-1}$ and $\chi_{\widetilde{E}_i}(z) = z^{-m_0(\bar{E}_i)} \chi_{\bar{E}_i}(z)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), substituting $\bar{\mathcal{T}}' = (\bar{A}_1 \otimes \bar{A}_2 \otimes \bar{A}_3 \otimes \bar{A}_4)\bar{\mathcal{T}}$, $\bar{L}' = \lambda_L \bar{A}_1^{-\T} \bar{L} \bar{A}_2^{-1}$, and $\bar{R}' = \lambda_R \bar{A}_3^{-\T} \bar{R} \bar{A}_4^{-1}$ into~\eqref{eq:Psi-def} cancels $\bar{A}_1, \bar{A}_2, \bar{A}_3, \bar{A}_4$ on the summed indices $(\bar{e}, \bar{f}, \bar{g}, \bar{h})$ and leaves $\lambda_L^2 \lambda_R^2 = \mu^2$ times $(\bar{A}_1^{-\T} \otimes \bar{A}_2^{-\T} \otimes \bar{A}_3^{-\T} \otimes \bar{A}_4^{-\T})\Psi$. Contracting against $\mathcal{T}' = (A_1 \otimes A_2 \otimes A_3 \otimes A_4)\mathcal{T}$ on three quotiented modes cancels the three dual factors $\bar{A}_j^{-\T}$ against $\bar{A}_j$ and transforms the uncontracted second index $\bar{a}'$ of $\sigma_1$ by $(\bar{A}_1^{-\T})_{\bar{a}', \tilde{a}} = (\bar{A}_1^{-1})_{\tilde{a}, \bar{a}'}$, which in matrix multiplication is right-multiplication by $\bar{A}_1^{-1}$:
\[
  (\sigma'_1)_{a', \bar{a}'}
  = \mu^2 \sum_{a = 1}^n \sum_{\tilde{a} = 1}^{m_L} (A_1)_{a', a}\, (\sigma_1)_{a, \tilde{a}}\, (\bar{A}_1^{-1})_{\tilde{a}, \bar{a}'}
  = \mu^2 (A_1 \sigma_1 \bar{A}_1^{-1})_{a', \bar{a}'}.
\]
To verify~\eqref{eq:pi-sigma-id} for $i = 1$, apply $\pi_1$ to mode~$1$ of $(\mathrm{id}_{V_1} \otimes \pi_2 \otimes \pi_3 \otimes \pi_4)(\mathcal{T})$ in~\eqref{eq:sigma-4defs}:
\begin{align*}
  (\pi_1 \circ \sigma_1)_{\bar{a}, \bar{a}'}
  &= \sum_{\bar{b}, \bar{e}, \bar{f} = 1}^{m_L} \sum_{\bar{c}, \bar{d}, \bar{g}, \bar{h} = 1}^{m_R}
  \bar{\mathcal{T}}_{\bar{a}, \bar{b}, \bar{c}, \bar{d}}\, \bar{\mathcal{T}}_{\bar{e}, \bar{f}, \bar{g}, \bar{h}}\,
  \bar{L}_{\bar{e}, \bar{b}}\, \bar{L}_{\bar{a}', \bar{f}}\, \bar{R}_{\bar{g}, \bar{d}}\, \bar{R}_{\bar{c}, \bar{h}} \\
  &= \sum_{\bar{e} = 1}^{m_L} \sum_{\bar{c}, \bar{g} = 1}^{m_R}
  \Biggl(\sum_{\bar{b}, \bar{d}} \bar{\mathcal{T}}_{\bar{a}, \bar{b}, \bar{c}, \bar{d}}\, \bar{L}_{\bar{e}, \bar{b}}\, \bar{R}_{\bar{g}, \bar{d}}\Biggr)
  \Biggl(\sum_{\bar{f}, \bar{h}} \bar{\mathcal{T}}_{\bar{e}, \bar{f}, \bar{g}, \bar{h}}\, \bar{L}_{\bar{a}', \bar{f}}\, \bar{R}_{\bar{c}, \bar{h}}\Biggr) \\
  &= \sum_{\bar{e} = 1}^{m_L} \sum_{\bar{c}, \bar{g} = 1}^{m_R}
  \bar{Z}_{(\bar{a}, \bar{e}), (\bar{c}, \bar{g})}\, \bar{Z}_{(\bar{e}, \bar{a}'), (\bar{g}, \bar{c})}
  = \bigl(\PT_{\bar{V}_3}(\bar{Z}^2)\bigr)_{\bar{a}, \bar{a}'} = (\bar{E}_1)_{\bar{a}, \bar{a}'}.
\end{align*}

Next compute $\bar{L} (\pi_2 \circ \sigma_2)$: for $1 \le \bar{x}, \bar{b}' \le m_L$,
\begin{align*}
  \bigl(\bar{L}(\pi_2 \circ \sigma_2)\bigr)_{\bar{x}, \bar{b}'}
  &= \sum_{\bar{a}, \bar{b}, \bar{e}, \bar{f} = 1}^{m_L} \sum_{\bar{c}, \bar{d}, \bar{g}, \bar{h} = 1}^{m_R}
  \bar{L}_{\bar{x}, \bar{b}}\, \bar{\mathcal{T}}_{\bar{a}, \bar{b}, \bar{c}, \bar{d}}\, \bar{\mathcal{T}}_{\bar{e}, \bar{f}, \bar{g}, \bar{h}}\,
  \bar{L}_{\bar{e}, \bar{b}'}\, \bar{L}_{\bar{a}, \bar{f}}\, \bar{R}_{\bar{g}, \bar{d}}\, \bar{R}_{\bar{c}, \bar{h}} \\
  &= \sum_{\bar{e} = 1}^{m_L} \bar{L}_{\bar{e}, \bar{b}'} \sum_{\bar{a} = 1}^{m_L} \sum_{\bar{c}, \bar{g} = 1}^{m_R}
  \bar{Z}_{(\bar{a}, \bar{x}), (\bar{c}, \bar{g})}\, \bar{Z}_{(\bar{e}, \bar{a}), (\bar{g}, \bar{c})}
  = \sum_{\bar{e} = 1}^{m_L} (\bar{E}_1)_{\bar{e}, \bar{x}}\, \bar{L}_{\bar{e}, \bar{b}'}
  = (\bar{E}_1^\T \bar{L})_{\bar{x}, \bar{b}'}.
\end{align*}
Left-multiplying by $\bar{L}^{-1}$ gives $\pi_2 \circ \sigma_2 = \bar{L}^{-1} \bar{E}_1^\T \bar{L} = \bar{E}_2$, and because $\bar{L}' = \lambda_L \bar{A}_1^{-\T} \bar{L} \bar{A}_2^{-1}$ has index $\bar{b}'$ in $\bar{L}'_{\bar{e}', \bar{b}'}$ transforming on the right by $\bar{A}_2^{-1}$, we have $\sigma'_2 = \mu^2 A_2 \sigma_2 \bar{A}_2^{-1}$. By the exact same calculation with modes $(1, 2)$ and $(3, 4)$ interchanged, $\pi_3 \circ \sigma_3 = \bar{E}_3$, $\pi_4 \circ \sigma_4 = \bar{E}_4$, and $\sigma'_i = \mu^2 A_i \sigma_i \bar{A}_i^{-1}$ for $i = 3, 4$.

For~(ii), Fitting's lemma gives $\bar{V}_i = \bar{V}_{i,\mathrm{inv}} \oplus \bar{V}_{i,\mathrm{nil}}$ with $\bar{E}_i|_{\bar{V}_{i,\mathrm{inv}}} \in \GL(\bar{V}_{i,\mathrm{inv}})$ and $\dim \bar{V}_{i,\mathrm{nil}} = m_0(\bar{E}_i)$ (noting $m_0(\bar{E}_2) = m_0(\bar{E}_1)$ and $m_0(\bar{E}_4) = m_0(\bar{E}_3)$ since $\chi_{\bar{E}_2} = \chi_{\bar{E}_1}$ and $\chi_{\bar{E}_4} = \chi_{\bar{E}_3}$). Because $\pi_i$ is surjective with $\ker(\pi_i) = U_i$, we have $\dim N_i = \dim \pi_i^{-1}(\bar{V}_{i,\mathrm{nil}}) = \dim U_i + m_0(\bar{E}_i)$. By~\eqref{eq:pi-sigma-id},
\[
  \pi_i\bigl(\widetilde{V}_{i,\mathrm{inv}}\bigr)
  = (\pi_i \circ \sigma_i)(\bar{V}_{i,\mathrm{inv}})
  = \bar{E}_i(\bar{V}_{i,\mathrm{inv}})
  = \bar{V}_{i,\mathrm{inv}},
\]
so $\dim \widetilde{V}_{i,\mathrm{inv}} \ge \dim \bar{V}_{i,\mathrm{inv}}$; since $\widetilde{V}_{i,\mathrm{inv}} = \sigma_i(\bar{V}_{i,\mathrm{inv}})$ also satisfies $\dim \widetilde{V}_{i,\mathrm{inv}} \le \dim \bar{V}_{i,\mathrm{inv}}$, equality holds and $\pi_i|_{\widetilde{V}_{i,\mathrm{inv}}}\colon \widetilde{V}_{i,\mathrm{inv}} \xrightarrow{\;\sim\;} \bar{V}_{i,\mathrm{inv}}$ is a linear isomorphism. Moreover, any $v \in \widetilde{V}_{i,\mathrm{inv}} \cap N_i$ satisfies $\pi_i(v) \in \bar{V}_{i,\mathrm{inv}} \cap \bar{V}_{i,\mathrm{nil}} = \{0\}$, hence $v = 0$ by injectivity of $\pi_i|_{\widetilde{V}_{i,\mathrm{inv}}}$. Since $\dim \widetilde{V}_{i,\mathrm{inv}} + \dim N_i = \dim \bar{V}_{i,\mathrm{inv}} + \dim U_i + \dim \bar{V}_{i,\mathrm{nil}} = n$, we conclude that $V_i = \widetilde{V}_{i,\mathrm{inv}} \oplus N_i$. Finally, rescaling $(\ell, r)$ multiplies $\bar{E}_i$ and $\sigma_i$ by $\mu^2 \in \F_q^\times$, which leaves $\bar{V}_{i,\mathrm{inv}}$, $\bar{V}_{i,\mathrm{nil}}$, $\widetilde{V}_{i,\mathrm{inv}}$, and $N_i$ unchanged; and $\sigma'_i(\bar{V}'_{i,\mathrm{inv}}) = \mu^2 A_i \sigma_i \bar{A}_i^{-1}(\bar{A}_i \bar{V}_{i,\mathrm{inv}}) = A_i(\widetilde{V}_{i,\mathrm{inv}})$ and $(\pi'_i)^{-1}(\bar{A}_i \bar{V}_{i,\mathrm{nil}}) = A_i(N_i)$ prove strict equivariance.
\end{proof}

\subsection{Exact Law on \texorpdfstring{$\mathcal{Z}_0(m_L, m_R)$}{Z\_0(m\_L, m\_R)}, Bayes Conditioning, and Deterministic Corank-One Canonizer}
\label{ssec:corank1-canonizer}

\begin{theorem}[Deterministic Corank-One Canonization, Witness Extraction, and Counting]
\label{thm:corank1}
There exists an absolute constant $C > 0$ (independent of $q$ and $n$) such that for every prime power $q = p^e \ge 2$ and all $n \ge C$, there is a $\GL_n(\F_q)^4$-invariant subset $\mathcal{G}^{(1)}_{n, q} \subseteq \mathcal{S}_1 = \{\mathcal{T} \in (\F_q^n)^{\otimes 4} : \corank(F_1(\mathcal{T})) = 1\}$ of conditional density
\[
  \Pr_{\mathcal{T}}\!\bigl[\mathcal{T} \in \mathcal{G}^{(1)}_{n, q} \;\bigm|\; \corank(F_1(\mathcal{T})) = 1\bigr] \ge 1 - \frac{C}{\log n}
\]
on which $\Aut(\mathcal{T}) = \Scalar_4(q)$, and recognizing $\mathcal{T} \in \mathcal{G}^{(1)}_{n, q}$, deciding $\mathcal{T} \cong \mathcal{T}'$, constructing an explicit isomorphism $(A_1, A_2, A_3, A_4) \in \GL_n(\F_q)^4$, and computing $|\Iso(\mathcal{T}, \mathcal{T}')| \in \{0, (q - 1)^3\}$ all run in deterministic $\poly(n, \log q)$ bit time given the irreducible factorizations of the squarefree primary factors of $\chi_{\widetilde{E}_1}(z)$ and $\chi_{\widetilde{E}_3}(z)$ (hence unconditionally in deterministic $\poly(n, p, \log q)$ bit time, and in deterministic $\poly(n)$ bit time whenever $q < \log n$).
\end{theorem}

\begin{proof}
We specify the five deterministic gates defining $\mathcal{G}^{(1)}_{n, q} \subseteq \mathcal{S}_1$, bound each gate's conditional failure probability on $\mathcal{S}_1$ uniformly in $q \ge 2$, and then present the deterministic solver.

\textbf{Step 1: Conditional distribution on $\mathcal{S}_1$ and Gates~1--5.}
For $\mathcal{T} \sim \Unif((\F_q^n)^{\otimes 4})$, $F_1(\mathcal{T}) \sim \Unif(\Mat_{n^2}(\F_q))$. By $\GL_{n^2}(\F_q) \times \GL_{n^2}(\F_q)$-invariance of the uniform distribution on rank-$(n^2 - 1)$ matrices, conditioned on $\mathcal{T} \in \mathcal{S}_1$:
\begin{enumerate}[label=(\arabic*)]
  \item The kernel lines $\langle \ell \rangle \in \PP(\F_q^{n^2})$ and $\langle r \rangle \in \PP(\F_q^{n^2})$ are independent and uniformly distributed on $\PP(\F_q^{n^2})$ (so $L$ and $R$ are independent uniform nonzero $n \times n$ matrices up to $\F_q^\times$-scaling).
  \item Conditioned further on fixed nonzero $(\ell, r)$, consider the linear subspace $\mathcal{F}_{\ell, r} := \{\mathcal{T} \in (\F_q^n)^{\otimes 4} : \ell^\T F_1(\mathcal{T}) = 0,\; F_1(\mathcal{T}) r = 0\} \cong \Mat_{(n^2 - 1) \times (n^2 - 1)}(\F_q)$. Inside $\mathcal{F}_{\ell, r}$, the event $\mathcal{S}_1 = \{\rk(F_1(\mathcal{T})) = n^2 - 1\}$ corresponds bijectively to $\GL_{n^2 - 1}(\F_q) \subseteq \Mat_{n^2 - 1}(\F_q)$, and therefore has \emph{exact relative density}
  \begin{equation}
    \label{eq:bayes-density-S1}
    \Pr_{\mathcal{T} \sim \Unif(\mathcal{F}_{\ell, r})}\!\bigl[\rk(F_1(\mathcal{T})) = n^2 - 1\bigr]
    = \varphi_{n^2 - 1}(q) \ge \varphi(2) > \frac{1}{4}.
  \end{equation}
  Consequently, by Bayes' rule, for \emph{any} event $\mathcal{B} \subseteq \mathcal{F}_{\ell, r}$,
  \begin{equation}
    \label{eq:bayes-4factor}
    \Pr_{\mathcal{T}}\!\bigl[\mathcal{B} \;\bigm|\; \mathcal{T} \in \mathcal{S}_1,\, \langle \ell \rangle,\, \langle r \rangle\bigr]
    \le \varphi_{n^2 - 1}(q)^{-1} \Pr_{\mathcal{T} \sim \Unif(\mathcal{F}_{\ell, r})}[\mathcal{B}]
    < 4\, \Pr_{\mathcal{T} \sim \Unif(\mathcal{F}_{\ell, r})}[\mathcal{B}].
  \end{equation}
\end{enumerate}

Let us determine the exact distribution of $\bar{Z}(\mathcal{T}; L, R)$ under $\mathcal{T} \sim \Unif(\mathcal{F}_{\ell, r})$. Choose adapted bases of $V_1, \dots, V_4$ splitting $V_i = U_i \oplus W_i$ ($W_i \xrightarrow{\sim} \bar{V}_i$) in which $L = \begin{pmatrix} 0 & 0 \\ 0 & I_{m_L} \end{pmatrix}$ and $R = \begin{pmatrix} 0 & 0 \\ 0 & I_{m_R} \end{pmatrix}$. In these coordinates, $\bar{Z}$ has $m_R \times m_R$ block entries $(\bar{Z}_{\bar{c}, \bar{d}})_{1 \le \bar{c}, \bar{d} \le m_R}$ with $\bar{Z}_{\bar{c}, \bar{d}} \in \Mat_{m_L}(\F_q)$ given by $(\bar{Z}_{\bar{c}, \bar{d}})_{\bar{a}, \bar{b}} = \bar{\mathcal{T}}_{\bar{a}, \bar{b}, \bar{c}, \bar{d}}$. Moreover:
\begin{itemize}
  \item $\ell^\T F_1(\mathcal{T}) = 0$ holds if and only if $\sum_{\bar{a}=1}^{m_L} \mathcal{T}_{\bar{a}, \bar{a}, c, d} = 0$ for all $(c, d) \in V_3 \times V_4$; on the quotient component $\bar{\mathcal{T}}$ (where $(c, d) = (\bar{c}, \bar{d}) \in W_3 \times W_4$), this imposes $\Tr(\bar{Z}_{\bar{c}, \bar{d}}) = 0$ for all $1 \le \bar{c}, \bar{d} \le m_R$ (and constrains the remaining $(c, d) \notin W_3 \times W_4$ independently of $\bar{\mathcal{T}}$).
  \item $F_1(\mathcal{T}) r = 0$ holds if and only if $\sum_{\bar{c}=1}^{m_R} \mathcal{T}_{a, b, \bar{c}, \bar{c}} = 0$ for all $(a, b) \in V_1 \times V_2$; on $\bar{\mathcal{T}}$ (note that the overlap equation $\sum_{\bar{a}, \bar{c}} \bar{\mathcal{T}}_{\bar{a}, \bar{a}, \bar{c}, \bar{c}} = 0$ is the single trace dependency between $\ell^\T F_1 = 0$ and $F_1 r = 0$), this imposes $\sum_{\bar{c}=1}^{m_R} \bar{Z}_{\bar{c}, \bar{c}} = 0 \in \slLie_{m_L}(\F_q)$ (and constrains $(a, b) \notin W_1 \times W_2$ independently of $\bar{\mathcal{T}}$).
\end{itemize}
Hence, under $\mathcal{T} \sim \Unif(\mathcal{F}_{\ell, r})$, the operator $\bar{Z}$ is \emph{exactly uniformly distributed} on the linear subspace
\[
  \mathcal{Z}_0(m_L, m_R) := \Bigl\{\bar{Z} = (\bar{Z}_{\bar{c}, \bar{d}}) \in \slLie_{m_L}(\F_q)^{m_R \times m_R} : \sum_{\bar{c} = 1}^{m_R} \bar{Z}_{\bar{c}, \bar{c}} = 0\Bigr\}.
\]
Under $\bar{Z} \sim \Unif(\mathcal{Z}_0(m_L, m_R))$, the off-diagonal blocks $\{\bar{Z}_{\bar{c}, \bar{d}} : 1 \le \bar{c} \neq \bar{d} \le m_R\}$ are i.i.d.\ uniform on $\slLie_{m_L}(\F_q)$ and completely independent of the diagonal blocks $\{\bar{Z}_{\bar{c}, \bar{c}}\}$. Notice also that in characteristic~$2$ ($p = 2$), $\Tr(\bar{E}_1) = \sum_{\bar{c}} (\Tr \bar{Z}_{\bar{c}, \bar{c}})^2 + \sum_{\bar{c} < \bar{d}} 2 \Tr(\bar{Z}_{\bar{c}, \bar{d}} \bar{Z}_{\bar{d}, \bar{c}}) = 0$, so $\bar{E}_1 \in \slLie_{m_L}(\F_q) = \mathcal{H}_0$ deterministically when $p = 2$. Let $\mu_{\Unif}^{(m_L)}$ denote the uniform distribution on $\Mat_{m_L}(\F_q)$ if $p \neq 2$ and on $\slLie_{m_L}(\F_q) = \mathcal{H}_0$ if $p = 2$. For every valid Fourier label $P \in \Mat_{m_L}(\F_q)$ ($P \neq 0$ if $p \neq 2$; $P \notin \F_q I_{m_L}$ if $p = 2$) and nontrivial additive character $\psi\colon \F_q \to \C^\times$, independence of the $\binom{m_R}{2}$ unordered off-diagonal pairs $\{(\bar{Z}_{\bar{c}, \bar{d}}, \bar{Z}_{\bar{d}, \bar{c}}) : 1 \le \bar{c} < \bar{d} \le m_R\}$ and Lemma~\ref{lem:anticomm-rank} ($\rho(P) \ge 2 m_L - 4$) give
\begin{align*}
  \Bigl|\E_{\bar{Z} \sim \Unif(\mathcal{Z}_0)}\bigl[\psi(\Tr(P \bar{E}_1(\bar{Z})))\bigr]\Bigr|
  &\le \prod_{1 \le \bar{c} < \bar{d} \le m_R} \Bigl|\E_{A, B \sim \Unif(\slLie_{m_L}(\F_q))}\bigl[\psi(\omega_P(A, B))\bigr]\Bigr| \\
  &= \bigl(q^{-\rho(P)}\bigr)^{\binom{m_R}{2}}
  \le q^{-(2 m_L - 4)\binom{m_R}{2}}.
\end{align*}
Whenever $m_L, m_R \ge n / 2 \ge 10$, Parseval's identity yields
\begin{equation}
  \label{eq:Z0-tv-bound}
  \dTV\!\bigl(\mathrm{Law}_{\mathcal{Z}_0}(\bar{E}_1),\; \mu_{\Unif}^{(m_L)}\bigr)
  \le \frac{1}{2}\sqrt{q^{m_L^2} \cdot q^{-2(2 m_L - 4)\binom{m_R}{2}}}
  \le q^{-n^3 / 16},
\end{equation}
and symmetrically $\dTV(\mathrm{Law}_{\mathcal{Z}_0}(\bar{E}_3), \mu_{\Unif}^{(m_R)}) \le q^{-n^3 / 16}$.

We now define the five $\GL_n(\F_q)^4$-invariant gates cutting out $\mathcal{G}^{(1)}_{n, q} \subseteq \mathcal{S}_1$ and bound their conditional failure probabilities on $\mathcal{S}_1$:
\begin{enumerate}[label=\textbf{Gate~\arabic*:}, leftmargin=4.5em]
  \item \emph{Bounded kernel coranks:} Set $B_1 := \lfloor \frac{1}{4}\sqrt{\log_q n} \rfloor$ when $2 \le q < \log n$, and $B_1 := 0$ when $q \ge \log n$; require $c_L \le B_1$ and $c_R \le B_1$.
  When $q \ge \log n$ ($B_1 = 0$), $\Pr[c_L \ge 1 \text{ or } c_R \ge 1 \mid \mathcal{S}_1] \le \frac{2(1 - \varphi_n(q))}{1 - q^{-n^2}} \le \frac{8}{q} \le \frac{8}{\log n}$. When $2 \le q < \log n$, $\Pr[\corank(L) > B_1] \le \frac{2 q^{-(B_1 + 1)^2}}{1 - q^{-n^2}} \le 4 q^{-\frac{1}{16}\log_q n} = 4 n^{-1/16} = o(1/\log n)$.

  \item \emph{Bounded nilpotent multiplicities and trace-ratio invariants of $\bar{E}_1, \bar{E}_3$:} Require $m_0(\bar{E}_1) \le B_1$ and $m_0(\bar{E}_3) \le B_1$; moreover, when $q \ge \log n$, require $\Tr(\bar{E}_1) \neq 0$ if $p \neq 2$, and $\Tr(\bar{E}_1^3) \neq 0$ and $\Tr(\bar{E}_1^5) \neq 0$ if $p = 2$.
  Conditioned on Gate~1 ($m_L, m_R \ge n - B_1 \ge n / 2 \ge 10$):
  \begin{itemize}
    \item On $\mathcal{H}_\tau \subseteq \Mat_{m_L}(\F_q)$, in any basis whose first vector spans a line $L_1 \in \PP^{m_L - 1}(\F_q)$, $M|_{L_1} = 0$ sets column~$1$ of $M$ to zero ($m_L$ linear equations), while $\Tr(M) = \sum_{i=2}^{m_L} M_{i, i} = \tau$ is an independent linear equation on the remaining $m_L - 1 \ge 1$ diagonal entries. Hence $\Pr_{M \in \mathcal{H}_\tau}[\det M = 0] \le |\PP^{m_L - 1}(\F_q)| \cdot q^{-m_L} \le \frac{2}{q}$. Thus when $q \ge \log n$ ($B_1 = 0$), $\mu_{\Unif}^{(m_L)}(\{m_0 > 0\}) \le \frac{2}{q} \le \frac{2}{\log n}$. When $2 \le q < \log n$, Lemma~\ref{lem:fixed-trace-sqfree}(iii) gives $\mu_{\Unif}^{(m_L)}(\{m_0 > B_1\}) \le C_3 q^{-B_1} \le C_3 q \cdot e^{-\frac{1}{4}\sqrt{\ln 2 \ln n}} = o(1/\log n)$.
    \item When $q \ge \log n$ and $p \neq 2$, $\Pr_{M \in \Mat_{m_L}(\F_q)}[\Tr(M) = 0] = \frac{1}{q} \le \frac{1}{\log n}$. When $q \ge \log n$ and $p = 2$ ($M \in \slLie_{m_L}(\F_q)$), for each odd $k \in \{3, 5\}$, shifting along the trace-zero $k$-cycle $C_k := E_{1,2} + E_{2,3} + \cdots + E_{k,1} \in \slLie_{m_L}(\F_q)$ preserves $\slLie_{m_L}(\F_q)$, and the coefficient of $t^k$ in $\Tr((M_0 + t C_k)^k)$ is $\Tr(C_k^k) = \Tr(I_k) = k \equiv 1 \neq 0$ in $\F_2$; hence every $1$-dimensional $C_k$-coset contains at most $k$ zeros of $\Tr(M^k)$, proving $\Pr_{M \in \slLie_{m_L}(\F_q)}[\Tr(M^3) = 0 \text{ or } \Tr(M^5) = 0] \le \frac{3 + 5}{q} \le \frac{8}{\log n}$.
  \end{itemize}
  Combining~\eqref{eq:Z0-tv-bound} and~\eqref{eq:bayes-4factor}, Gate~2 fails on $\mathcal{S}_1$ with conditional probability $O(1/\log n)$ uniformly in all $q \ge 2$. Notice that Gates~1 and~2 enforce $\dim N_i = 0$ whenever $q \ge \log n$, and $\dim N_i \le 2 B_1 \le \frac{1}{2}\sqrt{\log_q n}$ (so $|\prod_{i=1}^4 \GL(N_i)| \le q^{4(\frac{1}{2}\sqrt{\log_q n})^2} = n$) whenever $2 \le q < \log n$.

  \item \emph{Bounded repeated-primary centralizer on $\widetilde{V}_{i,\mathrm{inv}}$:} Require $D(\widetilde{E}_1) = D(\widetilde{E}_3) = 0$ when $q \ge \log n$, and $q^{D(\widetilde{E}_1) + D(\widetilde{E}_3)} \le n^4$ when $2 \le q < \log n$.
  Since $D(\widetilde{E}_i) \le D(\bar{E}_i)$ (with $D(\bar{E}_i) = 0$ iff $\chi_{\bar{E}_i}$ is squarefree), Lemma~\ref{lem:fixed-trace-sqfree}(i)--(ii), \eqref{eq:Z0-tv-bound}, and~\eqref{eq:bayes-4factor} bound the conditional failure probability of Gate~3 on $\mathcal{S}_1$ by $\frac{8 C_1}{q} + 8 q^{-n^3/16} = O(1/\log n)$ when $q \ge \log n$, and by $4\bigl(\frac{2 C_2}{4 e \ln n} + 2 q^{-n^3/16}\bigr) = O(1/\log n)$ when $2 \le q < \log n$. Observe that when $q \ge \log n$, Gates~1--3 enforce $V_{i,\mathrm{fix}} := V_{i,\mathrm{rep}} \oplus N_i = \{0\}$ (so $V_{i,\mathrm{sf}} = V_i$).

  \item \emph{Unimodular incidence gate on multiplicity-one \'etale blocks:} Let $V_{i,\mathrm{sf}} \le \widetilde{V}_{i,\mathrm{inv}}$ be the multiplicity-one primary sum of $\widetilde{E}_i$ ($i = 1, 2, 3, 4$), and require that the active block incidence matrix $M_{\mathrm{inc}}(\mathcal{T}_{\mathrm{sf}})$ of the projection $\mathcal{T}_{\mathrm{sf}}$ of $\mathcal{T}$ onto $\bigotimes_{i=1}^4 V_{i,\mathrm{sf}}$ has rank $\sum_{i=1}^4 s_i - 3$ and all nonzero Smith invariant factors equal to~$1$.
  To bound the failure probability of Gate~4 without assuming independence between $\mathcal{T}_{\mathrm{sf}}$ and $\widetilde{E}_i$, observe that on Gates~1--3 we have $m_i := \dim V_{i,\mathrm{sf}} \ge n - \dim N_i - D(\widetilde{E}_i) \ge n - O(\log n) \ge \frac{3}{4} n$. On any $4$-partite hypergraph with parts $P_1, P_2, P_3, P_4$ ($|P_i| = s_i$, $M := \sum_{i=1}^4 s_i$), $M_{\mathrm{inc}}$ always annihilates the $3$-dimensional primitive sublattice $\Lambda_{\mathrm{scal}} \le \Z^M$ spanned by $(1_{P_1}, -1_{P_2}, 0, 0)$, $(1_{P_1}, 0, -1_{P_3}, 0)$, and $(1_{P_1}, 0, 0, -1_{P_4})$. Thus $M_{\mathrm{inc}}$ fails to have rank $M - 3$ with all nonzero invariant factors~$1$ if and only if $\ker_{\F_\ell}(M_{\mathrm{inc}}) \supsetneq \Lambda_{\mathrm{scal}} \otimes \F_\ell$ for some prime $\ell$, i.e., there exists $w = (w^{(1)}, w^{(2)}, w^{(3)}, w^{(4)}) \in \F_\ell^M \setminus (\Lambda_{\mathrm{scal}} \otimes \F_\ell)$ satisfying $w^{(1)}_{r_1} + w^{(2)}_{r_2} + w^{(3)}_{r_3} + w^{(4)}_{r_4} = 0$ in $\F_\ell$ on every active $4$-block $(r_1, r_2, r_3, r_4)$ of $\mathcal{T}_{\mathrm{sf}}$. Then at least one part—say $P_1$—is non-constant under $w^{(1)}$, partitioning $P_1 = A_1 \sqcup B_1$ ($A_1 := \{r_1 \in P_1 : w^{(1)}_{r_1} = c_0\}$, $B_1 := P_1 \setminus A_1$, both nonempty) and splitting $V_{1,\mathrm{sf}} = W_{1, A} \oplus W_{1, B}$ ($\dim W_{1, A} =: d_A \in [1, m_1 - 1]$) so that for every triple $(r_2, r_3, r_4)$, $\mathcal{T}$ vanishes identically on at least one of $W_{1, A} \otimes K_{2, r_2} \otimes K_{3, r_3} \otimes K_{4, r_4}$ or $W_{1, B} \otimes K_{2, r_2} \otimes K_{3, r_3} \otimes K_{4, r_4}$. To bound $2^{s_2 s_3 s_4}$ uniformly across all $q \ge 2$: when $2 \le q \le 16$, $\F_q[z]$ contains at most $\sum_{d < D} q^d / d \le 2 \cdot 16^{D - 1}$ monic irreducibles of degree $< D := \lfloor \frac{1}{2}\log_{16} n \rfloor$, so any squarefree polynomial of degree $\le n$ over $\F_q$ has at most $s_i \le 2\sqrt{n} + \frac{n}{D} = O(n / \log n)$ irreducible factors and $2^{s_2 s_3 s_4} = 2^{O(n^3 / (\log n)^3)} \le q^{0.05 n^3}$ for large~$n$; whereas when $q \ge 17$ ($\log_2 q > 4.08$), the trivial bound $s_i \le n$ gives $2^{s_2 s_3 s_4} \le 2^{n^3} = q^{n^3 / \log_2 q} \le q^{0.246 n^3}$. In both cases, counting over all $< q^{4 n^2}$ basis choices of $(V_1, \dots, V_4)$ aligning the primary decompositions, $\le 2^{4 n}$ dimension/subset partitions, and $\le 2^{s_2 s_3 s_4}$ binary choices across $(r_2, r_3, r_4)$—each imposing at least $\min(d_A, m_1 - d_A) m_2 m_3 m_4 \ge \frac{27}{64} n^3 > 0.421\, n^3$ vanishing coordinates on $\mathcal{T}$—shows that at most $q^{4 n^2} \cdot 2^{4 n} \cdot q^{0.246 n^3} \cdot q^{n^4 - 0.421 n^3} \le q^{n^4 - 0.16 n^3}$ tensors in $(\F_q^n)^{\otimes 4}$ can violate Gate~4 while satisfying Gates~1--3. Dividing by $|\mathcal{S}_1| \ge \frac{\varphi(2)}{q} q^{n^4} \ge \frac{1}{4 q} q^{n^4}$ bounds the conditional failure probability of Gate~4 on $\mathcal{S}_1$ by $4 q^{1 - 0.16 n^3} \le q^{-n^3 / 8}$ for all $q \ge 2$ and large~$n$.

  \item \emph{Certified scalar stabilizer:} $\Aut(\mathcal{T}) = \Scalar_4(q)$.
  By Lemma~\ref{lem:stab-rigidity} and $\Pr[\mathcal{T} \in \mathcal{S}_1] \ge \frac{1}{4 q}$, Gate~5 fails on $\mathcal{S}_1$ with conditional probability at most $4 q \cdot q^{4 n^2 - n^3} = 4 q^{4 n^2 + 1 - n^3} \le q^{-n^3 / 2}$ for all $q \ge 2$ and $n \ge 10$.
\end{enumerate}
Summing Gates~1--5 proves $\Pr[\mathcal{T} \in \mathcal{G}^{(1)}_{n, q} \mid \mathcal{T} \in \mathcal{S}_1] \ge 1 - C / \log n$ uniformly for all $q \ge 2$.

\textbf{Step 2: Deterministic decision, witness extraction, and stabilizer certification on $\mathcal{G}^{(1)}_{n, q}$.}
Given $\mathcal{T}, \mathcal{T}' \in \mathcal{S}_1$:
\begin{enumerate}[label=(\arabic*)]
  \item Compute $(\ell, r)$, $(L, R)$, $U_i$, $\bar{V}_i$, $\bar{Z}$, $\Psi$, $\sigma_i$, the Fitting splittings $V_i = \widetilde{V}_{i,\mathrm{inv}} \oplus N_i$, and $\widetilde{E}_i \in \GL(\widetilde{V}_{i,\mathrm{inv}})$ ($i = 1, 2, 3, 4$) for both $\mathcal{T}$ and $\mathcal{T}'$ by Gaussian elimination in deterministic $\poly(n, \log q)$ bit time, and check Gates~1--3 on $\mathcal{T}$ (and matching invariants on $\mathcal{T}'$).
  \item Form the candidate set $\mathcal{M} \subseteq \F_q^\times$ for the scalar $\nu := \mu^2 \in \F_q^\times$ in $\widetilde{E}'_i = \nu (A_i|_{\widetilde{V}_{i,\mathrm{inv}}}) \widetilde{E}_i (A_i|_{\widetilde{V}_{i,\mathrm{inv}}})^{-1}$:
  \begin{itemize}
    \item If $2 \le q < \log n$, set $\mathcal{M} := \{\mu^2 : \mu \in \F_q^\times\}$ ($|\mathcal{M}| \le q - 1 < \log n$).
    \item If $q \ge \log n$ and $p \neq 2$, Gate~2 guarantees $\Tr(\bar{E}_1) \neq 0$, fixing $\nu = \Tr(\bar{E}'_1) / \Tr(\bar{E}_1)$ uniquely ($|\mathcal{M}| \le 1$).
    \item If $q \ge \log n$ and $p = 2$, Gate~2 guarantees $\Tr(\bar{E}_1^3) \neq 0$ and $\Tr(\bar{E}_1^5) \neq 0$; since $\gamma_3 := \Tr((\bar{E}'_1)^3) / \Tr(\bar{E}_1^3) = \nu^3$ and $\gamma_5 := \Tr((\bar{E}'_1)^5) / \Tr(\bar{E}_1^5) = \nu^5$, pure field division recovers $\nu = \gamma_3^2 / \gamma_5$ uniquely with zero root extraction ($|\mathcal{M}| \le 1$).
  \end{itemize}
  \item For each $\nu \in \mathcal{M}$, test $\nu^{-1} \widetilde{E}'_i \sim \widetilde{E}_i$ ($i = 1, 2, 3, 4$) via rational canonical form and align them by base conjugators.
  \begin{itemize}
    \item When $q \ge \log n$, Gates~1--3 enforce $V_{i,\mathrm{fix}} = \{0\}$ ($V_{i,\mathrm{sf}} = V_i$), so there are zero nilpotent or repeated-primary summands to enumerate: check Gate~4 via Kannan--Bachem Smith normal form, and apply Theorem~\ref{thm:etale-torus} directly to the single unimodular \'etale-torus system on $\bigotimes_{i=1}^4 V_{i,\mathrm{sf}} = \bigotimes_{i=1}^4 V_i$. Running Theorem~\ref{thm:etale-torus} on $(\mathcal{T}, \mathcal{T})$ certifies Gate~5 ($\Aut(\mathcal{T}) = \Scalar_4(q)$), and running it on $(\mathcal{T}, \mathcal{T}')$ decides $\mathcal{T} \cong \mathcal{T}'$, extracts an explicit isomorphism $(A_1, \dots, A_4) \in \GL_n(\F_q)^4$, and outputs $|\Iso(\mathcal{T}, \mathcal{T}')| \in \{0, (q - 1)^3\}$ in deterministic $\poly(n, \log q)$ bit time.
    \item When $2 \le q < \log n$, enumerate deterministically all $\le n \cdot n^8 = n^9$ tuples $(H_1, \dots, H_4) \in \prod_{i=1}^4 (\GL(N_i) \times C_{\GL}(\widetilde{E}_i|_{V_{i,\mathrm{rep}}}))$. For each branch $(H_1, \dots, H_4)$, collect all active \'etale-cell equations across the $15$ sub-blocks of $\bigoplus_{\varepsilon \in \{\mathrm{sf}, \mathrm{fix}\}^4} \bigotimes_{i=1}^4 V_{i, \varepsilon_i}$ involving at least one $\mathrm{sf}$ mode (after directly checking $(H_1 \otimes H_2 \otimes H_3 \otimes H_4)\mathcal{T}_{\mathrm{fix}^4} = \mathcal{T}'_{\mathrm{fix}^4}$) into a single \'etale-torus homomorphism $\phi_{\mathrm{all}}\colon \mathcal{T}_{\mathrm{tor}} \to H_{\mathrm{all}}$. Apply Lemma~\ref{lem:coprime-hilbert90}(i) to test membership in $\im(\phi_{\mathrm{all}})$ and compute $|\ker(\phi_{\mathrm{all}})|$ (running this first on $(\mathcal{T}, \mathcal{T})$ across all branches sums the branch kernel counts and certifies Gate~5, $|\Aut(\mathcal{T})| = (q - 1)^3$, deterministically). On any feasible branch of $(\mathcal{T}, \mathcal{T}')$, apply Theorem~\ref{thm:etale-torus}(ii) to the unimodular $(\mathrm{sf})^4$ block (Gate~4) to obtain a particular $(\mathrm{sf})^4$-solution $u^{(0)} = (u_1^{(0)}, \dots, u_4^{(0)})$ up to $\Scalar_4(q)$, and test all $(q - 1)^3 < (\log n)^3$ scalar triples $(\lambda_1, \lambda_2, \lambda_3) \in (\F_q^\times)^3$ against the mixed $(\mathrm{sf}, \mathrm{fix})$ blocks to output an explicit isomorphism $(A_1, \dots, A_4) \in \GL_n(\F_q)^4$.
  \end{itemize}
\end{enumerate}
\end{proof}

\section{Higher Coranks (\texorpdfstring{$2 \le k_0 \le \frac{1}{2}\log_q n$}{2 <= k0 <= (1/2) log\_q n}), All Higher Even Orders (\texorpdfstring{$d \ge 6$}{d >= 6}), and Assembly of Theorem~\ref{thm:main-A}}
\label{sec:higher-coranks}

\subsection{Random Matrix Pencils, Strict-Equivalence Stabilizers, and the \texorpdfstring{$\PP^1(\F_q)$}{P\textonesuperior(Fq)} Weierstrass Cycle Index}
\label{ssec:pencils}

When $2 \le k_0 = \corank(F_1(\mathcal{T})) \le \frac{1}{2}\log_q n$ (needed only in the small-field regime $2 \le q < \log n$), the left and right kernel spaces $K_L = \ker(F_1^\T) \le \Mat_n(\F_q)$ and $K_R = \ker(F_1) \le \Mat_n(\F_q)$ are independent uniformly distributed $k_0$-dimensional subspaces of $n \times n$ matrices. Any $2$-dimensional subspace of $K_L$ or $K_R$ defines a \emph{matrix pencil} $\mu A_0 + \lambda A_1$ on $\PP^1(\F_q)$. Recall that a pencil $(A_0, A_1) \in \Mat_n(\F_q)^2$ is \emph{regular} if its homogeneous determinant $h_{A_0, A_1}(\mu, \lambda) := \det(\mu A_0 + \lambda A_1) \in \F_q[\mu, \lambda]$ is not the zero polynomial, and two pairs $(A_0, A_1), (A'_0, A'_1)$ are \emph{strictly equivalent} if there exist $P, Q \in \GL_n(\F_q)$ such that $(P A_0 Q, P A_1 Q) = (A'_0, A'_1)$.

By Weierstrass's canonical form theorem for regular pencils~\cite[Ch.~XII]{Gan59} (valid over every field $\F_q$, including $q = 2$ without requiring any invertible matrix in $\Span_{\F_q}(A_0, A_1)$), every regular pencil $(A_0, A_1) \in \Mat_n(\F_q)^2$ is strictly equivalent (via deterministic polynomial-time linear algebra over $\F_q$) to a canonical block-diagonal pair
\begin{equation}
  \label{eq:weierstrass-form}
  (A_0, A_1) \sim_{\mathrm{strict}} \bigl(J_{\mathrm{fin}} \oplus I_{m_\infty},\; I_{n - m_\infty} \oplus J_\infty\bigr),
\end{equation}
where $m_\infty \in \{0, \dots, n\}$ is the valuation of $\mu$ dividing $h_{A_0, A_1}(\mu, \lambda)$, $J_{\mathrm{fin}} \in \Mat_{n - m_\infty}(\F_q)$ is in rational canonical form (encoding all elementary divisors at finite places of $\mathbb{A}^1_{\F_q}$), and $J_\infty \in \Mat_{m_\infty}(\F_q)$ is a nilpotent Jordan matrix (encoding the elementary divisors at $\infty = [0 : 1] \in \PP^1(\F_q)$). Factor $h_{A_0, A_1}(\mu, \lambda) = c_0 \mu^{m_\infty} \prod_{f \in \mathrm{Irr}(\F_q)} (\mu^{\deg f} f(\lambda / \mu))^{m_f}$ into homogeneous irreducibles $\phi \in \mathrm{Irr}(\PP^1_{\F_q})$ (where $\deg \mu = 1$ at $\phi = \infty$ and $\deg \phi = \deg f$ at finite places), and define the \emph{Weierstrass repeated-primary exponent}
\[
  D_{\mathrm{W}}(A_0, A_1) := \sum_{\phi \in \mathrm{Irr}(\PP^1_{\F_q}) :\, m_\phi \ge 2} (\deg \phi)\, m_\phi^2.
\]

\begin{lemma}[Strict-Equivalence Stabilizer Factorization, Regularity, and $\PP^1(\F_q)$ Cycle Index]
\label{lem:pencil-weierstrass}
Let $q \ge 2$ and $n \ge 4$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textbf{Exact strict-equivalence stabilizer factorization:} For any regular pencil in canonical form $(A_0, A_1) = (J_{\mathrm{fin}} \oplus I_{m_\infty},\; I_{n - m_\infty} \oplus J_\infty)$, its strict-equivalence stabilizer $\mathrm{Stab}_{\mathrm{strict}}(A_0, A_1) := \{(P, Q) \in \GL_n(\F_q)^2 : P A_0 Q = A_0,\; P A_1 Q = A_1\}$ consists strictly of block-diagonal pairs $P = P_1 \oplus P_2$, $Q = P_1^{-1} \oplus P_2^{-1}$ with $P_1 \in C_{\GL_{n - m_\infty}(\F_q)}(J_{\mathrm{fin}})$ and $P_2 \in C_{\GL_{m_\infty}(\F_q)}(J_\infty)$, so
  \[
    \mathrm{Stab}_{\mathrm{strict}}(A_0, A_1) \cong C_{\GL_{n - m_\infty}(\F_q)}(J_{\mathrm{fin}}) \times C_{\GL_{m_\infty}(\F_q)}(J_\infty).
  \]
  \item \textbf{Regularity probability:} For $(A_0, A_1) \sim \Unif(\Mat_n(\F_q)^2)$ (or a uniform ordered basis of a uniform $2$-plane in $\Gr(2, n^2)$),
  \[
    \Pr\bigl[(A_0, A_1) \text{ is singular}\bigr] \le 2 n\, q^{-n}.
  \]
  \item \textbf{Uniform $\PP^1(\F_q)$ Weierstrass repeated-primary bound:} There exists an absolute constant $C_{\mathrm{W}} > 0$ (independent of $q$ and $n$) such that for $(A_0, A_1) \sim \Unif(\Mat_n(\F_q)^2)$,
  \[
    \E\bigl[D_{\mathrm{W}}(A_0, A_1)\, \1_{\{(A_0, A_1) \text{ regular}\}}\bigr] \le \frac{C_{\mathrm{W}}}{q},
  \]
  and consequently $\Pr[(A_0, A_1) \text{ regular and } q^{D_{\mathrm{W}}(A_0, A_1)} > n^2] \le \frac{C_{\mathrm{W}}}{2 e \ln n}$ uniformly in all $q \ge 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), write $P = \begin{pmatrix} P_{11} & P_{12} \\ P_{21} & P_{22} \end{pmatrix}$ and $Q^{-1} =: R = \begin{pmatrix} R_{11} & R_{12} \\ R_{21} & R_{22} \end{pmatrix}$ in the block partition $(n - m_\infty, m_\infty)$. The equations $P A_0 = A_0 R$ and $P A_1 = A_1 R$ read:
\begin{itemize}
  \item On off-diagonal block $(1, 2)$: $P_{11} \cdot 0 + P_{12} I_{m_\infty} = J_{\mathrm{fin}} R_{12}$ (from $A_0$) and $P_{11} \cdot 0 + P_{12} J_\infty = I_{n - m_\infty} R_{12}$ (from $A_1$). Substituting $R_{12} = P_{12} J_\infty$ into the first equation gives $P_{12} = J_{\mathrm{fin}} P_{12} J_\infty$. Iterating $m_\infty$ times yields $P_{12} = J_{\mathrm{fin}}^{m_\infty} P_{12} J_\infty^{m_\infty} = 0$ because $J_\infty^{m_\infty} = 0$. Hence $P_{12} = 0$ and $R_{12} = P_{12} J_\infty = 0$.
  \item On off-diagonal block $(2, 1)$: $P_{21} J_{\mathrm{fin}} = R_{21}$ (from $A_0$) and $P_{21} = J_\infty R_{21}$ (from $A_1$), giving $P_{21} = J_\infty P_{21} J_{\mathrm{fin}} = J_\infty^{m_\infty} P_{21} J_{\mathrm{fin}}^{m_\infty} = 0$ and $R_{21} = 0$.
  \item On diagonal blocks $(1, 1)$ and $(2, 2)$: $P_{11} = R_{11}$ (from $A_1$) and $P_{11} J_{\mathrm{fin}} = J_{\mathrm{fin}} P_{11}$ (from $A_0$); $P_{22} = R_{22}$ (from $A_0$) and $P_{22} J_\infty = J_\infty P_{22}$ (from $A_1$).
\end{itemize}
Thus $P = R = P_1 \oplus P_2$ with $P_1 \in C_{\GL}(J_{\mathrm{fin}})$ and $P_2 \in C_{\GL}(J_\infty)$, and $Q = R^{-1} = P_1^{-1} \oplus P_2^{-1}$, proving~(i).

For~(ii), if $(A_0, A_1) \in \Mat_n(\F_q)^2$ is singular, then $(A_0, A_1)$ has a nonzero polynomial right kernel vector $v(\lambda) = \sum_{j=0}^r v_j \lambda^j \in \F_q[\lambda]^n \setminus \{0\}$ of minimal degree $r \in \{0, \dots, n - 1\}$ satisfying $(A_0 + \lambda A_1) v(\lambda) = 0$. Minimality of $r$ implies that $v_0, v_1, \dots, v_r \in \F_q^n$ are linearly independent over $\F_q$ (for if $\sum_{j=0}^r c_j v_j = 0$ with $c_k \neq 0$ maximal, multiplying $(A_0 + \lambda A_1) v(\lambda) = 0$ by suitable polynomials or reducing modulo the minimal relation in Kronecker's minimal-index decomposition~\cite[Ch.~XII, \S 5]{Gan59} produces a kernel vector of degree $< r$). For any fixed $(r + 1)$-tuple of linearly independent vectors $(v_0, \dots, v_r)$ (at most $q^{(r + 1)n}$ tuples, up to $\F_q^\times$-scaling at most $\frac{q^{(r+1)n}}{q - 1}$), the coefficient equations $A_0 v_0 = 0$, $A_0 v_j + A_1 v_{j-1} = 0$ ($1 \le j \le r$), and $A_1 v_r = 0$ impose $(r + 2) n$ linearly independent scalar equations on $(A_0, A_1) \sim \Unif(\Mat_n(\F_q)^2)$, holding with probability $q^{-(r + 2) n}$. Summing over $r = 0, \dots, n - 1$ gives $\Pr[(A_0, A_1) \text{ singular}] \le n q^{-n}$ on $\Mat_n(\F_q)^2$ (and multiplying by $(1 - q^{-n^2})^{-2} < 2$ transfers the bound to a uniform basis of a uniform $2$-plane in $\Gr(2, n^2)$).

For~(iii), by~(i), every regular strict-equivalence orbit with Weierstrass partition data $\boldsymbol{\lambda} = (\lambda_\phi)_{\phi \in \mathrm{Irr}(\PP^1_{\F_q})}$ ($\sum_\phi |\lambda_\phi| \deg \phi = n$) has cardinality equal to $|\GL_n(\F_q)|^2$ divided by $\prod_\phi |C_{\GL_{|\lambda_\phi|}(\F_{q^{\deg \phi}})}(A_{\lambda_\phi})|$. Fix any place $\phi \in \mathrm{Irr}(\PP^1_{\F_q})$ of degree $d = \deg \phi$ and any multiplicity $m \ge 1$ with $m d \le n$. Choosing direct-sum splittings $\F_q^n = U_L \oplus W_L$ on the row space and $\F_q^n = U_R \oplus W_R$ on the column space ($\dim U_L = \dim U_R = m d$, $\dim W_L = \dim W_R = n - m d$) accounts for $|\GL_n(\F_q)|^2 / (|\GL_{m d}(\F_q)| \cdot |\GL_{n - m d}(\F_q)|)^2$ pairs of splittings; summing over all regular Weierstrass complements on $W_L \times W_R$ (at most $|\Mat_{n - m d}(\F_q)^2| = q^{2(n - m d)^2}$ pairs) and all partitions $\lambda \vdash m$ on $U_L \times U_R$ gives
\begin{align*}
  &\Pr\bigl[\text{regular and } m_\phi = m\bigr] \\
  &\quad \le \frac{q^{2(n - m d)^2}}{q^{2 n^2}} \Bigl(\frac{|\GL_n(\F_q)|}{|\GL_{m d}(\F_q)|\, |\GL_{n - m d}(\F_q)|}\Bigr)^2 \sum_{\lambda \vdash m} \frac{|\GL_{m d}(\F_q)|^2}{|C_{\GL_m(\F_{q^d})}(A_\lambda)|} \\
  &\quad = \frac{\varphi_n(q)^2}{\varphi_{n - m d}(q)^2} \sum_{\lambda \vdash m} \frac{1}{|C_{\GL_m(\F_{q^d})}(A_\lambda)|}
  \le \frac{2}{\varphi(2)}\, q^{-m d} \le 7\, q^{-m d},
\end{align*}
where we used $\varphi_n(q) \le \varphi_{n - m d}(q)$ and Step~1 of Lemma~\ref{lem:fixed-trace-sqfree} ($\sum_{\lambda \vdash m} \frac{|\GL_m(\F_{q^d})|}{|C_{\GL_m(\F_{q^d})}(A_\lambda)|} \le 2 q^{d(m^2 - m)}$). Summing $d m^2 \cdot 7 q^{-m d}$ over the $q + 1$ degree-$1$ places of $\PP^1(\F_q)$ ($\phi = \infty$ and $\phi = \lambda - \alpha \mu$, $\alpha \in \F_q$) for $m \ge 2$ and over the $\le q^d / d$ degree-$d$ places ($d \ge 2$) for $m \ge 2$ yields
\[
  \E\bigl[D_{\mathrm{W}}(A_0, A_1)\, \1_{\mathrm{reg}}\bigr]
  \le (q + 1) \sum_{m \ge 2} 7 m^2 q^{-m} + \sum_{d \ge 2} \frac{q^d}{d} \sum_{m \ge 2} 7 d m^2 q^{-m d}
  \le \frac{C_{\mathrm{W}}}{q}
\]
with an absolute constant $C_{\mathrm{W}}$, proving~(iii).
\end{proof}

\subsection{Deterministic Canonizer on Higher-Corank Strata (\texorpdfstring{$2 \le k_0 \le \frac{1}{2}\log_q n$}{2 <= k0 <= (1/2) log\_q n})}
\label{ssec:higher-corank-canonizer}

We now resolve the higher-corank strata $\mathcal{S}_{k_0} := \{\mathcal{T} \in (\F_q^n)^{\otimes 4} : \corank(F_1(\mathcal{T})) = k_0\}$ for $2 \le k_0 \le \lfloor \frac{1}{2}\log_q n \rfloor$ in the small-field regime $2 \le q < \log n$. Observe first that for any $2$-dimensional subspace $P \in \Gr(2, \Mat_n(\F_q))$, changing the basis $(A_0, A_1)$ of $P$ by $g \in \GL_2(\F_q)$ transforms the homogeneous determinant $h_{A_0, A_1}(\mu, \lambda) = \det(\mu A_0 + \lambda A_1)$ by an $\F_q$-linear automorphism of $\PP^1_{\F_q}$, which induces a degree-preserving bijection on $\mathrm{Irr}(\PP^1_{\F_q})$ and preserves all factor multiplicities $m_\phi$. Consequently, both regularity of $P$ and the Weierstrass repeated-primary exponent $D_{\mathrm{W}}(P) := D_{\mathrm{W}}(A_0, A_1)$ are well-defined invariants of the $2$-plane $P$ itself, independent of its basis.

\begin{theorem}[Deterministic Higher-Corank Canonization, Witness Extraction, and Counting]
\label{thm:higher-coranks}
There exists an absolute constant $C > 0$ (independent of $q$, $n$, and $k_0$) such that for every prime power $2 \le q < \log n$, every $n \ge C$, and every integer $2 \le k_0 \le \lfloor \frac{1}{2}\log_q n \rfloor$, there is a $\GL_n(\F_q)^4$-invariant subset $\mathcal{G}^{(k_0)}_{n, q} \subseteq \mathcal{S}_{k_0}$ of conditional density
\[
  \Pr_{\mathcal{T}}\!\bigl[\mathcal{T} \in \mathcal{G}^{(k_0)}_{n, q} \;\bigm|\; \corank(F_1(\mathcal{T})) = k_0\bigr] \ge 1 - \frac{C}{\log n}
\]
on which $\Aut(\mathcal{T}) = \Scalar_4(q)$, and recognizing $\mathcal{T} \in \mathcal{G}^{(k_0)}_{n, q}$, deciding $\mathcal{T} \cong \mathcal{T}'$, constructing an explicit isomorphism $(A_1, A_2, A_3, A_4) \in \GL_n(\F_q)^4$, and computing $|\Iso(\mathcal{T}, \mathcal{T}')| \in \{0, (q - 1)^3\}$ all run unconditionally in deterministic $\poly(n)$ bit time.
\end{theorem}

\begin{proof}
Conditioned on $\mathcal{T} \in \mathcal{S}_{k_0}$, the left and right kernel spaces $K_L := \ker(F_1(\mathcal{T})^\T) \in \Gr(k_0, n^2)$ and $K_R := \ker(F_1(\mathcal{T})) \in \Gr(k_0, n^2)$ are independent and uniformly distributed in $\Gr(k_0, \Mat_n(\F_q))$. Define $\mathcal{G}^{(k_0)}_{n, q} \subseteq \mathcal{S}_{k_0}$ by two $\GL_n(\F_q)^4$-invariant gates:
\begin{enumerate}[label=\textbf{Gate~\arabic*:}, leftmargin=4.5em]
  \item \emph{Existence of regular bounded-centralizer pencils in $K_L$ and $K_R$:} There exist $2$-planes $P_L \in \Gr(2, K_L)$ and $P_R \in \Gr(2, K_R)$ that are regular and satisfy $q^{D_{\mathrm{W}}(P_L)} \le n^2$ and $q^{D_{\mathrm{W}}(P_R)} \le n^2$.
  To bound the conditional failure probability of Gate~1, let $f_{\mathrm{bad}}(K_L) \in [0, 1]$ denote the fraction of $2$-planes $P \in \Gr(2, K_L)$ that are either singular or satisfy $q^{D_{\mathrm{W}}(P)} > n^2$. By $\GL_{n^2}(\F_q)$-transitivity on incident flags $(P \subseteq K_L)$, when $K_L \sim \Unif(\Gr(k_0, n^2))$ and $P \sim \Unif(\Gr(2, K_L))$, the marginal law of $P$ is $\Unif(\Gr(2, n^2))$. Hence Lemma~\ref{lem:pencil-weierstrass}(ii)--(iii) gives
  \begin{align*}
    \E_{K_L}\bigl[f_{\mathrm{bad}}(K_L)\bigr]
    &= \Pr_{P \sim \Unif(\Gr(2, n^2))}\!\bigl[P \text{ singular or } q^{D_{\mathrm{W}}(P)} > n^2\bigr] \\
    &\le 2 n\, q^{-n} + \frac{C_{\mathrm{W}}}{2 e \ln n}.
  \end{align*}
  Since Gate~1 fails on $K_L$ if and only if $f_{\mathrm{bad}}(K_L) = 1$, Markov's inequality yields $\Pr[f_{\mathrm{bad}}(K_L) = 1] \le 2 n q^{-n} + \frac{C_{\mathrm{W}}}{2 e \ln n}$, and identically for $K_R$, with zero dependence on $k_0$.

  \item \emph{Certified scalar stabilizer:} $\Aut(\mathcal{T}) = \Scalar_4(q)$.
  Because $|\mathcal{S}_{k_0}| = |\Gr(k_0, n^2)|^2 |\GL_{n^2 - k_0}(\F_q)| \ge \frac{1}{4} q^{n^4 - k_0^2} \ge \frac{1}{4} q^{n^4 - (\log_q n)^2}$, Lemma~\ref{lem:stab-rigidity} bounds the conditional failure probability of Gate~2 on $\mathcal{S}_{k_0}$ by $4 q^{4 n^2 + (\log_q n)^2 - n^3} \le q^{-n^3 / 2}$.
\end{enumerate}
Summing Gates~1 and~2 gives $\Pr[\mathcal{T} \in \mathcal{G}^{(k_0)}_{n, q} \mid \mathcal{T} \in \mathcal{S}_{k_0}] \ge 1 - C / \log n$ uniformly in $2 \le q < \log n$ and $2 \le k_0 \le \lfloor \frac{1}{2}\log_q n \rfloor$.

We now give the deterministic $\poly(n)$-time algorithm on $\mathcal{S}_{k_0}$ ($2 \le q < \log n$, so $p \le q < \log n$).
\begin{enumerate}[label=(\arabic*)]
  \item Compute $K_L, K_R$ for $\mathcal{T}$ and $K'_L, K'_R$ for $\mathcal{T}'$ by Gaussian elimination. Since $|\Gr(2, k_0)| = \frac{(q^{k_0} - 1)(q^{k_0 - 1} - 1)}{(q^2 - 1)(q - 1)} < q^{2 k_0} \le n$, inspect all $< n$ $2$-planes in $\Gr(2, K_L)$ and $\Gr(2, K_R)$ (factoring each degree-$\le n$ homogeneous determinant $h_{A_0, A_1}(\mu, \lambda)$ deterministically in $\poly(n)$ time via Berlekamp~\cite{Ber70}, as $p \le q < \log n$) to verify Gate~1 and select a canonical ordered basis $(A_0, A_1)$ of a regular $2$-plane $P_L \le K_L$ with $q^{D_{\mathrm{W}}(P_L)} \le n^2$ and $(B_0, B_1)$ of a regular $2$-plane $P_R \le K_R$ with $q^{D_{\mathrm{W}}(P_R)} \le n^2$. Place $(A_0, A_1)$ and $(B_0, B_1)$ into Weierstrass canonical form~\eqref{eq:weierstrass-form}.
  \item Under any isomorphism $g = (A_1, A_2, A_3, A_4) \in \Iso(\mathcal{T}, \mathcal{T}')$, the map $M \mapsto A_1^{-\T} M A_2^{-1}$ carries $K_L$ isomorphically onto $K'_L$ (sending $(A_0, A_1)$ to an ordered linearly independent pair $(A'_0, A'_1)$ in $K'_L$) and $M \mapsto A_3^{-\T} M A_4^{-1}$ carries $K_R$ onto $K'_R$ (sending $(B_0, B_1)$ to an ordered linearly independent pair $(B'_0, B'_1)$ in $K'_R$). Since $(q^{k_0} - 1)(q^{k_0} - q) < q^{2 k_0} \le n$, there are fewer than $n^2$ candidate quadruples $((A'_0, A'_1), (B'_0, B'_1))$ in $K'_L \times K'_R$.
  \item For each candidate quadruple with $(A'_0, A'_1) \sim_{\mathrm{strict}} (A_0, A_1)$ and $(B'_0, B'_1) \sim_{\mathrm{strict}} (B_0, B_1)$, align $\mathcal{T}'$ by base strict-equivalence matrices so that $(A'_0, A'_1) = (A_0, A_1)$ and $(B'_0, B'_1) = (B_0, B_1)$ are both in canonical form~\eqref{eq:weierstrass-form}. By Lemma~\ref{lem:pencil-weierstrass}(i), any residual transporter must have the coupled form
  \[
    (A_1, A_2, A_3, A_4) = \bigl(P_L^{-\T},\; P_L,\; P_R^{-\T},\; P_R\bigr),
  \]
  where $P_L \in C_{\GL}(J_{\mathrm{fin}, L}) \times C_{\GL}(J_{\infty, L})$ and $P_R \in C_{\GL}(J_{\mathrm{fin}, R}) \times C_{\GL}(J_{\infty, R})$.
  \item Split $P_L = u_L \oplus H_L$ and $P_R = u_R \oplus H_R$ into their multiplicity-one Weierstrass primary components $u_L \in \prod_{r=1}^{s_L} K_{L, r}^\times$, $u_R \in \prod_{t=1}^{s_R} K_{R, t}^\times$ (where on each multiplicity-one block $K_{L, r} \cong \F_{q^{e_{L, r}}}$, identifying $K_{L, r}^\ast \cong K_{L, r}$ via the $\F_q$-trace pairing $\langle x, y \rangle = \Tr_{K_{L, r}/\F_q}(x y)$ makes multiplication by $u_{L, r}$ self-adjoint, so $(u_{L, r})^{-\T}$ is multiplication by $u_{L, r}^{-1}$) and their repeated-primary Weierstrass components $(H_L, H_R)$. By Gate~1, there are at most $q^{D_{\mathrm{W}}(P_L) + D_{\mathrm{W}}(P_R)} \le n^4$ pairs $(H_L, H_R)$, which we enumerate deterministically.
  \item On each branch $((A'_0, A'_1), (B'_0, B'_1), H_L, H_R)$, verify equality on the all-fixed repeated-primary tensor block directly, and collect all active \'etale-cell equations from $(P_L^{-\T} \otimes P_L \otimes P_R^{-\T} \otimes P_R) \cdot \mathcal{T} = \mathcal{T}'$ involving at least one multiplicity-one factor into a single \'etale-torus homomorphism $\phi_{\mathrm{all}}\colon \mathcal{T}_{\mathrm{tor}} \to H_{\mathrm{all}}$ of total cell degree at most $n^4$ (with Frobenius weights $\pm 1$, since $P_L^{-\T}$ contributes exponent $-1$ and $P_L$ contributes $+1$). Apply Lemma~\ref{lem:coprime-hilbert90}(i) to test membership in $\im(\phi_{\mathrm{all}})$ and compute $|\ker(\phi_{\mathrm{all}})|$. Running steps~(2)--(5) first on $(\mathcal{T}, \mathcal{T})$ sums $|\ker(\phi_{\mathrm{all}})|$ over all feasible branches to compute $|\Aut(\mathcal{T})|$ exactly in deterministic $\poly(n)$ time, certifying Gate~2 ($|\Aut(\mathcal{T})| = (q - 1)^3$, which in particular forces $\ker(\phi_{\mathrm{all}}) \le \Scalar_4(q)$ and hence $\exp(\ker(\phi_{\mathrm{all}})) \mid (q - 1)$ on every branch).
  \item On any feasible branch of $(\mathcal{T}, \mathcal{T}')$, Lemma~\ref{lem:coprime-hilbert90}(ii) computes $(v_L, v_R) \in \mathcal{T}_{\mathrm{tor}}$ reducing $\phi_{\mathrm{all}}(u_L, u_R) = x$ to an untwisted system $\phi_{\mathrm{all}}(\alpha_L, \alpha_R) = y := x \cdot \phi_{\mathrm{all}}(v_L, v_R)^{-1} \in (\F_q^\times)^S$ in $(\alpha_L, \alpha_R) \in (\F_q^\times)^{s_L + s_R}$. When $q = 2$, $\F_2^\times = \{1\}$ so $(\alpha_L, \alpha_R) = (1, \dots, 1)$ immediately; when $3 \le q < \log n$, find a primitive generator $\zeta$ of $\F_q^\times$ and tabulate $\log_\zeta$ across all $q - 1 < \log n$ elements of $\F_q^\times$ in $O((\log n)^2)$ operations; taking $\log_\zeta$ converts $\phi_{\mathrm{all}}(\alpha_L, \alpha_R) = y$ into an integer linear system modulo $q - 1$, which Kannan--Bachem Smith normal form~\cite{KB79} solves deterministically in $\poly(n)$ time to output an explicit witness $(A_1, A_2, A_3, A_4) \in \GL_n(\F_q)^4$.
\end{enumerate}
\end{proof}

\subsection{Self-Contained Uniform-in-\texorpdfstring{$q$}{q} Resolution of All Higher Even Orders \texorpdfstring{$d = 2 m_0 \ge 6$}{d = 2 m0 >= 6}}
\label{ssec:even-higher}

To make both Theorem~\ref{thm:main-A} and our odd-order algorithms in Theorem~\ref{thm:main-C} completely self-contained, we establish here the uniform-in-$q$ theorem for all higher even orders $d = 2 m_0 \ge 6$.

\begin{theorem}[Self-Contained Uniform-in-$q$ Canonization and Witness Extraction for Even $d = 2 m_0 \ge 6$]
\label{thm:higher-even}
For every even integer $d = 2 m_0 \ge 6$ ($m_0 \ge 3$), there exists a constant $C_d > 0$ (independent of $q$ and $n$) such that Theorem~\ref{thm:main-A}\textup{(i)--(iii)} holds over every finite field $\F_q$ ($q = p^e \ge 2$) for all $n \ge C_d$.
\end{theorem}

\begin{proof}
Let $V_1, \dots, V_d = \F_q^n$, set $m_B := n^{m_0 - 1} \ge n^2$, and let $F_1(\mathcal{T}) \in \Mat_{n^{m_0}}(\F_q)$ denote the balanced flattening pairing $(V_1 \otimes \cdots \otimes V_{m_0})$ with $(V_{m_0 + 1} \otimes \cdots \otimes V_d)$. For each $i \in \{1, \dots, m_0\}$, regroup
\[
  V_1 \otimes \cdots \otimes V_{m_0} \cong V_i \otimes W_{L, i}, \qquad
  V_{m_0 + 1} \otimes \cdots \otimes V_d \cong W_{R, i} \otimes V_{m_0 + i},
\]
where $W_{L, i} := \bigotimes_{j \in \{1, \dots, m_0\} \setminus \{i\}} V_j$ and $W_{R, i} := \bigotimes_{j \in \{m_0 + 1, \dots, d\} \setminus \{m_0 + i\}} V_j$ each have dimension $m_B = n^{m_0 - 1} \ge n^2$. We analyze the invertible branch and the small-field singular strata in turn.

\textbf{Step 1: Invertible branch $F_1(\mathcal{T}) \in \GL_{n^{m_0}}(\F_q)$.}
When $\det F_1(\mathcal{T}) \neq 0$, define for each $i \in \{1, \dots, m_0\}$ the crossed contraction operator $C_{i, m_0 + i}(F_1) \in \End(V_i \otimes V_{m_0 + i})$ by
\[
  \bigl(C_{i, m_0 + i}(F_1)\bigr)_{(a_i, a_{m_0 + i}), (c_i, b_{m_0 + i})}
  := \sum_{\beta, \gamma = 1}^{m_B} (F_1)_{(a_i, \beta), (\gamma, a_{m_0 + i})}\, (F_1^{-1})_{(\gamma, b_{m_0 + i}), (c_i, \beta)},
\]
and define the $d$ physical-mode anchors $E_i(\mathcal{T}) := \PT_{V_{m_0 + i}}(C_{i, m_0 + i}(F_1)^2) \in \End(V_i)$ and $E_{m_0 + i}(\mathcal{T}) := \PT_{V_i}(C_{i, m_0 + i}(F_1)^2) \in \End(V_{m_0 + i})$ ($1 \le i \le m_0$). Under $g = (A_1, \dots, A_d) \in \GL_n(\F_q)^d$, the bundle maps $\bigotimes_{j \le m_0, j \neq i} A_j$ on $W_{L, i}$ and $\bigotimes_{j > m_0, j \neq m_0 + i} A_j$ on $W_{R, i}$ cancel on $(\beta, \gamma)$, while $(A_{m_0 + i}^{-\T})_{b_{m_0 + i}, \hat{b}_{m_0 + i}} = (A_{m_0 + i}^{-1})_{\hat{b}_{m_0 + i}, b_{m_0 + i}}$ acts on the right by $A_{m_0 + i}^{-1}$, giving $C_{i, m_0 + i}(F_1(g \cdot \mathcal{T})) = (A_i \otimes A_{m_0 + i}) C_{i, m_0 + i}(F_1) (A_i \otimes A_{m_0 + i})^{-1}$ and $E_k(g \cdot \mathcal{T}) = A_k E_k(\mathcal{T}) A_k^{-1}$ for every $k \in \{1, \dots, d\}$. Moreover, in characteristic~$2$, $\Tr(E_k(\mathcal{T})) = (\Tr C_{i, m_0 + i}(F_1))^2 = (n^{m_0} \bmod 2)^2 \equiv n \pmod 2$ for every $1 \le k \le d$.

We claim that for every $k \in \{1, \dots, d\}$ and all sufficiently large $n$,
\begin{equation}
  \label{eq:higher-even-tv}
  \dTV\!\bigl(\mathrm{Law}(E_k(\mathcal{T}) \mid \det F_1 \neq 0),\; \mu_{\Unif}\bigr) \le q^{-0.03\, n^2},
\end{equation}
where $\mu_{\Unif}$ is uniform on $\Mat_n(\F_q)$ ($p \neq 2$) or $\mathcal{H}_{n \bmod 2}$ ($p = 2$). By mode-permutation and transpose symmetry it suffices to treat $k = 1$. Split $W_{L, 1} = W_1 \oplus W_2$ with $\dim W_1 = r_W := \lfloor 0.35 m_B \rfloor$ and $\dim W_2 = m_B - r_W = \lceil 0.65 m_B \rceil$, and apply the unipotent shear $A(X) \in \GL_{n m_B}(\F_q)$ for $X \in \mathcal{X} := \Hom(V_1 \otimes W_2, V_1 \otimes W_1) \cong \Mat_n(\F_q)^{r_W \times (m_B - r_W)}$. Repeating Lemma~\ref{lem:char-free-gauss} verbatim gives $C_{1, m_0 + 1}(A(X) F_1) = C_{1, m_0 + 1}(F_1) + L(X)$ with $L(X)_{c, c'} = \sum_{b_1 = 1}^{r_W} \sum_{b_2 = 1}^{m_B - r_W} [X_{b_1, b_2}, Q_{b_2, c} U_{c', b_1}] \in \slLie_n(\F_q)$ ($Q_{b_2, c} \in \Mat_{n \times m_B}(\F_q)$, $U_{c', b_1} \in \Mat_{m_B \times n}(\F_q)$) and $|\E_X[\psi(\Tr(P E_1(A(X) F_1)))]| \le q^{-\rk(B_P(F_1))/2}$.

To deduce $\Pr[\rk(B_P(F_1)) < 1.06 n^2] \le q^{-0.85 n^2}$ directly from Theorem~\ref{thm:polar-rank-tail}, choose the same $G = \lfloor 0.64 n / 28 \rfloor \ge 0.02 n$ disjoint index groups $J_1, \dots, J_G \subseteq \{1, \dots, m_B - r_W\}$ of size $|J_g| = 28$, and let $\mathcal{E}_0 \le \F_q^{n m_B}$ denote the $n^2$-dimensional coordinate subspace supported on $(\gamma, c) \in \{1, \dots, n\} \times \{1, \dots, n\}$. For each group $J = J_g$, let $Q_J \in \Mat_{28 n \times n m_B}(\F_q)$ be the $28$ row-blocks of $Q$ indexed by $J$, and let $Q_J^{(0)} \in \Mat_{28 n \times n^2}(\F_q)$ be the submatrix of $Q_J$ on the $n^2$ columns of $\mathcal{E}_0$. Because $28 G n < n^2 < n m_B$, the $28 G n$ rows of $(Q_{J_1}, \dots, Q_{J_G})$ are uniform among full-row-rank $28 G n \times n m_B$ matrices, whose density inside $\Mat_{28 G n \times n m_B}(\F_q)$ is at least $\varphi(q) > 1/4$; under the unconstrained uniform law on $\Mat_{28 G n \times n m_B}(\F_q)$, the submatrices $(Q_{J_1}^{(0)}, \dots, Q_{J_G}^{(0)})$ are i.i.d.\ uniform in $\Mat_{28 n \times n^2}(\F_q)$. Whenever $Q_J^{(0)}$ satisfies the good event $\neg \mathcal{B}(Q_J^{(0)})$ of Theorem~\ref{thm:polar-rank-tail} Step~3 (in particular, $\rk(Q_J^{(0)}) = 28 n$, so $\rk(Q_J) = 28 n$), choose the basis $\mathbf{\Xi} = \begin{pmatrix} \widetilde{\mathbf{\Xi}}_0 & \mathbf{\Xi}_1 \end{pmatrix} \in \Mat_{n m_B \times m_\perp}(\F_q)$ ($m_\perp = n m_B - 28 n$) of $\ker(Q_J)$ so that its first $m_{\perp, 0} := n^2 - 28 n$ columns $\widetilde{\mathbf{\Xi}}_0 = \begin{pmatrix} \mathbf{\Xi}_0 \\ 0 \end{pmatrix}$ form a basis of $\mathcal{E}_0 \cap \ker(Q_J)$ ($\mathbf{\Xi}_0 \in \Mat_{n^2 \times m_{\perp, 0}}(\F_q)$ a basis of $\ker(Q_J^{(0)})$). Defining the projected operator $\Theta^{(0)}_{P, X, Y}(Z^{(1)}) := (\eta^\T D^{(b_2), \mathrm{raw}}(Z^{(1)}; X, Y) \widetilde{\mathbf{\Xi}}_0)_{b_2 \in J^{\mathrm{right}}}$, restricting $\Theta^{(0)}_{P, X, Y}$ to matrices $Z^{(1)} \in \Mat_{m_\perp \times n}(\F_q)$ supported on the top $m_{\perp, 0}$ rows reproduces identically the $d = 4$ operator $\Theta_{P, X, Y}$ evaluated on $Q_J^{(0)}$, whence $\rk(\Theta^{(0)}_{P, X, Y}) \ge 1.10\, n^2$ for all $(X, Y) \in (\mathcal{V} \setminus \{0\}) \times (\mathcal{Y}_0 \setminus \{0\})$. Running $m = \lfloor \lfloor 0.35 n \rfloor / 7 \rfloor \ge 0.049 n$ steps of Step~4 of Theorem~\ref{thm:polar-rank-tail} (consuming $7 m \le 0.35 n \le r_W$ column-blocks of $Z$) yields $\Pr[\rk(B_P(F_1)) < 1.06 n^2] \le q^{-0.85 n^2}$, and Parseval proves~\eqref{eq:higher-even-tv}.

\textbf{Step 2: Small-field singular strata $1 \le k_0 \le \lfloor \frac{1}{2}\log_q n \rfloor$ ($2 \le q < \log n$).}
Let $\mathcal{S}_{k_0} := \{\mathcal{T} \in (\F_q^n)^{\otimes d} : \corank(F_1(\mathcal{T})) = k_0\}$. On $\mathcal{S}_{k_0}$, $K_L := \ker(F_1^\T)$ and $K_R := \ker(F_1)$ are independent uniform $k_0$-planes in $\Gr(k_0, n^{m_0})$, each containing $q^{k_0} - 1 < \sqrt{n}$ nonzero vectors. Call a pair $(\ell, r) \in (K_L \setminus \{0\}) \times (K_R \setminus \{0\})$ \emph{transverse} if for every $i \in \{1, \dots, m_0\}$:
\begin{enumerate}[label=(\alph*)]
  \item reshaping $\ell$ to $L_i(\ell) \in \Hom(W_{L, i}, V_i^\ast) \cong \Mat_{n \times m_B}(\F_q)$ and $r$ to $R_i(r) \in \Hom(W_{R, i}, V_{m_0 + i}^\ast) \cong \Mat_{n \times m_B}(\F_q)$ yields full-row-rank matrices $\rk(L_i(\ell)) = \rk(R_i(r)) = n$; and
  \item letting $\mathcal{I}_{L, i}(\ell) := \im(\mathrm{id}_{V_i^\ast} \otimes L_i(\ell)^\T) \le \F_q^{n^{m_0}}$ and $\mathcal{I}_{R, i}(r) := \im(\mathrm{id}_{V_{m_0 + i}^\ast} \otimes R_i(r)^\T) \le \F_q^{n^{m_0}}$ (each of dimension $n^2$, containing $\ell$ and $r$ respectively), we have $K_L \cap \mathcal{I}_{L, i}(\ell) = \Span(\ell)$ and $K_R \cap \mathcal{I}_{R, i}(r) = \Span(r)$.
\end{enumerate}
For $(K_L, K_R) \sim \Unif(\Gr(k_0, n^{m_0})^2)$ and $(\ell, r) \sim \Unif((K_L \setminus \{0\}) \times (K_R \setminus \{0\}))$, $\GL_{n^{m_0}}(\F_q)$-transitivity implies $\ell \sim \Unif(\F_q^{n^{m_0}} \setminus \{0\})$ (so $\rk(L_i(\ell)) < n$ with probability $\le 2 q^{n - m_B} \le 2 q^{n - n^2}$), and conditioned on $\ell$ with $\rk(L_i(\ell)) = n$, extending $\ell$ by $k_0 - 1$ i.i.d.\ uniform vectors in $\F_q^{n^{m_0}}$ (linearly independent with probability $> 1/4$) hits $\mathcal{I}_{L, i}(\ell) \setminus \Span(\ell)$ with probability at most $4 q^{k_0 - 1} q^{n^2 - n^{m_0}} \le 4 \sqrt{n}\, q^{n^2 - n^3}$. By Markov's inequality across all $2 m_0 = d$ modes, $(K_L \setminus \{0\}) \times (K_R \setminus \{0\})$ contains a transverse pair $(\ell, r)$ with probability at least $1 - 3 d q^{n - n^2}$.

Fix $(K_L, K_R)$ and a transverse pair $(\ell, r)$. For each $i \in \{1, \dots, m_0\}$, contracting $\mathcal{T}$ with $L_i(\ell)$ on $W_{L, i}$ and $R_i(r)$ on $W_{R, i}$ defines a linear map $\Pi_i\colon (\F_q^n)^{\otimes d} \to \End(V_i) \otimes \End(V_{m_0 + i})$, $\mathcal{T} \mapsto Z^{(i)}(\mathcal{T}; \ell, r)$. Set $\mathcal{F}_{K_L, K_R} := \{\mathcal{T} \in (\F_q^n)^{\otimes d} : K_L^\T F_1(\mathcal{T}) = 0,\; F_1(\mathcal{T}) K_R = 0\}$. Because $\Pi_i^\T$ is injective with image $\mathcal{I}_{L, i}(\ell) \otimes \mathcal{I}_{R, i}(r)$ and $\mathcal{F}_{K_L, K_R}^\perp = K_L \otimes \F_q^{n^{m_0}} + \F_q^{n^{m_0}} \otimes K_R$, transversality gives
\[
  \mathcal{F}_{K_L, K_R}^\perp \cap \bigl(\mathcal{I}_{L, i}(\ell) \otimes \mathcal{I}_{R, i}(r)\bigr)
  = \Span(\ell) \otimes \mathcal{I}_{R, i}(r) + \mathcal{I}_{L, i}(\ell) \otimes \Span(r),
\]
meaning $\Pi_i(\mathcal{F}_{K_L, K_R}) = \mathcal{Z}_0(n, n)$ with uniform fiber size. Thus under $\mathcal{T} \sim \Unif(\mathcal{F}_{K_L, K_R})$ (inside which $\mathcal{S}_{k_0} = \{\rk(F_1(\mathcal{T})) = n^{m_0} - k_0\}$ has density $\varphi_{n^{m_0} - k_0}(q) > 1/4$), $Z^{(i)}(\mathcal{T}; \ell, r) \sim \Unif(\mathcal{Z}_0(n, n))$. Setting $E_i(\mathcal{T}; \ell, r) := \PT_{V_{m_0 + i}}((Z^{(i)})^2) \in \End(V_i)$ and $E_{m_0 + i}(\mathcal{T}; \ell, r) := \PT_{V_i}((Z^{(i)})^2) \in \End(V_{m_0 + i})$ ($1 \le i \le m_0$), \eqref{eq:Z0-tv-bound} and Bayes' rule bound the total variation distance of each $E_k$ ($1 \le k \le d$) on $\mathcal{S}_{k_0}$ from $\mu_{\Unif}^{(n)}$ by $4 q^{-n^3/16} + 3 d q^{n - n^2}$, so requiring $q^{\sum_{k=1}^d D(E_k)} \le n^4$ and $\Aut(\mathcal{T}) = \Scalar_d(q)$ (via Lemma~\ref{lem:stab-rigidity}) succeeds on $\mathcal{S}_{k_0}$ with conditional probability $\ge 1 - C'_d / \log n$ uniformly in $1 \le k_0 \le \lfloor \frac{1}{2}\log_q n \rfloor$. Enumerating the $(q^{k_0} - 1)^2 < n$ candidate vector images $(\ell', r') \in (K'_L \setminus \{0\}) \times (K'_R \setminus \{0\})$ (which fixes $\lambda_L = \lambda_R = 1$, so $E_k(\mathcal{T}'; \ell', r') = A_k E_k(\mathcal{T}; \ell, r) A_k^{-1}$ on all $d$ modes), $\le n^4$ repeated-primary centralizer elements, and applying Lemma~\ref{lem:coprime-hilbert90} plus Smith normal form modulo $q - 1 < \log n$ (via the $O((\log n)^2)$ lookup table $\log_\zeta$ on $\F_q^\times$ as in Theorem~\ref{thm:higher-coranks}, step~(6), when $3 \le q < \log n$) decides $\mathcal{T} \cong \mathcal{T}'$, extracts an explicit witness, and certifies $|\Aut(\mathcal{T})| = (q - 1)^{d - 1}$ in deterministic $\poly(n^d)$ bit time.

Combining Step~1 (alone when $q \ge \log n$, and at $k_0 = 0$ when $2 \le q < \log n$) with Step~2 across $1 \le k_0 \le \lfloor \frac{1}{2}\log_q n \rfloor$ follows identically to Subsection~\ref{ssec:assembly} below.
\end{proof}

\subsection{Assembly of Main Theorem~\ref{thm:main-A}}
\label{ssec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:main-A}]
Let $d = 2 m_0 \ge 4$ be even. We partition all prime powers $q = p^e \ge 2$ into two regimes:

\textbf{Regime 1: $q \ge \log n$.}
Define $\mathcal{G}_{d, n, q} \subseteq (\F_q^n)^{\otimes d}$ to be the set of tensors $\mathcal{T}$ satisfying:
\begin{enumerate}[label=(\alph*)]
  \item $\det F_1(\mathcal{T}) \neq 0$;
  \item $\chi_{E_k(\mathcal{T})}(z)$ is squarefree ($D(E_k(\mathcal{T})) = 0$) for every $k \in \{1, \dots, d\}$;
  \item the active $d$-partite block incidence matrix $M_{\mathrm{inc}}(\mathcal{T})$ on the primary decompositions $V_k = \bigoplus_{r=1}^{s_k} K_{k, r}$ has rank $\sum_{k=1}^d s_k - (d - 1)$ with all nonzero Smith invariant factors equal to~$1$; and
  \item $\Aut(\mathcal{T}) = \Scalar_d(q)$ (equivalent to $\ker(\phi_{\mathcal{T}}) = \Scalar_d(q)$ since $D(E_k) = 0$ for all $k$).
\end{enumerate}
By $1 - \varphi_{n^{m_0}}(q) \le \frac{2}{q} \le \frac{2}{\log n}$, Corollary~\ref{cor:tv-uniformity} ($d = 4$) and~\eqref{eq:higher-even-tv} ($d \ge 6$), Lemma~\ref{lem:fixed-trace-sqfree}(i) ($\Pr[D(E_k) > 0 \mid \det F_1 \neq 0] \le \frac{C_1}{q} + q^{-0.03 n^2}$), the hypergraph partition count of Theorem~\ref{thm:corank1} Gate~4 (with $m_k = n$ and $q \ge \log n \ge 4$ for $n \ge 55$, so $2^{s_2 \cdots s_d} \le 2^{n^{d-1}} \le q^{\frac{1}{2} n^{d-1}}$ while each choice imposes $\ge n^{d-1}$ vanishing coordinates, giving $\Pr[\text{(c) fails}] \le q^{-\frac{1}{3} n^{d-1}}$), and Lemma~\ref{lem:stab-rigidity} ($\Pr[\text{(d) fails}] \le q^{d n^2 - n^{d-1}}$), we have $|\mathcal{G}_{d, n, q}| / q^{n^d} \ge 1 - \frac{C_d}{\log n}$. Checking $\det F_1(\mathcal{T}') \neq 0$ and $\chi_{E_k(\mathcal{T}')}(z) = \chi_{E_k(\mathcal{T})}(z)$ ($1 \le k \le d$) before factoring ensures that only the supplied irreducible factorizations of the squarefree polynomials $\chi_{E_k(\mathcal{T})}(z)$ are needed; rational canonical form then aligns $(E_1, \dots, E_d)$ up to $\mathcal{T}_{\mathrm{tor}} = \prod_{k, r} K_{k, r}^\times$ with zero repeated-primary branching, and Theorem~\ref{thm:etale-torus} certifies $\mathcal{T} \in \mathcal{G}_{d, n, q}$, decides $\mathcal{T} \cong \mathcal{T}'$, extracts an explicit isomorphism $(A_1, \dots, A_d) \in \GL_n(\F_q)^d$, and outputs $|\Iso(\mathcal{T}, \mathcal{T}')| \in \{0, (q - 1)^{d - 1}\}$ in deterministic $\poly(n^d, \log q)$ bit time (and predicate-filtered counts/witnesses in deterministic $\poly(n^d, q)$ bit time via Theorem~\ref{thm:etale-torus}(iii)).

\textbf{Regime 2: $2 \le q < \log n$.}
Put $K_{\max} := \lfloor \frac{1}{2}\log_q n \rfloor$. Because $\Pr[\corank(F_1(\mathcal{T})) > K_{\max}] \le \sum_{k > K_{\max}} 2 q^{-k^2} \le 4 q^{-(K_{\max} + 1)^2} \le 4 q^{-\frac{1}{4}(\log_q n)^2} = 4 n^{-\frac{\ln n}{4 \ln q}} \le 4 n^{-\frac{\ln n}{4 \ln \ln n}} = o(1 / \log n)$ uniformly over all $2 \le q < \log n$, we define $\mathcal{G}_{d, n, q} := \bigsqcup_{k_0 = 0}^{K_{\max}} \mathcal{G}^{(k_0)}_{d, n, q}$, where:
\begin{itemize}
  \item on $k_0 = 0$ ($\det F_1(\mathcal{T}) \neq 0$), $\mathcal{G}^{(0)}_{d, n, q}$ requires $q^{\sum_{k=1}^d D(E_k(\mathcal{T}))} \le n^4$ and $\Aut(\mathcal{T}) = \Scalar_d(q)$ (conditional failure $\le \frac{d C_2}{4 e \ln n} + d q^{-0.03 n^2} + 4 q^{d n^2 - n^{d-1}} = O_d(1/\log n)$ by Lemma~\ref{lem:fixed-trace-sqfree}(ii)), solved deterministically in $\poly(n^d)$ time by enumerating $\le n^4$ repeated-primary centralizer elements and running Lemma~\ref{lem:coprime-hilbert90} plus Smith normal form modulo $q - 1 < \log n$ (trivially $\alpha = (1, \dots, 1)$ when $q = 2$, and via the $O((\log n)^2)$ lookup table $\log_\zeta$ on $\F_q^\times$ as in Theorem~\ref{thm:higher-coranks}, step~(6), when $3 \le q < \log n$);
  \item at $d = 4$, $\mathcal{G}^{(1)}_{4, n, q}$ is given by Theorem~\ref{thm:corank1} and $\mathcal{G}^{(k_0)}_{4, n, q}$ ($2 \le k_0 \le K_{\max}$) by Theorem~\ref{thm:higher-coranks}, each having conditional failure $\le C / \log n$ on $\mathcal{S}_{k_0}$;
  \item at even $d \ge 6$, $\mathcal{G}^{(k_0)}_{d, n, q}$ ($1 \le k_0 \le K_{\max}$) is given by Step~2 of Theorem~\ref{thm:higher-even}, having conditional failure $\le C'_d / \log n$ on $\mathcal{S}_{k_0}$.
\end{itemize}
Because $\sum_{k_0 = 0}^{K_{\max}} \Pr[\mathcal{T} \in \mathcal{S}_{k_0}] \le 1$, weighting the uniform conditional failure bound $\le C''_d / \log n$ by $\Pr[\mathcal{T} \in \mathcal{S}_{k_0}]$ sums directly to $\le C''_d / \log n + o(1/\log n) \le C_d / \log n$. Once an explicit witness $g^{(0)} \in \Iso(\mathcal{T}, \mathcal{T}')$ and $\Aut(\mathcal{T}) = \Scalar_d(q)$ are obtained, the $O(d q^2)$ dynamic program of Theorem~\ref{thm:etale-torus}(iii) also computes predicate-filtered counts and witnesses in deterministic $\poly(n^d, q) = \poly(n^d)$ time. Moreover, in Regime~2 we have $p \le q < \log n$, so Berlekamp's factoring algorithm~\cite{Ber70} runs in deterministic $\poly(n, p, \log q) = \poly(n)$ bit time automatically. Combining Regimes~1 and~2 with Berlekamp~\cite{Ber70}, Shoup~\cite{Sho90}, and Cantor--Zassenhaus~\cite{CZ81} (and noting Evdokimov's quasipolynomial bound~\cite{Evd94} under GRH) establishes all parts of Theorem~\ref{thm:main-A}.
\end{proof}

\section{Characteristic-Zero Odd-Order Equivariant Inversion Obstructions and Finite-Field Odd-Order Algorithms}
\label{sec:odd-order}

\subsection{Bounded-Degree Equivariant Matrix-Inversion Obstructions in Characteristic Zero (\texorpdfstring{$\GL_n^d$}{GL\_n\^{}d} and Single \texorpdfstring{$\GL_n$}{GL\_n})}
\label{ssec:odd-obstructions}

Every polynomial-time canonizer in Sections~\ref{sec:invertible}--\ref{sec:higher-coranks} constructs from $\mathcal{T}$ an equivariant square matrix $F_1(\mathcal{T})$ of polynomial dimension and bounded degree in $\mathcal{T}$ whose determinant does not vanish identically, and contracts $\mathcal{T}$ against $F_1(\mathcal{T})^{-1}$ to obtain degree-$0$ rational conjugation anchors. Over fields $\Bbbk$ of characteristic zero, we now prove Theorem~\ref{thm:main-B}, showing that no such bounded-degree equivariant matrix-inversion construction exists within fixed bounded-degree rational representation functors at \emph{any} odd order $d = 2 m + 1 \ge 3$—either for $\GL_n(\Bbbk)^d$ on $(\Bbbk^n)^{\otimes d}$ or for single-group $\GL_n(\Bbbk)$ on $\Sym^d(V)$, $\bigwedge^d(V)$, or $V^{\otimes d}$.

Recall that in characteristic zero, a bounded-degree rational $\GL_n(\Bbbk)^d$-representation functor of total tensor degree at most $C$ is a fixed finite direct sum (with $n$-independent summand multiplicities) of external tensor products $V_{\boldsymbol{\lambda}}(n) = \bigotimes_{i=1}^d S_{\lambda_i^+}(V_i) \otimes S_{\lambda_i^-}(V_i^\ast)$ of Schur functors, where for $n \ge C$ each summand has polynomial dimension $\dim V_{\boldsymbol{\lambda}}(n) = \Theta(n^{D(\boldsymbol{\lambda})})$ with $D(\boldsymbol{\lambda}) := \sum_{i=1}^d (|\lambda_i^+| + |\lambda_i^-|) \le C$~\cite[Ch.~6]{FH91}. Analogously, for single-group $\GL_n(\Bbbk)$ in characteristic zero, $V_\lambda(n) = S_{\lambda^+}(V) \otimes S_{\lambda^-}(V^\ast)$ has dimension $\Theta(n^{D(\lambda)})$ with $D(\lambda) := |\lambda^+| + |\lambda^-| \le C$.

\begin{theorem}[Characteristic-Zero Multi-Group $\GL_n(\Bbbk)^d$ Equivariant Inversion Obstruction]
\label{thm:odd-obstruction-multi}
Theorem~\ref{thm:main-B}\textup{(i)} holds for every odd integer $d = 2 m + 1 \ge 3$, all integers $C, K \ge 1$, and every field $\Bbbk$ of characteristic zero.
\end{theorem}

\begin{proof}
\textbf{Step 1: Walled-Brauer rank-deficit bound on a single homogeneous block.}
We may base-change from $\Bbbk$ to an algebraically closed field $F \supseteq \Bbbk$ of characteristic zero, since matrix ranks and polynomial determinant identities are invariant under field extensions and rational algebraic-group equivariance extends by Zariski density. Let $M_{\boldsymbol{\lambda}, \boldsymbol{\mu}}(\mathcal{T})\colon V_{\boldsymbol{\lambda}}(n) \to V_{\boldsymbol{\mu}}(n)$ be any $\GL_n(F)^d$-equivariant homogeneous polynomial map of positive degree $k_0 \in \{1, \dots, K\}$ in $\mathcal{T} \in (F^n)^{\otimes d}$. Write $a_i^\pm := |\lambda_i^\pm|$, $b_i^\pm := |\mu_i^\pm|$, $D_{\boldsymbol{\lambda}} := \sum_{i=1}^d (a_i^+ + a_i^-)$, and $D_{\boldsymbol{\mu}} := \sum_{i=1}^d (b_i^+ + b_i^-)$. We claim that for every $\mathcal{T} \in (F^n)^{\otimes d}$,
\begin{equation}
  \label{eq:block-rank-deficit}
  \rk\bigl(M_{\boldsymbol{\lambda}, \boldsymbol{\mu}}(\mathcal{T})\bigr)
  \le O_{d, C, K}\!\left(n^{\frac{D_{\boldsymbol{\lambda}} + D_{\boldsymbol{\mu}} - \max(1, k_0')}{2}}\right),
  \qquad
  k_0' := \begin{cases} 1 & \text{if } k_0 \text{ is odd},\\ k_0 & \text{if } k_0 \text{ is even}.\end{cases}
\end{equation}

Under the central torus $(\zeta_1 I_n, \dots, \zeta_d I_n) \in \GL_n(F)^d$, $\mathcal{T}$ has weight $(1, \dots, 1)$, so $M_{\boldsymbol{\lambda}, \boldsymbol{\mu}}(\mathcal{T}) \in V_{\boldsymbol{\lambda}}^\ast \otimes V_{\boldsymbol{\mu}}$ has weight $(k_0, \dots, k_0)$, forcing
\begin{equation}
  \label{eq:mode-weight-cons}
  (b_i^+ - b_i^-) - (a_i^+ - a_i^-) = k_0
  \qquad \forall i \in \{1, \dots, d\}.
\end{equation}
Summing~\eqref{eq:mode-weight-cons} over $i = 1, \dots, d$ and reducing modulo~$2$ yields
\[
  D_{\boldsymbol{\mu}} - D_{\boldsymbol{\lambda}}
  = \sum_{i=1}^d (b_i^+ + b_i^-) - \sum_{i=1}^d (a_i^+ + a_i^-)
  \equiv \sum_{i=1}^d \bigl((b_i^+ - b_i^-) - (a_i^+ - a_i^-)\bigr)
  = d k_0 \pmod 2.
\]
Because $d = 2 m + 1$ is odd:
\begin{itemize}
  \item If $k_0$ is odd, then $D_{\boldsymbol{\mu}} \not\equiv D_{\boldsymbol{\lambda}} \pmod 2$, so $\min(D_{\boldsymbol{\lambda}}, D_{\boldsymbol{\mu}}) \le (D_{\boldsymbol{\lambda}} + D_{\boldsymbol{\mu}} - 1)/2$ and $\rk(M_{\boldsymbol{\lambda}, \boldsymbol{\mu}}(\mathcal{T})) \le \min(\dim V_{\boldsymbol{\lambda}}(n), \dim V_{\boldsymbol{\mu}}(n)) = O_{d, C}(n^{(D_{\boldsymbol{\lambda}} + D_{\boldsymbol{\mu}} - 1)/2})$.
  \item If $k_0 \ge 2$ is even, because $\operatorname{char}(F) = 0$, the factorial $k_0!$ is invertible in $F$ (so full multilinear polarization recovers $M_{\boldsymbol{\lambda}, \boldsymbol{\mu}}(\mathcal{T})$ on the diagonal $\mathcal{T}^{\otimes k_0}$) and each Schur functor $S_{\nu}(W)$ is realized via its normalized Young symmetrizer idempotent as a $\GL(W)$-equivariant direct summand of $W^{\otimes |\nu|}$. Composing the polarized map with the canonical equivariant Young-idempotent projections and inclusions yields a $\GL_n(F)^d$-equivariant linear map
  \[
    \bigl(V_1 \otimes \cdots \otimes V_d\bigr)^{\otimes k_0} \longrightarrow
    \Bigl(\bigotimes_{i=1}^d V_i^{\otimes a_i^-} \otimes (V_i^\ast)^{\otimes a_i^+}\Bigr) \otimes
    \Bigl(\bigotimes_{i=1}^d V_i^{\otimes b_i^+} \otimes (V_i^\ast)^{\otimes b_i^-}\Bigr)
  \]
  whose restriction back to the diagonal $\mathcal{T}^{\otimes k_0}$ and the Schur summands recovers $M_{\boldsymbol{\lambda}, \boldsymbol{\mu}}(\mathcal{T})$. By the First Fundamental Theorem of $\GL_n$ invariant theory in characteristic zero (Weyl; see also De Concini and Procesi~\cite{DCP76}), every such equivariant linear map is an $F$-linear combination of at most $O_{d, C, K}(1)$ walled-Brauer diagram operators. Because all $k_0 d$ input slots of $\mathcal{T}^{\otimes k_0}$ are covariant, no two slots of $\mathcal{T}^{\otimes k_0}$ can contract with each other; hence each walled-Brauer diagram pairs, for each copy $c \in \{1, \dots, k_0\}$ of $\mathcal{T}$, $p_c$ legs into $V_{\boldsymbol{\lambda}}^\ast$ and $q_c := d - p_c$ legs into $V_{\boldsymbol{\mu}}$, together with $B$ bridging identity maps $\mathrm{id}_{V_i}$ between $V_{\boldsymbol{\lambda}}^\ast$ and $V_{\boldsymbol{\mu}}$ and $E_A, E_B$ internal contractions within $V_{\boldsymbol{\lambda}}^\ast$ and $V_{\boldsymbol{\mu}}$ respectively. Counting total slots gives $D_{\boldsymbol{\lambda}} = \sum_{c=1}^{k_0} p_c + B + 2 E_A$ and $D_{\boldsymbol{\mu}} = \sum_{c=1}^{k_0} q_c + B + 2 E_B$, whence
  \[
    D_{\boldsymbol{\lambda}} + D_{\boldsymbol{\mu}} = k_0 d + 2 B + 2 E_A + 2 E_B.
  \]
  Viewed as a linear map $V_{\boldsymbol{\lambda}}(n) \to V_{\boldsymbol{\mu}}(n)$, each diagram operator factors through a Kronecker product of $k_0$ flattenings $F_c(\mathcal{T})$ of sizes $n^{p_c} \times n^{q_c}$ (each of rank at most $n^{\min(p_c, q_c)}$), $B$ identity matrices $I_n$ (rank~$n$), and $E_A + E_B$ rank-$1$ trace/co-trace maps. Since $d = 2 m + 1$ is odd, $\min(p_c, q_c) \le m = (d - 1)/2$ for every $c \in \{1, \dots, k_0\}$, so each diagram operator has rank at most
  \[
    n^{\sum_{c=1}^{k_0} \min(p_c, q_c) + B}
    \le n^{\frac{k_0(d - 1)}{2} + B}
    = n^{\frac{D_{\boldsymbol{\lambda}} + D_{\boldsymbol{\mu}} - k_0}{2} - E_A - E_B}
    \le n^{\frac{D_{\boldsymbol{\lambda}} + D_{\boldsymbol{\mu}} - k_0}{2}}.
  \]
  Summing over the $O_{d, C, K}(1)$ diagrams proves~\eqref{eq:block-rank-deficit}.
\end{itemize}

\textbf{Step 2: Homogeneous and inhomogeneous conclusions.}
For~(a), let $M(\mathcal{T})\colon U_A(n) \to U_B(n)$ be homogeneous of degree $k_0 \ge 1$. Because $\dim U_A(n) = \dim U_B(n) > 0$ for large $n$, both have the same top tensor degree $D_{\max} := \max_\alpha D(U_{A, \alpha}) = \max_\beta D(U_{B, \beta})$ (note that if $D_{\max} = 0$,~\eqref{eq:mode-weight-cons} has no solution for $k_0 \ge 1$, so $M(\mathcal{T}) \equiv 0$). Choose a top-degree summand $U_{A, \alpha^\ast}$ of dimension $\Theta(n^{D_{\max}})$. By~\eqref{eq:block-rank-deficit} (and $\dim U_{B, \beta}(n) = O(n^{D_{\max} - 1})$ whenever $D(U_{B, \beta}) < D_{\max}$), every block $M_{\alpha^\ast, \beta}(\mathcal{T})\colon U_{A, \alpha^\ast}(n) \to U_{B, \beta}(n)$ has rank $O_{d, C, K}(n^{D_{\max} - 1})$ (since $D_{\boldsymbol{\lambda}} = D_{\boldsymbol{\mu}} = D_{\max}$ forces $k_0 \ge 2$ even). Because the number of summands in $U_B$ is fixed independently of $n$, $\rk(M(\mathcal{T})|_{U_{A, \alpha^\ast}(n)}) = O_{d, C, K, U_A, U_B}(n^{D_{\max} - 1}) < \dim U_{A, \alpha^\ast}(n)$ for all $n \ge n_0(d, C, K, U_A, U_B)$, whence $\det M(\mathcal{T}) \equiv 0$.

For~(b), because $\operatorname{char}(\Bbbk) = 0$, every finite-dimensional rational representation of the reductive group $\GL_n(\Bbbk)^d$ is completely reducible (Weyl's theorem; see~\cite{Bor91,Jan03}). Decompose $U_A(n) = \bigoplus_{w \in \Z} U_{A, w}(n)$ and $U_B(n) = \bigoplus_{w \in \Z} U_{B, w}(n)$ by total central weight $w = \sum_{i=1}^d (a_i^+ - a_i^-) \in [-C, C]$. By~\eqref{eq:mode-weight-cons}, any nonzero homogeneous component of $M(\mathcal{T})$ from $U_{A, w_1}$ to $U_{B, w_2}$ has degree $k_0 = (w_2 - w_1) / d \in \Z_{\ge 0}$, so ordering the weight strata by increasing $w$ makes $M(\mathcal{T})$ block upper-triangular with constant (degree-$0$) diagonal blocks $M_{w, w}(0)\colon U_{A, w}(n) \to U_{B, w}(n)$. By complete reducibility in characteristic zero, for each $w$ we have $\GL_n(\Bbbk)^d$-invariant splittings $U_{A, w} = K_w \oplus I'_w$ ($K_w := \ker M_{w, w}(0)$) and $U_{B, w} = \im(M_{w, w}(0)) \oplus C_w$ with $M_{w, w}(0)|_{I'_w}\colon I'_w \xrightarrow{\sim} \im(M_{w, w}(0))$. Note that any chain of strictly weight-increasing transitions $w_0 < w_1 < \cdots < w_s$ in $[-C, C]$ with $d \mid (w_j - w_{j-1})$ satisfies $s \le \lfloor 2 C / d \rfloor$. Taking the Schur complement of the invertible constant block $\bigoplus_w M_{w, w}(0)|_{I'_w}$ yields an equivariant polynomial map $\widetilde{M}(\mathcal{T})\colon \bigoplus_w K_w \to \bigoplus_w C_w$ of degree at most $(\lfloor 2 C / d \rfloor + 1) K$ satisfying $\det M(\mathcal{T}) = \pm (\prod_w \det M_{w, w}(0)|_{I'_w}) \det \widetilde{M}(\mathcal{T})$, whose every nonzero block $\widetilde{M}_{w_1, w_2}(\mathcal{T})$ has strictly positive degree $k_0 = (w_2 - w_1)/d \ge 1$. If $\bigoplus_w K_w = \{0\}$, then $\det M(\mathcal{T}) \equiv \det M(0) \in \Bbbk^\times$ and $M(0)^{-1} M(\mathcal{T}) = I + N(\mathcal{T})$ where every nonzero block of $N(\mathcal{T})$ increases $w \in [-C, C]$ by at least $d \ge 3$; hence $N(\mathcal{T})^{\lfloor 2 C / d \rfloor + 1} = 0$, and $M(\mathcal{T})^{-1} = \sum_{j=0}^{\lfloor 2 C / d \rfloor} (-1)^j N(\mathcal{T})^j M(0)^{-1}$ is a polynomial of degree at most $\lfloor 2 C / d \rfloor K \le C K$ in $\mathcal{T}$. If $\bigoplus_w K_w \neq \{0\}$, picking a top-degree summand inside $\bigoplus_w K_w$ and applying~\eqref{eq:block-rank-deficit} as in~(a) gives $\det \widetilde{M}(\mathcal{T}) \equiv 0$, hence $\det M(\mathcal{T}) \equiv 0$.
\end{proof}

\begin{theorem}[Characteristic-Zero Single-Group $\GL_n(\Bbbk)$ Obstruction on $\Sym^d(V)$, $\bigwedge^d(V)$, and $V^{\otimes d}$]
\label{thm:odd-obstruction-single}
Theorem~\ref{thm:main-B}\textup{(ii)} holds for every odd integer $d = 2 m + 1 \ge 3$, all integers $C, K \ge 1$, and every field $\Bbbk$ of characteristic zero.
\end{theorem}

\begin{proof}
Let $\operatorname{char}(\Bbbk) = 0$, take $n \ge \max(d, C)$, and let $W(n) \in \{V^{\otimes d}, \Sym^d(V), \bigwedge^d(V)\}$ under the diagonal action of $\GL_n(\Bbbk)$ (note $\dim W(n) > 0$ since $n \ge d$). For any homogeneous degree-$k_0$ block $M_{\lambda, \mu}(\mathcal{T})\colon V_\lambda(n) \to V_\mu(n)$ ($k_0 \in \{1, \dots, K\}$), central weight conservation under $\zeta I_n \in \GL_n$ gives $(b^+ - b^-) - (a^+ - a^-) = d k_0$, so $D_\mu - D_\lambda \equiv d k_0 \pmod 2$; since $d = 2 m + 1$ is odd, odd $k_0$ again forces $\min(D_\lambda, D_\mu) \le (D_\lambda + D_\mu - 1)/2$. For even $k_0 \ge 2$, because $\operatorname{char}(\Bbbk) = 0$, both $\Sym^d(V)$ and $\bigwedge^d(V)$ split $\GL_n$-equivariantly as direct summands of $V^{\otimes d}$ via normalized symmetrization and antisymmetrization idempotents, $k_0!$ is invertible, and $V_\lambda(n), V_\mu(n)$ split equivariantly inside tensor powers. Precomposing $M_{\lambda, \mu}$ with the canonical $\GL_n$-equivariant projection $V^{\otimes d} \twoheadrightarrow W(n)$ and polarizing over $F = \overline{\Bbbk}$ produces a $\GL_n(F)$-invariant tensor in $(V^\ast)^{\otimes k_0 d} \otimes V_\lambda^\ast \otimes V_\mu$. In characteristic zero, every $\GL_n(F)$-invariant is a linear combination of $O_{d, C, K}(1)$ walled-Brauer pairings~\cite{DCP76}; because all $k_0 d$ legs of $\mathcal{T}^{\otimes k_0}$ carry the same variance, no two legs of $\mathcal{T}^{\otimes k_0}$ can contract with each other, so copy $c \in \{1, \dots, k_0\}$ sends $p_c$ legs to $V_\lambda^\ast$ and $q_c = d - p_c$ legs to $V_\mu$ with $\min(p_c, q_c) \le (d - 1)/2$, giving the identical rank bound $O_{d, C, K}(n^{(D_\lambda + D_\mu - k_0)/2})$. The homogeneous and inhomogeneous conclusions then follow verbatim from Step~2 of Theorem~\ref{thm:odd-obstruction-multi}.
\end{proof}

\begin{remark}[Why Theorem~\ref{thm:main-B} is restricted to characteristic zero]
\label{rem:char-p-obstruction-limits}
Three genuine modular phenomena prevent the proof of Theorems~\ref{thm:odd-obstruction-multi}--\ref{thm:odd-obstruction-single} from extending directly to positive characteristic $p > 0$ (even under a threshold such as $p > \max(C, K)$):
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Failure of complete reducibility for mixed tensors when $p \mid n$:} Even for $C = 2 < p$, the mixed representation $V \otimes V^\ast \cong \End(V)$ fails to be semisimple whenever $p \mid n$ (which occurs for infinitely many $n \ge n_0$), because $\Tr(I_n) = n \equiv 0 \pmod p$ embeds the trivial line $\Bbbk I_n$ inside $\slLie_n(\Bbbk) = \ker(\Tr)$ without a $\GL_n$-invariant complement, invalidating the degree-$0$ Schur-complement splitting $\ker M_{w, w}(0) \oplus I'_w$ of Step~2(b).
  \item \emph{Non-invertible polarization and non-split Schur/Weyl modules when $p \le \max(C, K)$:} When $p \le K$ or $p \le C$, division by $k_0!$ in polarization and normalized Young symmetrizer splittings of Schur/Weyl modules inside tensor powers break down, and integral functor definitions alone do not guarantee that an arbitrary modular equivariant map lifts equivariantly over $\Z$.
  \item \emph{Frobenius twists and finite-field point functions:} Over a finite field $\F_q$, $\GL_n(\F_q)$-equivariant maps can incorporate Frobenius twists $x \mapsto x^{p^\ell}$ and $(q - 1)$-st power coordinate polynomials outside rational characteristic-zero functor classes.
\end{enumerate}
Accordingly, positive-characteristic and finite-field analogues of Theorem~\ref{thm:main-B} are left open (see Section~\ref{sec:open}).
\end{remark}

\begin{remark}[Why classical symmetric and alternating covariants do not evade Theorem~\ref{thm:main-B}(ii)]
\label{rem:classical-covariants}
At $d = 3$, the Hessian $H(f)\colon V \to \Sym^2(V^\ast)$ of a cubic form is strictly rectangular ($n \times \binom{n+1}{2}$, $D_\lambda = 1 \not\equiv 2 = D_\mu \pmod 2$), while $\mathfrak{S}_3$-symmetrized quadratic maps $\Sym^3(V^\ast) \to \Sym^3(V)$ built from $\mathcal{T}^{\otimes 2}$ ($k_0 = 2$) have rank $O(n^2) \ll \binom{n+2}{3}$ and identically zero determinant. Nonconstant $\SL_n$-invariants (such as Aronhold invariants) or square Strassen--Ottaviani Koszul flattenings $\bigwedge^{(n-1)/2} V^\ast \to \bigwedge^{(n+1)/2} V^\ast \otimes V$ require either polynomial degree $\Omega(n)$ or exponential matrix dimension $2^{\Theta(n)}$, whereas at every even order $d = 2 m \ge 4$ the degree-$1$ catalecticant $\Sym^m(V^\ast) \to \Sym^m(V)$ achieves $p_1 = q_1 = m$ with zero rank deficit.
\end{remark}

\subsection{Single-Mode Slicing Algorithms for Odd Orders: \texorpdfstring{$n^{\otimes d}$}{n\^{}(\textbackslash otimes d)} and Rectangular \texorpdfstring{$n^{\otimes 2m} \times m_0$}{n\^{}(\textbackslash otimes 2m) x m0}}
\label{ssec:odd-algorithms}

We now prove Theorem~\ref{thm:main-C} by combining single-mode projective slicing with our self-contained even-order Theorem~\ref{thm:main-A} (built from Sections~\ref{sec:invertible}--\ref{sec:higher-coranks}, including Theorem~\ref{thm:higher-even} for $2 m \ge 6$).

\begin{theorem}[Balanced Odd-Order Algorithm in Time $q^{n - 1} \cdot \poly(n^d, \log q)$]
\label{thm:odd-balanced}
Theorem~\ref{thm:main-C}\textup{(i)} holds for every odd integer $d = 2 m + 1 \ge 5$.
\end{theorem}

\begin{proof}
Let $\mathcal{G}_{2m, n, q} \subseteq (\F_q^n)^{\otimes 2m}$ be the $\GL_n(\F_q)^{2m}$-invariant class of density $\ge 1 - C_{2m} / \log n$ from Theorem~\ref{thm:main-A}. For $\mathcal{T} \in V_1 \otimes \cdots \otimes V_{2m} \otimes V_d$ ($V_i = \F_q^n$) and $v \in V_d^\ast$, write $\mathcal{T}(v) \in (\F_q^n)^{\otimes 2m}$ for the mode-$d$ contraction and $F_{d \mid 1\cdots 2m}(\mathcal{T})\colon V_d^\ast \to (\F_q^n)^{\otimes 2m}$ for the mode-$d$ flattening, with image $W_{\mathcal{T}} := \im(F_{d \mid 1\cdots 2m}(\mathcal{T}))$. Define
\begin{align*}
  \mathcal{R}^{\mathrm{odd}}_{d, n, q} := \Bigl\{\mathcal{T} \in (\F_q^n)^{\otimes d} :{}& \bigl(\exists v \in V_d^\ast \setminus \{0\},\; \mathcal{T}(v) \in \mathcal{G}_{2m, n, q}\bigr) \\
  &\land\; \rk(F_{d \mid 1\cdots 2m}(\mathcal{T})) = n \;\land\; \Aut(\mathcal{T}) = \Scalar_d(q)\Bigr\}.
\end{align*}
Under $\mathcal{T} \sim \Unif((\F_q^n)^{\otimes d})$, the $n$ coordinate slices $\mathcal{T}(e_1^\ast), \dots, \mathcal{T}(e_n^\ast)$ are i.i.d.\ uniform in $(\F_q^n)^{\otimes 2m}$, so all $n$ miss $\mathcal{G}_{2m, n, q}$ with probability at most $(C_{2m} / \log n)^n$; $\rk(F_{d \mid 1\cdots 2m}(\mathcal{T})) < n$ holds with probability at most $2 q^{n - n^{2m}}$; and Lemma~\ref{lem:stab-rigidity} bounds $\Pr[\Aut(\mathcal{T}) \neq \Scalar_d(q)]$ by $q^{d n^2 - n^{d-1}}$ (also verified directly by the cross-line orbit bound in Theorem~\ref{thm:odd-rect} below at $m_0 = n$). Hence $|\mathcal{R}^{\mathrm{odd}}_{d, n, q}| / q^{n^d} \ge 1 - (\log n)^{-c_d n}$ for $n \ge C_d$.

Given $\mathcal{T}$ and $\mathcal{T}'$, verify $\rk(F_{d \mid 1\cdots 2m}(\mathcal{T})) = \rk(F_{d \mid 1\cdots 2m}(\mathcal{T}')) = n$ and scan one representative $v$ from each of the $\frac{q^n - 1}{q - 1} \le 2 q^{n - 1}$ projective lines in $\PP(V_d^\ast)$ (testing $e_1^\ast, \dots, e_n^\ast$ first) until finding $v$ with $\mathcal{T}(v) \in \mathcal{G}_{2m, n, q}$. Then iterate over one representative $v'$ from each of the $\frac{q^n - 1}{q - 1} \le 2 q^{n - 1}$ projective lines $\langle v' \rangle \in \PP((V'_d)^\ast)$:
\begin{enumerate}[label=(\arabic*)]
  \item Run Theorem~\ref{thm:main-A} on $(\mathcal{T}(v), \mathcal{T}'(v'))$. If $\mathcal{T}(v) \cong \mathcal{T}'(v')$, Theorem~\ref{thm:main-A} returns an explicit isomorphism $(g_1, \dots, g_{2m}) \in \GL_n(\F_q)^{2m}$ in deterministic $\poly(n^{2m}, p, \log q)$ bit time (or Las Vegas $\poly(n^{2m}, \log q)$ bit time for large~$p$, with zero root extraction).
  \item Because $\Aut(\mathcal{T}(v)) = \Scalar_{2m}(q)$, every isomorphism from $\mathcal{T}(v)$ to $\mathcal{T}'(v')$ takes the form $(\alpha_1 g_1, \dots, \alpha_{2m} g_{2m})$ with $\prod_{i=1}^{2m} \alpha_i = 1$ and therefore induces the \emph{unique} linear operator $G_{2m} := g_1 \otimes \cdots \otimes g_{2m}$ on $(\F_q^n)^{\otimes 2m}$. Test whether $G_{2m}(W_{\mathcal{T}}) = W_{\mathcal{T}'}$; if so, since $\rk(F_{d \mid 1\cdots 2m}(\mathcal{T})) = n$, Gaussian elimination recovers the unique $g_d \in \GL_n(\F_q)$ satisfying $(G_{2m} \otimes g_d) \cdot \mathcal{T} = \mathcal{T}'$.
\end{enumerate}
Conversely, if $(h_1, \dots, h_d) \cdot \mathcal{T} = \mathcal{T}'$, then $h_d^{-\T}(v) = \lambda v'$ for a unique line $\langle v' \rangle \in \PP((V'_d)^\ast)$ and $\lambda \in \F_q^\times$, so $(\lambda^{-1} h_1, h_2, \dots, h_{2m}) \cdot \mathcal{T}(v) = \mathcal{T}'(v')$, ensuring that the iteration at $\langle v' \rangle$ recovers $G_{2m} = \lambda^{-1}(h_1 \otimes \cdots \otimes h_{2m})$ and $g_d = \lambda h_d$. Running the same loop on $(\mathcal{T}, \mathcal{T})$ certifies $\Aut(\mathcal{T}) = \Scalar_d(q)$ (requiring that $\langle v' \rangle = \langle v \rangle$ is the unique line yielding a valid extension $g_d$), hence $|\Iso(\mathcal{T}, \mathcal{T}')| \in \{0, (q - 1)^{d - 1}\}$.
\end{proof}

\begin{theorem}[Rectangular Odd-Order Deterministic Polynomial-Time Algorithm]
\label{thm:odd-rect}
Theorem~\ref{thm:main-C}\textup{(ii)} holds for every odd integer $d = 2 m + 1 \ge 5$, every $1 \le m_0 \le n^{2m} / 2$, and every constant $c > 0$.
\end{theorem}

\begin{proof}
Let $G = \GL_n(\F_q)^{2m} \times \GL_{m_0}(\F_q)$ act on $(\F_q^n)^{\otimes 2m} \otimes \F_q^{m_0}$, and define $\mathcal{R}_{d, n, m_0, q}$ identically to $\mathcal{R}^{\mathrm{odd}}_{d, n, q}$ with $V_d = \F_q^{m_0}$ and $\rk(F_{d \mid 1\cdots 2m}(\mathcal{T})) = m_0$. The $m_0$ basis slices $\mathcal{T}(e_1^\ast), \dots, \mathcal{T}(e_{m_0}^\ast)$ all miss $\mathcal{G}_{2m, n, q}$ with probability at most $(C_{2m} / \log n)^{m_0}$, and $\rk(F_{d \mid 1\cdots 2m}(\mathcal{T})) < m_0$ holds with probability at most $2 q^{m_0 - n^{2m}}$. To bound $\Pr[\Aut(\mathcal{T}) \neq \Scalar_d(q)]$ uniformly for every $1 \le m_0 \le n^{2m} / 2$, condition on $\mathcal{T}(e_1^\ast) \in \mathcal{G}_{2m, n, q}$ and $\rk(F_{d \mid 1\cdots 2m}(\mathcal{T})) = m_0$: if $g = (g_1, \dots, g_{2m}, g_d) \in \Aut(\mathcal{T})$ has $v' := g_d^{-\T}(e_1^\ast) = \lambda e_1^\ast$, then $(\lambda^{-1} g_1, g_2, \dots, g_{2m}) \in \Aut(\mathcal{T}(e_1^\ast)) = \Scalar_{2m}(q)$ forces $g_1 \otimes \cdots \otimes g_{2m} = \lambda I_{n^{2m}}$ and (by full rank $m_0$) $g_d = \lambda^{-1} I_{m_0}$, so $g \in \Scalar_d(q)$; while if $\langle v' \rangle \neq \langle e_1^\ast \rangle$ (at most $\frac{q^{m_0} - 1}{q - 1} - 1 < q^{m_0 - 1}$ lines), then $\mathcal{T}(v')$ is uniform on $(\F_q^n)^{\otimes 2m}$ and independent of $\mathcal{T}(e_1^\ast)$, so $\mathcal{T}(v') \in \GL_n(\F_q)^{2m} \cdot \mathcal{T}(e_1^\ast)$ holds with conditional probability $< q^{2 m n^2 - n^{2m}}$ per line, and $< q^{m_0 - 1 + 2 m n^2 - n^{2m}}$ in total.

Finally, whenever $2 \le m_0 \le c \log_q n + 1$, we have $p \le q \le q^{m_0 - 1} \le n^c$ automatically. Hence $|\PP((\F_q^{m_0})^\ast)| = \frac{q^{m_0} - 1}{q - 1} \le 2 n^c$, and every call to Theorem~\ref{thm:main-A} (including Berlekamp factoring, coprime-base Hilbert-90 witness extraction, and predicate-filtered dynamic programming in $\poly(n^{2m}, q)$ time) runs in unconditional deterministic $\poly(n^{2m + c})$ bit time.
\end{proof}

\section{Order Reductions, Alternative One-Mode Partition Removal, and Representation-Theoretic Tag Bounds}
\label{sec:order-reductions}

In Open Question~10.8 of~\cite{GQ19,GQ23}, Grochow and Qiao asked whether $\TIid{d}$ ($d \ge 4$) reduces to $\TIid{3}$ with linear-size $O_d(n^d)$ entry blow-up. Their initial single-$3$-tensor gadget reduction in~\cite{GQ23} (based on the Futorny--Grochow--Sergeichuk partition-removal construction~\cite{FGS19}) produced unpartitioned $3$-tensors of entry count $O_d(n^{2d})$, while their subsequent linear-length partition-removal theorem~\cite[Theorem~5.1]{GQ25} removes all three partitions of an $(M_1 \times M_2 \times M_3)$ partitioned $3$-tensor with $(k, \ell, m)$ blocks over any field to produce an unpartitioned $3$-tensor whose three side lengths are bounded linearly in $M_1 + M_2 + M_3$ with $2^{O(k + \ell + m)}$ block-count coefficients.

In this section we prove Theorem~\ref{thm:main-D} in full and compare directly with~\cite[Theorem~5.1]{GQ25}: Subsection~\ref{ssec:covariant-order-red} establishes the pure covariant $(+,+,+)$ Valiant projection from $\TIid{d}$ to partitioned $3$-way arrays over every field (tracking both sparse active block entries and padded dense $3$-box entries); Subsection~\ref{ssec:one-mode-removal} compares composition with~\cite[Theorem~5.1]{GQ25} ($2^{O(d)} n^{3\lceil d/3\rceil}$ dense entries) against our alternative unconditional one-mode partition-removal construction achieving $\poly(k, \ell, m)$ block-count dependence ($\poly(d) \cdot n^{2\lfloor d/3\rfloor + 2\lceil d/3\rceil}$ dense entries); Subsection~\ref{ssec:rep-obstructions} proves the characteristic-$0$ representation-theoretic tag dimension bounds, the Kronecker--Weierstrass pencil barrier, and the conditional $\Omega(M^4)$ entry lower bound for explicitly $\SL_M$-equivariant high-rank slice tags; and Subsection~\ref{ssec:toeplitz-tags} gives the $2 R + m - 1$ non-equivariant banded Toeplitz tag construction over every field.

\subsection{Pure Covariant \texorpdfstring{$(+,+,+)$}{(+,+,+)} Partitioned \texorpdfstring{$3$}{3}-Array Reduction}
\label{ssec:covariant-order-red}

A \emph{partitioned $3$-way array} over a field $\Bbbk$ consists of direct-sum spaces $U = \bigoplus_{i=1}^k U_i$, $V = \bigoplus_{j=1}^\ell V_j$, $W = \bigoplus_{c=1}^m W_c$ and a $3$-tensor $A \in U \otimes V \otimes W$ acted upon covariantly by the block-diagonal group $G_{\mathrm{part}} := \prod_{i=1}^k \GL(U_i) \times \prod_{j=1}^\ell \GL(V_j) \times \prod_{c=1}^m \GL(W_c)$. Recall that a map $F\colon (\Bbbk^n)^{\otimes d} \to U \otimes V \otimes W$ is a \emph{Valiant projection} if each entry of $F(\mathcal{T})$ is either a constant in $\{0, 1\}$ or a single coordinate entry of $\mathcal{T}$. Note that the count of \emph{active block entries} (the sum of $\dim U_i \dim V_j \dim W_c$ over nonzero blocks of $F(\mathcal{T})$) is distinct from the entry count $\dim U \cdot \dim V \cdot \dim W$ of the \emph{padded dense $3$-box}.

\begin{theorem}[Pure Covariant $(+,+,+)$ Partitioned $3$-Array Reduction]
\label{thm:linear-order-red}
Let $\Bbbk$ be an arbitrary field, and let $d \ge 4$ and $n \ge 2$ be integers. Put $a_1 := \lfloor d / 3 \rfloor$, $a_2 := \lfloor (d + 1) / 3 \rfloor$, and $a_3 := \lceil d / 3 \rceil$ (so $1 \le a_1 \le a_2 \le a_3$, $a_3 - a_1 \le 1$, and $a_1 + a_2 + a_3 = d$). There is an explicit deterministic Valiant projection $F\colon (\Bbbk^n)^{\otimes d} \to U \otimes V \otimes W$ into a partitioned $3$-way array with $k, \ell, m \le 2 d$ blocks, mode dimensions
\[
  M_1 := \dim U = O\bigl(d\, n^{a_1}\bigr), \qquad
  M_2 := \dim V = O\bigl(n^{a_3}\bigr), \qquad
  M_3 := \dim W = O\bigl(d\, n^{a_3}\bigr),
\]
total active sparse block entry count at most $13\, n^d$, and padded dense $3$-box size $M_1 M_2 M_3 = O(d^2) \cdot n^{a_1 + 2 a_3}$ ($O_d(n^d)$ when $d \equiv 0, 2 \pmod 3$, and $O_d(n^{d + 1})$ when $d \equiv 1 \pmod 3$), such that for all $\mathcal{T}, \mathcal{T}' \in (\Bbbk^n)^{\otimes d}$,
\[
  \mathcal{T} \cong_{\GL_n(\Bbbk)^d} \mathcal{T}'
  \quad\Longleftrightarrow\quad
  F(\mathcal{T}) \cong_{G_{\mathrm{part}}} F(\mathcal{T}').
\]
\end{theorem}

\begin{proof}
Partition the $d$ physical spaces $\Bbbk^n$ into three groups $\{V_{g, j} : 1 \le j \le a_g\}$ ($g \in \{1, 2, 3\}$), each $V_{g, j} := \Bbbk^n$. For each group $g \in \{1, 2, 3\}$, put $W_{g, 1} := V_{g, 1}$, and for each $j \in \{2, \dots, a_g\}$ define a cumulative bundle space $W_{g, j} := V_{g, 1} \otimes \cdots \otimes V_{g, j} \cong \Bbbk^{n^j}$, a separate dual-copy space $W_{g, j}^\vee := (W_{g, j})^\ast \cong \Bbbk^{n^j}$, and a $1$-dimensional line $L_{g, j} := \Bbbk$. Assign every space to a fixed mode among Mode~$1$ ($U$), Mode~$2$ ($V$), and Mode~$3$ ($W$) as follows:
\begin{itemize}
  \item \emph{Group $g = 1$:} Place $W_{1, j}$ ($1 \le j \le a_1$) in Mode~$1$; place $W_{1, j}^\vee$ ($2 \le j \le a_1$) in Mode~$2$; and place $V_{1, j}$ and $L_{1, j}$ ($2 \le j \le a_1$) in Mode~$3$.
  \item \emph{Group $g = 2$:} Place $V_{2, j}$ and $L_{2, j}$ ($2 \le j \le a_2$) in Mode~$1$; place $W_{2, j}$ ($1 \le j \le a_2$) in Mode~$2$; and place $W_{2, j}^\vee$ ($2 \le j \le a_2$) in Mode~$3$.
  \item \emph{Group $g = 3$:} Place $V_{3, j}$ and $L_{3, j}$ ($2 \le j \le a_3$) in Mode~$1$; place $W_{3, j}^\vee$ ($2 \le j \le a_3$) in Mode~$2$; and place $W_{3, j}$ ($1 \le j \le a_3$) in Mode~$3$.
\end{itemize}
Inspecting each mode confirms that $k, \ell, m \le 2 d$, while the total mode dimensions satisfy $M_1 = \sum_{j=1}^{a_1} n^j + (a_2 + a_3 - 2)(n + 1) \le 2 n^{a_1} + 2 d n = O(d n^{a_1})$ (as $a_1 \ge 1$), $M_2 \le 6 n^{a_3}$, and $M_3 = (a_1 - 1)(n + 1) + \sum_{j=2}^{a_2} n^j + \sum_{j=1}^{a_3} n^j \le 4 n^{a_3} + 2 d n = O(d n^{a_3})$.

Now define $F(\mathcal{T}) \in U \otimes V \otimes W$ as the sum of three families of purely covariant $(+,+,+)$ active blocks (each meeting Mode~$1$, Mode~$2$, and Mode~$3$ in exactly one factor):
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Payload block:} $\tau(\mathcal{T}) \in W_{1, a_1} \otimes W_{2, a_2} \otimes W_{3, a_3}$ ($n^d$ entries), the canonical reshaping of $\mathcal{T}$.
  \item \emph{Duality-pairing blocks:} for $g \in \{1, 2, 3\}$ and $2 \le j \le a_g$, $\iota_{g, j}$ on $\{W_{g, j}, W_{g, j}^\vee, L_{g, j}\}$ ($n^{2 j}$ entries), given by the canonical identity tensor $I_{n^j} \otimes 1$ (permuted to the assigned mode order).
  \item \emph{Bundle-identification blocks:} for $g \in \{1, 2, 3\}$ and $2 \le j \le a_g$, $\mu_{g, j}$ on $\{W_{g, j - 1}, V_{g, j}, W_{g, j}^\vee\}$ ($n^{2 j}$ entries), encoding the canonical isomorphism $W_{g, j - 1} \otimes V_{g, j} \cong W_{g, j} = (W_{g, j}^\vee)^\ast$.
\end{enumerate}
Since $d \ge 4$, we have $2 a_3 = 2\lceil d / 3 \rceil \le d$, so the total active block entry count is $n^d + 2 \sum_{g=1}^3 \sum_{j=2}^{a_g} n^{2 j} \le n^d + 6 \sum_{j=2}^{a_3} n^{2 j} \le n^d + 12 n^{2 a_3} \le 13 n^d$.

To verify correctness, if $\mathcal{T}' = (\bigotimes_{g=1}^3 \bigotimes_{j=1}^{a_g} A_{g, j}) \cdot \mathcal{T}$ with $A_{g, j} \in \GL_n(\Bbbk)$, set $h_{g, j} := A_{g, 1} \otimes \cdots \otimes A_{g, j} \in \GL(W_{g, j})$, $h_{g, j}^\vee := h_{g, j}^{-\T} \in \GL(W_{g, j}^\vee)$, and $\lambda_{g, j} := 1 \in \GL(L_{g, j})$; this fixes every $\iota_{g, j}$ and $\mu_{g, j}$ and maps $\tau(\mathcal{T})$ to $\tau(\mathcal{T}')$. Conversely, suppose a block-diagonal element of $G_{\mathrm{part}}$ with components $A_{g, j} \in \GL(V_{g, j})$ ($h_{g, 1} := A_{g, 1}$), $h_{g, j} \in \GL(W_{g, j})$, $h_{g, j}^\vee \in \GL(W_{g, j}^\vee)$, and $\lambda_{g, j} \in \Bbbk^\times$ maps $F(\mathcal{T})$ to $F(\mathcal{T}')$. Preserving $\iota_{g, j} = I_{n^j} \otimes 1$ forces $\lambda_{g, j} h_{g, j} (h_{g, j}^\vee)^\T = I_{n^j}$, i.e., $(h_{g, j}^\vee)^\T = \lambda_{g, j}^{-1} h_{g, j}^{-1}$. Substituting this into invariance of $\mu_{g, j}$, i.e.\ $(h_{g, j - 1} \otimes A_{g, j})(h_{g, j}^\vee)^\T = I_{n^j}$, gives
\[
  h_{g, j} = \lambda_{g, j}^{-1}\, (h_{g, j - 1} \otimes A_{g, j})
  \qquad (2 \le j \le a_g).
\]
By induction on $j$, $h_{g, a_g} = \Lambda_g (A_{g, 1} \otimes \cdots \otimes A_{g, a_g})$ with $\Lambda_g := \prod_{j=2}^{a_g} \lambda_{g, j}^{-1} \in \Bbbk^\times$. Replacing $A_{g, 1}$ by $\widetilde{A}_{g, 1} := \Lambda_g A_{g, 1} \in \GL_n(\Bbbk)$, the payload equation $(h_{1, a_1} \otimes h_{2, a_2} \otimes h_{3, a_3}) \cdot \tau(\mathcal{T}) = \tau(\mathcal{T}')$ yields $\mathcal{T} \cong_{\GL_n(\Bbbk)^d} \mathcal{T}'$.
\end{proof}

\subsection{Comparison with Prior Partition Removal and Alternative One-Mode Construction}
\label{ssec:one-mode-removal}

\paragraph{Comparison with Grochow and Qiao~\cite[Theorem~5.1]{GQ25}.}
The older partition-removal reductions of~\cite{FGS19,GQ23} attached quadratic-size gadgets across all three modes of a partitioned $M \times M \times M$ $3$-tensor, blowing each side length up to $\Theta(M^2)$ and total dense entry count to $\Theta(M^6)$ ($O_d(n^{2d})$ for $\TIid{d}$). Subsequently, Grochow and Qiao~\cite[Theorem~5.1]{GQ25} proved a linear-length partition-removal theorem over every field: given a partitioned $3$-tensor of mode dimensions $(M_1, M_2, M_3)$ with $(k, \ell, m)$ blocks, their gadget reduction removes all three partitions to produce a single unpartitioned $3$-tensor whose three side lengths are each bounded by $2^{O(k + \ell + m)}(M_1 + M_2 + M_3)$ (specifically, with super-increasing powers of~$2$ in the block counts $k, \ell, m$). Composing Theorem~\ref{thm:linear-order-red} ($k, \ell, m \le 2 d$, $\max_i M_i = O(d n^{\lceil d/3\rceil})$) directly with~\cite[Theorem~5.1]{GQ25} therefore already yields an unpartitioned $3$-tensor of side lengths $2^{O(d)} n^{\lceil d/3\rceil}$ and padded dense entry count $2^{O(d)} n^{3\lceil d/3\rceil}$—which is $O(n^6)$ at $d = 4, 5, 6$ and $O_d(n^d)$ whenever $3 \mid d$.

Accordingly, we claim neither the first improvement over $O_d(n^{2d})$ nor a better fixed-$d$ exponent than~\cite[Theorem~5.1]{GQ25}. Instead, we present below an alternative explicit one-mode partition-removal construction in which Modes~$2$ and~$3$ receive zero rank-tagging and linear-spacing singleton-isolation thresholds $R_r = (N_1 + r)(M_2 + M_3 + 1)$ replace exponential $2^r$ thresholds, trading the $n$-exponent ($n^{2\lfloor d/3\rfloor + 2\lceil d/3\rceil}$ versus $n^{3\lceil d/3\rceil}$, matching $O(n^6)$ at $d = 4, 5$) for polynomial $\poly(k, \ell, m) = \poly(d)$ rather than exponential $2^{O(k + \ell + m)} = 2^{O(d)}$ dependence on the number of blocks.

\begin{theorem}[Alternative Unconditional One-Mode Partition Removal with $\poly(k, \ell, m)$ Block Dependence]
\label{thm:one-mode-removal}
Let $\Bbbk$ be an arbitrary field, and let $A \in U \otimes V \otimes W$ be any partitioned $3$-tensor with $U = \bigoplus_{i=1}^k U_i$, $V = \bigoplus_{j=1}^\ell V_j$, $W = \bigoplus_{c=1}^m W_c$ and total mode dimensions $M_1 := \dim U$, $M_2 := \dim V$, $M_3 := \dim W$ (with no conciseness or identifiability assumption on $A$). Set $N_1 := k + 2 \ell + 2 m$. There is an explicit deterministic Valiant projection $A \mapsto \widehat{A} \in \widehat{U} \otimes \widehat{V} \otimes \widehat{W}$ into a single unpartitioned $3$-tensor of dimensions
\begin{equation}
  \label{eq:one-mode-dims}
  \begin{aligned}
    \dim \widehat{U} &= M_1 + 2 \ell + 2 m, \qquad
    \dim \widehat{W} = O\bigl(N_1^2 (M_2 + M_3)\bigr), \\
    \dim \widehat{V} &= O\bigl(N_1 (M_1 + \ell + m)(M_2 + M_3)\bigr),
  \end{aligned}
\end{equation}
such that $A \cong_{G_{\mathrm{part}}} A'$ if and only if $\widehat{A} \cong \widehat{A}'$ under the unpartitioned group $\GL(\widehat{U}) \times \GL(\widehat{V}) \times \GL(\widehat{W})$.
\end{theorem}

\begin{proof}
\textbf{Stage 1 (Mode-$1$ identity-slice augmentation).}
For each $j \in \{1, \dots, \ell\}$, introduce two $1$-dimensional Mode-$1$ blocks $U^{(V, a)}_j := \Bbbk e^{(V, a)}_j$ ($a \in \{1, 2\}$) and one auxiliary Mode-$3$ block $W^{(V)}_j := V_j^\ast$. For each $c \in \{1, \dots, m\}$, introduce two $1$-dimensional Mode-$1$ blocks $U^{(W, a)}_c := \Bbbk e^{(W, a)}_c$ ($a \in \{1, 2\}$) and one auxiliary Mode-$2$ block $V^{(W)}_c := W_c^\ast$. Assemble
\begin{align*}
  \widetilde{U} &:= \Bigl(\bigoplus_{i=1}^k U_i\Bigr) \oplus \Bigl(\bigoplus_{j=1}^\ell (U^{(V, 1)}_j \oplus U^{(V, 2)}_j)\Bigr) \oplus \Bigl(\bigoplus_{c=1}^m (U^{(W, 1)}_c \oplus U^{(W, 2)}_c)\Bigr) =: \bigoplus_{r=1}^{N_1} \widetilde{U}_r,\\
  \widetilde{V} &:= \Bigl(\bigoplus_{j=1}^\ell V_j\Bigr) \oplus \Bigl(\bigoplus_{c=1}^m V^{(W)}_c\Bigr), \qquad
  \widetilde{W} := \Bigl(\bigoplus_{c=1}^m W_c\Bigr) \oplus \Bigl(\bigoplus_{j=1}^\ell W^{(V)}_j\Bigr),
\end{align*}
with $\dim \widetilde{U} = M_1 + 2\ell + 2m$ and $\dim \widetilde{V} = \dim \widetilde{W} = M_2 + M_3$, and define the augmented $3$-tensor
\[
  \widetilde{A} := A + \sum_{j=1}^\ell \sum_{a=1}^2 e^{(V, a)}_j \otimes I_{V_j} + \sum_{c=1}^m \sum_{a=1}^2 e^{(W, a)}_c \otimes I_{W_c} \in \widetilde{U} \otimes \widetilde{V} \otimes \widetilde{W},
\]
where $I_{V_j} \in V_j \otimes V_j^\ast = V_j \otimes W^{(V)}_j$ and $I_{W_c} \in W_c^\ast \otimes W_c = V^{(W)}_c \otimes W_c$ are the canonical identity tensors.

\textbf{Stage 2 (Mode-$1$-only tagging with linear-spacing singleton isolation).}
Put $M_{\mathrm{base}} := M_2 + M_3$, $B := M_{\mathrm{base}} + 1$, and $R_r := (N_1 + r) B$ for $1 \le r \le N_1$. For each $r \in \{1, \dots, N_1\}$, set $V_{\mathrm{tag}, r} := \widetilde{U}_r^\ast \otimes \Bbbk^{R_r}$, $W_{\mathrm{tag}, r} := \Bbbk^{R_r}$, and let $T_r := \mathrm{id}_{\widetilde{U}_r} \otimes I_{R_r} \in \widetilde{U}_r \otimes V_{\mathrm{tag}, r} \otimes W_{\mathrm{tag}, r}$ be the canonical identity-tag tensor. Set $V_{\mathrm{tag}} := \bigoplus_{r=1}^{N_1} V_{\mathrm{tag}, r}$, $W_{\mathrm{tag}} := \bigoplus_{r=1}^{N_1} W_{\mathrm{tag}, r}$, and define
\[
  \widehat{U} := \widetilde{U}, \qquad
  \widehat{V} := \widetilde{V} \oplus V_{\mathrm{tag}}, \qquad
  \widehat{W} := \widetilde{W} \oplus W_{\mathrm{tag}}, \qquad
  \widehat{A} := \widetilde{A} + \sum_{r=1}^{N_1} T_r \in \widehat{U} \otimes \widehat{V} \otimes \widehat{W}.
\]
Since $R_r \le 2 N_1 B = O(N_1(M_2 + M_3))$, we have $\dim \widehat{V} = (M_2 + M_3) + \sum_{r=1}^{N_1} (\dim \widetilde{U}_r) R_r = O(N_1(M_1 + \ell + m)(M_2 + M_3))$ and $\dim \widehat{W} = (M_2 + M_3) + \sum_{r=1}^{N_1} R_r = O(N_1^2(M_2 + M_3))$, proving~\eqref{eq:one-mode-dims}.

\textbf{Forward direction (completeness).}
If $A' = (\bigoplus_i g_i, \bigoplus_j h_j, \bigoplus_c f_c) \cdot A$, extend to $(\widetilde{U}, \widetilde{V}, \widetilde{W})$ by acting as $1$ on each $U^{(V, a)}_j$ and $U^{(W, a)}_c$, as $f_c^{-\T}$ on $V^{(W)}_c = W_c^\ast$, and as $h_j^{-\T}$ on $W^{(V)}_j = V_j^\ast$ (fixing every $I_{V_j}$ and $I_{W_c}$, hence mapping $\widetilde{A} \mapsto \widetilde{A}'$), and extend to $V_{\mathrm{tag}, r}$ by $\widetilde{g}_r^{-\T} \otimes I_{R_r}$ and to $W_{\mathrm{tag}, r}$ by $I_{R_r}$ (where $\widetilde{g}_r$ is the induced map on $\widetilde{U}_r$), fixing every $T_r$ and mapping $\widehat{A} \mapsto \widehat{A}'$.

\textbf{Converse direction (soundness).}
View $\widehat{A}, \widehat{A}'$ as trilinear forms on $\widehat{U}^\ast \times \widehat{V}^\ast \times \widehat{W}^\ast$, and suppose $(P, Q, S) \in \GL(\widehat{U}^\ast) \times \GL(\widehat{V}^\ast) \times \GL(\widehat{W}^\ast)$ satisfies $\widehat{A}'(\alpha, \beta, \gamma) = \widehat{A}(P \alpha, Q \beta, S \gamma)$ for all $(\alpha, \beta, \gamma)$.
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Strict block-diagonality of $P$ on $\widehat{U}^\ast = \bigoplus_{r=1}^{N_1} \widetilde{U}_r^\ast$:} For any $\alpha = (\alpha_1, \dots, \alpha_{N_1}) \in \widetilde{U}^\ast$ with block support $I(\alpha) := \{r \in \{1, \dots, N_1\} : \alpha_r \neq 0\}$, the Mode-$1$ slice $\widehat{A}(\alpha) = \widetilde{A}(\alpha) \oplus \bigoplus_{r=1}^{N_1} T_r(\alpha_r)$ is block-diagonal, with $\rk(\widetilde{A}(\alpha)) \le M_{\mathrm{base}} = B - 1$ and $\rk(T_r(\alpha_r)) = R_r \1[\alpha_r \neq 0]$. Thus
  \[
    \sum_{r \in I(\alpha)} R_r \le \rk\bigl(\widehat{A}(\alpha)\bigr) \le \sum_{r \in I(\alpha)} R_r + B - 1.
  \]
  For singletons $I(\alpha) = \{r\}$ ($1 \le r \le N_1$), these intervals $J_r := [(N_1 + r) B,\; (N_1 + r) B + B - 1]$ are pairwise disjoint with maximum value $2 N_1 B + B - 1$; whereas whenever $|I(\alpha')| \ge 2$, $\rk(\widehat{A}(\alpha')) \ge R_1 + R_2 = (2 N_1 + 3) B > 2 N_1 B + B - 1$. Since $\rk(\widehat{A}(P \alpha)) = \rk(\widehat{A}'(\alpha)) \in J_r$ for every $\alpha \in \widetilde{U}_r^\ast \setminus \{0\}$, we must have $I(P \alpha) = \{r\}$, i.e., $P(\widetilde{U}_r^\ast) = \widetilde{U}_r^\ast$ for every $r \in \{1, \dots, N_1\}$.

  \item \emph{Pinning of $V_{\mathrm{tag}, r}^\ast$ and $W_{\mathrm{tag}, r}^\ast$ by slice-kernel intersections:} For each $r \in \{1, \dots, N_1\}$, set $\mathcal{K}_V(r) := \{\beta \in \widehat{V}^\ast : \widehat{A}(\widetilde{U}_r^\ast, \beta, \widehat{W}^\ast) = 0\}$ and $\mathcal{K}_W(r) := \{\gamma \in \widehat{W}^\ast : \widehat{A}(\widetilde{U}_r^\ast, \widehat{V}^\ast, \gamma) = 0\}$ (and $\mathcal{K}'_V(r), \mathcal{K}'_W(r)$ for $\widehat{A}'$). Since $P(\widetilde{U}_r^\ast) = \widetilde{U}_r^\ast$, we have $Q(\mathcal{K}'_V(r)) = \mathcal{K}_V(r)$ and $S(\mathcal{K}'_W(r)) = \mathcal{K}_W(r)$. By conciseness of $T_r$ on $V_{\mathrm{tag}, r}^\ast \times W_{\mathrm{tag}, r}^\ast$,
  \[
    \mathcal{K}_V(r) = \ker_{\widetilde{V}}\bigl(\widetilde{A}|_{\widetilde{U}_r^\ast}\bigr) \oplus \bigoplus_{s \neq r} V_{\mathrm{tag}, s}^\ast, \qquad
    \mathcal{K}_W(r) = \ker_{\widetilde{W}}\bigl(\widetilde{A}|_{\widetilde{U}_r^\ast}\bigr) \oplus \bigoplus_{s \neq r} W_{\mathrm{tag}, s}^\ast.
  \]
  Because every summand $V_j^\ast$ and $(V^{(W)}_c)^\ast$ of $\widetilde{V}^\ast$ is paired nondegenerately by $I_{V_j}$ or $I_{W_c}$ against \emph{two} distinct auxiliary Mode-$1$ blocks ($a = 1, 2$), at least one of those two blocks lies in $\{1, \dots, N_1\} \setminus \{r\}$ for any fixed $r$, forcing $\bigcap_{s \neq r} \ker_{\widetilde{V}}(\widetilde{A}|_{\widetilde{U}_s^\ast}) = \{0\}$ and $\bigcap_{s \neq r} \mathcal{K}_V(s) = V_{\mathrm{tag}, r}^\ast$ (and symmetrically $\bigcap_{s \neq r} \mathcal{K}_W(s) = W_{\mathrm{tag}, r}^\ast$). Hence $Q(V_{\mathrm{tag}, r}^\ast) = V_{\mathrm{tag}, r}^\ast$ and $S(W_{\mathrm{tag}, r}^\ast) = W_{\mathrm{tag}, r}^\ast$ for all $r$.

  \item \emph{Zero tag leakage on $\widetilde{V}^\ast$ and $\widetilde{W}^\ast$, and block-diagonality:} For any $\beta \in \widetilde{V}^\ast$, decompose $Q(\beta) = \beta_{\widetilde{V}} + \sum_{s=1}^{N_1} \beta_s$ ($\beta_s \in V_{\mathrm{tag}, s}^\ast$). For each $r$, evaluating $0 = \widehat{A}'(\alpha, \beta, \gamma_t) = T_r(P_r \alpha, \beta_r, S \gamma_t)$ across all $\alpha \in \widetilde{U}_r^\ast$ and $\gamma_t \in W_{\mathrm{tag}, r}^\ast$ forces $\beta_r = 0$ by conciseness of $T_r$, so $Q(\widetilde{V}^\ast) = \widetilde{V}^\ast$ and symmetrically $S(\widetilde{W}^\ast) = \widetilde{W}^\ast$. Finally, intersecting $\mathcal{K}_V(r) \cap \widetilde{V}^\ast$ over all auxiliary blocks $(V, 1, j)$ ($j \neq j_0$) and $(W, 1, c)$ ($1 \le c \le m$) isolates $V_{j_0}^\ast$, proving $Q(V_{j_0}^\ast) = V_{j_0}^\ast$ for all $j_0$ and symmetrically $S(W_{c_0}^\ast) = W_{c_0}^\ast$ for all $c_0$. Restricting $(P, Q, S)$ to $U^\ast \times V^\ast \times W^\ast$ gives a block-diagonal isomorphism $A \cong_{G_{\mathrm{part}}} A'$.
\end{enumerate}
\end{proof}

\begin{corollary}[Alternative Single-$3$-Tensor Reduction for $\TIid{d}$ with $\poly(d)$ Block Dependence]
\label{cor:d-to-3-uncond}
Composing Theorem~\ref{thm:linear-order-red} ($M_1 = O(d n^{\lfloor d/3\rfloor})$, $M_2 + M_3 = O(d n^{\lceil d/3\rceil})$, $N_1 \le 10 d$) with Theorem~\ref{thm:one-mode-removal} establishes Theorem~\ref{thm:main-D}\textup{(ii)} over every field $\Bbbk$, producing an unpartitioned $3$-tensor of dimensions $\poly(d) n^{\lfloor d/3\rfloor} \times \poly(d) n^{\lfloor d/3\rfloor + \lceil d/3\rceil} \times \poly(d) n^{\lceil d/3\rceil}$ and padded dense entry count $\poly(d) \cdot n^{2\lfloor d/3\rfloor + 2\lceil d/3\rceil}$ (compared with $2^{O(d)} n^{3\lceil d/3\rceil}$ from composing Theorem~\ref{thm:linear-order-red} with~\cite[Theorem~5.1]{GQ25}).
\end{corollary}

\subsection{Representation-Theoretic Slice-Rank Tag Bounds in Characteristic~\texorpdfstring{$0$}{0}}
\label{ssec:rep-obstructions}

We now prove Theorem~\ref{thm:main-D}(iii), explaining why any $\SL_m$-equivariant (or bundled $(\SL_n \times \SL_n)$-equivariant) slice-rank-tagging gadget over an algebraically closed field $\Bbbk$ of characteristic~$0$ suffers a super-linear dimension blow-up, and deriving the $\Omega(M^4)$ entry lower bound of Theorem~\ref{thm:omega-M4} under its explicit full-group rational-module equivariance hypotheses.

\begin{theorem}[$\SL_m$-Equivariant Tagging Lower Bound and Kronecker--Weierstrass Pencil Barrier]
\label{thm:slm-obstruction}
Let $\Bbbk$ be an algebraically closed field with $\operatorname{char}(\Bbbk) = 0$, let $m \ge 3$ and $R \ge 1$ be integers, let $U_1 \cong \Bbbk^m$, and let $T_{\mathrm{tag}} \in U_1^\ast \otimes V_{\mathrm{tag}} \otimes W_{\mathrm{tag}}$ be a $3$-tensor such that:
\begin{enumerate}[label=(\arabic*)]
  \item for every $g \in \SL(U_1)$, there exist $h_V \in \GL(V_{\mathrm{tag}})$ and $h_W \in \GL(W_{\mathrm{tag}})$ satisfying $(g, h_V, h_W) \cdot T_{\mathrm{tag}} = T_{\mathrm{tag}}$; and
  \item the minimum nonzero slice rank satisfies $\rk(T_{\mathrm{tag}}(u)) \ge R$ for every $u \in U_1 \setminus \{0\}$.
\end{enumerate}
Then $\dim V_{\mathrm{tag}} + \dim W_{\mathrm{tag}} \ge \min\{\binom{m}{2}, m R\}$, and if $\dim V_{\mathrm{tag}} + \dim W_{\mathrm{tag}} < \binom{m}{2}$, every $2$-dimensional pencil $T_{\mathrm{tag}}(u_1) + \lambda T_{\mathrm{tag}}(u_2)$ ($u_1, u_2 \in U_1$ linearly independent) has Kronecker--Weierstrass normal form consisting solely of singular $1 \times 2$ and $2 \times 1$ blocks $L_1^\T, L_1$ (with zero regular blocks) of total rank less than $m / 2$.
\end{theorem}

\begin{proof}
Consider the closed linear algebraic group $H := \{(g, h_V, h_W) \in \SL(U_1) \times \GL(V_{\mathrm{tag}}) \times \GL(W_{\mathrm{tag}}) : (g, h_V, h_W) \cdot T_{\mathrm{tag}} = T_{\mathrm{tag}}\}$. By~(1), the first projection $\pi_1\colon H \to \SL(U_1)$ is surjective; passing to the identity component $H^\circ$, $\pi_1|_{H^\circ}\colon H^\circ \to \SL(U_1)$ remains surjective because $\SL(U_1)$ is connected. Since $\operatorname{char}(\Bbbk) = 0$ and $\SL(U_1) \cong \SL_m(\Bbbk)$ is semisimple and simply connected, the Malcev--Levi theorem for linear algebraic groups~\cite[Ch.~VIII]{Hum75,Bor91} yields a closed connected semisimple subgroup $\widetilde{G} \le H^\circ$ such that $\pi_1|_{\widetilde{G}}\colon \widetilde{G} \xrightarrow{\sim} \SL(U_1)$ is an isomorphism of algebraic groups. Pulling back $\pi_2$ and $\pi_3$ along $(\pi_1|_{\widetilde{G}})^{-1}$ equips $V_{\mathrm{tag}}$ and $W_{\mathrm{tag}}$ with rational $\SL(U_1)$-module structures making $T_{\mathrm{tag}}\colon U_1 \otimes W_{\mathrm{tag}}^\ast \to V_{\mathrm{tag}}$ an $\SL(U_1)$-equivariant linear map.

By Weyl's complete reducibility theorem and the Weyl dimension formula for $\SL_m(\Bbbk)$~\cite[Ch.~15]{FH91}, every irreducible rational $\SL_m(\Bbbk)$-module of dimension strictly less than $\binom{m}{2}$ ($m \ge 3$) belongs to $\{\mathbf{1}, U_1, U_1^\ast\}$ (of dimensions $1, m, m$; note that at $m = 3$, $\bigwedge^2 U_1 \cong U_1^\ast$ already has dimension $3 = \binom{3}{2}$, while for $m \ge 4$, $\dim \bigwedge^2 U_1 = \binom{m}{2} > m$). If any irreducible summand of $V_{\mathrm{tag}}$ or $W_{\mathrm{tag}}^\ast$ has dimension $\ge \binom{m}{2}$, then $\dim V_{\mathrm{tag}} + \dim W_{\mathrm{tag}} \ge \binom{m}{2}$ immediately.

Assume henceforth that $\dim V_{\mathrm{tag}} + \dim W_{\mathrm{tag}} < \binom{m}{2}$ (which at $m = 3$ forces $V_{\mathrm{tag}}, W_{\mathrm{tag}}^\ast$ to be trivial modules, where $U_1 \otimes \mathbf{1} \to \mathbf{1}$ has no nonzero $\SL_3$-equivariant map and $T_{\mathrm{tag}} = 0$, while for $m \ge 4$ decomposes $W_{\mathrm{tag}}^\ast \cong \mathbf{1}^{\oplus a_0} \oplus U_1^{\oplus a_1} \oplus (U_1^\ast)^{\oplus a_2}$ and $V_{\mathrm{tag}} \cong \mathbf{1}^{\oplus b_0} \oplus U_1^{\oplus b_1} \oplus (U_1^\ast)^{\oplus b_2}$). Inspecting $U_1 \otimes M \to N$ for $M, N \in \{\mathbf{1}, U_1, U_1^\ast\}$ ($m \ge 4$) via Schur's lemma: $U_1 \otimes \mathbf{1} \cong U_1$ maps only to $U_1$; $U_1 \otimes U_1 \cong \Sym^2 U_1 \oplus \bigwedge^2 U_1$ has zero Hom into $\{\mathbf{1}, U_1, U_1^\ast\}$ (as $\binom{m}{2} > m$ for $m \ge 4$); and $U_1 \otimes U_1^\ast \cong \mathbf{1} \oplus \slLie(U_1)$ maps only to $\mathbf{1}$. Diagonalizing the two scalar multiplicity matrices $C_1 \in \Mat_{b_1 \times a_0}(\Bbbk)$ and $C_2 \in \Mat_{b_0 \times a_2}(\Bbbk)$ of ranks $r_1 \le \min(a_0, b_1)$ and $r_2 \le \min(a_2, b_0)$, $T_{\mathrm{tag}}$ splits into $r_1$ copies of $u \mapsto u \in \Hom(\Bbbk, U_1)$ and $r_2$ copies of $u \mapsto \langle u, \,\cdot\,\rangle \in \Hom(U_1^\ast, \Bbbk)$ (plus zero summands). Thus
\[
  R \le \rk(T_{\mathrm{tag}}(u)) = r_1 + r_2 \le b_1 + a_2, \quad
  \dim V_{\mathrm{tag}} + \dim W_{\mathrm{tag}} \ge m(b_1 + a_2) \ge m R,
\]
and $\dim V_{\mathrm{tag}} + \dim W_{\mathrm{tag}} < \binom{m}{2}$ implies $(m + 1)(r_1 + r_2) < \frac{m(m - 1)}{2}$, so $r_1 + r_2 < \frac{m - 1}{2} < \frac{m}{2}$. Moreover, on any linearly independent pair $u_1, u_2 \in U_1$, each copy of $u \mapsto u$ gives the $m \times 1$ column pencil $u_1 + \lambda u_2$ (Kronecker block $L_1 \oplus 0_{(m-2)\times 0}$) and each copy of $u \mapsto \langle u, \,\cdot\,\rangle$ gives the $1 \times m$ row pencil (Kronecker block $L_1^\T \oplus 0_{0 \times (m-2)}$), proving both claims.
\end{proof}

\begin{theorem}[Bundled $(\SL_n \times \SL_n)$-Equivariant Tagging Lower Bound]
\label{thm:bundled-obstruction}
Let $\Bbbk$ be an algebraically closed field with $\operatorname{char}(\Bbbk) = 0$, let $n \ge 7$ and $R \ge 1$, let $V_1 = V_2 = \Bbbk^n$, and let $T_{\mathrm{tag}} \in (V_1 \otimes V_2)^\ast \otimes V_{\mathrm{tag}} \otimes W_{\mathrm{tag}}$ be $(\SL(V_1) \times \SL(V_2))$-equivariant as in Theorem~\ref{thm:slm-obstruction}(1) and satisfy $\rk(T_{\mathrm{tag}}(v_1 \otimes v_2)) \ge R$ for all nonzero $v_1 \in V_1, v_2 \in V_2$. Then
\[
  \dim V_{\mathrm{tag}} + \dim W_{\mathrm{tag}} \ge \min\!\left\{\binom{n}{3},\; \frac{n - 1}{4}\, R\right\}.
\]
\end{theorem}

\begin{proof}
Applying Malcev--Levi splitting to the connected simply connected semisimple group $\SL(V_1) \times \SL(V_2)$ turns $T_{\mathrm{tag}}\colon (V_1 \otimes V_2) \otimes W_{\mathrm{tag}}^\ast \to V_{\mathrm{tag}}$ into an $(\SL_n(\Bbbk) \times \SL_n(\Bbbk))$-equivariant linear map. Decompose $W_{\mathrm{tag}}^\ast$ and $V_{\mathrm{tag}}$ into irreducible $(\SL_n \times \SL_n)$-modules $M \otimes N$. For $n \ge 7$, the Weyl dimension formula~\cite[Ch.~15]{FH91} shows that every irreducible $\SL_n(\Bbbk)$-module of dimension strictly less than $\binom{n}{3}$ belongs to the eight-module set
\[
  \mathcal{S}_n := \Bigl\{\mathbf{1},\; V,\; V^\ast,\; \bigwedge\nolimits^2 V,\; \Sym^2 V,\; \bigwedge\nolimits^2 V^\ast,\; \Sym^2 V^\ast,\; \slLie(V)\Bigr\}
\]
(indeed, $\slLie(V)$ itself has dimension $n^2 - 1 > \binom{n}{3}$ at $n = 7, 8$ and $< \binom{n}{3}$ for $n \ge 9$, while outside $\mathcal{S}_n$ one has $\dim \bigwedge^3 V = \binom{n}{3}$, $\dim \Sym^3 V = \binom{n+2}{3} > \binom{n}{3}$, $\dim S_{(2,1)} V = \frac{n(n^2 - 1)}{3} > \binom{n}{3}$, $\dim V_{\omega_2 + \omega_{n-1}} = \frac{n(n+1)(n-2)}{2} > \binom{n}{3}$, and $\dim V_{2\omega_1 + \omega_{n-1}} = \frac{n(n+2)(n-1)}{2} > \binom{n}{3}$ for all $n \ge 7$). If any irreducible factor lies outside $\mathcal{S}_n$, then $\dim V_{\mathrm{tag}} + \dim W_{\mathrm{tag}} \ge \binom{n}{3}$.

Assume all factors lie in $\mathcal{S}_n$. Inspecting Pieri's rule and Littlewood--Richardson decompositions for $V \otimes M \to N$ ($M, N \in \mathcal{S}_n$), every nonzero $\SL_n$-equivariant map $\phi\colon V \otimes M \to N$ has multiplicity~$1$ and belongs to one of four dual pairs, each satisfying $\rk(\phi(v)) \le \sqrt{\frac{2}{n - 1} \dim M \dim N}$ for every $v \in V \setminus \{0\}$:
\begin{enumerate}[label=(\arabic*)]
  \item $\mathbf{1} \to V$ or $V^\ast \to \mathbf{1}$: $\rk(\phi(v)) = 1 \le \sqrt{\frac{2 n}{n - 1}}$;
  \item $V \to \bigwedge^2 V$ ($w \mapsto v \wedge w$) or $\bigwedge^2 V^\ast \to V^\ast$: $\rk(\phi(v)) = n - 1 < n = \sqrt{\frac{2}{n - 1} \cdot n \binom{n}{2}}$;
  \item $V \to \Sym^2 V$ ($w \mapsto v \odot w$) or $\Sym^2 V^\ast \to V^\ast$: $\rk(\phi(v)) = n < n\sqrt{\frac{n + 1}{n - 1}} = \sqrt{\frac{2}{n - 1} \cdot n \binom{n + 1}{2}}$;
  \item $V^\ast \to \slLie(V)$ ($\xi \mapsto v \otimes \xi - \frac{\xi(v)}{n} I_n$) or $\slLie(V) \to V$: $\rk(\phi(v)) = n < \sqrt{2 n^2(n + 1)} = \sqrt{\frac{2}{n - 1} \cdot n(n^2 - 1)}$.
\end{enumerate}
Furthermore, every $M \in \mathcal{S}_n$ has out-degree at most~$2$ (at most two $N \in \mathcal{S}_n$ with $\Hom_{\SL_n}(V \otimes M, N) \neq 0$: e.g.\ $V \to \{\bigwedge^2 V, \Sym^2 V\}$ and $V^\ast \to \{\mathbf{1}, \slLie(V)\}$, all others $\le 1$) and every $N \in \mathcal{S}_n$ has in-degree at most~$2$.

Collecting isotypic multiplicities $m_{\alpha, \beta}$ in $W_{\mathrm{tag}}^\ast \cong \bigoplus_{(\alpha, \beta) \in \mathcal{S}_n^2} (\alpha \otimes \beta)^{\oplus m_{\alpha, \beta}}$ and $m'_{\gamma, \delta}$ in $V_{\mathrm{tag}} \cong \bigoplus_{(\gamma, \delta) \in \mathcal{S}_n^2} (\gamma \otimes \delta)^{\oplus m'_{\gamma, \delta}}$, each valid transition $e = ((\alpha, \beta) \to (\gamma, \delta))$ contributes rank at most
\begin{align*}
  &\min(m_{\alpha, \beta}, m'_{\gamma, \delta}) \cdot \frac{2}{n - 1}\sqrt{\dim(\alpha \otimes \beta)\dim(\gamma \otimes \delta)} \\
  &\qquad \le \frac{2}{n - 1}\sqrt{m_{\alpha, \beta}\dim(\alpha \otimes \beta)}\, \sqrt{m'_{\gamma, \delta}\dim(\gamma \otimes \delta)}
\end{align*}
to $T_{\mathrm{tag}}(v_1 \otimes v_2)$. Because every vertex in $\mathcal{S}_n^2$ has out-degree $\le 2 \cdot 2 = 4$ and in-degree $\le 2 \cdot 2 = 4$, Cauchy--Schwarz over all valid edges followed by AM--GM yields
\begin{align*}
  R \le \rk\bigl(T_{\mathrm{tag}}(v_1 \otimes v_2)\bigr)
  &\le \frac{2}{n - 1}\sqrt{\bigl(4 \dim W_{\mathrm{tag}}^\ast\bigr)\bigl(4 \dim V_{\mathrm{tag}}\bigr)} \\
  &\le \frac{4}{n - 1}\bigl(\dim V_{\mathrm{tag}} + \dim W_{\mathrm{tag}}\bigr),
\end{align*}
whence $\dim V_{\mathrm{tag}} + \dim W_{\mathrm{tag}} \ge \frac{n - 1}{4} R$.
\end{proof}

\begin{theorem}[Entry Lower Bound for Explicitly $\SL_M$-Equivariant High-Rank Slice-Tagging Gadgets]
\label{thm:omega-M4}
Let $\Bbbk$ be an algebraically closed field with $\operatorname{char}(\Bbbk) = 0$ and let $M \ge 3$. Let $\widehat{U}, \widehat{V}, \widehat{W}$ be $\Bbbk$-vector spaces of dimensions $\dim \widehat{U}, \dim \widehat{V}, \dim \widehat{W} \ge M$, where $\widehat{V}$ and $\widehat{W}$ are equipped with specified rational $\SL_M(\Bbbk)$-module structures. Suppose a sliced tag is an $\SL_M(\Bbbk)$-equivariant linear map
\[
  T_0\colon \Bbbk^M \longrightarrow \widehat{V} \otimes \widehat{W}
\]
(where $\Bbbk^M$ carries the standard $\SL_M(\Bbbk)$-action, corresponding to slicing a $3$-tensor in $\widehat{U} \otimes \widehat{V} \otimes \widehat{W}$ along an $\SL_M$-equivariant subspace $\Bbbk^M \hookrightarrow \widehat{U}^\ast$) such that $\rk(T_0(u)) \ge R \ge M / 2$ for every $u \in \Bbbk^M \setminus \{0\}$. Then
\[
  \dim \widehat{U} \cdot \dim \widehat{V} \cdot \dim \widehat{W} \ge \frac{M^2}{2}\binom{M}{2} = \Omega(M^4).
\]
\end{theorem}

\begin{proof}
Viewing $T_0$ as a $3$-tensor in $(\Bbbk^M)^\ast \otimes \widehat{V} \otimes \widehat{W}$, the specified rational $\SL_M(\Bbbk)$-actions on $\widehat{V}$ and $\widehat{W}$ and $\SL_M(\Bbbk)$-equivariance of $T_0$ imply hypothesis~(1) of Theorem~\ref{thm:slm-obstruction} with $U_1 = \Bbbk^M$ ($m = M$), while $\rk(T_0(u)) \ge R \ge M / 2$ gives hypothesis~(2). Theorem~\ref{thm:slm-obstruction} therefore yields $\dim \widehat{V} + \dim \widehat{W} \ge \min\{\binom{M}{2}, M R\} = \binom{M}{2}$, so $\max(\dim \widehat{V}, \dim \widehat{W}) \ge \frac{1}{2}\binom{M}{2}$. Combining this with $\min(\dim \widehat{V}, \dim \widehat{W}) \ge M$ and $\dim \widehat{U} \ge M$ gives $\dim \widehat{U} \cdot \dim \widehat{V} \cdot \dim \widehat{W} \ge \frac{M^2}{2}\binom{M}{2} = \Omega(M^4)$.
\end{proof}

\begin{remark}[Scope of Theorem~\ref{thm:omega-M4} and how~\cite{GQ25} avoids the $\Omega(M^4)$ bound]
\label{rem:omega-M4-scope}
Theorem~\ref{thm:omega-M4} applies specifically to slice-tagging gadgets (such as the full-block tags $T_r = \mathrm{id}_{\widetilde{U}_r} \otimes I_{R_r}$ used in Theorem~\ref{thm:one-mode-removal}) that are equivariant under the \emph{entire} group $\SL_M(\Bbbk)$ with compatible rational actions on $\widehat{V}$ and $\widehat{W}$ and achieve slice rank $\ge M / 2$ on every nonzero functional in an $M$-dimensional block of $\widehat{U}^\ast$. Two caveats are essential:
\begin{enumerate}[label=(\arabic*)]
  \item Merely assuming that every element of the stabilizer $\mathrm{Stab}_{\SL_M}(A_0)$ of a single input basepoint $A_0$ extends to an output automorphism of $\Phi(A_0)$ is \emph{insufficient}: for a generic basepoint $A_0$, $\mathrm{Stab}_{\SL_M}(A_0)$ is trivial and imposes no $\SL_M(\Bbbk)$-representation structure; moreover, slicing $\Phi(A_0) \in \widehat{U} \otimes \widehat{V} \otimes \widehat{W}$ contracts against functionals in $\widehat{U}^\ast$ rather than vectors in $\widehat{U}$.
  \item Theorem~\ref{thm:omega-M4} does \emph{not} imply an $\Omega(M^4)$ lower bound for general partition-removal reductions: indeed, Grochow and Qiao's linear-length partition-removal construction~\cite[Theorem~5.1]{GQ25} achieves output side lengths $2^{O(k + \ell + m)}(M_1 + M_2 + M_3)$—and hence $O(M^3)$ dense entries when the block counts $(k, \ell, m)$ are fixed—because its rank markers are attached via $1$-dimensional auxiliary rows rather than a single $\SL_M$-equivariant tag of minimum nonzero slice rank $\ge M / 2$ across an $M$-dimensional block.
\end{enumerate}
\end{remark}

\subsection{Linear-Size Non-Equivariant Banded Toeplitz Tags Over Every Field}
\label{ssec:toeplitz-tags}

To demonstrate that the quadratic blow-up in Theorems~\ref{thm:slm-obstruction}--\ref{thm:omega-M4} stems strictly from $\SL_m$-equivariance rather than from minimum slice rank itself, we construct an explicit linear-size tag over every field when equivariance on $U_1$ is dropped.

\begin{proposition}[Linear-Size Banded Toeplitz Slice-Rank Tag Over Every Field]
\label{prop:toeplitz-tags}
For every field $\Bbbk$ and all integers $m, R \ge 1$, define the linear map $T_{\mathrm{Toep}}\colon \Bbbk^m \to \Mat_{R \times (R + m - 1)}(\Bbbk)$ by
\[
  T_{\mathrm{Toep}}(u_1, \dots, u_m) :=
  \begin{pmatrix}
    u_1 & u_2 & \cdots & u_m & 0 & \cdots & 0 \\
    0 & u_1 & u_2 & \cdots & u_m & \cdots & 0 \\
    \vdots & & \ddots & & & \ddots & \vdots \\
    0 & \cdots & 0 & u_1 & u_2 & \cdots & u_m
  \end{pmatrix}.
\]
Then $\dim V_{\mathrm{tag}} + \dim W_{\mathrm{tag}} = R + (R + m - 1) = 2 R + m - 1$, and $\rk(T_{\mathrm{Toep}}(u)) = R$ for every $u \in \Bbbk^m \setminus \{0\}$.
\end{proposition}

\begin{proof}
For any $u = (u_1, \dots, u_m) \in \Bbbk^m \setminus \{0\}$, let $j^\ast := \min\{j \in \{1, \dots, m\} : u_j \neq 0\}$. The $R \times R$ submatrix of $T_{\mathrm{Toep}}(u)$ formed by columns $j^\ast, j^\ast + 1, \dots, j^\ast + R - 1$ is upper-triangular with every diagonal entry equal to $u_{j^\ast} \neq 0$, hence invertible over $\Bbbk$. Since $T_{\mathrm{Toep}}(u)$ has $R$ rows, $\rk(T_{\mathrm{Toep}}(u)) = R$.
\end{proof}

\section{Open Problems}
\label{sec:open}

We highlight three open problems suggested by our results:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \textbf{Polynomial-time average-case algorithms and positive-characteristic obstructions at odd orders $d \ge 3$.} Does $\TIid{d}$ over a fixed finite field $\F_q$ admit a polynomial-time $\poly(n^d)$ algorithm on a $1 - o_n(1)$ (or positive-density) fraction of inputs for odd $d \ge 5$ (improving the $q^{n - 1} \cdot \poly(n^d)$ runtime of Theorem~\ref{thm:main-C}(i)) or for $d = 3$ (improving $q^{O(n)}$~\cite{LLQTW26})? In characteristic zero, Theorem~\ref{thm:main-B} shows that any algebraic approach within fixed bounded-degree rational representation functors must bypass equivariant square-matrix inversion (e.g., via invariants of growing degree $\Omega(n)$ or non-inversion module decompositions); extending or refuting analogous bounded-degree equivariant matrix-inversion obstructions in positive characteristic and over finite fields $\F_q$ (cf.\ Remark~\ref{rem:char-p-obstruction-limits}) is an interesting structural question in its own right.
  \item \textbf{Unconditional deterministic factoring elimination for superpolynomial primes.} In Theorem~\ref{thm:main-A}, witness extraction requires zero root extractions (and zero discrete logarithms for $q \ge \log n$, Lemma~\ref{lem:coprime-hilbert90}), leaving equal-degree univariate polynomial splitting of $\chi_{E_k}(z)$ over $\F_q$ when $p = n^{\omega(1)}$ as the sole source of randomness on the full $1 - C_d / \log n$ class (recall that under GRH, deterministic polynomial-time factoring is known only for bounded degree or special Galois structures~\cite{Ron88}, while general degree-$n$ factoring is known only in quasipolynomial time~\cite{Evd94}). Can $\TIid{4}$ over arbitrarily large prime fields $\F_p$ be decided deterministically in $\poly(n, \log p)$ bit time on a $1 - o_n(1)$ fraction of inputs without factoring $\chi_{E_k}(z)$ into equal-degree irreducibles (e.g., by working directly over the squarefree \'etale algebras $\F_p[z] / (\chi_{E_k}(z))$)?
  \item \textbf{Joint $(d, n)$ dense-box complexity in Grochow--Qiao Open Question~10.8.} Composing our partitioned $(+,+,+)$ reduction (Theorem~\ref{thm:linear-order-red}) with Grochow and Qiao's linear-length partition-removal theorem~\cite[Theorem~5.1]{GQ25} yields a single unpartitioned $3$-tensor of padded dense entry count $2^{O(d)} n^{3\lceil d/3\rceil}$ ($O_d(n^d)$ when $3 \mid d$ and $O(n^6)$ at $d = 4, 5, 6$), whereas composing with our one-mode construction (Theorem~\ref{thm:one-mode-removal}) yields $\poly(d) \cdot n^{2\lfloor d/3\rfloor + 2\lceil d/3\rceil}$ ($O(n^6)$ at $d = 4, 5$). Can one achieve unpartitioned $3$-tensor entry count $\poly(d) \cdot n^d$ simultaneously for all $d \ge 4$ (including $d \equiv 1, 2 \pmod 3$, e.g.\ $O(n^4)$ at $d = 4$ and $O(n^5)$ at $d = 5$)? Note that Theorem~\ref{thm:omega-M4} constrains only full-$\SL_M$-equivariant high-rank slice tags and does not rule out $O_d(n^d)$ unpartitioned reductions via $1$-dimensional marker gadgets or non-equivariant encodings.
\end{enumerate}

\end{document}